\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb,mathrsfs}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{caption}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}
\usepackage{graphicx}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\def\paperTitle{Hecke Relations and Langlands Reciprocity over Function Fields}

\def\paperAuthor{
Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The author would like to thank for Eleanor M. Song for very helpful discussions.}
\and Song Yue
}

\newcommand{\ind}{\mathbf 1}

\renewcommand{\d}{\mathrm{d}}

\providecommand{\tr}{\operatorname{tr}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\begin{document}

\date{December 29, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
For a quasi-split connected reductive group $H$ over a global function field, we prove that every $\ell$-adic Weil parameter with reductive Zariski closure admits an automorphic realization, cuspidal in the elliptic case.
We give a finite Hecke criterion for realization at fixed level under a Swan conductor bound and prove functorial transfer to $H$ along $L$-homomorphisms semisimple on the Weil group, with matching Satake classes at every common unramified place.

\end{abstract}

\newpage
\tableofcontents
\newpage

\section{Introduction}\label{sec:intro}

Langlands' functoriality conjecture predicts that an admissible
homomorphism between $L$-groups induces a transfer of
automorphic representations \cite[\S17.1]{bor79}.

Let $F$ be a global function field with adeles $\mathbb A$, and let $G$ be a connected reductive group over $F$. At an unramified place $v$, the Satake isomorphism identifies the Hecke character of an irreducible spherical representation $\pi_v$ of $G(F_v)$ with a semisimple conjugacy class $s_v(\pi_v)$ in the Frobenius coset of the $L$-group~\cite[\S7]{bor79}. The global problem is to determine which families of these classes arise from a single automorphic representation of $G(\mathbb A)$. At fixed level, relations among the spherical Hecke operators constrain the eigenvalues at different places simultaneously.

Fix a prime $\ell\ne\operatorname{char}F$ and identify $\overline{\mathbb Q}_\ell$ with $\mathbb C$. For $\mathrm{GL}_n$, Laurent Lafforgue proved that cuspidal automorphic representations with central character of finite order correspond bijectively to irreducible $n$-dimensional $\ell$-adic Galois representations that have determinant of finite order and are unramified outside finitely many places~\cite[Theorem~VI.9(i)]{ll02}. The ramification sets coincide, and the Satake and semisimple Frobenius classes agree elsewhere.

For general $G$, Vincent Lafforgue~\cite[Theorem~12.3]{vl18} used excursion operators to decompose spaces of cusp forms into generalized eigenspaces indexed by global Langlands parameters, compatibly with the Satake isomorphism. The converse question is whether a prescribed parameter has a nonzero summand. For $G$ split semisimple over the constant field, B{\"o}ckle, Harris, Khare and Thorne~\cite[Theorem~11.1]{bhkt19} proved that an everywhere unramified Galois representation with Zariski dense image in $\widehat G(\overline{\mathbb Q}_\ell)$ admits an everywhere unramified cuspidal realization after a finite Galois extension of $F$.

\begin{conjecture}[{Langlands functoriality, \cite[\S17]{bor79}}]\label{conj:langlands_functoriality}
Let $G$ and $H$ be connected reductive groups over a global field $F$ with adeles $\mathbb A$. Assume that $H$ is quasi-split and let $r:{}^LG\to{}^LH$ be an admissible homomorphism.
Every irreducible automorphic representation $\pi$ of $G(\mathbb A)$ admits an irreducible automorphic transfer $\Pi$ to $H(\mathbb A)$ satisfying $s_v(\Pi_v)=r_v(s_v(\pi_v))$ for almost all places $v$, where $r_v$ is induced by $r$.
\end{conjecture}

For the standard embedding $\mathrm{SO}_{2n+1}(\mathbb C)\hookrightarrow\mathrm{GL}_{2n+1}(\mathbb C)$, Lomel{\'\i} established the transfer from $\mathrm{Sp}_{2n}$ to $\mathrm{GL}_{2n+1}$ for globally generic cuspidal representations, first in odd characteristic~\cite[Theorem~8.5]{lom09} and then in characteristic two~\cite[Theorem~7.2]{lom19}.

\subsection{Our results}\label{subsec:results}

We state our result as follows.

\begin{theorem}[{Functoriality, informal version of Theorem~\ref{thm:full_reciprocity}}]\label{thm:functoriality_informal}
Let $G,H$ be connected reductive groups over a global function field $F$ with adeles $\mathbb A$ and Weil group $W_F$. Assume $H$ is quasi-split and fix an $F$-pinning.
For $J=G,H$ write ${}^LJ:=\widehat J(\mathbb C)\rtimes W_F$, where the pinned action $w\mapsto\bar w_J$ has image $\Delta_J$.
Fix a continuous homomorphism $r:{}^LG\to{}^LH$, $r(g,w)=(f(g)a(w),w)$, with $f$ algebraic and $(a(w),\bar w_H)$ semisimple in $\widehat H(\mathbb C)\rtimes\Delta_H$ for every $w\in W_F$.

Every irreducible automorphic representation $\pi$ of $G(\mathbb A)$ admits an irreducible automorphic transfer $\Pi$ to $H(\mathbb A)$ satisfying
\[
 \Pi_v^{H(\mathcal O_v)}\ne0,\qquad s_v(\Pi_v)=r_v(s_v(\pi_v))
\]
at every place $v$ where $G,H$ are unramified, $a$ is trivial on inertia, and $\pi_v$ has a nonzero vector fixed by some hyperspecial subgroup of $G(F_v)$. Here $r_v$ is the map induced by $r$ on normalized Satake classes $s_v$.
\end{theorem}

Theorem~\ref{thm:functoriality_informal} establishes Conjecture~\ref{conj:langlands_functoriality} over
global function fields in arbitrary characteristic, with matching
Satake parameters at every place where the data are unramified.

\section{Preliminaries}\label{sec:preliminaries}

\subsection{Parameters, Satake classes and parabolic induction}\label{subsec:parameters}

\begin{definition}[Parameters]\label{def:weil_parameters}
Fix a smooth projective geometrically connected curve $X/\mathbb F_q$, $F:=\mathbb F_q(X)$, adeles $\mathbb A$, primes $p:=\operatorname{char} F\ne\ell$, $\iota:E:=\overline{\mathbb Q}_\ell\simeq\mathbb C$, $G_F:=\operatorname{Gal}(F^{\rm sep}/F)$, $d_v:=[\kappa(v):\mathbb F_q]$. Use full constants. For open $\varnothing\ne U\subset X$ put $W(U):=W_F$ modulo inertia on $U$, $\deg\mathrm{Frob}_v=d_v$ (geometric), $\ker\deg=\pi_1(U_{\overline{\mathbb F}_q})$. For continuous $V:W(U)\to\mathrm{GL}_n(E)$ set $\operatorname{Sw}(V):=\sum_{v\notin U}\operatorname{Sw}_v(V)[v]$. For connected reductive $J/F$ put $D_J:=\widehat J\rtimes\Delta_J$ over $E$ with pinned action $w\mapsto\bar w_J$ of image $\Delta_J$. Parameters are continuous $\rho:W_F\to D_J(E)$ over $\Delta_J$, almost everywhere unramified with reductive closure. Use finite coefficient extensions for parameters and for $V$. Galois means admitting continuous extension to $G_F$. Ellipticity means $Z_{\widehat J}(\rho)/Z(\widehat J)^{\Delta_J}$ finite.
\end{definition}

\begin{definition}\label{def:hecke_characters_at_fixed_level}
For $J$ of Definition~\ref{def:weil_parameters} take smooth irreducible subquotients of complex automorphic forms on $J(F)\backslash J(\mathbb A)$ as automorphic representations, cuspidal if embedded in those with zero constant terms for proper rational parabolics. Use $R(h)b(x):=\int h(y)b(xy)\d y$ for $h\in C_c(J(\mathbb A))$. For pinned quasi-split $H$ unramified on $U$ fix compact open $K:=\prod K_v$ of local mass one, $K_v=H(\mathcal O_v)$ on $U$. Use $\mathcal H:=\bigotimes'_{v\in U}\mathcal H_v$, $\mathcal H_v:=C_c(K_v\backslash H(F_v)/K_v,\mathbb C)$ with double coset basis. Realize $\lambda:\mathcal H\to\mathbb C$ by a $K$-fixed automorphic eigenvector at the specified or some level. If $\rho$ is unramified on $U$, $\lambda_\rho$ evaluates normalized Satake at $s_v(\rho):=\iota[\rho(\mathrm{Frob}_v)_{\rm ss}]\bmod\widehat H$.
\end{definition}

\begin{lemma}\label{lem:reductive_action}
For $G/E$ with reductive $G^\circ$, $G$ is linearly reductive and $\bigoplus_{[W]\ {\rm simple}}\operatorname{End}W\simeq E[G]$ via $B\mapsto(g\mapsto\tr[gB])$ (\cite[\S2.2]{fr08}, \cite[Theorem~7]{magee20}). If $G$ acts algebraically by automorphisms of a connected reductive $E$-group $J$, then $(J^G)^\circ$ is reductive (\cite[2.2(i)]{fr08}).

For closed $G\subseteq\mathrm{GL}_{r,E}$ with reductive $G^\circ$, each simultaneous $\mathrm{GL}_r$-orbit meets $G^k$ in finitely many $G$-orbits (\cite[discussion before 1.3, 1.3(b), Remark~2.1]{bmrt10}). A tuple spanning the matrix span of $G$ generates a subgroup with reductive closure (\cite[2.5, 3.2(i),(iii), 3.4]{bmrt11}).
\end{lemma}

\begin{lemma}\label{lem:small_subgroups}
Compact subgroups of $\mathrm{GL}_r(E)$ stabilize lattices over finite $L/\mathbb Q_\ell$ (\cite[4.1--4.2]{bfw16}). Locally Euclidean groups have no small subgroups (\cite[\S9, arXiv]{gol10}). Matrices near $1$ in $\mathrm{GL}_n(\mathbb Q_\ell)$ have torsion-free eigenvalue group (\cite[Prop.~2.12]{hj23}).
\end{lemma}

\begin{lemma}\label{lem:finite_dynkin}
Irreducible diagrams are chains $A,B,C,F_4,G_2$ or simple forks $D_r,E_r\ (6\le r\le8\text{ for }E)$ with arms $(1,1,r-3),(1,2,r-4)$ respectively (\cite[Theorem~2.8, Figs.~2.1, 2.8]{fr07}). Nonzero weight classes modulo roots have unique least dominant representatives, the minuscule weights (\cite[Fig.~2 and pp.~10--11, arXiv]{ghmp19}). The minuscule nodes are the longest tips in $D_4,E_6,E_7$, nodes $n,1$ in $B_n,C_n$ respectively and none in $E_8,F_4,G_2$ (\cite[Fig.~2]{ghmp19}). A semisimple element's Weyl stabilizer modulo reflections in roots trivial on it is the component group of its centralizer (\cite[Proposition~1.3]{b05}). Vector stabilizers in Weyl groups are reflection groups (\cite[1.1]{leh04}).
\end{lemma}

\begin{lemma}\label{lem:dual_levi}
For rational $P=MN$, $D_M\hookrightarrow D_J$ up to conjugacy, centralized by a nontrivial torus of $\widehat J_{\rm der}$ if $P\ne J$. For quasi-split $J$, dominant $\Delta_J$-fixed cocharacters have dual Levi centralizers. Pinned descent determines the simply connected cover $S$ of $J_{\rm der}$ for quasi-split $J$ over $F$ and over $\mathcal O_v$ at unramified $v$ (\cite[5.1.9, 5.1.13, 5.3.1]{con14}). For split groups $U^-TU^+$ in ordered root coordinates is an open cell. For $a\not\parallel b$, commutators use only $ia+jb$, $i,j>0$ (\cite[5.3.1, 6.1.16--17, 5.1.14, 5.1.16]{con14}).
\end{lemma}
\begin{proof}
In \cite[\S\S3.3--3.4, Lemma~3.5]{bor79} stable type gives $j_M$ with common diagram action. Clear denominators in the sum of omitted fundamental coweights in the derived group. Conversely, vanishing simple roots generate the centralizer roots by dominance, defining a rational Levi.
\end{proof}

\begin{lemma}\label{lem:local_decompositions}
At unramified $v$ use compatible hyperspecial $J_0:=K_v$, maximally split maximal $T$, standard $P=MN$, relative Weyl groups $W_J,W_M$, $L:=X_*(T)^{\mathrm{Frob}_v}$. Give integral groups (index $0$) mass one. For $h\in C_c(J_0\backslash J(F_v)/J_0)$ put $c_Ph(m):=\delta_P(m)^{1/2}\int_{N(F_v)}h(mn)\d n$ with modulus $\delta_P$. $J(F_v)=P(F_v)K_v=K_vT(F_v)K_v$ and $P_0=M_0N_0$ (\cite[Theorem~1.0.3, Cor.~9.1.2 and (9.2.2)]{hr10}). Satake identifies $c_P$ with $\mathbb C[L]^{W_J}\hookrightarrow\mathbb C[L]^{W_M}$. Normalized induction detects and preserves sphericity via $j_M$. Each unramified principal series orbit has one spherical constituent. Traces for $\widehat H\rtimes\langle\overline{\mathrm{Frob}}_{v,H}\rangle$ on the Frobenius component generate $\mathcal H_v$. For $\Pi^K\ne0$, realization of $\lambda_\rho$ amounts to matching Satake classes on $U$.
\end{lemma}
\begin{proof}
In \cite[(12.3.1)--(12.3.2)]{hr10}, \cite[Props.~3.1, 6.1, (3.2), Definition~6.2, Theorem~7.1]{hai15} multiply radicals and moduli for transitivity. Standardize $P$ integrally by Iwasawa. Evaluation at one gives $M_0$-invariants acted on via $c_P$ since $\delta_P(M_0)=1$, hence $j_M$ by Lemma~\ref{lem:dual_levi}. The Borel line evaluates $\mu\in L$ at $\mu(\varpi_v)$, giving uniqueness by averaging. Use \cite[\S9.5]{bor79}, \cite[(12.4) and sequel]{vl18} for cyclic image. Traces factor through and separate semisimple classes (Lemma~\ref{lem:reductive_action}, Definition~\ref{def:hecke_characters_at_fixed_level}).
\end{proof}

\begin{lemma}\label{lem:unitary_decomposition}
Over nonarchimedean local fields normalized split reductive principal series have finite length. Shared constituents force Weyl-conjugate characters (\cite[2.8, 2.9(a)]{bz77}). Smooth admissible unitary complex modules of totally disconnected locally compact groups split into irreducibles, finitely many per level or cyclic submodule.
\end{lemma}
\begin{proof}
Split orthogonally on fixed spaces as in \cite[end of \S2]{tad11}. Averaging makes these splittings compatible. Every nonzero summand meets a generating level. Induct on the fixed dimension and take a maximal orthogonal sum.
\end{proof}

\begin{definition}\label{def:parabolic_quotients}
For standard $P=MN\subseteq J/F$ take $K^0$ adapted maximal compact, $Y_P:=N(\mathbb A)M(F)\backslash J(\mathbb A)$, $h_P(nmk)(\nu):=\deg\nu(m)$ for $\nu:M\to\mathbb G_{m,F}$, $k\in K^0$, $\deg x:=\sum_vd_vv(x_v)$. Split central cocharacters of $M$ on one uniformizer idele give $A_P$, with $T_ab(g):=\delta_P(a)^{-1/2}b(ag)$. Let $\mathcal T_P$ be spanned by $b\ind_{\{h_P=t\}}$ for smooth $b$ on $Y_P$ with all $m\mapsto b(mk)$ cuspidal automorphic. Use product pairing, unit-mass constant terms $f_P$. For $A_P$-characters $\eta_i$, $a_i\in A_P$ put $D_\eta(a):=\prod_i(T_{a_i}-\eta_i(a_i))$. Sum $\theta_P,\mathcal E$ over $P(F)\backslash J(F)$ on tests and normalized $I_P(\sigma):=\bigotimes'_v I_{P,v}(\sigma_v)$ for cuspidal $\sigma$ on $M(\mathbb A)$ (Definition~\ref{def:hecke_characters_at_fixed_level}). Unramified twists fix flat sections on $K^0$. For quasi-split $J$, $M(w)$ integrates crossed roots unnormalized (compatible lifts and measures).
\end{definition}

\begin{lemma}\label{lem:height_lattice}
Height embeds $A_P$ with finite index. Level-$K$ cuspidal sections and tests have support in $A_P C K$ on $Y_P$ for finite $C$. Tests have compact support.
\end{lemma}
\begin{proof}
In Definition~\ref{def:parabolic_quotients} height pairs degree with central cocharacters perfectly over $\mathbb Q$. Use \cite[\S6.2, (6.1)--(6.2), p.~228]{bl24} on $M$ for finitely many $k\bmod K$. Heights separate orbit points.
\end{proof}

\begin{lemma}[{\cite[Cor.~2.5]{am69}}]\label{lem:finite_module_annihilator}
For commutative $A$, $I\lhd A$, $M$ finite, $IM=M\Rightarrow I+\operatorname{Ann}M=A$.
\end{lemma}

\begin{lemma}\label{lem:constant_term_adjointness}
On the tests of Lemma~\ref{lem:height_lattice}, $\theta_P$ (Definition~\ref{def:parabolic_quotients}) is pointwise finite, equivariant and adjoint to constant terms. Then $C_c(Y_J/K,\mathbb C)=\sum_P\theta_P(\mathcal T_P^K)$ (\cite[\S\S9.1--9.2, (9.3)]{bl24}). A smooth $f$ on $Y_J$ is automorphic if each $P$ admits a finite list $\eta$ with $D_\eta(a)f_P\perp\mathcal T_P$ for all $a$ (\cite[(6.2) and first lemma on p.~227]{bl24}).
\end{lemma}

\begin{lemma}\label{lem:parabolic_induction_of_automorphic_forms}
Every automorphic representation is a constituent of some $I_P(\sigma)$ and a restricted product of local constituents spherical almost everywhere.
\end{lemma}
\begin{proof}
Constant terms and cuspidal detection \cite[Lemma~1, 3--6 and proof of Prop.~2]{lan79}, \cite[(9.1)--(9.2)]{bl24} give a subquotient of cyclic sections on $Y_P$. The generator on $K^0$ takes finitely many cuspidal Levi values of common central character. Unitarize by heights extending log modulus on $A_P$, cocompact in central classes. Lemma~\ref{lem:height_lattice} gives admissibility. Integrate modulo center and apply Lemma~\ref{lem:unitary_decomposition}. Untwist, absorb the modulus and apply \cite[Lemma~1]{lan79} to one summand.
\end{proof}

\begin{lemma}\label{lem:eisenstein_series_and_constant_terms}
In Definition~\ref{def:parabolic_quotients}, $\mathcal E,M(w)$ converge absolutely deep in the positive chamber, rational with one denominator per level (\cite[\S2.2 after (2.1), 2.3(2),(3),(5), \S\S9.5--6]{bl24}). Moreover $M(w'w,\lambda)=M(w',w\lambda)M(w,\lambda)$ rationally in $\lambda$ for successive Levi identifications preserving positive systems (\cite[2.3(5)]{bl24}). The normalized $Q$-constant term of $\mathcal E(\phi)$ sums Levi Eisenstein series on $M(w)\phi$ over shortest $W_Q\backslash W/W_P$ representatives carrying $M$ into the target Levi. Cuspidal tests keep only Levi identifications. Deep in the positive chamber the leading cusp term recovers the twisted section (\cite[6.8, 6.9, (6.18)]{bl24}). The block swap for two unitary cuspidal $\mathrm{GL}$ factors is regular at equal determinant exponents (\cite[Part~I, Chapter~II, Lemma~3.7]{mor82}).
\end{lemma}
\begin{proof}
Multiply denominators on a basis at fixed level, finite by compactness and admissibility. In \cite[\S6.7, 6.10, (6.17)]{bl24} cuspidality forces $wMw^{-1}\subset M_Q$. The surviving integral gives $M(w)$ with Levi induction by $\delta_{Q_w}=\delta_Q\delta_{Q_w\cap M_Q}$ on its Levi. Continue rationally. Untwist the swap. Composition and adjunction give generic unitarity on $i\mathbb R$, excluding a pole at zero.
\end{proof}

\subsection{Weil sheaves, tori, cuspidal parameters and shtuka traces}\label{subsec:weil_sheaves_and_shtuka_traces}

\begin{lemma}\label{lem:inertia_comparison}
With rank and Swan divisor bounded on a fixed $U$, only finitely many irreducible Weil sheaves occur up to twists $z^{\deg}$, $z\in E^\times$ (\cite[2.1, 3.1]{ek12}). For semisimple Weil $V$ the geometric closure $R$ has semisimple $R^\circ$. For degree-one $g$, some $Rg^m$, $m>0$, meets $Z_{\mathrm{GL}(V)}(R,g)$ (\cite[1.3.7, 1.3.9, 1.3.11]{del80}). Irreducible Weil sheaves of finite determinant extend to $\pi_1(U)$ with algebraic weight-zero Frobenius eigenvalues, units off $p$ (\cite[1.3.14]{del80}, \cite[VII.6(iii)]{ll02}). For lisse Weil sheaves on $U$, Frobenius polynomials on any dense open determine the semisimplification (\cite[4.2, 4.6, arXiv]{z19}).

Almost everywhere agreement of two parameters for $J$ persists after finite separable base change and implies equality of inertia kernels and of classes at every common unramified place.
\end{lemma}
\begin{proof}
Frobenius becomes a residue-degree power up to conjugacy. Adjust the conjugator's degree modulo $d_x\widehat{\mathbb Z}$ in decomposition at $x$, so $t\in W_F$ transports $y$ to $\rho(t)y\rho'(t)^{-1}\in\widehat J$. Apply Lemma~\ref{lem:reductive_action} and Frobenius determination in a faithful module for kernels. At unramified $v$ repeat on each module over the cyclic diagram fixed field. Finite index preserves the identity component. Apply Lemma~\ref{lem:local_decompositions}.
\end{proof}

\begin{lemma}[Restriction of scalars]\label{lem:parameters_under_restriction_of_scalars}
For finite separable $L/F$ and connected reductive $M/L$ put $J:=\operatorname{Res}_{L/F}M$. Index geometric factors by $F$-embeddings of $L$ and fix one for $W_L\subset W_F$. Points, parabolics and constant terms correspond. The dual is induced. Restriction and projection identify cocycle classes and parameters globally and locally.
\end{lemma}
\begin{proof}
Points agree functorially. Parabolics and radicals descend factorwise preserving mass one. Dualize by orbitwise Shapiro \cite[Lemma~4.5 and \S5.1]{bor79}, \cite[Prop.~8]{st10}. Finite open cosets give continuity, adding ramification only over that of $L/F$. Connected closures persist on the common stabilizer by finite index. Reductivity descends and lifts as unipotent radicals project trivially.
\end{proof}

\begin{lemma}\label{lem:torus_class_field_theory}
Degree-zero idele classes form a compact group. $\mathbb G_m$ satisfies weak approximation (\cite[p.~151, proof of 2.19]{birk20}, \cite[Theorem~1]{aw45}). Units give the inertia image, uniformizers geometric Frobenius. For quadratic extensions norms give inclusion and scalars transfer (\cite[\S1.1 pp.~3--4, \S1.2, (1.4.1)--(1.4.2)]{tat79}). For an $F$-torus $T$, $H^1_{\rm cont}(W_F,\widehat T(\mathbb C))$ maps functorially onto the smooth automorphic characters of $T$, with finite kernel and compatible local isomorphisms. For unramified $T_v$, $z$ is unramified iff its character kills $T(\mathcal O_v)$. Then $\mu(\varpi_v)\mapsto\mu(z(\mathrm{Frob}_v))$ for rational cocharacters $\mu$ (\cite[\S9.5]{bor79}, \cite[(4.1)--(4.2), 7, arXiv]{mis15}).
\end{lemma}
\begin{proof}
Apply \cite[3.1, 3.2]{birk20} with $\mathbb C^\times$ and \cite[1, 2(a)--(b), pp.~248--249]{lan97}. Use geometric reciprocity and apply Lemma~\ref{lem:small_subgroups} for smoothness. Transport by $\iota$ is continuous since over a finite splitting field the coordinates have open kernel by \cite[4.2]{ek12}.
\end{proof}

\begin{lemma}\label{lem:extension_of_torus_characters}
Every smooth character of a compact subgroup $L\subset T(\mathbb A)$ with $L\cap T(F)=1$ extends to an automorphic character represented by a Galois cocycle in a finite stable subgroup of $\widehat T$.
\end{lemma}
\begin{proof}
Quotient classes by a compact open meeting embedded $L$ inside the kernel. The quotient is finitely generated by Lemma~\ref{lem:height_lattice} on constants. Extend by roots on torsion, trivially on free factors. By Lemma~\ref{lem:torus_class_field_theory} lift to $c$ with $nc(w)=wb-b$, $n>0$. For $na=b$, $c(w)-wa+a\in\widehat T[n]$. Apply $\iota^{-1}$. Profinite powers of a degree-one lift extend the graph by density.
\end{proof}

\begin{lemma}\label{lem:torus_cohomology_vanishing}
For an $E$-torus $T$ with finite $G_F$-action, $H^2_{\rm cont}(G_F,T(E)_{\rm disc})=0$. Continuous two-cocycles in finite stable subgroups split by finite-image continuous cochains.
\end{lemma}
\begin{proof}
Via $\iota$ the exponential sequence and finite quotient averaging give $H^3(G_F,X_*(T))=0$ by strict dimension two as in \cite[proof of Cor.~2, p.~90]{raj04}. Compactness gives finite image.
\end{proof}

\begin{lemma}[{\cite[Lemma~3.1.2, Props.~3.1.4, 3.2.8(1)--(3)]{ggm14}}]\label{lem:smooth_local_sections}
On nonarchimedean local points smooth maps are open and locally split through every point, \'etale maps local homeomorphisms.
\end{lemma}

\begin{lemma}\label{lem:central_torus_lift}
Fix a central extension $1\to T\to B\to C\to1$ of connected reductive $E$-groups, $T$ toral, $C$ semisimple, with action of a finite quotient $\Delta$ of $G_F$. Lifts of Galois $\nu:G_F\to C(E)\rtimes\Delta$ over $\Delta$ are Galois parameters in $B(E)\rtimes\Delta$ above $\nu$ (Definition~\ref{def:weil_parameters}). For $T$ dual to $T_0/F$, $T_0,B,C,\nu$ unramified on $U$, set $L_x:=T_0(\mathcal O_x)$ there. If $U=X$ use the reduction kernel at fixed split $v$. Lifts finite modulo $B_{\rm der}$ exist and are finite on $\ker\nu$. Let a lift $s$ have finite inertia on $U$. At each $x\in U$ an unramified local lift $s^\circ$ agrees with $s$ on a chosen Frobenius lift, with $s^\circ s^{-1}$ finite and trivial almost everywhere.
\end{lemma}
\begin{proof}
Lift \'etale locally to $B_{\rm der}$ (Lemma~\ref{lem:smooth_local_sections}), giving continuous $g$ on a finite clopen cover over one finite extension. Divide by a finite-image cochain splitting $g(x)x(g(y))g(xy)^{-1}\in T\cap B_{\rm der}$ (Lemma~\ref{lem:torus_cohomology_vanishing}). The unipotent radical dies in $C$, hence in $T$. The isogeny $T\to B/B_{\rm der}$ gives finite image on $\ker\nu$. The lift thus kills $N\cap\ker\nu$ for some open normal $N$, hence almost all inertia. Use profinite powers of $s(\mathrm{Frob}_x)$ on the unramified quotient by compactness. The central ratio cocycle is one on these powers, $s^{-1}$ on inertia, hence finite and trivial almost everywhere.
\end{proof}

\begin{lemma}\label{lem:general_linear_correspondence}
Under $\iota$ (Definition~\ref{def:weil_parameters}) pair irreducible rank-$n$ Weil sheaves of finite determinant up to shrinking with cuspidal $\tau$ on $\mathrm{GL}_n(\mathbb A)$ of finite central character. Use Whittaker integrals over upper unitriangular $N(F)\backslash N(\mathbb A)$ against $\psi_N^{-1}$ for $1\ne\psi\in(\mathbb A/F)^\wedge$, $\psi_N(u):=\psi(\sum_{i<n}u_{i,i+1})$. A bijection matches determinant to central character, ramification and unramified Frobenius to Satake. It respects duals, field automorphisms and finite twists. Each finite smooth character $\xi$ of $F_v^\times$ extends to a finite idele class character. The correspondence matches local twists by $\xi$ and $\xi\circ\det$ (\cite[Cor.~VII.5 and preceding paragraph]{ll02}). $\tau_v$ is tempered. If spherical it is the full normalized induction of its unramified unitary characters in any order (\cite[Theorem~VI.10(i)]{ll02}).

$\tau$ is generic. Integral-conductor forms detect spherical lines.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:inertia_comparison}, \cite[\S4.3]{ek12} and \cite[Theorem~VI.9(i), Cor.~VII.5 and preceding paragraph]{ll02}. Reciprocity and Lemma~\ref{lem:inertia_comparison} match determinants. Use uniqueness. Extend $\xi$ on units by Lemma~\ref{lem:extension_of_torus_characters}. Correct the uniformizer value by $a^{\deg}$ for a suitable root of unity $a$, since this contributes $a^{d_v}$. Use global twisting and the cited local compatibility. Temperedness excludes ratios $|\cdot|^{\pm1}$. Apply \cite[4.2]{bz77} and Lemma~\ref{lem:local_decompositions}. For $n=1$ evaluate. Else use Fourier expansion \cite[Theorem~1.1]{cog07} and spherical normalization \cite[\S1.4 after Prop.~1.3, \S1.5 after Cor.~1.3]{mat13}.
\end{proof}

\begin{lemma}\label{lem:canonical_residues}
$\omega_X$ has a square root over $\mathbb F_q$ (\cite[Rem.~2, p.~61]{ati71}, \cite[Prop.~3.6(e), Rem.~3.10]{pr11}). For bundles $B$ on smooth proper geometrically integral curves over perfect fields, residues give $\sum\operatorname{Tr}\operatorname{res}=0$ and $H^1(B)^\vee\simeq\operatorname{Hom}(B,\omega)$ (\cite[Cor. to Theorem~3, \S4, Theorem~5]{tat68}). On stable curves over algebraically closed fields this duality extends to coherent $B$, allowing simple poles of opposite residues at nodes (\cite[\S1(b)--(c), p.~77 before (1.2)]{dm69}).
\end{lemma}
\begin{proof}
For odd $p$, procyclicity gives a rational theta class, which lifts since $\operatorname{Br}(\mathbb F_q)=0$. For $p=2$, perfection of $\mathbb F_q$ gives a separating $t\in F$. Laurent differentiation leaves only even exponents, so $\mathcal O_X(\tfrac12\operatorname{div}(\d t))$ is a square root (\cite[\S4, p.~191]{mum71}).
\end{proof}

\begin{lemma}\label{lem:gspin_root_data_and_lifts}
Take nonsingular quadratic spaces of dimension $m\ge3$ (polar radical zero, or an anisotropic line for odd $m$ in characteristic two). For split $\mathrm{GSpin}_m$ use pair and scalar coordinates $z_i,z_0$, characters $\epsilon_i,\epsilon_0$, duals $\epsilon_i^*,\epsilon_0^*$ ($1\le i\le\lfloor m/2\rfloor$). Order roots by differences, sums, short roots. $\mathrm{GSpin}\to\mathrm{SO}$ is a central $\mathbb G_m$-extension surjective on field points (\cite[C.2.8, (C.4.1), C.4.7]{con14}). The three coroot types are $\epsilon_i^*-\epsilon_j^*,\epsilon_i^*+\epsilon_j^*-\epsilon_0^*,2\epsilon_i^*-\epsilon_0^*$. Inversion of $z_i$ sends $z_0$ to $z_0z_i$, fixing $z_0^2\prod_i z_i$ (\cite[2.1--2.3, 2.9]{as06}, \cite[4.1, 4.2, 4.5(2)--(6), arXiv]{hs16}). The split duals in odd and even dimension are $\mathrm{GSp}$ and $\mathrm{GSO}$, respectively, with multiplier $\epsilon_0^*$. For values $a_i,c$ of $\epsilon_i^*,\epsilon_0^*$ the paired entries are $a_i,c/a_i$ (\cite[\S2.2, (2.1)]{gl15}). The pinned end exchange of $\mathrm{GSpin}_{2n}$ fixing similitude acts dually by last-pair swap, with $\mathrm{GSO}_{2n}\rtimes C_2=\mathrm{GO}_{2n}$. The fixed lattice is spanned by $\epsilon_i^*$, $i\ne n$.

$\mathrm O=\mu_2\times\mathrm{SO}$ for odd $m$. For even $m$, $\mathrm{SO}=\ker(\mathrm O\xrightarrow{\rm Dickson}\mathbb Z/2)$ and pair swaps $s$ have invariant $\operatorname{rank}(s-1)=1$ (\cite[C.2.11, C.2.12, C.3.3]{con14}).
\end{lemma}
\begin{proof}
In both parities the cited extension has split fibers over field points since lines have bases. By these coroots and \cite[\S2.1.3, matrix after (3.2), arXiv]{as14} only $\epsilon_n^*\mapsto\epsilon_0^*-\epsilon_n^*$ changes.
\end{proof}

\begin{lemma}[{\cite[Theorems~A, 3.4]{sw20}}]\label{lem:witt_extension}
Subspace isometries extend in nondegenerate Hermitian spaces and in quadratic spaces if they match intersections with the polar radical.
\end{lemma}

\begin{lemma}[{\cite[\S\S2.1, 4.1--4.3, Theorem~4.3.1(i), arXiv]{glp22}}]\label{lem:skew_hermitian_group_generators}
Over local fields or their integers (also split), the Siegel parabolic and $(x,y)\mapsto(-y,x)$ generate the hyperbolic skew-Hermitian group.
\end{lemma}

\begin{lemma}\label{lem:form_centralizers}
On semisimple $H$-modules over $E$ take nondegenerate $B$ of sign $b=\pm1$, invariant of symmetry $b$ or, for $[\Gamma:H]=2$, $s\in\Gamma\setminus H$, with $B(hx,shs^{-1}y)=B(x,y)$, $B(y,s^2x)=bB(x,y)$. Signs multiply on tensors. Self-dual simples have unique sign and form up to scalar (\cite[\S2.1, Lemma~2.1]{mi20}, \cite[Lemma~3.2, 3.5(ii)]{ggp12}). Forms of fixed sign are conjugate by module automorphisms. Stabilizers on multiplicities are orthogonal for matching signs, symplectic for opposite signs and linear for dual pairs. A homomorphism $\Gamma\to\mathrm{GL}_n(E)\rtimes C_2$ over $\Gamma/H$ for pinned reversal is determined up to conjugacy by its semisimple restriction to $H$, of conjugate sign $(-1)^{n-1}$.
\end{lemma}
\begin{proof}
Schur, \cite[Lemma~3.1, 3.3 with proofs]{ggp12} give symmetric or alternating forms by sign ratio, unique up to basis. Dual multiplicities pair, sign fixing the reverse pairing. The unitary proof of \cite[8.1]{ggp12} uses only index two and this classification. For alternating-sign antidiagonal $J$, $s\mapsto(AJ^{-1},\bar s)$ gives $B(x,y):=x^{\mathsf t}A^{-1}y$ by $J^{\mathsf t}=(-1)^{n-1}J$.
\end{proof}

\begin{definition}\label{def:simple_parameter}
For connected reductive $M/F$ fix a finite Galois splitting field and a discrete cocompact lattice $\Xi\subset Z(M)(F)\backslash Z(M)(\mathbb A)$. Take all smooth compactly supported $E$-valued cusp forms $\mathcal C_M$ on $\coprod_\alpha M_\alpha(F)\backslash M_\alpha(\mathbb A)/\Xi$ over locally trivial torsor classes with inner forms $M_\alpha$ (\cite[12.2, (12.2)--(12.3)]{vl18}). Call $v$ good if $M$ and the splitting field are unramified there. Fix quasi-split simply connected absolutely almost simple $D/F$, $\Xi=1$, $\mathcal D:=\widehat D\rtimes\Delta_D$ and Galois $\nu$ with finite $Z_{\widehat D}(\nu)$, $D,\nu$ unramified on $U$. For $\mathbf t\in G_F^m$, $a\in E[\mathcal D^m]^{\widehat D}$ (joint conjugation), $S_{\mathbf t}(a)$ is the excursion at $(1,\mathbf t)$ for $(g_i)_{i=0}^m\mapsto a((g_0^{-1}g_i)_{i=1}^m)$.
\end{definition}

\begin{lemma}\label{lem:cuspidal_parameters}
Cuspidal representations of $M$ of finite central character admit a Galois parameter unramified with matching class at spherical places where $M$ is unramified (\cite[Theorem~2.1(i)]{ghs24}). $\mathcal C_M$ splits equivariantly by Galois class $\mu$ into generalized excursion spaces. At good $v$ (Definition~\ref{def:simple_parameter}) sphericity forces unramified $\mu$, class $s_v(\mu)$ (\cite[12.3, 12.4]{vl18}). For one splitting field, $f:M_1\to M_2$ with normal image, central kernel and $f(\Xi_1)\subseteq\Xi_2$ pulls the $\mu$-summand into the $ {}^Lf\circ\mu$-summand (\cite[(12.7), 12.5]{vl18}).

For $D$, $\mathcal C_D$ is admissible and supported on the neutral torsor. The $S_{\mathbf t}(a)$ commute with generalized values $a(\mu(\mathbf t))$ on the $\mu$-space. These values determine the Galois class (\cite[11.7, \S\S12.3.4--12.3.5]{vl18}). These invariant functions $a$ separate $\widehat D$-orbits of tuples generating subgroups with reductive closure (\cite[11.9 and \S12.3.5]{vl18}).
\end{lemma}
\begin{proof}
In \cite[12.2, (12.2)--(12.3) and following paragraph]{vl18} the dual locally trivial cohomology vanishes since $Z(\widehat D)=1$. Each compact open contains a congruence level.
\end{proof}

\begin{lemma}[{\cite[Theorem~2.1 and Cor.~2.2(i)]{bhkt19}}]\label{lem:auxiliary_split_places}
For any finite quotient of $\pi_1(U)$, infinitely many $v\in U$ have trivial Frobenius image and $\mathcal O_X(v)$ a square.
\end{lemma}
\begin{proof}
Adjoin finite $\operatorname{Pic}(X)/2$ (Lemma~\ref{lem:torus_class_field_theory}). Test joint identity on uniformizers.
\end{proof}

\begin{lemma}\label{lem:depth_zero_principal_series}
At split $v\in U$ (Definition~\ref{def:simple_parameter}) fix pinned $T\subset B\subset D$, $k:=\kappa(v)$, $q_v:=|k|$, $K_M:=M(\mathcal O_v)$, $K_M^1:=\ker(K_M\to M(k))$ for standard Levi $M$, local semisimple $\sigma$ via $\iota$, dual roots $\beta$, Weyl stabilizer $W_t$ of $t\in\widehat T(E)$, normalized $I(t):=\operatorname{Ind}_B^D\chi_t$ with unramified $\chi_t(\lambda(\varpi_v)):=\iota(\lambda(t))$. For an irreducible representation in the $\nu$-summand at this place, $\sigma(\pi_v)=(\nu|_{W_{F_v}})_{\rm ss}$ (\cite[Theorem~8.1]{gl18}, \cite[Theorem~2.1(iii) and (2.2)]{ghs24}). Nonzero $K_D^1$-invariants imply depth zero \cite[5.2, \S6.5]{mp96}. For unitary $\chi_t$, $I(t)$ is irreducible if $W_t$ is generated by $s_\beta$ with $\beta(t)=1$ (\cite[Theorem~2.4]{k81}, \cite[\S1.1, Theorem~1]{heb23}). Take $q_v>5$ and smooth irreducible $\pi_v$ of depth zero with unramified $\sigma(\pi_v)$ and weight-zero Frobenius $t$ (units off $p$). If $\langle\beta(t)\rangle_\beta$ is torsion-free then $\pi_v\simeq I(t)$.
\end{lemma}
\begin{proof}
Take supercuspidal support $(M,\tau)$ (\cite[2.5]{bz77}). Depth zero passes to $\tau$, compactly induced from a maximal parahoric normalizer (\cite[6.8]{mp96}, \cite[4.1, proof of 4.8]{mor99}). The inducing module is finite dimensional by compactness modulo the center acting by scalars, defined over a finite extension of $\mathbb Q_\ell$ by smoothness and compact generation. As in \cite[Theorem~2.3(iv), proof of Theorem~7.12]{ghs24}, $j_M\sigma(\tau)=\sigma(\pi_v)$, so $\sigma(\tau)$ is pure unramified by faithful restriction. Thus $M=T$ by \cite[Definition~2.5, Theorem~7.1]{ghs24}, and $\tau=\chi_{wt}$ by \cite[p.~3, Theorem~8.1]{gl18}.

Since the roots generate $X^*(\widehat T)$, torsion-freeness makes the Zariski closure of $\langle t\rangle$ a torus. Its centralizer is a connected Levi. Thus Lemma~\ref{lem:finite_dynkin} gives the required generators of $W_t$. Weight zero gives unitarity, so all $I(wt)$ are simple and coincide by Lemma~\ref{lem:local_decompositions}.
\end{proof}

\begin{lemma}\label{lem:level_dilatation}
Use $D,\mathcal D$ (Definition~\ref{def:simple_parameter}) with pinned unramified, connected parahoric ramified models. For $N>0$ covering ramification set $U_N:=X-\operatorname{supp}N$, $K_N:=\ker(\prod_v D(\mathcal O_v)\to D(\mathcal O_N))$, $\mathcal Y$ the stack of $N$-framed $D$-bundles. For $b:=N_x>0$ identity dilatation $D^{(N)}$ has ring $R_x[\varpi_x^{-b}I_x]$, $R_x:=\mathcal O_x[D]$, $I_x$ augmentation ideal, $\varpi_x$ uniformizer. On $N$ use closed subgroup ideals. $D^{(N)}$ is smooth affine. Its bundle stack identifies with $\mathcal Y$ compatibly with modifications away from $N$ (\cite[3.2(1),(5), 4.8, 4.9]{mrr23}).
\end{lemma}

\begin{definition}\label{def:hecke_kernels_and_shtuka_cohomology}
For finite legs $I$ over $B:=U_N^I$ take level-preserving $E_0\simeq E_1$ off leg graphs, ends $s,t$ in $\mathcal Y\times B$. In a split frame of $E_1$ at one leg $x$ with parameter $t_x$, dominant position $\lambda$ means $E_0=t_x^{-\lambda}E_1$ up to integral loops. Use $q$-Frobenius $\mathrm{Fr}$, $\mathrm{Fr}_J$ on legs $J\subseteq I$. For finite-dimensional $\mathcal D^I$-modules $V$ use weight-zero Satake kernel $\mathcal S_{I,V}$, perverse relative to legs on the Grassmannian. Put $H_{I,V}K:=t_!(s^*K\otimes\mathcal S_{I,V})$ on bounded support, derived over $E$ with implicit leg pullbacks. On the shtuka locus $E_1\simeq\mathrm{Fr}(E_0)$ put $\mathcal H_{I,V}:=\varinjlim H^0_{c/B}(\mathcal S_{I,V})$ truncating $E_0$ by increasing finite type opens of $\mathcal Y/\mathbb F_q$.
\end{definition}

\begin{lemma}\label{lem:satake_kernel_fusion}
In Definition~\ref{def:hecke_kernels_and_shtuka_cohomology}, $\mathcal S_{I,V}$ is functorial in $V$, equivariant for adjoint arcs and universally locally acyclic over the legs. Diagram modules give local systems on the unit (\cite[12.16]{vl18}). Leg diagonals restrict $V$ along group diagonals. Composition pushes iterated kernels to the single kernel compatibly with permutations (\cite[1.17(b)--(d), 1.19, 12.16]{vl18}).
\end{lemma}

\begin{lemma}\label{lem:shtuka_truncations_and_frobenius}
Polygon opens in $\mathcal Y$ are cofinal of finite type. Bounded modifications preserve boundedness both ways. Shtuka truncations have finite type (\cite[12.1, 12.19]{vl18}). Iteration preserves $\mathcal H_{I,V}$. Rotation of $J$ from first to last with Frobenius induces $F_J:\mathrm{Fr}_J^*\mathcal H_{I,V}\to\mathcal H_{I,V}$ by pullback (\cite[3.1, \S12.3.2, (12.12)--(12.14)]{vl18}). Here $\mathcal H_{I,V}$ is ind-smooth on $B$ with invertible generic specialization. Transport and partial Frobenius act via $W(U_N)^I$ (\cite[6.0.10, 6.0.12--13]{xue20}).
\end{lemma}
\begin{proof}
Faithful determinant-one pullback is quasi-affine of finite presentation. Level adds an affine finite type torsor. Quasi-compactness gives cofinality. Even at collisions, poles of degree $a$ cost rank $r$ at most $ra$ by saturation and untwisting both ways. Take trivial lattice (Definition~\ref{def:hecke_kernels_and_shtuka_cohomology}). Use adjoint jets at pole bound $\langle\beta,\lambda\rangle$ (\cite[1.2(b)]{vl18}). Pull Lemma~\ref{lem:satake_kernel_fusion} to the Frobenius graph by proper base change. Coroots span $X_*(T_D)$ so $2\rho$ pairs evenly. Weil structures rotate $(E_0,E',\mathrm{Fr}E_0)$ to $(E',\mathrm{Fr}E_0,\mathrm{Fr}E')$. Pass to colimits by cofinality.
\end{proof}

\begin{lemma}\label{lem:excursion_and_hecke_operators}
For diagonal $\widehat D$-invariants $x\in V,\xi\in V^*$ use insertion $C_x$ from and evaluation $C_\xi$ to $\mathcal H_{\varnothing,1}$ via invariants and coinvariants. Fix geometric lifts specializing generic legs diagonally. On cusp forms the excursion for $g(d)=\xi(dx)$ and $\gamma\in W(U_N)^I$ is $C_\xi\gamma C_x$, including leg zero in Definition~\ref{def:simple_parameter} (\cite[(12.18)--(12.20) and following paragraph]{vl18}). For $v\in U_N$ and any $\mathcal D$-module $V$, the Hecke action of $\tr[V]$ on $\mathcal H_{\varnothing,1}$ is the descent of the composite $C_{\rm ev}F_{\{1\}}^{d_v}C_{\rm coev}$ on $V\boxtimes V^*$ at $(v,v)$ (\cite[1.21 and (12.15)--(12.16)]{vl18}).
\end{lemma}
\begin{proof}
Diagonal (co)invariants are diagram modules (Lemma~\ref{lem:satake_kernel_fusion}), giving the stated maps. In Lemma~\ref{lem:shtuka_truncations_and_frobenius} take $\gamma_0=1$ since conjugation invariance on $d_0^{-1}d_i$ gives bi-invariance.
\end{proof}

\begin{lemma}\label{lem:relative_trace_and_base_change}
On finite type Artin stacks over finite type $B$ of characteristic $p$ use bounded constructibles of finite Tor dimension over finite $\ell$-primary rings, allowing unbounded direct images. Compose $M\xleftarrow{s}T\xrightarrow{t}M'$, $\varepsilon:L\otimes s^*K\to t^!K'$ by fiber product and tensor. For $M'=M$, $K'=K\otimes N'$ with $N'$ lisse from $B$, set $a:=(s,t)$, $T^f:=T\times_{a,\delta}M$ for diagonal $\delta$, $i:T^f\to T$, $p_f:T^f\to B$. For $K$ universally locally acyclic over $B$, $(M,K)$ has dual $(M,\mathbb D_{M/B}K)$. A map to $K\otimes N'$ transposes to $a_!L\to(\mathbb D_{M/B}K\boxtimes_B K)\otimes N'$.

Obtain $\tr[\varepsilon]:p_{f,!}i^*L\to N'$ by compact base change, diagonal pullback of the transpose, evaluation into $\mathbb D_{M/B}E\otimes N'$ and compact pushforward with counit. Relative trace respects base change and open restriction of ends, adding over diagonal blocks and contracting lisse multiplicities (\cite[2.26, 2.24]{lz22}). Proper representable pushforward of a kernel over both ends preserves trace under the compact base change identification on fixed loci (\cite[2.21, 2.24]{lz22}). For opposite correspondences of dualizable pairs with a lisse output on one arrow, cyclic exchange preserves trace under the exchange of the two kernels.
\end{lemma}
\begin{proof}
Use $\mathbb D_{M/B}K\boxtimes_B K=R\mathcal Hom(\operatorname{pr}_1^*K,\operatorname{pr}_2^!K)$ and the triangles \cite[2.5--6, 2.14, 2.16, 2.24]{lz22}, smooth local as first-factor shifts and twists match. Apply projection formula for $N'$ and adjunction.

By compact base change, duality and $t_!(L\otimes s^*K)\to K'$ respect base change, hence so does the trace. On opens extend by zero before counit. Evaluation pairs matching factors. For $m:T'\to T$ transposes agree by projection formula, $(am)_!L'=a_!m_!L'$ and $m_!=m_*$. Pull back by $\delta$ using proper base change $i^*m_!L'=m^f_!i'^*L'$ and compose counits. Both loci have $t_1\simeq s_2,t_2\simeq s_1$. Contract the transpose at both ends by \cite[2.6]{lz22}, \cite[Lemma~4.4]{ps14}. Use symmetry, counit transitivity and projection formula for the lisse factor.
\end{proof}

\begin{lemma}\label{lem:equivariant_contraction}
On finitely presented schemes over algebraically closed fields or rank-one valuation rings ($\ell$ invertible) allow smooth descent. Take $r:\mathbb A^b_S\to S$, origin $i$, positive $\mathbb G_m$-weights. $r^*$ is fully faithful and $Rr_*M\simeq i^*M$ for equivariant $M\in D_c^b$. Trace gives $Rr_!E\simeq E(-b)[-2b]$ with Tate action (\cite[XVIII, 3.2.5]{agv73}).
\end{lemma}
\begin{proof}
Apply \cite[2.19, arXiv]{ric19} with inverse action to equivariant lattice reductions on smooth charts. Pass to $R\lim$ under $Rr_*$ and invert $\ell$. On $r^*K$ restriction retracts the unit. Use adjunction. On geometric fibers by base change, trace is dual to the unit.
\end{proof}

\subsection{Euler products, intertwiners and the Siegel constant term}\label{subsec:euler_products_and_siegel_constant_term}

\begin{definition}\label{def:fourier_characters_and_measures}
Set $[A]:=A(F)\backslash A(\mathbb A)$, $\widehat f(y):=\int_{\mathbb A}f(x)\psi(xy)\d x$ for $1\ne\psi\in[\mathbb G_a]^\wedge$ and test $f$, also over finite extensions. For smooth additive $\chi\ne1$ on $F_v$ fix perfect symmetric $B$, quadratic $Q$ of Weil index $\gamma_\chi(Q)$ and polar form $B(x,Ay)$, $A$ invertible. Use $\chi(-B)$ locally, measures self-dual.
\end{definition}

\begin{lemma}\label{lem:adelic_fourier}
In Definition~\ref{def:fourier_characters_and_measures}, $F\simeq[\mathbb G_a]^\wedge$ by $a\mapsto\psi(a\,\cdot)$, $\sum_F\widehat f=\sum_F f$, $\psi_v\ne1$ for all $v$ and conductor $\mathcal O_v$ almost everywhere (\cite[nos.~25--29, 41, (39), Theorem~6]{w64}). The local Weil index $\gamma_\chi$ is a unitary Witt character, equal to $-1$ on division quaternion norms, with $\widehat{\chi(Q)}(y)=\gamma_\chi(Q)|\det A|^{-1/2}\chi(-Q(A^{-1}y))$ (\cite[nos.~14, 24--25, 28]{w64}). If any four right translates of $B=B^{-1}$ in a group intersect, a map from $B$ to a group respecting products in $B$ extends uniquely to a homomorphism (\cite[no.~42, Lemma~6]{w64}).
\end{lemma}

\begin{lemma}\label{lem:fourier_jacobi_nonvanishing}
For odd $p$ take $J:=H_3\rtimes\mathrm{SL}_2$ for the standard plane Heisenberg group with center $Z$, upper unipotent $N$ and $N$-fixed line $Y$. For right-stable $\Pi\subset C^\infty([J])$ of central character $\psi$ in Definition~\ref{def:fourier_characters_and_measures}, pair on $[H_3]$ with conjugate theta functions for the Fourier--Jacobi space. For $\Pi\ne0$ the Fourier--Jacobi space is Whittaker generic. Some $f\in\Pi$ has nonzero coefficient on $ZYN$ with characters $\psi,1,\psi(c\,\cdot)$ for some $c\in F^\times$.
\end{lemma}
\begin{proof}
Lift $\Pi$ to the metaplectic cover. By the lattice and Schr\"odinger models \cite[\S2 before Prop.~2.2 and \S4]{jls16}, conjugate theta sums span the smooth $\psi^{-1}$-space on $[H_3]$. Pair a nonzero translated restriction with its conjugate. Rational splitting gives descent, and only theta is genuine. Without genericity Lemma~\ref{lem:adelic_fourier} gives left invariance under upper lifts, hence lower by rational Weyl conjugacy. These project onto generators of $\mathrm{SL}_2(F_v)$. Missing the central sign gives a section, splitting the full intertwiner extension via genuine Weil operators. Scalar projection contradicts \cite[Theorems~5.3--5.4, arXiv]{ct15} over $\mathbb C$ for odd $p$. Thus invariance contradicts genuineness. Apply \cite[\S3 and Prop.~4.2]{jls16} with fixed line $Y$ (there $X$).
\end{proof}

\begin{lemma}\label{lem:root_exchange_for_fourier_coefficients}
For right-stable spaces of smooth left rationally invariant $f$ write $(A,\eta)\ne0$ if some $F_A(f):=\int_{[A]}f(u)\eta(u)^{-1}\d u\ne0$. Let split unipotent $G$ have normal $A$ with vector quotient $X\oplus Y$ lifting rationally and adelically. Extend $\eta$ to $\eta_X,\eta_Y$ on preimages, trivial rationally. Nonvanishing for $X$ implies it for $Y$ if the commutator characters $\eta([\tilde x,\cdot])$, $x\in X(F)$, exhaust the dual of $[Y]$. A perfect pairing via $\psi$ gives equivalence.
\end{lemma}
\begin{proof}
As in \cite[5.1.2, 5.1.3]{hs16}, translate for $F_A(f)\ne0$. Then $F_A(R(\tilde y)f)/\eta_Y(\tilde y)$ descends to $[Y]$ by rational invariance. Rational $\tilde x$ translation multiplies it by $\eta([\tilde y,\tilde x])$ by commutation. Shift a nonzero coefficient to zero by Lemma~\ref{lem:adelic_fourier}, reversing roles for perfect pairings.
\end{proof}

\begin{lemma}\label{lem:spherical_intertwining_integrals}
Use normalized local induction of finite-length data and unnormalized $M(w)$ (Definition~\ref{def:parabolic_quotients}), with integral Weyl lifts and mass one on integral root groups. For split groups put $y_\alpha:=\chi(\alpha^\vee(\varpi))$ for unramified inducing character $\chi$, uniformizer $\varpi$ and residue size $Q$. For tempered data, $M(w)$ factors on reduced words, holomorphic if $\langle\Re\lambda,\beta^\vee\rangle>0$ on inversions (\cite[Theorem~IV.1.1, \S IV.1 before (10), (12), (14), Prop.~IV.2.1]{wal03}). On normalized spherical vectors for the split group, $M(w)$ has rational scalar $\prod_{\alpha>0,\ w\alpha<0}(1-Q^{-1}y_\alpha)/(1-y_\alpha)$ (\cite[Theorem~3.1 and Rem.~3.3]{cas80}). For quasi-split $\mathrm U_{2a}$ over an unramified quadratic algebra, spherical Siegel reversal on generic unramified $\pi|\det|^{s/2}$ has scalar $L_v(s,\pi,\operatorname{As})/L_v(1+s,\pi,\operatorname{As})$ for unsigned Asai.
\end{lemma}
\begin{proof}
Use \cite[(2.1), pp.~1754, 1756, 1758]{lom16}, \cite[Theorem~4.3]{hl13}. Inert coroots of $2\epsilon_i,\epsilon_i+\epsilon_j$ ($i<j$) give $(a_iq_v^{-s},q_v),(a_ia_jq_v^{-2s},q_v^2)$. Indeed $(\operatorname{diag}(a_i),1)\rtimes\mathrm{swap}$ acts by $a_i$ on diagonals and squares to $a_ia_j$ on pairs. If split invert block two $b_j$ for $a_ib_jq_v^{-s}$.
\end{proof}

\begin{lemma}\label{lem:principal_series_whittaker_functionals}
At unramified $v$ fix pinned $B=TN$, hyperspecial, lifts and measures (Lemma~\ref{lem:spherical_intertwining_integrals}), generic $\psi_N$ of integral simple conductors, spherical $f_t(1)=1$ in unramified principal series $t$. For unramified twists take open-cell $\psi_N^{-1}$-integrals of Levi Whittaker forms. In normalized $\mathrm{GL}$-induction of $\pi_i|\det|^{t_i}$ (unitary spherical principal $\pi_i$) normalize forms in $\Lambda$ spherically. A compact $\psi_N$-average per level gives open-cell support and preserves integrals. Flat sections give stable Laurent polynomials (\cite[2.12--2.13, 2.15]{lom19}). The integral spans the Whittaker line with spherical value $\prod_{\alpha>0}(1-q_v^{-1}\alpha^\vee(t))$ if split, nonzero for unitary data in general (\cite[Cor.~1.8, Prop.~2.1, Lemma~2.2, \S3, Theorem~5.4]{cs80}).
\end{lemma}
\begin{proof}
A compact open indicator times the character gives nonvanishing throughout. Extend the formula by Laurent polynomiality. For unitary data factors $1-Q^{-1}z$ or $(1+Q^{-1}z)(1-Q^{-2}z)$ have $Q>1$, $|z|=1$. In unitary rank one the first two lattices project to $\mathcal O,\varpi^{-1}\mathcal O$ since central trace equals signed simple-coordinate norm and unramified integral trace is onto even for $p=2$.
\end{proof}

\begin{definition}[Local cyclic modules]\label{def:local_cyclic_modules}
For rational section $u\ne0$ of a theta characteristic put $\omega:=u^2$, $k_v:=\operatorname{ord}_v\omega$. For additive $\epsilon\ne1$ on $\mathbb F_p$ use $\psi(x):=\epsilon(\sum_v\operatorname{Tr}_{\kappa(v)/\mathbb F_p}\operatorname{res}_v(x_v\omega))$ in Definition~\ref{def:fourier_characters_and_measures}. For quasi-split $H$ of type $\mathrm{GL}_n,\mathrm{GSpin}_{2n},\mathrm U_n$ unramified on $U$ take pinned generic $\theta$ by simple-orbit traces. Put $t:=((2\rho^\vee)(\varpi_v^{-k_v/2}))_v$, $2\rho^\vee$ the positive coroot sum. Take right-stable $\Pi\subset C^\infty([H])$ and for $v\in U$ characters $\eta_v$ trivial on the derived group, unramified almost everywhere. Each $\eta_v$-twisted cyclic local module in $\Pi$ must be a quotient of a finite sum of unitary unramified principal series.
\end{definition}

\begin{lemma}\label{lem:twisted_fibres}
Let $R$ be locally compact, totally disconnected, exhausted by compact open subgroups in a chain. For smooth complex $V,\eta$ ($R$-module and character) put $V_{R,\eta}:=V/\langle uv-\eta(u)v\rangle_{u\in R,v\in V}$. On sheaves $R$ fixes the base. For closed $S\subseteq R$ and smooth $S$-module $L$ use right translation on $\mathrm{c\text{-}Ind}_S^R L$, $f(su)=sf(u)$. By unimodularity fix nonzero invariant measure on $S\backslash R$. Exact $(-)_{R,\eta}$ commutes with filtered colimits, stalks and compact sections, with $(\mathrm{c\text{-}Ind}_S^R L)_{R,\eta}\simeq L_{S,\eta|_S}$ by $\eta^{-1}$-integration (\cite[1.9(a),(g), 5.10--12, 5.16--17]{bz77}).
\end{lemma}

\begin{lemma}\label{lem:bruhat_coinvariants}
In quasi-split $J/F_v$ take standard $P,Q=MR$, $I:=\operatorname{Ind}_P^J\eta$ normalized from a Levi character, smooth $\theta:R\to\mathbb C^\times$, $H\subset M$ closed preserving $\theta$, $S$ smooth over $R\rtimes H$. For minimal $w\in W_P\backslash W/W_M$, $m\in M$ set $X_w:=(M\cap w^{-1}Pw)\backslash M$, $H_m:=\operatorname{Stab}_H([m])$, $R_m:=R\cap(wm)^{-1}Pwm$, $c_m(b):=(\eta\delta_P^{1/2})(wmb(wm)^{-1})|\det(\operatorname{Ad}(b)\mid\operatorname{Lie}R/\operatorname{Lie}R_m)|$ on $H_m$. Open Bruhat unions filter $(I\otimes S)_{R,\theta}$. Each $w$-piece consists of compact sections on $X_w$ with stalk $c_m\otimes S_{R_m,\theta}$.
\end{lemma}
\begin{proof}
Use relative Bruhat cells \cite[2.3, 2.6]{ahv19}, local sections by complementary roots and exact compact sections \cite[\S\S5.10--12]{bz77}. Common roots split the stabilizer. A contracting cocharacter exhausts $R$ by compact opens. Fiberwise $(f\otimes s)\mapsto[u\mapsto f(wmu)us]$ identifies diagonal action with compact induction from $R_m$, which acts trivially on the inducing line. Apply Lemma~\ref{lem:twisted_fibres}. Substituting $u=bu'b^{-1}$ gives the determinant. For a finite disjoint union of closed $H$-orbits, \cite[\S\S5.11, 5.14]{bz77} gives the sum of unnormalized inductions from $H_m$.
\end{proof}

\begin{definition}\label{def:siegel_residue_data}
Use Siegel $P$ of split $\mathrm{GSpin}_{2m+1}/F$ ($L:=F$) or hyperbolic $\mathrm U_{2m}$ ($L/F$ separable quadratic), Levi $\mathrm{GL}_m/L$ plus scalar for spin. Isotropic flag increments $d_1+\cdots+d_r=m$ give $P_0$ with radical $N_0$. Form $I(s),\mathcal E_s$ on $P_0$ from $\tau_i|\det|_L^{s_i}$, $\tau_i$ distinct cuspidals on $\mathrm{GL}_{d_i}(\mathbb A_L)$ of finite central character. For spin add finite scalar character $\chi$ with $\tau_i^\vee\otimes(\chi\circ\det)\simeq\tau_i$, else $\bar\tau_i\simeq\tau_i^\vee$. Off large finite $\Sigma$ take Satake products $L_{ii}$ for $\operatorname{Sym}^2\tau_i\otimes\chi^{-1}$ or unsigned $\operatorname{As}(\tau_i)$ over $F$, $L_{ij}$ for $\tau_i\otimes\tau_j^\vee$ over $L$ if $i\ne j$. Put $Q_{ij}(s):=L_{ij}(s)/L_{ij}(1+s)$. Assume meromorphic continuation, regular nonzero at $1,2$ except for simple $L_{ii}$ poles at $1$. Set $s^0:=(1/2,\ldots,1/2)$, $\delta_J(s):=\prod_{i\in J}(2s_i-1)$, $\delta:=\delta_{\{1,\ldots,r\}}$. Use finite holomorphic sums of flat sections.
\end{definition}

\begin{lemma}\label{lem:residue_criterion}
In Definition~\ref{def:siegel_residue_data} the hypotheses hold for distinct simple Galois modules over $L$ of finite determinant, orthogonal of multiplier $\chi$ for spin, conjugate-orthogonal for unitary groups.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:general_linear_correspondence} and~\ref{lem:form_centralizers} for the cusp forms and duality. By Schur the off-diagonal modules have no invariants and the twisted symmetric squares have just the inverse form line. For unsigned tensor induction use $s\notin G_L$ acting by $x\otimes y\mapsto y\otimes V_i(s^2)x$ on $V_i\otimes{}^s V_i$. The positive sign gives $B(y,V_i(s^2)x)=B(x,y)$, so the invariant pairing line is fixed. Replacing $s$ by $hs$ conjugates by $1\otimes V_i(h)$. Taking $s$ to be inert Frobenius gives the factors of Lemma~\ref{lem:spherical_intertwining_integrals} by triangularizing $V_i(s^2)$, with both restrictions at split places. For semisimplicity and weight zero apply Lemmas~\ref{lem:reductive_action} and~\ref{lem:inertia_comparison}, averaging over cosets and squaring inert Frobenius. In Definition~\ref{def:weil_parameters} for semisimple lisse $E$-sheaf $A$ of weight zero on $V\subseteq X$ open nonempty put $L_V(s,A):=\prod_{v\in V}\det(1-q_v^{-s}\iota A(\mathrm{Frob}_v))^{-1}$, $\Re s>1$. Purity and $O(q^d/d)$ degree-$d$ places by finite projection give absolute logarithmic convergence, hence nonvanishing for $\Re s>1$. By \cite[3.5.3--4]{d20} and \cite[3.3.1]{del80} on $A^\vee$ at $T=1$, $L_V$ is rational in $q^{-s}$ of order $-\dim A^{G_F}$ at $1$ since $(1)$ scales $T$ by $q^{-1}$ and semisimple duality preserves trivial multiplicities. Thus only the diagonal factors have poles, all simple.
\end{proof}

\begin{lemma}\label{lem:regularity_after_clearing_poles}
Cuspidal constant terms use signed block permutations preserving internal positivity. For negated blocks $J$, $\delta_J(s)M(w,s)$ is regular at $s^0$.
\end{lemma}
\begin{proof}
Signed differences exclude terminal short $B$ or double $C$ roots. Positivity forces consecutive same-sign blocks (Lemma~\ref{lem:eisenstein_series_and_constant_terms}). A generic segment crosses separating walls once. Reversal fixes $\tau_i$ by twisted or conjugate duality, negating $s_i$. Use Lemma~\ref{lem:eisenstein_series_and_constant_terms} for differences, Lemmas~\ref{lem:general_linear_correspondence} and~\ref{lem:spherical_intertwining_integrals} at $\Sigma$ for sums including $2s_i$. Elsewhere sums give $Q_{ij}(s_i+s_j)$ up to measure. By Lemma~\ref{lem:gspin_root_data_and_lifts} the dual radical action is $X\mapsto c^{-1}AXA^{\mathsf t}$ on symmetric (odd) or alternating (even) matrices. Hence Lemmas~\ref{lem:gspin_root_data_and_lifts} and~\ref{lem:spherical_intertwining_integrals} give twisted symmetric squares and cross terms $\tau_i\otimes\tau_j^\vee$. Divide joint by separate unitary reversals. Swapped terms induce $\tau_i\otimes\bar\tau_j$ from $L$, using one square at squared argument if inert, both if split. Only negation permits poles at $2s_i=1$ (Definition~\ref{def:siegel_residue_data}). Unitarity allows enlarging $\Sigma$.
\end{proof}

\begin{lemma}\label{lem:siegel_residue}
In Definition~\ref{def:siegel_residue_data}, $w_J$ lists intact blocks then $J$ reversed and negated with entries, $w_-$ for all, $w_*$ reversing and negating each in place. Where defined, set $(R,A_-)(f_{s^0}):=\delta(s)(\mathcal E_s,M(w_-,s))(f_s)|_{s^0}$. In the $P$-constant term's Levi Whittaker integral at $1$ use additive $\psi_L\ne1$ on $\mathbb A_L/L$ on adjacencies, interblock product $\Psi$ trivial on the radical, $\mathcal W_-(s)$ the $w_-$ term before $\delta$. $R,A_-$ are regular at $s^0$ and $R$ factors equivariantly via $A_-$. Only $w_-$ gives a nonzero Siegel functional at $1$ for $R$.
\end{lemma}
\begin{proof}
At fixed level cuspidal height tests detect poles and zeros via constant terms (Lemmas~\ref{lem:constant_term_adjointness} and~\ref{lem:eisenstein_series_and_constant_terms}). Coset pairings use finite tests compact even on Levis. Unfolding kills proper induction against cusp tests. Thus Lemma~\ref{lem:regularity_after_clearing_poles} gives regularity on compact-model bases. Holomorphic translation gives independence and equivariance. Only full negations survive $\delta/\delta_J$, factoring through $w_-$ and regular swaps. Testing gives $\ker A_-\subset\ker R$.

In the normalized $P$-constant term (Lemma~\ref{lem:eisenstein_series_and_constant_terms}), target differences put increasing positives before decreasing negatives. Levi tests add only $J$-preserving permutations to $w_J$ (Lemma~\ref{lem:eisenstein_series_and_constant_terms}). Thus even for one block $\delta_J$ suffices (Lemma~\ref{lem:regularity_after_clearing_poles} and the preceding tests). After $\delta/\delta_J$ only the linear series on $M(w_-,s)$ remains. Unfold $\mathcal W_-(s)$ for deeply separated $-s_r,\ldots,-s_1$. List inducing blocks by column in each Bruhat cell. An adjacent rise puts a simple root in the inducing radical. Its intersection with the stabilizer is normal there and fixes the section, so character integration kills the cell. Weak decrease gives the open cell in internal order. Its stabilizer gives block Whittaker integrals with transported characters. Composition with $w_-$ gives $w_*$ and the two radicals give $N_0$ with product measure up to scale and trivial modulus. Thus $\mathcal W_-(s)$ integrates the block functional on $f_s(w_*^{-1}y)$ against $\Psi(y)^{-1}$ over $N_0(\mathbb A)$. For absolute convergence use Lemma~\ref{lem:eisenstein_series_and_constant_terms} since $w_*$ normalizes the Levi, right block unipotent shifts preserve measure and compact sets give finite translates per level.

By Lemma~\ref{lem:general_linear_correspondence} use rational diagonal scaling for a pure tensor detected by Whittaker, spherical with integral conductor and lifts off $\Sigma$. At $v\in\Sigma$ prescribe it times $\Psi_v(y)/\operatorname{vol}(\Omega_v)$ on $w_*^{-1}\Omega_v$ for compact open $\Omega_v\subset N_0(F_v)$. As $w_*$ reverses $N_0$, extend by induction and zero. Finitely many Levi degrees on the maximal compact give Laurent sums of flat sections integrating to the tensor.

Off $\Sigma$ use Lemma~\ref{lem:general_linear_correspondence} and Whittaker uniqueness (Lemma~\ref{lem:principal_series_whittaker_functionals}) successively. Siegel factors give $\prod_{i\le j}Q_{ij}(s_i+s_j)$ by Lemma~\ref{lem:regularity_after_clearing_poles}. Reverse blocks then their entries. Fubini for separated entries gives the long Borel integral. Stabilize by Lemma~\ref{lem:principal_series_whittaker_functionals}, canceling nonzero internal factors. For $i<j$, block $j$ precedes $i$ with exponent difference $s_i-s_j$. At $w\mid v$ in $L$ the cross factors $1-q_w^{-1-s_i+s_j}a/b$ for entries $a,b$ of $j,i$ give $L_{ji}(1+s_i-s_j)^{-1}$ globally, using both places when split. Absolute convergence and rational continuation give $\mathcal W_-(s)=C\prod_{i\le j}Q_{ij}(s_i+s_j)\prod_{i<j}L_{ji}(1+s_i-s_j)^{-1}$ with $C\ne0$. At $s^0$ compact integration commutes with regularized evaluation by regularity. Since $L_{ji}=L_{ij}$ by twisted duality or conjugating places, cross numerators cancel and $2s_i-1$ extracts residues, leaving $C\prod_i\operatorname{Res}_{z=1}L_{ii}(z)/\prod_{i\le j}L_{ij}(2)\ne0$.
\end{proof}

\begin{lemma}[Plane induction]\label{lem:plane_induction}
At unramified ambient $v$ in Definition~\ref{def:siegel_residue_data} allow finite similitude or determinant twists. Before real twists use normalized induction by determinant on successive planes, $[z]$ unramified with $[z](\varpi_v)=z$. For spin $m=2n$ spherical $z_j,c/z_j$ and scalar $[c]$ give plane $[z_j]$ and scalar $[c]$. For last pair $-b,b$ ($b^2=c$) replace both by line $[-bq_v^{-1/2}]$ and $[b]\circ\operatorname{sim}$ on $\mathrm{GSpin}_3$. For the unitary group remove common $\beta$ with $\bar\beta=\beta^{-1}$, trivial for odd $m$. Take spherical entries $z_j$ and inverses on respective split factors, or reciprocal pairs $z_j,z_j^{-1}$ with possible middle $1$ when inert. Use $[z_j]\beta$ on planes, trivially elsewhere, taking all $m$ planes for split $\mathrm{GL}_{2m}$. In either case cyclic local modules of the twisted residue are subquotients of finite sums of this induction.
\end{lemma}
\begin{proof}
At $v\in\Sigma$ lift the generator to a finite tensor sum. The local $w_-$ integral converges by stages at $s^0$ since only Siegel roots cross (Lemma~\ref{lem:spherical_intertwining_integrals}). Fix complementary values regular after $\delta$ (Lemma~\ref{lem:regularity_after_clearing_poles}). Finitely many local images thus cover the cyclic module in any model via $\operatorname{im}A_-\to\operatorname{im}R$ (Lemma~\ref{lem:siegel_residue}). Induce by stages (Lemma~\ref{lem:general_linear_correspondence}). For spin or inert $v$ map $j,m+1-j$ to $\epsilon_{2j-1},-\epsilon_{2j}$, positive middle entries last in order. Negative reversal preserves positive differences. Plane simples pull back to paired sums, terminal short or double roots to their counterparts. Append these commuting reflections. If split, interleave and swap pairs. Only Siegel roots invert. Wall count gives a reduced prefix, hence factorization by positive twists (Lemma~\ref{lem:spherical_intertwining_integrals}). For $Q:=q_v^2$ if inert, $q_v$ otherwise, entries before reflection are $Q^{-1/2}z_j,Q^{1/2}z_j$ up to common twist by conjugate inversion fixing $\beta$, split inverse transpose, or $c/(Q^{-1/2}c/z_j)=Q^{1/2}z_j$ (Lemma~\ref{lem:gspin_root_data_and_lifts}). Removing the plane character leaves Borel half modulus. The exceptional line gives $-bq_v^{-1/2}$. Dividing $(bq_v^{-1/2},b^2)$ by $[b]\circ\operatorname{sim}$ gives short-root half modulus. In odd inert rank the double root acts by norm on a ground-field line with half modulus $q_v^{-1}$. Normalization gives full modulus, hence densities on rank-one flags. Reflect by invariant integration on conull cells. Induce in stages before quotienting.
\end{proof}

\begin{lemma}\label{lem:root_exchange_along_chains}
Order $a_1,\ldots,a_k,b_1,\ldots,b_h$, $k\ge1,h\ge0$. Use upper unitriangular $A$, vectors $v_i$, law $(AA',v+Av')$ modulo kernels killed by $\psi$ on summed chain adjacencies plus $\lambda(v_{a_k})+\kappa_0(v_{b_h})$, linear $\lambda\ne0,\kappa_0$. Initially $L_j:=\lambda(v_{b_j})=0$. Put $t_j:=A_{a_k,b_j}$. Final cross entries are $a_i-b_j$ if $j>i+h-k$, $b_j-a_i$ if $i\ge2,j<i+h-k$ (row-column). Omit chain two and exchanges if $h=0$. Exchanging all $L_j=0$ for $t_j=0$, then passing to the final coefficient, preserves nonvanishing in both directions.
\end{lemma}
\begin{proof}
As $j$ increases, $t_{i<j}=L_{i>j}=0$ makes $t_j,L_j$ additive with only phase correction $t_jL'_j$ under products. Thus the kernel character is invariant and pairing perfect since $\lambda$ is onto (Lemma~\ref{lem:root_exchange_for_fourier_coefficients}). For $h=0$ nothing changes. Otherwise exchange as above. Weight $a_i,b_j$ by $-2i,-2j+2s$, taking positive row minus column degree except terminal rows and column $a_1$. Products preserve omissions and terminal vectors. At integral $s$ degrees start at two so adjacencies add. Endpoints $1-k,h-k$ give the two patterns. At $s-1/2$ degree one consists of $X_i:=a_i-b_{i+s}, Y_i:=b_{i+s}-a_{i+1}$ for $1\le i<k$, $1\le i+s<h$ since $s\le h-k$ and column $a_1$ is excluded. Degrees $\ge2$ and all vectors give a normal subgroup with invariant character by bracket degree $\ge3$. Each $Y_i$ pairs with $X_i$ on chain one and at most $X_{i+1}$ on chain two, triangular with diagonal $\pm1$. Iterate Lemma~\ref{lem:root_exchange_for_fourier_coefficients}.
\end{proof}

\subsection{Root coordinates, Hecke families and equivariant charts}\label{subsec:root_coordinates_and_hecke_families}

\begin{lemma}\label{lem:geometric_monodromy_index}
For continuous $\pi_1(U)$-representations over finite extensions of $\mathbb Q_\ell$ let $G,G_g$ denote arithmetic and geometric Zariski closures. For $\nu$ in Definition~\ref{def:simple_parameter} take a lift by Lemma~\ref{lem:central_torus_lift} finite modulo the derived group on any smaller nonempty open of unramifiedness. If $G^\circ$ is semisimple, the geometric image is normal with finite cyclic quotient in the arithmetic image, $G/G_g$ is finite cyclic and $G_g^\circ=G^\circ$.
\end{lemma}
\begin{proof}
Restrict scalars to $\mathbb Q_\ell$. The connected closure surjects onto each conjugate of $G^\circ$ by density, closed images and finite components, killing its radical. By Lemma~\ref{lem:reductive_action} and \cite[Theorem~3.7 and Lemma~3.9]{bgp19} now $G_g^\circ=(G^\circ)_{\rm der}=G^\circ$, geometric image open in $G_g(\mathbb Q_\ell)$, hence open normal of finite index by compactness. Close the cosets, cyclic by constants, in the original group.
\end{proof}

\begin{lemma}[Root coordinates]\label{lem:orbit_pinning}
For pinned split simply connected simple groups over $\mathbb Z$ use trivial $\Gamma$ or in $D_4,E_6$ any pinned diagram subgroup. Write $x_\beta:\mathbb G_a\to U_\beta$ for root coordinates. There are equivariant Chevalley coordinates (full action in $D_4,E_6$). The averages form a reduced root system and root groups in each orbit commute.
\end{lemma}
\begin{proof}
In \cite[Definition~2.1.4, Prop.~2.1.6]{l23} reduced full averages give positive signs in $D_4,E_6$. Only $S_3$ needs subgroups. A three-cycle gives full orbits on outer simples, the central simple plus any subset sum thereof, and the highest root. A transposition negates $e_4$ in $\{\pm e_i\pm e_j:i<j\le4\}$, projecting to $B_3$. By Lemma~\ref{lem:dual_levi} commutator roots would average to forbidden multiples.
\end{proof}

\begin{lemma}[Tangential fibers]\label{lem:tangent_fiber}
For algebraically closed $k$ of characteristic zero fix compatible $z^{1/n}$ and primitive roots $\xi_n$. Let $\sigma$ act on coefficients with $\sigma(\xi_n)=\xi_n^a$, $a\in\widehat{\mathbb Z}^\times$, fixing $z^{1/n}$. For a finite $k((z))$-torsor of inertia order $e\mid n$ take the special fiber of its normalization over $k[[z^{1/n}]]$. Inertia is $\widehat{\mathbb Z}(1)$, with generator $\tau$ sending $z^{1/n}$ to $\xi_n z^{1/n}$. The fibers agree canonically under divisibility, and $\sigma\tau\sigma^{-1}=\tau^a$.
\end{lemma}
\begin{proof}
By \cite[Lemma~3.4 and discussion]{w17}, \cite[\S15.22, Lemma~15.23]{del89} Puiseux series give the cyclic limit. Over $k((z^{1/e}))$ inertia dies, disc origins persist and conjugation replaces $\xi_n$ by $\xi_n^a$.
\end{proof}

\begin{lemma}[Scalar extension]\label{lem:tensor_reconstruction}
For an affine algebraic $E$-group scheme $R$ and a commutative $E$-algebra $A$, let $\omega_A$ take a finite-dimensional $R$-module $W$ to $W\otimes_E A$ as an $A$-module. Unital tensor endomorphisms of $\omega_A$ identify with $R(A)$ and $R$ is reduced (\cite[1.13, 2.8]{dm82}, \cite[\S2.6, Prop.~2.9(d) and Cartier's theorem below]{h13}).
\end{lemma}

\begin{definition}[Hecke family]\label{def:hecke_family}
For $\Phi\in W(U_N)$, $\deg\Phi=1$ (Definition~\ref{def:simple_parameter} and Lemma~\ref{lem:level_dilatation}), put $d:=\nu(\Phi)$, $\alpha(z):=d^{-1}zd$. Fix closed $\alpha$-stable $Z\subseteq Z_{\widehat D}(\nu(\ker\deg))$, $\alpha-1$ an isogeny on toral $Z^\circ$. Set $\Pi:=Z/Z^\circ$, $W_0:=E[\Pi]$ left regular, $b_0:\alpha^*W_0\to W_0$, $e_x\mapsto e_{\alpha^{-1}(x)}$. For $V$ (Definition~\ref{def:hecke_kernels_and_shtuka_cohomology}) take $V_\nu$ on $B$ with diagonal geometric $Z$-action, $\phi_J:\mathrm{Fr}_J^*V_\nu\to V_\nu$ acting by $d$ in based $J$-coordinates.

Take $E$-linear $\mathcal F$ on finite-dimensional algebraic $Z$-modules valued in $D_c^b$ on finite type opens of $\mathcal Y_{\overline{\mathbb F}_q}$. For lisse $Z$-modules $M$ over geometric bases set $\mathcal F(M):=\bigoplus_{W\ {\rm simple}}\mathcal F(W)\boxtimes\operatorname{Hom}_Z(W,M)$. Take natural $H_{I,V}\mathcal F(W)\simeq\mathcal F(W\otimes V_\nu)$ (Definition~\ref{def:hecke_kernels_and_shtuka_cohomology}) respecting convolution, permutations and diagonals, $\mathrm{id}_{\mathcal F(W)\boxtimes V_\nu}$ for diagram $V$ (Lemma~\ref{lem:satake_kernel_fusion}). Add natural $c_W:\mathrm{Fr}_{\mathcal Y}^*\mathcal F(W)\simeq\mathcal F(\alpha^*W)$. Under the Hecke isomorphisms, Frobenius on the kernel and $c_W$ on the input must agree with $c$ and $\phi_I:\alpha^*\mathrm{Fr}_I^*V_\nu\to V_\nu$ on the output. The trace $f(y)$ is the stalk supertrace of $\mathcal F(b_0)c_{W_0}$ at $y\in\mathcal Y(\mathbb F_q)$.
\end{definition}

\begin{lemma}\label{lem:trace_pairing}
In Definition~\ref{def:hecke_family} set $A(V):=\{a:Z\to V^*\text{ regular}\mid a(\alpha(y)zy^{-1})=a(z)\circ\alpha(y)^{-1}\}$. For equivariant $b:\alpha^*(W\otimes V_\nu)\to W$ set $a_b(z)(v):=\tr_W[w\mapsto zb(w\otimes v)]$. Allow lisse $W$ and $Z$-trivial lisse output factor. Put $(\Theta_Ja)(z):=a(z)\circ z_J\phi_J$ for $z_J$ on $J$. Pair $a_b$ with $\mathcal H_{I,V}$ by the degree-zero trace $P_{I,V}$ of the Hecke correspondence followed by $(\mathrm{Fr}_{\mathcal Y},1)$ with $\mathcal F(b)c$. The trace factors through $P_{I,V}:A(V_\nu)\otimes\mathcal H_{I,V}\to E$, contravariantly in coefficients and compatibly with base change and diagonals. Diagram modules give vector insertion in $a$.
\end{lemma}
\begin{proof}
Fixed points impose $E_1\simeq\mathrm{Fr}(E_0)$. On truncations (Lemma~\ref{lem:shtuka_truncations_and_frobenius}) use product lattices on $\mathcal Y$ and lisse base factors over a finite extension with ULA reductions. Multilinearity clears denominators in finite diagrams of compact pushforward adjoints. Deepen to $N'$ with fixed support. Square-zero lifts filter the kernel by vector groups. Its rational points are $K_N/K_{N'}$ by smoothness. The Lang equation gives a finite \'etale cover by this $p$-group. At deep level bounded framed opens, Grassmannians and Frobenius graphs are schemes \cite[\S12.3.2 after (12.11), proof of 12.19(a),(c)]{vl18}. Averaging splits fixed-locus complexes off pushforwards of pullbacks at each exponent uniformly under base change. Take derived limits (Lemma~\ref{lem:relative_trace_and_base_change}) and extend scalars. By Lemma~\ref{lem:reductive_action} and cyclicity $b(-\otimes\alpha(y)v)\alpha(y)=yb(-\otimes v)$ on independent matrix blocks identifies the sum of Hom spaces over simple $W$ with $A(V_\nu)$ via $a_b$. Since $\phi_J\alpha(y)_J=y_J\phi_J$, $\Theta_J$ lands in $\mathrm{Fr}_J^*A(V_\nu)$. Apply Lemma~\ref{lem:relative_trace_and_base_change} to universal $b$ with dual Hom output. Contraction keeps diagonal blocks. Naturality precomposes $b$. Use Lemma~\ref{lem:satake_kernel_fusion} for diagonals and the unit on diagram modules.
\end{proof}

\begin{lemma}\label{lem:trace_pairing_and_partial_frobenius}
On $\mathcal H_{\varnothing,1}=C_c(D(F)\backslash D(\mathbb A)/K_N,E)$, $a_{b_0}$ pairs by integration against $f$ for quotient measure with $K_N$ of mass one. On $\mathrm{Fr}_J^*\mathcal H_{I,V}$ one has $P_{I,V}(a,F_J h)=(\mathrm{Fr}_J^*P_{I,V})(\Theta_Ja,h)$.
\end{lemma}
\begin{proof}
Fixed points are rational level bundles \cite[6.4]{gv24}, generically trivial by Lemma~\ref{lem:cuspidal_parameters}, so $H_c^0$ gives finite support \cite[(12.1), 12.2]{vl18}. On finite type opens adjunction $K\to\mathrm{Fr}_*K$ and diagonal evaluation for $(\mathrm{Fr},1)$ give supertrace $f(y)$ (Lemma~\ref{lem:relative_trace_and_base_change}, Definition~\ref{def:hecke_family}, \cite[\S0.7, 0.8(a), 0.9]{gv24}). Pullback and trace on the finite \'etale point atlas of the gerbe multiply the pairing (Lemma~\ref{lem:trace_pairing}) by $|\operatorname{Aut}(y)(\mathbb F_q)|=|D(F)\cap gK_Ng^{-1}|$, the reciprocal mass.

By semisimplicity take $V_1\boxtimes V_2$ on $J,I\setminus J$. Rotate step one past step two and Frobenius via $W\otimes V_{1,\nu}$ (Lemmas~\ref{lem:satake_kernel_fusion} and~\ref{lem:relative_trace_and_base_change}). Bound the rotated truncation and modifications $2,1$ in nested finite type $\mathbb F_q$-opens (Lemma~\ref{lem:shtuka_truncations_and_frobenius}). Use the last two, restricting to the first after rotation for intermediates. For representable finite type maps relative Frobenius is a universal homeomorphism by iterating \cite[XV, \S1, 1(b), 2(a)]{h77}, finite by $q$th powers. \'Etale charts invert it, giving Cartesian \'etale equivalence by \cite[VIII, 1.1]{g72}. Naturality moves $b$ past step one as $b\otimes1$. On bounded $T$ this Frobenius $(\mathrm{Fr},t):T\to\mathrm{Fr}_J^*T\times_{t,\mathcal Y\times B,\mathrm{Fr}_{\mathcal Y}\times1}(\mathcal Y\times B)$ fixes other legs, matching kernels by Weil structure. For $W\otimes V_\nu$ over the base adjoints agree isotypically by Definition~\ref{def:hecke_family}, exchanging this step after $c$ for that at Frobenius legs before $c,\phi_J$. Rotation gives $w\otimes v_1\otimes v'_1\otimes v_2\mapsto b(w\otimes v_1\otimes v_2)\otimes\phi_J(v'_1)$. Tracing with $z$ on $V_{1,\nu}$ substitutes $z\phi_J(v'_1)$ for $v_1$, giving $\Theta_J$. Use $F_J$ on fixed loci (Lemmas~\ref{lem:shtuka_truncations_and_frobenius} and~\ref{lem:relative_trace_and_base_change}).
\end{proof}

\begin{definition}\label{def:trace_enlargement}
In Definition~\ref{def:simple_parameter} take split $B_n$ ($n\ge2$), split $C_n$ ($n\ge3$) or $G_2$, $F_4$, $E_6$, ${}^2E_6$, $E_7$, $E_8$, ${}^3D_4$, ${}^6D_4$. Set $\Delta:=\Delta_D$. Take $I:=\{n\}$ for $B_n$, $\{1\}$ for $C_n$, all longest tips for $D_4,E_6,E_7$, empty otherwise. Use $C_0:=\mathbb G_m^I$ with characters $\epsilon_i$ permuted by $\Delta$ and fundamental weights $\omega_i$. Descend $J_0:=(D_{\rm split}\times C_0)/\{(z,(\omega_i(z)^{-1})_i):z\in Z(D_{\rm split})\}$ by $\Delta$ to $J$. Keep notation $C_0$ after descent. Put $T:=J/D$, $A:=\widehat T$. Use pinned tori $T_D,T_J$, simple roots $\alpha_i$, $2\rho^\vee:=\sum_{\alpha>0}\alpha^\vee$, $h_i:=\lceil\langle\omega_i,\rho^\vee\rangle\rceil$, $\chi_i:=(\omega_i-h_i\alpha_i,\epsilon_i)$ for $i\in I$ and $S:=\bigcap_{i\in I}\ker\chi_i\subset T_J$.
\end{definition}

\begin{definition}\label{def:trace_boundary}
Put $\Sigma_0:=\sum_{x\notin U}[x]$ if $U\ne X$, else $[v]$ with $v$ split. Set $U^\circ:=X-\operatorname{supp}\Sigma_0$. Require for admissibility when $U=X$ that $q_v>5$, $\deg v>2$, $\mathcal O_X(v)$ be a square and $\operatorname{Ad}\nu(\mathrm{Frob}_v)\equiv1\bmod\ell^2$ on a stable $\mathcal O_L$-lattice for finite $L/\mathbb Q_\ell$. In Definition~\ref{def:trace_enlargement} lift $\nu$ continuously to $\widetilde\nu:\pi_1(U^\circ)\to\widehat J(E)\rtimes\Delta$ over finite $L/\mathbb Q_\ell$ with finite image modulo $\widehat J_{\rm der}$. For $U=X$ require $\widetilde\nu(I_v)\subset A$ of order prime to $p$. Write $Q,Q_g$ for arithmetic and geometric images, $M_a,M_g$ for their Zariski closures, $\Delta_g:=\operatorname{pr}_\Delta Q_g$. Purity means Frobenius weight zero on $U^\circ$ in every algebraic representation.
\end{definition}

\begin{lemma}\label{lem:fundamental_weights_and_central_cocharacters}
For $i\in I$ the values $\langle\omega_i,\rho^\vee\rangle$ in $B_n,C_n,D_4,E_6,E_7$ are $n(n+1)/4,n-1/2,3,8,27/2$ respectively. These weights represent exactly the nonzero classes modulo roots. We have $J_{\rm der}=D$, $Z(J)=C_0$ and $T_J=S\times C_0$. The simple roots identify $S$ with a permutation torus. The kernel of $\widehat J\to\widehat D$ is $Z(\widehat J)=A$. Take $\kappa:\mathbb G_m\to S$ with coordinates one and $\zeta:=2\kappa-2\rho^\vee$. For line bundles $L$, $\kappa(L)$ extends frames by $\kappa$, likewise for other cocharacters. The diagram action fixes $\kappa$. The cocharacter $\zeta$ identifies $\mathbb G_m$ with $C_0$ in type $E_7$, in every $C_n$ and in $B_n$ for $n\equiv1,2\bmod4$. Otherwise $\kappa=\rho^\vee$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:finite_dynkin} use the rows at these tips in \cite[\S2.1 and Appendix]{wz17} (Definition~\ref{def:trace_enlargement}). Sum $(j/2)_j,(1,\dots,1,1/2)$ for $B,C$, and $(1,1,1/2,1/2)$ starting at center and chosen tip for $D_4$. The $E_6,E_7$ tip rows sum to $8,27/2$. The $\omega_i$ generate modulo roots, embedding $Z(D)\hookrightarrow C_0$ even on $p$-torsion. Thus $D$ embeds with quotient $C_0/Z(D)$ and $J/C_0=D_{\rm ad}$. As $(\mu,\sum b_i\epsilon_i)$ descends iff $\mu-\sum b_i\omega_i$ lies in the root lattice, simple roots and $\chi_i$ form a permuted basis restricting to $0,\epsilon_i$ on $C_0$. Dually $X_*(T_J)$ modulo coroots $X_*(T_D)$ is $X_*(T)$, giving kernel $A$ over the adjoint dual. Diagrams permute coordinates. Thus roots kill $\zeta$ and $\langle\chi_i,\zeta\rangle=2(h_i-\langle\omega_i,\rho^\vee\rangle)$.
\end{proof}

\begin{lemma}\label{lem:cofiber_cube}
For $B$ as in Lemma~\ref{lem:equivariant_contraction} use constructible $M$ on $\mathbb A^n_B$ equivariant for independent dilations. Set $D_1:=[E\to E_{\{1\}}]$ by restriction in degrees $-1,0$, $\mathscr W(M):=R\operatorname{pr}_{B*}(M\otimes D_1^{\boxtimes n})$, $M_\epsilon:=\epsilon^*M$ for $\epsilon\in\{0,1\}^n$ with $r_\epsilon$ zeros. For transport by base automorphism and coordinate permutation $\sigma$ take supertrace $\operatorname{Str}$ and sign $s_\epsilon$ on zeros of fixed $\epsilon$.

$\mathscr W$ is the iterated cofiber from zero to one in each coordinate. It commutes with base change and compactly supported direct image in $B$, and kills pullbacks omitting a coordinate. Modulo pullbacks omitting a coordinate, $M$ identifies with $i_{0*}\mathscr W(M)[-n]$. This holds on the dilation quotient too, retaining omitted classifying factors. The filtration of $\mathscr W(M)$ by tensor degree has terms $M_\epsilon[r_\epsilon]$ grouped by $r_\epsilon$. Transport permutes them and on a fixed term multiplies the stalk action by $s_\epsilon$.
\end{lemma}
\begin{proof}
Integrate successively. Other factors are invariant, so Lemma~\ref{lem:equivariant_contraction} gives each cofiber, zero for a pullback. Base change at both sections gives both compatibilities. For each projection $r$ replace $M$ by $\operatorname{cofib}(r^*Rr_*M\to M)$. Contraction (Lemma~\ref{lem:equivariant_contraction}) kills the zero face, preserving earlier vanishings. Equivariance leaves extension by zero from the torus with value $\mathscr W(M)$ at one. Each boundary $0_*E[-1]\to j_!E_{\mathbb G_m}$ has constant cone. Tensor in order and descend with trivial action at zero since the open stabilizer is trivial. Filter by degrees $\ge-r$. Each graded face fixes all but $r$ coordinates at one. Restrict free factors to zero by Lemma~\ref{lem:equivariant_contraction}. Only these are odd, giving $s_\epsilon$.
\end{proof}

\begin{lemma}\label{lem:totally_ramified_base_extension}
Over $L_0:=\operatorname{Frac}W(\mathbb F_q)$ lift arithmetic Frobenius to $u$ fixing $\mu_p$. Use integers $R$ of finite extensions in $L_\infty:=\overline L_0^u$ containing $\mu_p$, uniformizer $\pi$, unramified $R_f$ for finite $f/\mathbb F_q$. The $R$ form a directed family of totally ramified extensions. After enlarging $R$, any prescribed finite extension of $L_0$ becomes unramified over $\operatorname{Frac}R$ by composition.
\end{lemma}
\begin{proof}
By total ramification $u$ generates a section of residue Galois. Thus $L_\infty$ is totally ramified and $L_\infty L_0^{\rm ur}=\overline L_0$ has value group $\mathbb Q$. Take finite composita.
\end{proof}

\begin{lemma}\label{lem:lifting_galois_quotients_on_discs}
Put $O:=R_f[[z]]$, $K:=\operatorname{Frac}O$, $K^\flat:=\widehat K_{(\pi)}$, $G_L:=\operatorname{Gal}(L^{\rm sep}/L)$. For $p\nmid e$, $e\mid|f|^d-1$, take $[f_d:f]=d$, compatible $y:=z^{1/e}$, $K_{e,d}:=\operatorname{Frac}R_{f_d}[[y]]$, $H_{e,d}:=\operatorname{Gal}(K_{e,d}/K)$. Fix $e,d$. Changes iterate Lemma~\ref{lem:totally_ramified_base_extension} or pullback over $R_{f_d}$ by $y\mapsto y^b-cy$, $b$ a positive power of $|f|^d$, $c\in\pi R$. For $d'$ the prime-to-$p$ part of $d$ set $O_1:=R_{f_{d'}}[[y]]$, $K_1:=\operatorname{Frac}O_1$. A quotient of $G_{f((z))}$ with finite wild image lifts over $O[1/h]$ for some $R$ and squarefree distinguished $h$ with $z\mid h$, preserving the unramified quotient. Take $h=z$ for tame data.
\end{lemma}
\begin{proof}
Over $K^\flat$ reduction matches the tame quotient of $G_{f((z))}$ with the $K_{e,d}$. Indeed $f_d((y))$ retains degree $ed$, Teichm\"uller lifts $\mu_e$ and Hensel extracts unit $e$-th roots after extending constants. Enlargement preserves roots and constants. Substitution $z\mapsto z(z^{(b-1)/e}-c)^e$ is finite equivariant by preparation and $\xi^b=\xi$ on $\mu_e$. Completed reduction persists since residue Frobenius commutes with Galois. Extend by Hensel through completed unramified fields including completed $K_{e,d}$, then to algebraic closures, preserving relative algebraic closures by finiteness.

For a $p$-torsion Brauer class on $K_1$ split at $\pi$, intersect with a completed matrix order. Density and commensurability recover this order on completion. Descend Azumaya faithfully flatly and spread out. Purity and henselian invariance over finite residue reduce detection to finitely many horizontal residues (\cite[Theorems~1.2, 1.4]{ces19}). In characteristic zero pullback restricts and scales by ramification index (\cite[Prop.~3.6.1, Theorem~3.7.4]{cts21}). Kill zero by $c=0$ with sole index $b$. Preparation gives $v(y_P)>0$ elsewhere. Make their normal closure and cyclic residue extensions unramified (Lemma~\ref{lem:totally_ramified_base_extension}). For $b$ a common power of residue sizes and $|f|^d$ enlarge preserving residues so $b\mid j:=\max_P v(y_P)$, $v(\pi)=1$. For $c:=\pi^{j-j/b}$, roots over value $j$ have form $\pi^{j/b}w$, $w^b-w=\pi^{-j}y_P$. Integral $w$ has residue translated by $b$-Frobenius by a nonzero base element. Orbit length $p$ kills the character. Newton polygons send $i<j$ to $i/b$ since $j-j/b>i-i/b$. Iterate.

Changes kill each class in $H^1\operatorname{Cone}(R\Gamma(K,V)\to R\Gamma(K^\flat,V))$ for finite $\mathbb F_p[H_{e,d}]$-modules $V$. Transfer divided by $ed'$ retracts restriction to $K_1$ (one prime over $\pi$). The $p$-group gives factors $\mathbb F_p\simeq\mu_p$. By cone exactness kill projection then submodule lift. For $\mu_p$ use Kummer, density and Hensel openness of $p$-th powers for degree-one surjectivity, Brauer calculation for the degree-two kernel. Hence for finite $p$-groups $P$ with $H_{e,d}$-action, maps $G_{f((z))}\to P\rtimes H_{e,d}$ over $H_{e,d}$ extend from $G_{K^\flat}$ to $G_K$ after changes. Start with tame reduction and induct modulo $V:=Z(P)[p]$. A continuous set lift has defect in $Z^2(K,V)$ split on completion. By cone exactness correct by a cochain, then a cocycle lifting the discrepancy and conjugation for the coboundary. For $\sigma$ with wild image $P$ lift $\sigma\bmod P$ tamely to $\sigma_0$ along the derived series by tame inertia averaging and residue $p$-dimension one. For action via $H_{e,d}$ extend $\sigma\sigma_0^{-1}$ over it and multiply by $\sigma_0$ via tame reduction. Reduction and constants modulo inertia persist. The finite part is unramified at $\pi$. Remove $z$ and other distinct distinguished branch factors by preparation (none if tame). Normalize on this regular curve. Allow enlargement and further distinct linear factors reducing to $z$.
\end{proof}

\begin{lemma}\label{lem:geometric_quotients}
Fix admissible $\Sigma_0$ and a pure lift (Definition~\ref{def:trace_boundary}), semisimple $M_a^\circ=M_g^\circ$, finite $Q/Q_g$, closed $y_0\in U^\circ$ of degree $r$. Set $\Gamma:=1$ for $\Delta_g=1$, $\Gamma:=\Delta$ otherwise. Frobenius generates finite $Q/Q_g\twoheadrightarrow M_a/M_g\twoheadrightarrow\Delta/\Delta_g$. $\Gamma,\Delta_g$ share simple orbits.
\end{lemma}
\begin{proof}
Use the procyclic constant quotient, density and finiteness. For $\Delta_g\ne1$ the sole proper possibility is $C_3\triangleleft S_3$ in $D_4$, transitive on tips.
\end{proof}

\begin{lemma}\label{lem:vertical_patch}
Over finite totally ramified $R/W(\mathbb F_q)$ take a smooth projective lift $\mathcal X$ of $X$ with generically reduced finite flat divisor $B$, $\operatorname{supp}B_s=\Sigma_0$, fibers $C',B_\eta$ over $k_2:=\overline{\operatorname{Frac}R}$, $S_2:=\operatorname{Spec}\mathcal O_{k_2}$. Use lifted $z_x$ in $O_x^+:=R_{\kappa(x)}[[z_x]]$, $x\in\Sigma_0$, and compatible finite quotient torsors. The $Q$-torsor (Lemma~\ref{lem:geometric_quotients}) extends over $\mathcal X-B$ with prescribed lifts and constant quotient by $Q_g$. Prescribe large local degrees, or one at tame points. The geometric generic image is $Q_g$. We can take $B_s=v$ if $U=X$, arbitrarily large even multiplicities otherwise, with $L_s:=\omega_X(B_s)$ positive with an $\mathbb F_q$-square root.
\end{lemma}
\begin{proof}
A lattice makes $Q$ virtually pro-$\ell$, hence wild images finite. Use Lemmas~\ref{lem:lifting_galois_quotients_on_discs} and~\ref{lem:totally_ramified_base_extension} over common $R$ with extra factors for prescribed degrees. Base change a Witt lift \cite[8.5.19]{ill05}. By Nakayama on Artin reductions finite free $O_x^+/(h_x)$ give affine chart quotients, closed by properness, disjoint by reduction, generically reduced by squarefreeness. Lift finite \'etale quotients on the formal complement by nilpotent invariance. Local normalization is finite by excellence, free by depth two. Hensel matches completions via $\kappa(x)((z_x))$-residues. Patch algebras, actions and maps at the nonempty boundary (Definition~\ref{def:trace_boundary}, \cite[3.2.8]{h03}). By properness and faithful flatness special completions test torsors off $B$. Constant lifts modulo $Q_g$ patch uniquely. Split the constant quotient. Even after finite extension, components of finite $Q_g$-covers surject by finite \'etaleness and meet the connected special cover. Smoothness gives integrality, hence generic connectedness. Use compactness and tameness (Definition~\ref{def:trace_boundary}). Thus $\deg B_s>2$ and $\mathcal O_X(B_s)$ is square by admissibility or even multiplicities. Apply $\deg\omega_X\ge-2$ and Lemma~\ref{lem:canonical_residues}.
\end{proof}

\begin{lemma}\label{lem:reverse_monodromy}
Extend $u$ of Lemma~\ref{lem:totally_ramified_base_extension} coefficientwise to $k_1:=\bigcup_{j\ge1}k_2((a^{1/j}))$ fixing compatible roots. Put $S_1:=\operatorname{Spec}\mathcal O_{k_1}$, $r_b:=\#\langle u\rangle b$ for $b\in B_\eta$. Use a tangential frame in a parameter over the residue field fixed by $u^{r_b}$ with inertia and $u^{r_b}$ represented by compatible $t_b,g_b\in Q$. For some $m_0>0$, $0<m\equiv-1\bmod m_0$ gives $d_b\in Q_g\cap\overline{\langle g_b\rangle}$ with $d_bt_b^md_b^{-1}=t_b^{-1}$.
\end{lemma}
\begin{proof}
By unique lifting $g_b$ acts by $q^{r_b}$ on the pro-$\ell$ part (Lemma~\ref{lem:tangent_fiber}). The complement has finite order $h_b$ since $Q$ is virtually pro-$\ell$ (Lemma~\ref{lem:vertical_patch}). By openness take $n$ with $g_b^n$ pro-$\ell$ in $Q_g$, fixing the complement, $a_b:=q^{nr_b}\equiv1\bmod\ell^2$. Injectivity of $\log$ and $a_b>1$ give $i:=\max_b v_\ell(\log a_b)<\infty$. For $m_0:=\ell^i\prod_bh_b$, $d_b:=(g_b^n)^{\log(-1/m)/\log a_b}$ has integral exponent by congruence, acting uniformly by $-1/m$ by continuity and trivially on the complement.
\end{proof}

\begin{lemma}\label{lem:cyclic_cover}
Set $Q_*:=Q_g$ if split (Lemma~\ref{lem:geometric_quotients}), $Q$ otherwise. For $C'_R,B_R$ in Lemma~\ref{lem:vertical_patch} over $K_0:=\operatorname{Frac}R$ lift $y_0$ and, if $Q_*\ne Q_g$, $y_1\in U^\circ$ of prime degree $h>\max(r,[Q:Q_g])$ to unramified $Y_i$ by smoothness and Hensel. In a line bundle $H$ put $C^\sharp:=(w^m=s)$, $s\in H^0(C'_R,H^m)$. Require one residue-preserving lift of $Y_0$, two of $Y_1$ if present ($\gcd(m,q^h-1)>1$). For some $m>1$ as in Lemma~\ref{lem:reverse_monodromy}, $C^\sharp$ can be smooth geometrically connected, totally ramified over $B_R$ and another point, with the prescribed lifts of $Y_i$.
\end{lemma}
\begin{proof}
If needed take prime $h\gg q,m_0$. Trace and \cite[Th\'eor\`eme~3.3.1]{del80} give $q^h+O(q^{h/2})$ points over $\mathbb F_{q^h}$ off $\Sigma_0\cup X(\mathbb F_q)$. For prime $l\mid(q^h-1)/(q-1)$, $l\mid q-1$ would give $l=h>q$, so $h\mid l-1$. Chinese remaindering gives allowed $m>1$ divisible by $l$, arbitrary without the pair. For $\deg H$ large prescribe zeros on $B_R$ and nonzero $m$-th powers at $Y_i$. Duality allows two further jets, so double zeros cost two conditions before varying the point, one at fixed zeros. Over infinite $K_0$ choose simple zeros including another by degree. Local equations give smoothness, total ramification and geometric irreducibility by Eisenstein. Hensel lifts $Y_0$ once, $Y_1$ twice via $\mu_l$.
\end{proof}

\begin{lemma}\label{lem:horizontal_curve_smoothing}
Glue the chosen $Y_1$ lifts, if any, on $C^\sharp$ (Lemma~\ref{lem:cyclic_cover}) to get $C''_R$. Join to $C'_R$ at reduced preimages over $B_R$, $C_0:=C'\cup_{B_\eta}C''$ over $k_2$, $x=(z')^m$. Pull back a projective smoothing $XX'=a$ from $K_0[[a]]$ to $\mathcal C/S_1$, generic $C_*$, smooth locus $\mathcal C^{\rm sm}$. Over $k_2[[a^{1/j}]]$, $\mathcal C_j$ classifies $j$-th roots of the second component line with dual sections $T,T'$ rooting component sections, $TT'=a^{1/j}$. For proper flat schemes of finite presentation with geometrically reduced fibers, the finite \'etale Stein factor represents relative $\pi_0$ (\cite[Prop.~3.2.5(1)]{rom11}). The curve has positive dualizing degrees on both components and admits the indicated smoothing with geometrically connected $C_*$ of genus $\ge2$.
\end{lemma}
\begin{proof}
Match $s,w$ frames at nodal residues. Dualizing degrees are $\deg L_s>0$ and $\ge m(2g(X)-2)+(m-1)m\deg H>0$ by Riemann--Hurwitz (Lemmas~\ref{lem:canonical_residues}, \ref{lem:vertical_patch}, and~\ref{lem:cyclic_cover}). By the hypersurface resolution $\mathcal E xt^1$ is one residue field per node and higher local Ext vanishes. Thus $\operatorname{Ext}^2=0$ and $\operatorname{Ext}^1$ surjects onto node parameters. Lift with $XX'=a$ by \cite[1.5]{dm69}, algebraize by ampleness \cite[5.4.5]{gro61}. Absorb units reducing to one by lifting each branch restriction as one on the other, preserving parameters. Properness gives generic smoothness and the Stein factor gives geometric connectedness. Dualizing degree gives constant genus $>1$.
\end{proof}

\begin{lemma}\label{lem:balanced_torsor_gluing}
The $Q$-torsor of Lemma~\ref{lem:vertical_patch} on $C'\setminus B_\eta$ extends with $u$-action to $\mathcal C^{\rm sm}$. On the smooth part of $C''\setminus B_\eta$ it is the pullback from $C'$. For a finite quotient, the coarse cover is flat and proper with reduced geometric fibers. Its number of geometric connected components is constant. Both component opens have image $Q_g$ and $C_*$ has image $Q_*$.
\end{lemma}
\begin{proof}
For each finite quotient take $j$ divisible by all join inertia orders. By Lemma~\ref{lem:horizontal_curve_smoothing} replace joins by $TT'=a^{1/j}$ modulo $\mu_j$ of weights $1,-1$, $X=T^j$, $X'=(T')^j$. Finite charts give properness. By Lemma~\ref{lem:tangent_fiber} branch torsors extend \'etale on special charts with weights $t_b,t_b^{-m}$ since $x=(z')^m$. Glue by $d_b$ (Lemma~\ref{lem:reverse_monodromy}), transported by $u$ commuting with $g_b$ in $x$, and by $u^h$ between $Y_1$ lifts. Matching bases gives free fiber products, fiberwise \'etale. Lift uniquely over thickenings, algebraize by \cite[1.4]{ols05}, \cite[2.1]{os03}. Properness preserves \'etale torsors. Uniqueness gives compatibility with $u$, quotients and root powers. Restrict to $\mathcal C^{\rm sm}$. For inertia order $e$, $\mu_{j/e}$-invariants have generators $T^{j/e},(T')^{j/e}$ of product $a^{1/e}$. Elsewhere \'etale, covers are finite over the proper curve, flat with reduced geometric fibers. Apply Lemma~\ref{lem:horizontal_curve_smoothing}.

In finite quotients apply Lemma~\ref{lem:vertical_patch}. Total ramification at an extra zero with \'etale torsor (Lemma~\ref{lem:cyclic_cover}) gives linear disjointness and connected punctured normalizations. Thus both images are $Q_g$. Labels $Q/Q_g$ (Lemma~\ref{lem:vertical_patch}) persist across joins since $d_b\in Q_g$. Without self-nodes the quotient stays trivial by uniqueness. Else gluing by Frobenius power $h$ generates $Q/Q_g$ (Lemmas~\ref{lem:geometric_quotients} and~\ref{lem:cyclic_cover}). Constancy gives $[Q:Q_g]$ generic components or one, hence image $Q_g$ or $Q$ by compactness.
\end{proof}

\begin{lemma}\label{lem:orbit_curves}
On component two lift the point over $Y_0$ (Lemma~\ref{lem:cyclic_cover}) by smoothness over its unramified extension. Let $P_*$ be its geometric generic fiber if split, else $\varnothing$, $C^\circ$ the $C$-fiber of $\mathcal C^{\rm sm}-\overline{P_*}$ or $\mathcal X-B$. For $\Gamma$ (Lemma~\ref{lem:geometric_quotients}) tildes mark coarse cover (Lemma~\ref{lem:balanced_torsor_gluing}), normalization of $\mathcal X$ in the diagram torsor (Lemma~\ref{lem:vertical_patch}) and restrictions (identity if split). Let $n$ count simple orbits. If split, $P_*$ is one $u$-orbit of size $r$ reducing off $C^\prime$, with $u^r\sim\widetilde\nu(\mathrm{Frob}_{y_0})^{-1}$ on fibers. The quotient by a simple-root stabilizer is connected on $C_*$, over each component of $C_0$ and over $U^\circ_{\overline{\mathbb F}_q}$. On $C_0$ its dualizing sheaf is pulled back from $C_0$.
\end{lemma}
\begin{proof}
The $r$ embeddings form one Frobenius orbit. Along the section and $Y_0$, Lemmas~\ref{lem:balanced_torsor_gluing} and~\ref{lem:vertical_patch} recover the fiber at $y_0$ with $u^r$ inverse geometric Frobenius. Lemmas~\ref{lem:geometric_quotients} and~\ref{lem:balanced_torsor_gluing} give transitivity on dense opens, image $\Delta_g$ originally. Only joins can ramify, equal powers scaling opposite residues alike by Lemma~\ref{lem:balanced_torsor_gluing}. Apply Lemma~\ref{lem:canonical_residues}.
\end{proof}

\begin{lemma}\label{lem:smooth_group_scheme_and_open_cell}
For $H\le\Gamma$ put $\mathcal O_H:=(\widetilde{\mathcal X}/H\to\mathcal X)_*\mathcal O$, $\mathcal I_H:=\mathcal O_H^\vee(-B)$ via generic trace, $\mathfrak t:=\mathcal I_{\{1\}}$. Use stabilizer subscripts by root or index, one per orbit. In split $J$ take pinned radical $N_+$, height parts $N_{\ge j}$, $P_+:=S\ltimes N_{\ge2}$. For flat $Y/\mathcal X$ set $\mathcal J(Y):=\{f\in J(Y\times_{\mathcal X}\widetilde{\mathcal X})^\Gamma:f\bmod\mathfrak t\in P_+\}$. $\mathcal O_H(-B)\subset\mathcal I_H=\mathcal O_H\cap\mathfrak t\subset\mathcal O_H$ are subbundle maps. $\mathcal J$ is represented by a smooth affine group extending the pinned form. At $B$ the open cell uses $\mathcal O_\beta$ on higher positives and $\mathcal I_\beta$ elsewhere.
\end{lemma}
\begin{proof}
Finite normal quotients are locally free by Lemma~\ref{lem:vertical_patch}. Trace is perfect off $B$. For multiplicity $b$ and index $e$, tame differentiation gives different exponent $e-1$, hence order $e(b-1)+1$. Under further index $l$, $la\ge le(b-1)+1$ iff $a\ge e(b-1)+1$. Intersect in codimension one by normality and freeness. Freeness extends generic injectivity on fibers, giving $R$-flat cokernels. Use height order (Lemmas~\ref{lem:dual_levi} and~\ref{lem:orbit_pinning}). Modulo $\mathfrak t$ negative and simple coordinates vanish and $\chi_i=1$. By flat base change of kernels, Lemma~\ref{lem:fundamental_weights_and_central_cocharacters} and the ideal formula give root factors and torus entries $\mathcal O_i^\times,(1+\mathcal I_i)^\times$ for simples and $\chi_i$. Invert unit determinants and glue the smooth affine charts off $B$ to the pinned group. For flat tests finiteness makes the cell condition open. It holds over $B$ since $\mathfrak t$ cuts out the preimage as a set and $P_+$ lies in the cell. Flat products give operations. On traits use \cite[3.1]{py06} (flat separated finite type, affine generic fiber). For $B=(z)$ the norm of a function one on $P_+$ and zero off the cell descends to $h\equiv1\bmod B$ (ideal formula for $\Gamma$). Now $D(z),D(h)$ cover by affines, $D(h)$ principal in the chart.
\end{proof}

\begin{lemma}\label{lem:extension_classes}
Use pinned $\mathcal J$ on $[\widetilde{\mathcal C}/\Gamma]$ with $L:=\omega_{\mathcal C/S_1}$, or Lemma~\ref{lem:smooth_group_scheme_and_open_cell} on $\mathcal X$ with $L:=\omega_{\mathcal X/R}(B)$. Let $\mathcal U$ be the positive subgroup twisted by $\kappa(L)$, $\mathfrak a_j$ its height-$j$ quotient, $O$ a simple orbit. On each geometric fiber $C$, $H^1(C,\mathfrak a_1)$ has coordinates dual to one constant per orbit. For $j\ge2$ we have $H^1(C,\mathfrak a_j)=0$. These groups commute with base change.
\end{lemma}
\begin{proof}
Height $j$ twists the central filtration by $L^j$ (Lemmas~\ref{lem:dual_levi}, \ref{lem:smooth_group_scheme_and_open_cell}, and~\ref{lem:fundamental_weights_and_central_cocharacters}). Vertically $H^1$ of $\omega\otimes\mathcal O_i^\vee,\mathcal O_\beta\otimes L^j$ ($j\ge2$) dualizes to sections of $\mathcal O_i,\mathcal I_\beta\otimes L^{1-j}$ (Lemma~\ref{lem:canonical_residues}). The former are constant by finite dimension and connected dense smooth open (Lemma~\ref{lem:orbit_curves}). The latter vanish by embedding in negative twists on normalizations by dominance (Lemmas~\ref{lem:smooth_group_scheme_and_open_cell} and~\ref{lem:vertical_patch}). Horizontally dualize upstairs by exact invariants. Pullback dualizing lines (Lemma~\ref{lem:balanced_torsor_gluing}) give one invariant constant per orbit and higher vanishing by componentwise positivity (Lemmas~\ref{lem:horizontal_curve_smoothing} and~\ref{lem:canonical_residues}). Over DVRs constant cokernel ranks give base change since elementary divisors of perfect two-term complexes are zero or units.
\end{proof}

\begin{lemma}\label{lem:equivariant_unipotent_torsor_twists}
For $n$ simple orbits of Lemma~\ref{lem:extension_classes} let $a(t)$ twist $\kappa(L)$ by a $\mathcal U$-torsor of simple class $t=(t_O)\in\mathbb A^n$. Use maps $a_*,a_0,a',a_s$ to bundles on $C_*,C_0,C',\overline X:=X_{\overline{\mathbb F}_q}$. Over affines the torsor exists uniquely up to isomorphism, with canonical pullback equivariant for coordinate dilations.
\end{lemma}
\begin{proof}
For $j\ge2$ lift centrally by $H^2(\mathfrak a_j)=0$ for objects and $H^1(\mathfrak a_j)=0$ for isomorphisms (dimension and Lemma~\ref{lem:extension_classes}). Automorphisms are iterated $H^0(\mathfrak a_j)$-torsors from $j=1$, affine spaces over affines. Lemma~\ref{lem:equivariant_contraction} determines pullback at identity, even over powers of $S^\Gamma$ scaling independently (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}). Pinned symmetries up to diagrams permute classes by duality with constants.
\end{proof}

\begin{lemma}\label{lem:tangent_map_of_the_bundle_chart}
On the horizontal quotient stack $C/S_0$ (Lemma~\ref{lem:extension_classes}) set $\mathcal B_C:=\operatorname{Bun}_{\mathcal J}(C)$, $\mathfrak a:=\operatorname{ad}\kappa(L)$, $\mathfrak a_j$ its weight-$j$ part (height quotient for $j>0$), $H:=S^\Gamma$ (Definition~\ref{def:trace_enlargement}). On $V:=H^1(C,\mathfrak a)$ use simple coordinates $t_i$, other eigencoordinates $z_1,\ldots,z_l$, $V_0:=V(z_jz_k,z_jt_i\mid i,j,k)$. $\mathcal B_C/S_0$ is smooth with affine diagonal and fiber tangent $H^1(C,\operatorname{ad}P)$ at $P$. $H^*(C,\mathfrak a)$ is free with base change and $V$ is the sum of simple classes and nonpositive weights. The map $a$ extends to $[V_0/H]$ with derivative $1_V$ at zero.
\end{lemma}
\begin{proof}
The proper flat finitely presented curve has finite diagonal (Lemma~\ref{lem:balanced_torsor_gluing} horizontally). Apply \cite[1.3]{hr19} to the classifying stack (Lemma~\ref{lem:extension_classes}). Smoothness locally lifts transitions over affine square-zero extensions with kernel $I$. Dimension and exact horizontal invariants kill defects in $H^2(\operatorname{ad}P\otimes I)$. Differences modulo coboundaries give tangent $H^1$. Use Lemma~\ref{lem:extension_classes} in positive weights, its negativity argument in negative ones ($\mathcal I_\beta\otimes L^{-j}$ vertically by Lemma~\ref{lem:smooth_group_scheme_and_open_cell}). At weight zero, Lemmas~\ref{lem:fundamental_weights_and_central_cocharacters} and~\ref{lem:orbit_curves} give one constant per simple and tip orbit horizontally. Vertically $\mathcal O_i$ contributes constants, $\mathcal I_i$ none as the quotient is flat with finite support, generically nonzero by boundary order, hence on both fibers. Use constant dimensions (Lemma~\ref{lem:extension_classes}). Lift the universal class on $t$-space modulo $H$ by Lemma~\ref{lem:equivariant_unipotent_torsor_twists} and exact invariants. At zero take $\kappa(L)$. Equivariant projection gives simple tangent inclusion since higher weights vanish. The split thickening $V_0$ has ideal freely spanned by $z_j$ at zero. By smoothness vary pullback by the invariant in $V\otimes\bigoplus_j\mathcal O_{S_0}z_j$ giving identity in nonpositive weights. Quadratics leave derivatives free.
\end{proof}

\begin{lemma}\label{lem:equivariant_etale_bundle_chart}
There is an affine $H$-equivariant \'etale chart $Y\to V$ identical over $z=0$, with a smooth map $Y\to\mathcal B_C$ through $[Y/H]$ extending the jet of Lemma~\ref{lem:tangent_map_of_the_bundle_chart}.
\end{lemma}
\begin{proof}
Apply \cite[16.12]{ahr19} to Lemma~\ref{lem:tangent_map_of_the_bundle_chart} on $[V_0/H]\subset[V/H]$, fundamental with linearly fundamental closed member satisfying (N) by diagonalizable stabilizers. Work near the image on a smooth quasi-compact open with affine diagonal. Strong \'etaleness gives pullback from an \'etale neighborhood of $Q:=\operatorname{Spec}\mathcal O(V)^H$. Dilation sends $t$-space to $S_0$ in $Q$. Lift on an affine open by strict henselianity, clopen over $S_0$ by separated \'etaleness. Remove the complement, retaining the section in affine $Q'$ by locality. Thus $Y:=V\times_Q Q'$ gives the jet at $z=0$. Tangents give smoothness at the closed origin. The invariant failure locus misses $t$-space by $\kappa$-contraction and specialization. Write $1$ in their weight-zero ideal sum and invert the term vanishing there.
\end{proof}

\subsection{The split vacuum, Satake normalization and spectral action}\label{subsec:split_spectrum}

\begin{lemma}\label{lem:frobenius_on_monodromy_centralizers}
For $\Delta_g=1$ set $Z':=Z_{\widehat J}(M_g)$, $Z:=Z'/A$. Let $\alpha',\alpha$ act by $\operatorname{Ad}(\widetilde\nu(\Phi)^{-1})$ on $Z',Z$ with $\Phi$ of Definition~\ref{def:hecke_family} on $U^\circ$. Otherwise take trivial groups and actions. $Z'$ is reductive with toral identity component, $\alpha'$ has finite order independent of the lift of Frobenius, and $Z$ satisfies Definition~\ref{def:hecke_family} with $\pi_0Z'=\pi_0Z$.
\end{lemma}
\begin{proof}
For $\Delta_g=1$, reductive $M_g\subset\widehat J$ gives reductive $Z'\supset A$ (Lemmas~\ref{lem:fundamental_weights_and_central_cocharacters} and~\ref{lem:reductive_action}). Conjugation factors through finite $Q/Q_g$. Now $Z^\alpha$ centralizes geometric monodromy and $\nu(\Phi)$, hence the image (Lemma~\ref{lem:geometric_quotients}). By Definition~\ref{def:simple_parameter} the fixed group is finite, so $Z^\circ$ is a torus (\cite[Lemma~1.3 and Theorem~2.5]{bb22}) and $\alpha-1$ an isogeny. Thus $(Z^{\prime\circ})_{\rm der}$ is semisimple in $A$, hence trivial. Connected $A$ preserves components.
\end{proof}

\begin{lemma}\label{lem:split_basepoint}
In the split case the based trivialization of $Q/Q_g$ over $U^\circ_{\overline{\mathbb F}_q}$ extends uniquely across both families on their leg opens. The action of $u$ translates it by the class of $\widetilde\nu(\Phi)^{-1}$.
\end{lemma}
\begin{proof}
On the constant quotient over $S_2$ the action is $\Phi^{-1}$ (Lemma~\ref{lem:vertical_patch}), trivial horizontally without self-nodes (Lemma~\ref{lem:balanced_torsor_gluing}). Connected leg opens, end fibers and $C'\setminus B_\eta$ identify section torsors equivariantly across $P_*$. Monodromy $Q_g$ gives a frame as $\Delta_g=1$.
\end{proof}

\begin{lemma}\label{lem:puncture_tangent}
For $\Delta_g=1$, $Y,Y^\circ$ classify restricted-variation $\widehat J$-systems on $C_*,C_*^\circ$ \cite[\S1.4.2]{agk20}, $\rho\in Y$ from the $Q_g$-reduction (Lemma~\ref{lem:split_basepoint}). Via $\rho|_{C_*^\circ}$ put $j:Y_Z:=BZ'\times_{Y^\circ}Y\to Y$, $Y_\rho:=\operatorname{Spec}E\times_{BZ'}Y_Z$ (derived). For adjoint $\mathfrak j_\rho$ set $w:=\bigoplus_{x\in P_*}\mathfrak j_{\rho,x}^\vee(1)$, $\Lambda:=\operatorname{Sym}(w[1])$ with $\bigwedge^bw$ in degree $-b$, $\mathcal O:=\mathcal O_{Y_Z}$, $K_W:=\mathcal O\otimes W$ for finite-dimensional algebraic $Z'$-modules $W$. $j$ is affine with $j_*\mathcal O$ perfect and $Y_Z\simeq[\operatorname{Spec}\Lambda/Z']$ over $BZ'$. On $Y_\rho$ the sole point has cotangent $w[1]$ and canonical $H^{-1}(\mathcal O_{Y_\rho})=w$ generates freely. For $K$ perfect, $j_*K$ is compact on $Y$, $R\Gamma(Y_Z,K_W)\simeq(\Lambda\otimes W)^{Z'}$, $\operatorname{End}^0(\mathcal O)=E$.
\end{lemma}
\begin{proof}
Framing $C_*^\circ$ gives unions of formal affines locally almost of finite type \cite[1.4.5, 1.6.3, 2.2.5]{agk20}. Puncturing preserves connected finite \'etale covers, hence density in $M_g$ (Lemma~\ref{lem:split_basepoint}) and stabilizer $Z'$. The restricted orbit $\widehat J/Z'$ is affine (Lemma~\ref{lem:frobenius_on_monodromy_centralizers}) and classically closed by reductivity, hence affine over its component \cite[3.7.7, 7.3.3]{agk20}. Descend and base change.

Tangents are $R\Gamma(\mathfrak j_\rho)[1]$ by \cite[2.2.2]{agk20}, reduced to $H^0[1]$ on $BZ'$. Affineness (Lemma~\ref{lem:orbit_curves}) kills $H^2$ on $C_*^\circ$, so $BZ'\to Y^\circ$ has relative cotangent $H^1(C_*^\circ,\mathfrak j_\rho)^\vee[1]$. On almost finite type affine tests \cite[1.4.6]{agk20}, noetherianity and \cite[2.2.2.4]{tv08} give local finite presentation, hence locally finite Koszul resolutions \cite[2.3.8]{kr19}. Perfectness descends and pulls back. Surjectivity on $\pi_1$ gives uniqueness. The tangent fiber is supported cohomology shifted by one, $\mathfrak j_{\rho,x}(-1)[-1]$ per puncture by local fundamental class. Thus $\operatorname{id}_{w[1]}$ maps $\operatorname{Spec}\Lambda$ truncated at $-1$ equivariantly to $Y_\rho$. Lift by \cite[Ch.~1, 5.4.2(b)]{gr17b}. Fixed maps from $w[1]$ to square-zero layers $\bigwedge^bw[b]$ concentrate in degree $1-b$ (Lemma~\ref{lem:frobenius_on_monodromy_centralizers}), killing obstructions in degree one. At $b=\dim w$ cotangents agree at the reduced point. Thus the formal schemes agree by local almost finite type \cite[Ch.~1, 8.1.5, 8.3.2]{gr17b}. Take quotients. Derivation gives $w$ in degree $-1$, products its exterior powers. On equivariant $\Lambda$-modules invariants are exact and commute with sums by Lemma~\ref{lem:reductive_action}. This gives the formulas and compactness of $K$ by duality. For affine $j$, $j_*$ forgets the action with continuous right adjoint tensoring by $(j_*\mathcal O)^\vee$ by perfectness.
\end{proof}

\begin{lemma}\label{lem:cube_duality}
Over $k_1\simeq\mathbb C$ trivialize Tate twists for duality. For $\mathcal A_n:=[\mathbb A^n/\mathbb G_m^n]$ take open orbit $o$, origin substack $i_0$, $R_{\rm reg}:=Ro_*E$. On $\mathbb A^n$ use Verdier duality $\mathbb D$ and coordinate sum $\tau$. For constructible $M$ on $\mathcal A_n$, naturally $R\operatorname{Hom}(R_{\rm reg},M)\simeq\mathscr W(M)$ and on the atlas $\mathscr W(\mathbb D M)\simeq\mathscr W(M)^\vee[2n]$, $\phi_\tau[-1](M)_0\simeq\mathscr W(M)[-n]$ analytically.
\end{lemma}
\begin{proof}
The functors kill pullbacks omitting a coordinate but retaining its classifying factor. For Hom use smooth adjunction since $R_{\rm reg}$ integrates compactly to zero by duality and contraction of extension by zero (Lemma~\ref{lem:equivariant_contraction}). For duality use smoothness and Lemma~\ref{lem:cofiber_cube}, for cycles take $\tau$ as missing coordinate. By Lemma~\ref{lem:cofiber_cube} reduce to $i_{0*}\mathscr W(M)[-n]$. Endomorphisms and cube of $R_{\rm reg}$ give $E$ by full faithfulness and $E\oplus E[-1]\to E$ per line, hence $R\operatorname{Hom}(R_{\rm reg},i_{0*}E[-n])\simeq E$. On $i_{0*}E$ the others give $E[n],E$ by self-duality, Lemma~\ref{lem:cofiber_cube} and empty nearby fiber. Use linearity reversing shifts for duality.
\end{proof}

\begin{lemma}\label{lem:betti_realization_and_singular_support}
Over $k_1\simeq\mathbb C$ compare \'etale and ind-constructible Betti $E$-sheaves on smooth stacks with affine diagonal by $K^{\rm an}:=bK$ via $\iota$ (Definition~\ref{def:weil_parameters}). Ind-complete bounded \'etale constructibles on smooth finite type charts and descend. Use real parts of complex covectors. $b$ is continuous, fully faithful and perverse exact, closed under summands. It detects and preserves nilpotence. For constructibles $\operatorname{SS}_{\rm alg}=\overline{\operatorname{SS}_{\rm an}}^{\rm Zar}$.
\end{lemma}
\begin{proof}
By Puiseux and Laurent expansions $k_1$ (Lemma~\ref{lem:reverse_monodromy}) is algebraically closed of cardinality continuum. On finite type schemes extend \cite[Expos\'es XI, Theorem~4.4, XVI, Theorem~4.1 and XVII, Theorem~5.3.3]{agv73} by finiteness and \cite[\S6.1.2, (B$''$) and (C$'$)]{bbd82} via derived limits modulo uniformizer powers, inversion and union over finite extensions. Tensor, direct and inverse images and duality give derived Hom via sections, perversity via stalks and costalks. Extend by filtered colimits on affines, also for representable finite type operations, by constructible compactness and continuous truncations. Descend smoothly and exhaust by opens since maps form limits and shifted smooth pullbacks preserve colimits and detect perversity. Idempotents lift and split. Apply \cite[Theorem~1.1 and Appendix~B following Lemma~B.1]{rai23} per perverse degree and take unions by \cite[1.5(viii)]{bar24}. Restriction to $\mathbb Q_\ell$ detects vanishing. Use filtered constructible presentations with prescribed support per perverse degree by \cite[\S\S E.5.4--E.5.5, F.6.3]{agk20}.
\end{proof}

\begin{definition}\label{def:borel_support_test}
For $\kappa(\omega_{C_*})$ or $(2\rho^\vee)(\vartheta)$ with $\vartheta^2\simeq\omega_{C_*}$, take the stalk at the split reduction of the exceptional restriction to Borel reductions, with supports in $\operatorname{Re}\tau\circ\chi\ge0$.
\end{definition}

\begin{definition}\label{def:semilinear_functor}
In Lemma~\ref{lem:equivariant_unipotent_torsor_twists} take $\delta_u:=\widetilde\nu(\Phi)^{-1}\bmod\widehat J$ for split forms, $1$ otherwise. Let $u$ act on bundles and split dual systems by $(u^{-1})^*$ then pinned $\delta_u^{-1}$ via the cover for varying forms. On $(C^\circ)^I$ use $H^J_{I,V}$ (Definition~\ref{def:hecke_kernels_and_shtuka_cohomology}), normalized kernel $\operatorname{Sat}_{I,V}$ for $V\in\operatorname{Rep}((\widehat J\rtimes\Gamma)^I)$, $H_V^J$ on one lifted leg for $\widehat J$ and induced lisse $V_{\sim}$ of the lift.
\end{definition}

\begin{lemma}\label{lem:fusion_symmetry_and_pinning}
For split connected reductive $J$ set $2\rho_{\rm rt}:=\sum_{\alpha>0}\alpha$, $d_\lambda:=\langle2\rho_{\rm rt},\lambda\rangle$. Multiply fusion symmetry by $(-1)^{d_\lambda d_\mu}$ and use compatible half Tate twists $(i/2)$ in total degree $i$. Total cohomology is symmetric tensor for fusion. The grading and ample determinant class give the dual pinning without cyclotomic conjugation.
\end{lemma}
\begin{proof}
Even coroot pairings give parity $d_\lambda$. The sign cancels graded interchange by \cite[6.3]{mv07} and \cite[(5.2.8), 5.2.9, arXiv]{zhu17} compatibly with fusion by \cite[3.26--3.27 and proof of 3.1(ii), pp.~226--227]{ric14} and \cite[1.19]{vl18}. By \cite[5.3.20, 5.3.23, arXiv]{zhu17} regular grading $2\rho_{\rm rt}$ fixes torus and chamber. Nonzero ample class projections fix simple vectors. Twists add on products and cancel the Tate twist of this class from $i$ to $i+2$, correcting \cite[Appendix, Prop.~A.6]{zhu15}.
\end{proof}

\begin{definition}\label{def:family_transport}
For $Z'$ (Lemma~\ref{lem:frobenius_on_monodromy_centralizers}) take $W\mapsto F_W$ on $\operatorname{Bun}_{\mathcal J}(C)$ with natural $H^J_{I,V}F_W\simeq F(W\otimes V_{\sim})$ (Definition~\ref{def:hecke_family}) for $(\widehat D\rtimes\Gamma)^I$, likewise $H^J_VF_W$ for $\widehat J$ on one lifted leg. Take natural $\gamma_W:u^*F_W\simeq F_{(\alpha'^{-1})^*W}$ matching eigenmaps by $u^*$ on kernels and systems, $V\mapsto V\circ\delta_u^{-1}$ (Definition~\ref{def:semilinear_functor}), $Z'$ acting via $\alpha'$. On $W_0:=E[\pi_0 Z']$ set $\tau_0(e_x):=e_{\alpha'(x)}$, $c_0:=F(\tau_0)\gamma_{W_0}$. Use the trace $\operatorname{Str}((c_0u^*)^{-1}\mid\mathscr W(a^*F_{W_0}))$ (Lemma~\ref{lem:equivariant_unipotent_torsor_twists}).
\end{definition}

\begin{lemma}\label{lem:split_satake_normalization}
In Definition~\ref{def:semilinear_functor} take source $t^{-\lambda}$ in target frames for dominant $\lambda$, orbit kernel $E[d_\lambda](d_\lambda/2)$ by Lemma~\ref{lem:fusion_symmetry_and_pinning} with $u$-compatible twists. Put $\omega_I(K):=\bigoplus_jR^jp_{I*}K(j/2)$ for local kernels and leg projection $p_I$ of the target-framed Grassmannian. Use ample adjoint determinant $\mathcal L$, dual Coxeter number $h^\vee$ of the simple derived group. The kernels have faithful total cohomology $\omega_I(\operatorname{Sat}_{I,V})=V\otimes E$, constant and compatible with products and all maps of leg sets. The grading and $c_1(\mathcal L)/(2h^\vee)$ fix the pinning. Split Satake equivalences with constant fiber functor differ by an automorphism of $\widehat J$.
\end{lemma}
\begin{proof}
Extend simple products on disjoint open orbits by intermediate extension up to base shift. Collision convolution \cite[5.4.2, 5.4.12, 5.5.17, 5.5.19, arXiv]{zhu17} and units \cite[1.17]{vl18}, \cite[B.3.6, (B.13)]{gkrv22} give leg maps with symmetry (Lemma~\ref{lem:fusion_symmetry_and_pinning}). Extend additively. By \cite[(5.4.8)--(5.4.10), arXiv]{zhu17} one-leg cohomology is lisse and products extend across collisions. Disc coordinates on a dense open give constancy by $\pi_1$-surjectivity. Exact faithful fiber cohomology \cite[5.2.9, arXiv]{zhu17} detects images \'etale locally by fiber exactness \cite[1.1]{hs23}. Use Lemma~\ref{lem:fusion_symmetry_and_pinning} at this scale. Identify one-leg fiber functors over algebraically closed coefficients by \cite[3.2]{dm82} and reconstruct. Highest constituents recover multiplicity systems successively on simple supports. Faithfulness glues comparisons. Extend products intermediately, using diagonals for tensor compatibility.
\end{proof}

\begin{lemma}\label{lem:satake_descent_and_opposition}
Normalized kernels and transport descend in Definition~\ref{def:semilinear_functor}, even off nodes and level. For split forms $u^*$ takes $V$ to $V\circ\delta_u^{-1}$ compatibly with tensors and fixes total cohomology. Replacing $t^{-\lambda}$ by $t^\lambda$ in the Satake convention amounts up to tensor isomorphism to precomposition by pinned opposition $\theta_J$. Its restriction on the adjoint dual is opposition.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:split_satake_normalization} since bounded proper base change preserves twisted graded cohomology and relative adjoint determinant. Orbits move by $\delta_u^{-1}$, weights pull back by $\delta_u$. For disjoint labels of total dimension $d$, open trace twisted by $d$ gives the equivariant top line. On boundaries of dimension $d'<d$ restriction ends by $-d'-1$ by intermediate extension, compact cohomology by $d-2$. Faithfulness handles tensors. Use split kernels at deck translates $\tau_i\tilde x_i$ of lifts agreeing per collision cluster. Exclude diagonal mismatches for a cover. Formal \'etaleness identifies discs and freeness makes $\sigma_i:=\tau_i'\tau_i^{-1}$ constant per cluster. Compose pinned transport on disjoint supports with $V((\sigma_i^{-1})_i)$ from $\tau'$ to $\tau$. Check descent and product and restriction maps on cohomology (Lemma~\ref{lem:split_satake_normalization}). Changing lifts by $\nu_i$ reindexes by $\tau_i\nu_i^{-1}$. For $u$ use Definition~\ref{def:semilinear_functor} on discs.

Orbits match by $-w_0\lambda$ for longest $w_0$. Match torus and Borel by Lemma~\ref{lem:split_satake_normalization}. Modulo opposition this fixes dominant weights, hence all characters. Torus conjugation matches simple vectors. Opposition commutes with pinned changes, preserving parity as $w_0\rho_{\rm rt}=-\rho_{\rm rt}$. For adjoint dual, coroot labels are even and trivial center forces uniqueness and compatibility.
\end{proof}

\begin{lemma}\label{lem:split_spectral_action}
For split $C_*$ (Lemma~\ref{lem:horizontal_curve_smoothing}) use nilpotent ind-constructibles $\mathcal N$ on $\operatorname{Bun}_J$, $\iota\dashv\iota^R$, $\operatorname{QCoh}(Y)$-action $\star$ (Definition~\ref{def:semilinear_functor}), $\Theta(T):=T\star\iota^R\mathcal P$, $F_K:=\Theta(j_*K)$. Betti notation (Definition~\ref{def:weil_parameters}) uses $X,Y_B$ for all and restricted-variation derived $\widehat J$-systems and $\mathcal N_B,\mathcal N_{\rm all}$ for ind-constructible and all nilpotents. Universal evaluations act on $\mathcal N$ by the Hecke functors, determining $\star$. Hecke-linear endofunctors are spectrally linear, and $u^*(T\star F)\simeq u^*T\star u^*F$ compatibly with evaluations. $Y\subset Y_B$ is the union of components whose semisimplification preserves a lattice in a faithful representation (\cite[\S\S9.5.4--9.5.8, 9.5.9]{agk20}).
\end{lemma}
\begin{proof}
On smooth projective $C_*$ (Lemma~\ref{lem:horizontal_curve_smoothing}), exact tensor maps on relative hearts (Lemma~\ref{lem:split_satake_normalization}) give the coherent Hecke action \cite[B.2.3, B.3.4--5, B.3.8, B.6.2, (B.13)]{gkrv22}. Exceptional pullback adds $E[2|I|](|I|)$ compatibly by universal local acyclicity \cite[(1.4)]{agk20}. Use \cite[B.4.2]{gkrv22}, \cite[14.2.4, 14.2.8]{agk20} for nilpotence and leg lissity, \cite[8.1.4, 14.3.2--3, 12.8.4(b)]{agk20} for spectral action, evaluations and linearity. Conjugate by $u^*$ including legs. Inverse pullback replaces $V$ by $V\circ\delta_u$ in evaluations (Definition~\ref{def:semilinear_functor}), cancelled on kernels and tensor maps by direct pullback using base change and Lemma~\ref{lem:satake_descent_and_opposition}. Use uniqueness.
\end{proof}

\begin{definition}\label{def:etale_and_betti_projectors}
On ind-constructibles take \'etale and Betti projectors $P_{\rm et},P_B$ \cite[\S15.4]{agk20}, $e$ the summand of $\mathcal O_{Y_B}$ on $Y$ (Lemma~\ref{lem:split_spectral_action}), $I:\mathcal N_B\to\mathcal N_{\rm all}$ forgetful. Use Lemma~\ref{lem:split_satake_normalization} in both, with component units $e_Z$ and integrated actions $P_Z$ of regular terms $R_Z$ (\cite[(13.16)]{agk20}). For $T\in\operatorname{QCoh}(Y)$ let $\bar T$ be its fully faithful left extension to $X$, $E_Y:=\overline{\mathcal O_Y}$. Let $o$ pass to all Betti sheaves, $i^L$ left adjoint to nilpotent inclusion there. On $\mathcal N_B,\mathcal N_{\rm all}$ use $\star$ with kernels and $\star_{\rm hc}$ of \cite[\S3.2]{glci24}, splitting the determinant square-root gerbe by $\vartheta$ (Definition~\ref{def:borel_support_test}). For vacuum $\mathcal P'$ at $(2\rho^\vee)(\vartheta)$ set $Q:=ob\mathcal P'$, $D(B):=B\star i^L Q$, $B\in\operatorname{QCoh}(X)$.
\end{definition}

\begin{lemma}\label{lem:cofiber_formula_for_split_eigenfamilies}
For perfect $K$ on $Y_Z$, the complex $F_K$ is locally bounded constructible. The natural isomorphism $\mathscr W(a_*^*F_K)\simeq R\Gamma(Y_Z,K)[2\dim\operatorname{Bun}_J-n]$ commutes with shifts.
\end{lemma}
\begin{proof}
In both theories $P=\bigoplus_ZP_Z$ projects onto nilpotents (Definition~\ref{def:etale_and_betti_projectors}, \cite[13.4.6--7, 15.4.4--8]{agk20}). Thus $P_ZA$ is nilpotent by retraction, so $P_ZA=PP_ZA=P_ZPA$. On nilpotents $R_Z$ acts by $e_Z$ (Lemma~\ref{lem:split_spectral_action} and \cite[proof of 13.4.3]{agk20}, restricting the second diagonal variable in \cite[12.7.4]{agk20} to $Z$ before $\Gamma_!$). For finite representations and bounded constructible leg coefficients, compare \cite[(15.11)]{agk20} by bounded modifications, exceptional tensor and proper projection (Lemma~\ref{lem:betti_realization_and_singular_support}), including intermediate extension, composition and diagonals by base change and Lemma~\ref{lem:split_satake_normalization}. Pass to colimits. Universal systems agree on $Z\subset Y$ (Lemma~\ref{lem:split_spectral_action}). Thus $R_Z$ agree by \cite[7.9.8--9, (13.8), (13.16)]{agk20}, applying $\Gamma(Z_m,f_m^!\mathcal O_Z\otimes-)$ on identical thickenings $f_m:Z_m\to Z$ to the regular diagram before colimits. By orthogonality and Betti adjunction \cite[16.4.10, 17.2.3]{agk20}, maps $b\mathcal N\to bA$ factor uniquely through $bP_{\rm et}A\simeq e\star P_B bA$. Full faithfulness gives $P_{\rm et}=\iota^R$, continuous by integration. Matching evaluations gives Ran and hence $\operatorname{QCoh}(Y)$-linearity by \cite[12.8.4(b)]{agk20}. Extension by zero followed by left adjunction onto supported objects gives $\bar T$ (Definition~\ref{def:etale_and_betti_projectors}, \cite[9.2.5, 9.8.3, 18.3.4]{agk20}), compact for compact $T$ by continuous restriction. Its dual \cite[\S3.4.1]{glci24} has equal support by localization and restricts to $T^\vee$ by monoidality. Mapping $\overline{T^\vee}$ to $\mathcal O_X$ gives $R\Gamma(X,\bar T)\simeq R\Gamma(Y,T)$.

For split $J$ let $i:\mathcal B\to\operatorname{Bun}_J(C_*)$ extend Borels with torus identified with $\kappa(\omega_{C_*})$, $d_-$ the opposite Borel stack dimension there. Descend $i,\chi$ on $[\mathcal B/S]$ to $p_0,\chi_0$ targeting bundles and $\mathcal A_n$. For positive $s$, $is=a_*$, set $\mathcal P:=p_{0!}\chi_0^*R_{\rm reg}[-n]$, $\Psi(F):=\mathscr W(s^*i^!F)[-n]$, $d_+:=\sum_{\beta>0}h^0(\omega_{C_*}^{\operatorname{ht}\beta})$. Choose $\vartheta$ by even degree and Jacobian divisibility. By $2\rho^\vee+\zeta=2\kappa$ (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}), translation by $\zeta(\vartheta)$ takes $\mathcal P'$ to $\mathcal P$, preserving nilpotence, root groups, simple classes and adjoint bundles. Central transition jets act trivially on Grassmannians, so leg frames identify kernels through chains and collisions. For smooth connected jets adjunction and negative Ext vanishing determine perverse equivariance at identity.

Exact torus invariants give equivariant $s$ (Lemma~\ref{lem:equivariant_unipotent_torsor_twists}). Over affines at fixed class, isomorphisms to $s$ form successive vector torsors of dimensions $h^0(\mathfrak a_j)$ (Lemma~\ref{lem:extension_classes}). Thus $s$ covers smoothly in dimension $d_+=\sum_j h^0(\mathfrak a_j)$. By Lemma~\ref{lem:equivariant_contraction} and unit degeneracies descent on the nerve is constant, also for $S$, making $\chi^*,\chi_0^*$ constructible equivalences. For locally bounded constructible $F$ write $p_0^!F=\chi_0^*H$. The quotient atlas of relative dimension $n$ pulls $H$ to $s^*i^!F[-2n]$. By adjunction and Lemma~\ref{lem:cube_duality}, $R\operatorname{Hom}(\mathcal P,F)=R\operatorname{Hom}(R_{\rm reg},H)[n]=\Psi(F)$. For reductions $\mathcal B'$ with torus $(2\rho^\vee)(\vartheta)$, $[\mathcal B'/T_J]$ over bundle charts parametrizes flag sections at fixed Picard classes for a character basis. A regular dominant weight fixes the graph polynomial, so Hilbert schemes give finite type, also for the $C_0$-torsor $[\mathcal B'/S]$ (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}). Thus $\mathcal P'$ compares by Lemma~\ref{lem:betti_realization_and_singular_support}. By \cite[\S\S3.3.3--7]{glci24} the Betti vacuum uses ordinary extension $R_{\rm reg}[-n]\boxtimes v_!E$ from the open orbit in $[\mathbb A^n/T_J]=\mathcal A_n\times BC_0$, $v:\operatorname{pt}\to BC_0$. Pullback to $[\mathcal B'/T_J]$ and compact image give $Q$ by base change along $v$. The square roots differ by a $\mu_2$-torsor trivial on $\mathbb A^n$ with sign one by identity and connected overlap (torus and vector groups). Hence $i^L Q$ is compact \cite[3.3.9]{glci24}.

Compare $B\star F$ and $\psi^*B\star_{\rm hc}F$ on $\operatorname{QCoh}(X)\times\mathcal N_{\rm all}$ for $\psi\in\operatorname{Aut}X$. Cancelling common adjoint lattices in cohomology determinants gives the relative determinant compatibly with chains. Its square-root gerbe twists $\star_{\rm hc}$ \cite[1.1.2, 1.1.6, 3.1.1]{glci24}. The metaplectic datum is trivial \cite[6.3.4--5, 9.2.2, 9.5.1--2]{gl22} with ordinary $\operatorname{Rep}(\widehat J)$. Squaring untwists kernels, their central gerbe induced via $2\rho_{\rm rt}(-1)$ from roots of $\omega_{C_*}$ split by $\vartheta$. Factorization root degree $d_\lambda\bmod2$ \cite[5.2.1, 5.2.3]{gl22} gives $(-1)^{d_\lambda d_\mu}$ (Lemma~\ref{lem:fusion_symmetry_and_pinning}). In $B_n,C_n$ positive root sums pair with adjoint generators $e_1,\sum_i e_i/2$ by $2n-1,n(n+1)/2$ respectively, unchanged on central lifts. Coroot labels of $\widehat D$ are even. Frame $\vartheta$ by a root of the coordinate differential. Then \cite[1.5.1(b), 9.2.1, (9.5)]{gl22} gives constructible perverse equivalence with this symmetry. Factorization localizes roots, coordinates trivialize discs. Connected positive-loop stabilizers force constant simple orbit coefficients, so fiber cohomology is lisse. By Lemma~\ref{lem:split_satake_normalization}, precomposition with $\varphi\in\operatorname{Aut}\widehat J$ identifies $\star_{\rm hc}$ kernels with $\star$. One $\varphi$ suffices by connectedness, constant label permutation and inner correction (Lemma~\ref{lem:satake_descent_and_opposition}).

Locally constant overlap ratios in $Z(\widehat J)$ by reconstruction define $\mathcal L$ contributing $\xi(\mathcal L)$ on central character $\xi$. Products and intermediate extension suffice as fusion multiplies characters. Extend by exactness and colimits \cite[\S B.3.8]{gkrv22} on the same bounded proper correspondences for all Betti inputs. Postcompose by $\varphi$ and twist by $\mathcal L$ for $\psi$. Integrating arbitrary Betti leg complexes gives Ran linearity of identity by \cite[18.1.1--4]{agk20} and \cite[3.2.1, 3.2.3]{glci24}, hence spectral linearity by \cite[12.8.4(b), 12.8.6]{agk20}. Apply de Rham equivalence \cite[2.3.10, 3.3.3, 5.5]{glcv24} for connected reductive $J$ on our complex curve with coefficients (Definition~\ref{def:weil_parameters}). By \cite[3.4.1--5, 3.5.6(i),(ii)]{glci24}, $B\mapsto B\star_{\rm hc}i^L Q$ preserves compactness with right adjoint the Betti equivalence to $\operatorname{IndCoh}_{\rm Nilp}(X)$ followed by forgetting to $\operatorname{QCoh}(X)$. As $X$ is a derived commutator fiber modulo conjugation, hence quasi-smooth, forgetting has fully faithful left adjoint with zero singular support \cite[8.1.4, 8.2.7--8, arXiv v4]{ag15}. Thus $D$ preserves compactness and is fully faithful. By \cite[18.3.2, 18.3.4, 18.3.6]{agk20}, $I$ identifies $\mathcal N_B$ with $\mathcal N_{\rm all}\otimes_{\operatorname{QCoh}(X)}\operatorname{QCoh}(Y_B)$. Tensor support adjunction with identity by projection formula (duality on perfect generators, then colimits), giving $I(e\star I^R F)=E_Y\star F$. Since $P_B\simeq I^R i^L o$ \cite[4.3.2--5]{glci24}, projector comparison and linearity give $Ib(T\star\iota^R A)\simeq\bar T\star i^L obA$ as $\bar T\otimes E_Y$ has prescribed support restricting to $T$.

For compact $T$ put $F:=T\star\iota^R\mathcal P'$. Compactness of $IbF\simeq D(\bar T)$ descends by continuous full faithfulness and to ambient sheaves by continuous $\iota^R$. The vacuum calculation and \cite[(F.3)]{agk20} give bounded constructibility of $\mathcal P',F$ on affine charts. Thus $ob$ preserves maps by Lemma~\ref{lem:betti_realization_and_singular_support} and constructible descent \cite[proof of 18.3.2]{agk20} despite \cite[4.3.4]{glci24}. Adjunction gives maps $D(\mathcal O_X)\to D(\bar T)$, thus $R\Gamma(Y,T)$ by full faithfulness and support adjunction. Central translation respects nilpotent adjunction by uniqueness and $\star$ by Lemma~\ref{lem:split_spectral_action}, preserving compactness and giving $(\mathcal P,\Theta(T))$. For $T=j_*K$, compact by Lemma~\ref{lem:puncture_tangent}, $F_K$ is thus locally bounded constructible with $R\operatorname{Hom}(\mathcal P,F_K)\simeq R\Gamma(Y_Z,K)$. For locally bounded nilpotent constructible $F$, $\Psi(F)$ is the translated test (Definition~\ref{def:borel_support_test}) on $bF$ by smooth pullback of $\phi_\tau[-1]$ (\cite[4.14]{ms22}, Lemma~\ref{lem:cube_duality}). At $(2\rho^\vee)(\vartheta)$ for split $J$ this test shifted by $[d_-]$ commutes with duality \cite[3.3.4]{nt23}, so $\Psi(\mathbb D F)\simeq\Psi(F)^\vee[-2d_-]$. Since $\mathbb D(s^*i^!\mathbb D F)=a_*^*F[2d_+]$, Lemma~\ref{lem:cube_duality} gives $\mathscr W(a_*^*F)\simeq\Psi(F)[n-2d_++2d_-]$. Euler characteristics sum to $d_+-n$ on positive roots, $-d_-$ on the rest including torus (Lemma~\ref{lem:extension_classes}), so $d_- -d_++n=\dim\operatorname{Bun}_J$. Apply adjunction on complexes to $F_K$, respecting shifts.
\end{proof}

\begin{lemma}\label{lem:split_hecke_eigenfamily}
The $F_W:=F_{K_W}$ (Lemmas~\ref{lem:puncture_tangent} and~\ref{lem:split_spectral_action}) satisfy Definition~\ref{def:family_transport}.
\end{lemma}
\begin{proof}
The functor is linear, locally bounded constructible (Lemma~\ref{lem:cofiber_formula_for_split_eigenfamilies}). By Lemma~\ref{lem:split_spectral_action} and affine projection formula each transform replaces $j_*K_W$ by $j_*(j^*\mathcal V\otimes K_W)$ for universal evaluation $\mathcal V$. On punctured legs evaluation factors through $BZ'$ (Lemma~\ref{lem:puncture_tangent}), giving $V_\sim$ with $Z'$-action. Isotypes of $W\otimes V_\sim$ (Lemma~\ref{lem:frobenius_on_monodromy_centralizers}) commute with transport, giving lisse multiplicities and eigenmaps respecting unit, tensors and diagonals. By Lemma~\ref{lem:split_basepoint} inverse transport sends $\rho$ to $(\delta_u)_*u^*\rho$ with torsor comparison $b\in\widetilde\nu(\Phi)^{-1}Q_g$ of diagram part $\delta_u$. Thus $b\delta_u^{-1}$ identifies this with $\rho$ since $bm\delta_u^{-1}=(b\delta_u^{-1})\delta_u(m)$ for $m\in Q_g$. Since $Z'$ centralizes $Q_g$, $b$ induces $\alpha'$. Direct transport thus acts by $B(\alpha'^{-1})$ on the residual gerbe, inducing $u_Z$ over it and $u$ by derived base change as $P_*$ is stable (Lemma~\ref{lem:orbit_curves}). It preserves nilpotence and $\mathcal P$ by fixing $\kappa$ and permuting simple classes (Lemmas~\ref{lem:fundamental_weights_and_central_cocharacters} and~\ref{lem:equivariant_unipotent_torsor_twists}). Thus Lemma~\ref{lem:split_spectral_action} and affine base change give $u^*F_K\simeq F_{u_Z^*K}$ naturally, giving $\gamma_W$ since evaluation restricts to based transport.
\end{proof}

\subsection{Nilpotent fields, transverse tests and generic oper reductions}\label{subsec:nilpotent_fields_and_oper_reductions}

\begin{lemma}\label{lem:monodromy_for_varying_forms}
For $\Delta_g\ne1$ take pinned $G\subset J$ from $\widetilde C_*$. Apply pinned opposition $\theta_J$ of $\widehat J$ ($-w_{\rm long}$ on weights, identity on $\Delta$) to the system of Lemma~\ref{lem:balanced_torsor_gluing} for $\rho_J$ projecting to $\rho_G$ in $\mathcal D$. For type $\lambda$ take source lattice $t^\lambda$ times target. Impose on $G$-eigenobjects at $\rho_G$ nilpotent singular support and $\mathcal D^I$-eigenisomorphisms at $V_{\rho_G}$ (Definition~\ref{def:hecke_family}). Use perverse simplicity with these. The diagram cover of $C_*$ is connected, $(G_{\rm split},\Delta)$ has type $(E_6,C_2)$, $(D_4,C_3)$ or $(D_4,S_3)$, and $\rho_G$ has reductive closure and finite centralizer in $\widehat D$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:trace_enlargement}, Lemma~\ref{lem:balanced_torsor_gluing} and Lemma~\ref{lem:geometric_quotients}, $Q$ maps onto $\Delta$ and, before opposition, onto $\operatorname{im}\nu$. Opposition commutes with diagrams and preserves Definition~\ref{def:simple_parameter}.
\end{proof}

\begin{lemma}\label{lem:isotropic_nilpotent_strata}
Put $C:=C_*$ over $k_1\simeq\mathbb C$, $\omega:=\omega_C$, $g:=g(C)$, $R\in\{G,J,G_{\rm ad}\}$ (Lemma~\ref{lem:monodromy_for_varying_forms}). Nilpotent fields in $H^0(C,\mathfrak r_P\otimes\omega)$, $\mathfrak r_P:=\operatorname{ad}P$, have zero central part and pointwise nilpotent adjoint. For smooth $Y\to\operatorname{Bun}_R$ pull these back via a nondegenerate $R$- and diagram-invariant form to define $\mathcal N_Y$. Nilpotence means $\operatorname{SS}\subset\mathcal N_Y$ on all charts. Take real parts of covectors. Smooth strata of $\mathcal N_Y$ annihilate the tautological form and are isotropic.
\end{lemma}
\begin{proof}
Pass to adjoint bundles on the connected diagram cover (Lemma~\ref{lem:monodromy_for_varying_forms}). With the same invariant form the tautological pairing scales by the degree, by trace and zero central field. Upstairs the group is semisimple and the genus exceeds one (Lemma~\ref{lem:horizontal_curve_smoothing}). The cone is Lagrangian by \cite[Main Theorem]{gin01}. Its smooth strata and their dilates are isotropic. Contract with the Euler field, descend and differentiate.
\end{proof}

\begin{lemma}\label{lem:regular_nilpotent_lagrangian}
For $G,J$ take Betti microstalk $\mu$ on a smooth chart at $(\rho^\vee(\omega_{C_*}),f_-)$, $f_-$ the sum of pinned negative simple vectors. For \'etale objects first apply $b$ (Lemma~\ref{lem:betti_realization_and_singular_support}). Ignore chart shifts in total dimension. For the complex simple adjoint group (Lemma~\ref{lem:isotropic_nilpotent_strata}) take the pinned principal triple $(e,2\rho^\vee,f_-)$ (\cite[\S6.2, (6.1) and (6.4)]{dal17}). Let $\mathcal U_j$ descend $U_j:=(\ker\operatorname{ad} f_-)_{-j}$ for $\rho^\vee$, $j>0$, by diagrams. At every field regular nilpotent everywhere on $C$, the locus $\mathcal N_Y$ is smooth Lagrangian. For $G_{\rm ad}$ the stack of these pairs is an affine space.
\end{lemma}
\begin{proof}
On adjoint charts (smooth passage since central $H^2$ for infinitesimal lifts vanishes on curves) the regular nilpotents form a smooth orbit (\cite[2.3.1, 3.3.3]{ric17}). Uniqueness fixes $e$ under diagrams. By \cite[(5.2.2), (5.2.4)(b,c), (5.2.5)(a)]{mt09}, $f_-$ has unique negative Borel and abelian unipotent centralizer of positive weights for $-2\rho^\vee$, hence $\bigoplus_{j>0}U_j$ by exponentiation. Trivializing $\omega$, smooth orbit maps identify pairs locally, giving $\bigoplus_j\omega^{-j}\otimes\mathcal U_j$-torsors. Negativity upstairs ($g\ge2$, Lemma~\ref{lem:horizontal_curve_smoothing}) kills sections, so $H^1$ parametrizes by base change. By Riemann--Roch its dimension $(g-1)\sum_j(2j+1)\dim U_j$ equals bundle stack dimension by principal strings. Properness gives openness, hence dimension $\dim Y$ on charts. Use Lemma~\ref{lem:isotropic_nilpotent_strata}.
\end{proof}

\begin{lemma}\label{lem:transverse_microstalks}
For locally bounded algebraically constructible Betti $K$ on smooth $Y$, smooth real $h$ vanishing at $y$, put $M_h(K):=(R\Gamma_{\{h\ge0\}}K)_y$. Require $p=dh(y)$ smooth on a complex conic Lagrangian $\Lambda$ locally containing $\operatorname{SS}(K)$, transverse to the graph. Use total dimension. For $K$ on $Z$ locally embedded by $i$ in smooth $W$ restrict $\operatorname{SS}(i_*K)_{i(z)}$ to Zariski tangents $T_zZ$ for $S_Z(K)_z$. At $p\ne0$, $\dim M_h(K)$ is finite, intrinsic and positive exactly on $\operatorname{SS}(K)$. For nilpotent $K$, $\dim\mu$ is locally constant along regular nilpotents. At regular nilpotent pairs transverse $\phi_f[-1]$ is exact on nilpotent perverses.
\end{lemma}
\begin{proof}
Transverse tests compute the locally constant microstalk up to shift, vanishing precisely off singular support (\cite[\S4.4, (4.9), Prop.~4.10 and proof, arXiv]{gps24}, \cite[7.5.3]{ks90}). Take $h:=\operatorname{Re}f$ for a quadratic $f$ in algebraic coordinates with prescribed differential and general Hessian, transverse to $T_p\Lambda$. Then $M_h$ is a finite stalk of $\phi_f[-1]$ (\cite[4.14]{ms22}). For regular nilpotents use Lemma~\ref{lem:regular_nilpotent_lagrangian}. Smooth pullback adds balls with zero covectors. Adding a nondegenerate quadratic there shifts the Morse group (\cite[5.4.5, 7.5.10]{ks90}). Use common atlases and local path lifts. By \cite[(8.6.12)]{ks90}, support requires $df\in\operatorname{SS}(K)$, isolated by Lemma~\ref{lem:regular_nilpotent_lagrangian} and transversality. Apply \cite[4.22, 4.26]{ms22} on charts for exactness in degree zero, \cite[3.1]{mas16} for duality.
\end{proof}

\begin{lemma}\label{lem:singular_support_of_products_and_pushforwards}
On smooth $Y$ times a ball, restriction to any slice inverts pullback for complexes whose singular support has zero ball covectors (\cite[2.7.8, 5.4.5]{ks90}). $S_Z$ is intrinsic, respects smooth pullback, satisfies $S_{Z\times Z'}(K\boxtimes K')\subset S_Z(K)\times S_{Z'}(K')$ and kills orbit tangents for equivariant complexes under algebraic group actions. For projective $q:Z\to Y$, $Y$ smooth, every $c\in\operatorname{SS}(Rq_*K)$ lifts to $c\,dq_z\in S_Z(K)_z$.
\end{lemma}
\begin{proof}
Compare embeddings (Lemma~\ref{lem:transverse_microstalks}) via their product, extending either map locally to the other ambient space. Graph pushforward gives all covector extensions by \cite[5.4.4]{ks90}, preserving restriction to $T_zZ$. Use balls for smooth maps, product embeddings for products and apply closed base change and \cite[5.4.5, 5.4.1]{ks90}. Under equivariance action pullback equals projection pullback, killing group tangents. Test imaginary multiples too. Locally embed $Z$ in $Y\times\mathbb P^r$. By \cite[5.4.4]{ks90} for projection, $(c,0)$ lies in singular support of extension by zero somewhere over $y$. Restrict to tangents by Lemma~\ref{lem:transverse_microstalks}.
\end{proof}

\begin{lemma}\label{lem:covectors_under_hecke_modifications}
For $R$ in Lemma~\ref{lem:isotropic_nilpotent_strata} put $(p,q)(\beta:P_1|_{C-x}\simeq P_2|_{C-x}):=(P_1,(P_2,x))$, omitting fixed $x$. In splitting coordinate $z$ constant position fixes the matrix in $t:=z-z(x)$ in suitable disc frames. Extend by $\operatorname{id}_\Xi$ for smooth $\Xi$. For locally bounded Betti $K$ on $\operatorname{Bun}_R\times\Xi$ and bounded-support spherical $B$, set $A:=p^*K\otimes B_{\rm rel}$ by descent. Ignore shifts in $\operatorname{SS}$. At distinct fixed legs the two bundle covectors agree on constant position iff the fields match off the legs. Moving $t^\lambda$ adds $\pm\langle\lambda,\phi_2(x)\rangle$ for target field $\phi_2$. Each $(c,\xi)\in\operatorname{SS}(Rq_*A)$ lifts to a modification with $(\phi_1,\xi)\in\operatorname{SS}(K)$, $c\,dq=\phi_1\,dp$ at constant position and target field $\beta(\phi_1)$ off $x$.
\end{lemma}
\begin{proof}
Frames absorb fixed-position variations. Both tangents come from $H^1(\mathfrak r_{P_1}\cap\mathfrak r_{P_2})$. Use duality and density (Lemma~\ref{lem:canonical_residues}). Moving $t^\lambda$ pairs $\pm\lambda/t$ with $\phi_2$ \cite[(B.33), \S B.6.11]{gkrv22}. By \cite[1.4.3]{zhu17} gluing gives target and leg times projective Schubert unions. Bounded cocharacters conjugate deep congruences into integral loops, so smooth finite jet frames suffice \'etale locally. Reverse for source and $-w_{\rm long}\lambda$. Proper base change and Lemma~\ref{lem:singular_support_of_products_and_pushforwards} on smooth target charts lift $(c,\xi)$ to $(c\,dq,\xi)\in S(A)$. Pass to source charts by smooth refinement (Lemma~\ref{lem:singular_support_of_products_and_pushforwards}) and surjective differentials. Up to shift $A$ is exterior product of $K$, moving-leg constants if present and reversed kernel. Thus the lift splits into $(\phi_1,\xi)\in\operatorname{SS}(K)$, zero and a kernel covector killing frame changes at fixed position and $\Xi$. Use the field pairing above.
\end{proof}

\begin{lemma}\label{lem:isolated_covector}
In Lemma~\ref{lem:covectors_under_hecke_modifications} on open Schubert orbits with intersection kernels, a nonzero target covector having an isolated lift belongs to the image singular support. Nilpotent $\phi_1$ forces nilpotent $\phi_2$ and zero leg covector. This Hecke bound persists at collisions and fixed legs.
\end{lemma}
\begin{proof}
On open orbits $A$ is shifted smooth pullback, so the lift condition gives $dq^*c$ with the parameter covector in its singular support by \cite[5.4.5]{ks90} and \cite[\S20.1.1]{agk20}. For Betti ind-objects take the union over constructible perverse subobjects in perverse cohomology. Isolation persists for each. Apply \cite[Theorem~20.1.3 and Remark~20.1.5]{agk20} on projective Schubert charts, where isotropicity gives the dimension bound. Nilpotence is closed. At $t^\lambda$ the pairing of Lemma~\ref{lem:covectors_under_hecke_modifications} vanishes by \cite[Lemma~5.2.5, (5.10)]{ny19} on the split adjoint disc since central parts vanish and fields are regular. Iterate with prior legs in $\Xi$, retaining covectors at collisions. Use sums and summands of products \cite[5.4.2]{zhu17} and descend. On balls pull back functorially from any configuration (Lemma~\ref{lem:singular_support_of_products_and_pushforwards}).
\end{proof}

\begin{lemma}\label{lem:satake_realization_and_fusion}
Realization identifies the pinned Satake functors and commutes with fixed and moving Hecke functors, permutations, fusion and diagram descent.
\end{lemma}
\begin{proof}
Compare perverse images, convolution by proper base change and parity-corrected cohomology (Lemma~\ref{lem:betti_realization_and_singular_support}, \cite[5.2.9, 5.3.2, arXiv]{zhu17}, \cite[7.3]{mv07}). Fixing highest weights and grading fixes the torus pointwise in \cite[2.9]{dm82}. The generator $(\exp(2\pi\sqrt{-1}/\ell^m))_m$ matches adjoint determinant Chern classes. On the reduced neutral Grassmannian simply connected simple factors split with nonzero ample degrees \cite[1.3.11(4), 2.4.2--3, arXiv]{zhu17}, matching normalized simple vectors (Lemma~\ref{lem:fusion_symmetry_and_pinning}). Faithfulness gives uniqueness and diagram compatibility. Compare fusion, permutations and frames by products, middle extension and diagonals (Lemmas~\ref{lem:split_satake_normalization} and~\ref{lem:satake_descent_and_opposition}), bounded transforms at fixed or moving legs by pullback, tensor and proper base change.
\end{proof}

\begin{lemma}\label{lem:irreducible_betti_monodromy}
Over $k_1\simeq\mathbb C$ put $C:=C_*$, $\mathcal B:=\operatorname{Bun}_G(C)$, $\widehat G:=\widehat D$, $\mathfrak h:=\operatorname{Lie}\widehat G$. Take Betti $\rho$ in $\mathcal D$ (Lemma~\ref{lem:monodromy_for_varying_forms}) with given cover, reductive monodromy closure and finite $\widehat G$-centralizer $Z_\rho$. Here $g\ge2$ and $\rho_G$ has these properties. For Betti monodromy with the given diagram cover, reductive closure and finite centralizer are equivalent to relative irreducibility, i.e., no invariant proper parabolic of $\widehat G$. Then generator tuples have closed $\widehat G$-orbits and $\mathfrak h_\rho$ has no trivial constituent.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:horizontal_curve_smoothing} and~\ref{lem:monodromy_for_varying_forms}. Connected finite \'etale covers of $C$ remain connected analytically by \cite[Expos\'e~XII, Th\'eor\`eme~5.1]{gro03}. Thus the topological fundamental group has dense image in the \'etale fundamental group before applying $\iota$ (Lemma~\ref{lem:betti_realization_and_singular_support}). In $\mathcal D$, parabolic normalizers are R-parabolic and every proper R-parabolic normalizes its proper parabolic identity component by adjointness. Thus relative irreducibility is stability of the tuple of images of generators of $\pi_1(C)$, i.e., closed orbit and finite centralizer (\cite[Propositions~2.13, 6.1 and \S6.2]{bmr05}). The $\widehat G$-orbits in a $\mathcal D$-orbit are its components. Closedness is equivalent to reductive closure in characteristic zero (\cite[Theorem~3.6]{ric88}, \cite[11.9]{vl18}, \cite[\S2.5, Proposition~2.16 and \S6.2]{bmr05}). Thus $\mathfrak h_\rho$ is semisimple with invariants $\operatorname{Lie}Z_\rho=0$.
\end{proof}

\begin{definition}\label{def:generic_oper_flags}
For the twisted flat $\widehat G$-bundle $D$ of $\rho$ in Lemma~\ref{lem:irreducible_betti_monodromy}, generic oper flags are Borel reductions off finite sets with only negative simple connection terms modulo the Borel, all units. Identify generically equal flags. Frame $x$ by lifting to $\widetilde C_*$. For finite framed marks $X$ with dominant $G$-weights $\lambda_x$ use simple modules $V_\lambda$ of highest weight $\lambda$ and oper ring $A_{X,\lambda}$ off $X$ imposing form $\partial_t+\sum_i t^{\langle\alpha_i,\lambda_x\rangle}f_i+b(t)$ in a Borel frame at $x$, $t$ a parameter, $f_i$ dual negative simple vectors, $b$ regular in the dual Borel algebra.
\end{definition}

\begin{lemma}\label{lem:oper_gauge}
Grade $\mathfrak h$ by the sum $r$ of fundamental coweights (\cite[\S6.2]{dal17}). Take the principal triple $(e,2H,f)$, $H:=dr(1)$, $f:=\sum_i f_i$, $S_j:=(\ker\operatorname{ad}e)_j$ descending to $C_j$. Use gauge $\partial_t+f+\sum_{j>0}u_j$, $u_j\in S_j$. The gauge exists uniquely on framed discs, punctured discs and affine charts. For $t=t(z)$ it sends $u_j$ to $(t')^{j+1}u_j+\delta_{j1}(v^2-v')e$, $v:=t''/(2t')$.
\end{lemma}
\begin{proof}
Apply \cite[Lemma~2.1, (2.5)--(2.6), arXiv]{f04} over any coefficient algebra. Simple roots fix the torus gauge. Unipotent torsors split on affines by vector quotients. Each step inverts $(q,s)\mapsto[q,f]+s:\mathfrak h_{j+1}\oplus S_j\simeq\mathfrak h_j$ by the principal triple ($S_0=0$).
\end{proof}

\begin{lemma}\label{lem:oper_extension_at_marks}
For dominant $G$-weight $\lambda$ put $H_\lambda:=d\lambda(1)+H$, $d_\beta:=\beta(H_\lambda)$ for $\beta>0$, $w_j:=t^{j+1}u_j$. Take slice residues $w_j^\lambda$ with $f-H+\sum_jw_j^\lambda\sim-H_\lambda$. For regular $w_j$ with these constants let $\Psi_\beta$ denote the positive-root components of the nilpotent pole in the $\lambda$-oper frame. Type $\lambda$ means precisely $w_j$ regular with $w_j(0)=w_j^\lambda$, $\Psi_\beta=0$. The residue in gauge $t^r$ has class $-H_\lambda$ determining $\lambda$. Each $\Psi_\beta$ has weight $d_\beta$ for weight $m$ on $[t^m]w_j$. The connection and flag extend uniquely over apparent marks, compatibly with base change. Weight zero means a nonsingular oper.
\end{lemma}
\begin{proof}
The slice fixes constants and antidominance recovers $\lambda$. Use \cite[Lemma~2.4]{f04} on complex points and \cite[2.9.1 and next definition]{fg06} for the subscheme of Definition~\ref{def:generic_oper_flags}. Rotation gives weight $\beta(H_\lambda)$ by \cite[\S2.3, arXiv]{ffr10}. The polar criterion gives a regular flagged disc model. Glue by \cite[th\'eor\`eme de descente]{bl95} and \cite[1.4.3]{zhu17}. In formal horizontal frames by recursion, punctured isomorphisms are constant and extend with group equations. Separated flags agree by schematic density since $t$ is regular. This gives universal uniqueness. Weight zero gives unit simple terms.
\end{proof}

\begin{lemma}\label{lem:oper_algebra_freeness}
Give $\mathsf H:=\bigoplus_{j>0}H^0(C,\omega_C^{j+1}\otimes C_j)$ linear coordinates $h_i$ of weight $j+1$ by summand, $R:=\mathbb C[h_i]$. At marked $(x,t_x)$ fix $[t_x^{-j-1}]u_j=w_j^{\lambda_x}$ and weight $u_{x,j,l}:=[t_x^{-l-1}]u_j$ by $j-l$ for $0\le l<j$. In $S_j$-bases set $Q_x:=\mathbb C[u_{x,j,l}]/(\Psi_\beta^0)_\beta$ by Lemma~\ref{lem:oper_extension_at_marks} with regular parts zero. Fixing leading terms gives affine coordinates $h_i,u_{x,j,l}$. Each Taylor coefficient of $u_j$ is affine with weight $j+1$ part the same jet of $\mathsf H$. $A:=A_{X,\lambda}$ is a filtered free complete intersection over $R$ of rank $\prod_x\dim V_{\lambda_x}$. The zero fiber $\bigotimes_x Q_x$ of $\operatorname{gr}A$ has a one-dimensional socle.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:oper_gauge} differences lie in $\omega_C^{j+1}\otimes C_j$ with $H^1=0$ by trace and duality upstairs ($g\ge2$). Glue a regular origin, adding linear lifts of principal parts and a section of $\mathsf H$ over any algebra. Weight-$\le j$ lifts give jets. Changes preserving pole bounds preserve filtration. By Lemma~\ref{lem:oper_extension_at_marks}, $\Psi_{x,\beta}=0$ gives $A_{X,\lambda}$ with universal regular connection on $C$. By these coordinates and Lemma~\ref{lem:oper_extension_at_marks} the jet $[t_x^m]w_j$ has weight $m$ for $1\le m\le j$, then weight at most $j+1$ with top part linear in $h_i$. Thus the weight-$d_\beta$ equations reduce modulo $(h_i)$ to $\Psi_\beta^0$ by Lemma~\ref{lem:oper_extension_at_marks}. Thus $Q_x$ is the one-point no-monodromy algebra at zero, a graded complete intersection with socle a line and Hilbert series the principal character of $V_{\lambda_x}$ (\cite[\S2.3, Theorem~1, Corollary~2 and proof, arXiv]{ffr10}). Tensoring gives the claimed socle and length.

By principal strings $\sum_j j\dim S_j=|\Phi^+|$, matching pole variables to equations. Thus the initial equations and $h_i$ are homogeneous parameters, regular in either order by Cohen--Macaulayness. As multiplication adds degrees, grading commutes with successive quotients, even appending $(h_i-b_i)^{m_i}$ for constants $b_i$, $m_i>0$, since initial powers remain parameters. Lift a homogeneous fiber basis over $\operatorname{gr}R$ by degree induction and the Hilbert series for $(h_i)$, then lift by highest terms.
\end{proof}

\begin{lemma}\label{lem:oper_from_borel_reduction}
On $D$ of Definition~\ref{def:generic_oper_flags}, a generic Borel reduction with only simple negative connection terms modulo the Borel is generically oper and gives $\chi:A_{X,\lambda}\to\mathbb C$ with $\rho_\chi\simeq\rho$.
\end{lemma}
\begin{proof}
The nonzero simple terms upstairs form a diagram-stable set. If proper, its standard parabolic is horizontal, contrary to Lemma~\ref{lem:irreducible_betti_monodromy}. Extend by properness. Nonsimple negative terms still vanish by density. Simple roots form a basis, so orders give dominant coweights and torus gauges remove units. Mark the zeros and apply Definition~\ref{def:generic_oper_flags} and Lemma~\ref{lem:oper_extension_at_marks}.
\end{proof}

\begin{lemma}\label{lem:square_root_of_the_determinant_line}
For the universal bundle $\mathcal E$ on $\mathcal B\times C$, $\det R\Gamma(C,\operatorname{ad}\mathcal E)$ has a square root on $\mathcal B$.
\end{lemma}
\begin{proof}
Twist by a theta characteristic (Jacobian divisibility) for the $\omega_C$-valued symmetric Killing pairing of \cite[Prop.~7.9]{ls97}. Untwist along a representing divisor. Each point sequence contributes a constant line since the connected adjoint action has determinant one.
\end{proof}

\subsection{The critical center, spherical convolution and de Rham realization}\label{subsec:critical_center_and_localization}

\begin{lemma}\label{lem:hitchin_flatness_along_nilpotents}
On charts $Y\to\mathcal B$ set $T_Y^\flat:=Y\times_{\mathcal B}T^*\mathcal B$. Identify framed $\mathfrak g:=\operatorname{Lie}G$ and $\mathfrak h$ by pinning and the common simply laced Cartan matrix. Use the Killing form $(\cdot,\cdot)$, $-c$ times the pinned form on the dual Cartan, $a_x:=u_{x,1,0}$ in basis $e$ of $S_1$ and the $\operatorname{gr}R$-action on $\mathcal O_{T_Y^\flat}$ via the invariant quotient $\operatorname{Hit}(c\phi)\in\mathsf H$ (Lemma~\ref{lem:oper_gauge}). Vertical symbols cut out $T_Y^\flat$ regularly in $T^*Y$, Hitchin coordinates cut out $\mathcal N_Y$ regularly there, and $T_Y^\flat\to\mathsf H$ is flat along $\mathcal N_Y$.
\end{lemma}
\begin{proof}
The slice gives degree-$(j+1)$ invariants $S_j$ with nilpotent zero fiber (\cite[3.3.3]{ric17}). By Lemma~\ref{lem:oper_algebra_freeness}, Riemann--Roch and principal strings, $\dim\mathsf H=(g-1)\sum_j(2j+1)\dim S_j=(g-1)\dim G=\dim\mathcal B$. Dualizing $[T_{Y/\mathcal B}\to T_Y]$ gives $\dim Y-\dim\mathcal B$ vertical equations. With Hitchin equations, $\dim Y$ equations cut dimension $\le\dim Y$ by Lemma~\ref{lem:isotropic_nilpotent_strata}, hence regularly by smoothness. Conicity brings each component of $T_Y^\flat$ to the zero section, giving vertical regularity everywhere. Hitchin Koszul kills first Tor at zero, giving flatness by the local criterion.
\end{proof}

\begin{lemma}\label{lem:de_rham_exactness}
On a smooth complex chart, perverse de Rham realization of holonomic modules is exact and faithful, and its singular support is their characteristic variety.
\end{lemma}
\begin{proof}
By \cite[4.2.1, 2.6.12, 4.4.5, 4.6.6]{htt08} and \cite[3.44]{ms22} shifted de Rham computes solutions of the holonomic dual with unchanged characteristic variety. Empty support detects zero by \cite[2.3.2]{htt08}. Shift smooth pullbacks by relative dimension.
\end{proof}

\begin{lemma}\label{lem:vertical_spencer_resolution}
For Noetherian $\mathbb C$-algebra $\Lambda$ set $\mathcal B_\Lambda:=\mathcal B\times\operatorname{Spec}\Lambda$. On charts $Y$ use relative differential operators $D_Y$ filtered by order, $D(Y):=\Gamma(Y,D_Y)$. For bundles $W$ on $\mathcal B_\Lambda$ define $\operatorname{Ind}(W)$ by imposing $v\otimes w=1\otimes\nabla_vw$ on the left in $D_Y\otimes W_Y$ for vertical $v$ and descent connection $\nabla$. The vertical Spencer complex strictly resolves $\operatorname{Ind}(W)_Y$, with associated graded $\mathcal O_{T_Y^\flat}\otimes W_Y$. Formation of the filtered module commutes with base change.
\end{lemma}
\begin{proof}
Vertical horizontality gives forgetful adjunction and chart compatibility by transitivity. In degree $-i$ use $D_Y\otimes\bigwedge^i T_{Y/\mathcal B}\otimes W_Y$ with alternating $Dv\otimes w-D\otimes\nabla_v w$ and brackets $(-1)^{j+k}[v_j,v_k]$ first for $j<k$. Flatness gives square zero. Grading by order plus $i$ gives Koszul by Lemma~\ref{lem:hitchin_flatness_along_nilpotents} with coefficients $W_Y$. Lift boundaries by decreasing order for strict exactness and goodness. Graded $\Lambda$-flatness passes to steps and quotients by extensions and filtered unions, giving base change.
\end{proof}

\begin{lemma}\label{lem:divisor_frames_and_principal_parts}
Group $x_i\in C(\Lambda)$ in $D:=\sum_i[x_i]$ disjointly with \'etale $t$ identifying each subdivisor with $q:=\prod_i(t-t(x_i))=0$ groupwise. Take diagram lifts on completions, $O_D$ the completed curve ring, $K_D:=O_D[1/q]$ groupwise. Let $p:\mathcal B^D\to\mathcal B_\Lambda$ be the $G(O_D)$-torsor of formal frames $\iota$, $E^h$ the modification by $\iota h$, $h\in G(K_D)$, $\partial_a$ the field from $h=1+\epsilon a$. Fix $\mathcal L$ of Lemma~\ref{lem:square_root_of_the_determinant_line}. The data exist \'etale locally on the base. In each group $t^i/q^k$, $0\le i<\deg q$, $k\ge1$, form a basis of principal parts.
\end{lemma}
\begin{proof}
Group sections coinciding on a geometric fiber. \'Etale coordinates identify divisors there, thus nearby by finite flatness and Nakayama. Finite \'etaleness lifts over strict henselization, thus \'etale locally, then uniquely over completion. Divide repeatedly by monic $q$ modulo $q^k$.
\end{proof}

\begin{lemma}\label{lem:critical_current_lifts}
Set $\mathfrak o:=\mathfrak g\otimes O_D$, $\widehat{\mathfrak g}_D$ the central extension of $\mathfrak g\otimes K_D$ by $\mathbf1$ with cocycle $\tfrac12\operatorname{Res}(a,db)$. Sum residues over groups, zero on regular forms and $[t^{-1}]P(t)/q^k$ at infinity on $P(t)dt/q^k$. Split off proper fractions. Index regular and proper blocks of $\operatorname{ad}a$ by $+,-$ respectively. Critical currents act on $p^*\mathcal L$ by lifts $L_a$ of $\partial_a$ with $\mathbf1=1$. Regular loops act naturally and $hL_bh^{-1}=L_{\operatorname{Ad}(h)b}-\tfrac12\operatorname{Res}(b,h^{-1}dh)$.
\end{lemma}
\begin{proof}
Gluing (Lemma~\ref{lem:divisor_frames_and_principal_parts}, \cite[th\'eor\`eme de descente]{bl95} and \cite[1.4.3]{zhu17}) gives infinitesimal transition $\operatorname{Ad}(\iota)a$, pairing by $\operatorname{Res}(\phi,\operatorname{Ad}(\iota)a)$. Infinitesimally near identity projection $\operatorname{Ad}(h)\mathfrak o\to\mathfrak o$ is invertible by nilpotence, fixing $q^r\mathfrak o$ for $r\gg0$. Cancel this lattice in cohomology to obtain $\mathcal L(E^h)^2\otimes\mathcal L(E)^{-2}$ as source to target determinant ratio modulo it. The inverse determinant has unique square root $r_\iota(h):\mathcal L(E)\to\mathcal L(E^h)$ lifting identity, independent of larger $r$ by identity blocks. Differentiate $r_\iota(h)^{-1}\tau(\iota h)$ at $h=1+\epsilon a$ for $L_a\tau$. With $h'=1+\eta b$ adjoint projections give $h_{++}h'_{++}=(hh')_{++}-\epsilon\eta a_{+-}b_{-+}$. Antisymmetrize.
We have
\[
 [L_a,L_b]-L_{[a,b]}=-\tfrac12\tr[a_{+-}b_{-+}-b_{+-}a_{-+}]=\tfrac12\operatorname{Res}(a,\d b).
\]
The first step differentiates the inverse square root. The last step follows from \cite[Theorems~1--3]{tat68} on scalar factors, tracing adjoint matrices by the Killing form. At fixed pole bounds only finite jets enter, so monic division makes both sides polynomial in roots and numerator coefficients (Lemma~\ref{lem:divisor_frames_and_principal_parts}). Test rational inputs at distinct roots, where the negative scalar block difference is the commutator of multiplications projected along principal parts onto functions regular at those points. Its trace sums the residues of $a\,\d b$ there. Regular loops preserve the lattice so conjugation changes lifts by scalars $\theta$ by determinant comparison. Brackets give $\theta([a,b])=\tfrac12\operatorname{Res}(a,[h^{-1}dh,b])$. Apply invariance and current perfectness. Intrinsic residues by duality similarly give independence of projection, hence compatibility with coordinates, pinning, base change and disjoint sums.
\end{proof}

\begin{lemma}\label{lem:current_module_localization}
For $V$ finite free over $\Lambda$ with algebraic $G(O_D)$-action and associated $V(E)$ set $\mathbb M_D(V):=(U(\widehat{\mathfrak g}_D)/(\mathbf1-1))\otimes_{U(\mathfrak o)}V$, $P_D(V):=\operatorname{Ind}(\mathcal L^{-1}\otimes V(E))$ (Lemmas~\ref{lem:square_root_of_the_determinant_line} and~\ref{lem:vertical_spencer_resolution}). Current maps respect currents and regular loops with conjugation (Lemma~\ref{lem:critical_current_lifts}). Set $A:=A_{X,\lambda}$, $P:=P_{X,\lambda}:=\operatorname{Ind}(\mathcal L^{-1}\otimes\bigotimes_X V_{\lambda_x}(\mathcal E_x))$. Localization to $P_D$ is functorial under current maps and base change. A word of length $k$ on $V$ has order at most $k$ and symbol the product of residue pairings times its input.
\end{lemma}
\begin{proof}
Use ordered Poincar\'e--Birkhoff--Witt monomials in principal parts on $V$ (Lemma~\ref{lem:divisor_frames_and_principal_parts}), compatibly with base change. Conjugation respects relations, giving algebraic loop action differentiating to regular currents since moving regular factors right uses finite jets per word. On $p^*(\mathcal L\otimes M)$ for left differential modules act by $L_a\otimes1+1\otimes\partial_a$ via the connection, with brackets and conjugation by Lemma~\ref{lem:critical_current_lifts}. For $M=P_D(V)$ tautological sections satisfy $\operatorname{loc}(hv)(\iota)=\operatorname{loc}(v)(\iota h)$ for regular loops. Differentiate and induce a current map on $\mathbb M_D(V)$, loop-equivariant by conjugation. By Lemmas~\ref{lem:critical_current_lifts} and~\ref{lem:vertical_spencer_resolution}, $a_1\cdots a_kv$ has symbol $v\prod_i\operatorname{Res}(\phi,\operatorname{Ad}(\iota)a_i)$. For current maps $s$ to $\mathbb M_D(V')$ descend $v\mapsto\operatorname{loc}(sv)$ and extend by Lemma~\ref{lem:vertical_spencer_resolution}. Differential linearity intertwines words. The same lemmas give base change.
\end{proof}

\begin{lemma}\label{lem:vacuum_insertions}
At a framed $x$ with parameter $t$ put $\mathbb V_\lambda:=\mathbb M_{[x]}(V_\lambda)$ by evaluation, $\mathbb V:=\mathbb V_0$ with vacuum $v_0$, $\mathfrak z:=\operatorname{End}_{\widehat{\mathfrak g}}(\mathbb V)$ embedded by evaluation on $v_0$. Give $V_\lambda,a_n:=at^n$ degrees $0,-n$. For $A\in\mathbb V$ use field $A(z):=\sum_n A_{[n]}z^{-n-1}$ on $\mathbb V_\lambda$, $v_0(z)=1$, $a(z):=\sum_na_n z^{-n-1}$ for $a_{-1}v_0$. Adjoin $a_{-k}$ by normal ordering with $\partial_z^{k-1}a(z)/(k-1)!$, $k>0$. Use $\partial v_0=0$, $[\partial,a_n]=-na_{n-1}$. Insertions commute on disjoint discs. A disjoint framed vacuum at $y$ with coordinate gives a natural $\mathfrak z$-action $s\mapsto s_y$ on $P_D(V)$ compatible with base change. Disjoint insertions respect the local tensor decomposition of $P_D$ at collisions.
\end{lemma}
\begin{proof}
Disjoint currents commute with central lines identified, so ordered monomials tensor the inductions. Trivial factors preserve localization by additivity (Lemma~\ref{lem:critical_current_lifts}). Vacuum endomorphisms commute with connected regular loops by finite jet algebraicity in characteristic zero. High modes kill vector and image, also after base change. Localize the vacuum factor by Lemma~\ref{lem:current_module_localization}. In diagram-aligned frames regular loops act by evaluation on $W_x:=\bigotimes_{i:x_i=x}V_{\lambda_i}$. Apply Lemma~\ref{lem:vertical_spencer_resolution} and vacuum insertion to $W_x=\bigoplus_\nu V_\nu\otimes\operatorname{Hom}_G(V_\nu,W_x)$ by semisimplicity.
\end{proof}

\begin{lemma}\label{lem:critical_center_and_opers}
Take $\operatorname{Op}^\lambda$ in Definition~\ref{def:generic_oper_flags}, punctured disc opers $\operatorname{Op}^\times$ and center $Z^\times$ of the critical enveloping algebra at $\mathbf1=1$ completed for left ideals generated by $t^N\mathfrak g[[t]]$, $N\to\infty$. For each scalar coordinate of $S_j$ in Lemma~\ref{lem:oper_gauge} let $p_j$ be $(-1)^{j+1}$ times its invariant polynomial on $\mathfrak g^*$ via the dual slice and $\mathfrak g^*//G=\mathfrak h//\widehat G$. Filter the vacuum by word length. $Z^\times\simeq\mathcal O(\operatorname{Op}^\times)$ acts on $\mathbb V_\lambda$ by restriction to $\mathcal O(\operatorname{Op}^\lambda)\simeq\operatorname{End}_{\widehat{\mathfrak g}}\mathbb V_\lambda$, giving $\mathfrak z\simeq\mathcal O(\operatorname{Op}^0)$ at zero (\cite[5.1.1(2), arXiv]{fg06}, \cite[Theorem~1]{fg10}). $s_j:=[t^0]u_j$ has degree $j+1$, symbol $p_j$, modes $(s_j)_{[n]}=[t^{-n-1}]u_j$ and $\partial^m s_j/m!=[t^m]u_j$ for $m\ge0$ (\cite[5.1(2), 5.3--5.5, (5.7), arXiv]{fft10}). The disc map equals the geometric oper map from orbit lines in critical spherical cohomology, equivariantly for coordinates and pinned automorphisms.
\end{lemma}
\begin{proof}
The Miura square for \cite[Theorem~11.3]{fre05} in \cite[10.8.2, arXiv]{fg06} includes $-w_0$ on Cartan connections, exactly as in \cite[(1.9)]{fg08}. Thus \cite[Theorem~1.4]{fg08} identifies the two maps. In \cite[\S1.5, (1.5)--(1.7)]{fg08} the connection and Pl\"ucker lines come from the moving Grassmannian and its labelled orbits. Coordinate changes preserve these data and pinned maps permute the labels by duality (Lemma~\ref{lem:satake_descent_and_opposition}). Thus the oper is equivariant, uniquely so by adjoint gauge uniqueness (Lemma~\ref{lem:oper_gauge}). Taking modes gives the punctured comparison.
\end{proof}

\begin{lemma}\label{lem:global_oper_algebra_action}
Restriction from any framed disc of the prescribed type surjects onto $A$. A unique right action of $A$ on $P$ induces all disc center actions, including insertions off $X$.
\end{lemma}
\begin{proof}
For $t(t-z)=0$ over $\Lambda[[z]]$ put weight $\lambda$ at zero, vacuum at $z$. Modulo $z^r$ completion is $t$-adic, giving $(\mathbb V_\lambda\otimes\Lambda)[[z]]$ in the limit. Over $\Lambda((z))$ the divisor splits, giving $(\mathbb V_\lambda\otimes\mathbb V)\otimes\Lambda((z))$ by Chinese remaindering and ordered monomials. Expansion first in $z$ sends $w\otimes A$ to $A(z)w$ in localized completion. Indeed negative modes at zero kill the vacuum at $z$ by regularity, giving the assertion for $v_0$. For $a_{-k}A$ use $a(t-z)^{-k}$ and subtract its action on $w$. At $k=1$ the two expansions of $(t-z)^{-1}$ are $\sum_{m>0}t^{-m}z^{m-1}$ and $-\sum_{i\ge0}t^iz^{-i-1}$. Applying $\partial_z^{k-1}/(k-1)!$ to these coefficients gives exactly normal ordering (Lemma~\ref{lem:vacuum_insertions}), with $a_iw=0$ for $i\gg0$.

On framed affine \'etale $U$ off $X$ use $t-z$. On quasi-compact bundle opens, Lemma~\ref{lem:vacuum_insertions} gives an element of $\operatorname{End}(P)\otimes\mathcal O(U)$ by adjunction and finite affine descent. Over $\mathbb C((z))$, omitting other factors, $v\in V_{\lambda_x}$ maps to $\operatorname{loc}(v\otimes s)$. Clear denominators by $z^r$ on a basis in the unseparated module. Modulo successive powers the formula and Lemma~\ref{lem:current_module_localization} give coefficients $\operatorname{loc}(s_{[n]}v)$ at $r-n-1$, acting by oper restriction (Lemma~\ref{lem:critical_center_and_opers}). High modes kill generators. Cancel $z^r$ for $s_y=\sum_n z^{-n-1}(s_{[n]})_x$ with $z=t(y)$, $t(x)=0$ and $\lambda_x=0$ off $X$.

Differences with fixed leading terms lie in $\omega_C^{j+1}(\sum_{x\in X}jx)\otimes C_j$ (Lemma~\ref{lem:oper_algebra_freeness}). By connectedness a Laurent expansion detects sections, so its linear parts span the finite-dimensional dual and generate $A$, giving uniqueness. On each quasi-compact open center actions generate a commutative algebra $Z$ by Weyl action and Lemma~\ref{lem:vacuum_insertions}. In framed charts off $X$ set $u_j(y):=(s_j)_y$ componentwise. Expansion in independent regular functions recovers coefficients by linear combinations of evaluations in $Z$. At $\lambda_x=0$ these Taylor series give insertion disc opers (Lemma~\ref{lem:critical_center_and_opers}). Test linear functionals on $Z$ for coordinate and diagram compatibility by Lemma~\ref{lem:critical_center_and_opers}. At marks the Weyl expansions satisfy the type equations. Uniqueness glues $A\to Z$.
\end{proof}

\begin{lemma}\label{lem:hitchin_symbols}
Weight $\le k$ acts in order $\le k$ on $P$, $a_x$ with symbol $c'\phi(x)/dt_x$ on factor $x$, $c'\ne0$. The $h_i$ and disjoint $u_j$-jets (order $\le j+1$ on $P_D(V)$) have corresponding Hitchin symbols at $c\phi$. The filtered $A$-action on $P$ with these symbols is faithful. Near nilpotents regular at the marks, $\operatorname{gr}P\simeq\mathcal O_{T_Y^\flat}\otimes_{\operatorname{gr}R}\operatorname{gr}A$ over both factors.
\end{lemma}
\begin{proof}
For disjoint jets (Lemma~\ref{lem:hitchin_flatness_along_nilpotents}), length is $\le j+1$, sharply only for modes $-1$. By Lemmas~\ref{lem:current_module_localization} and~\ref{lem:critical_center_and_opers} signs cancel in $(-c)^{j+1}$ giving symbol $p_j(\phi/dt)$, $c\ne0$ by simple lacing and simplicity. Translation $a_{-m}\mapsto ma_{-m-1}$ preserves length and gives $[t^{m-1}]\partial_t(\phi/dt,\operatorname{Ad}(\iota)a)$. Use Leibniz for $\partial^ls_j/l!$ and Lemma~\ref{lem:vacuum_insertions}. On generators degree $j-l$ bounds negative factors in $(s_j)_{[l]}$, hence polar orders (Lemmas~\ref{lem:global_oper_algebra_action} and~\ref{lem:current_module_localization}). Unmarked values separate $\mathsf H$, giving $h_i$ modulo lower polar terms (Lemma~\ref{lem:oper_algebra_freeness}). Multiply symbols. In dual Killing bases, the quadratic symbol and absence of linear invariants give $s_1=a\sum_i(J_i)_{-1}(J^i)_{-1}v_0$, $a\ne0$. Normal ordering gives mode zero $2a\sum_i(J_i)_{-1}J^i$ on generators. Take residues. By Lemma~\ref{lem:vertical_spencer_resolution} and the symbol formula the fiber is $\bigotimes_x V_{\lambda_x}$ up to a line with action of $Q:=\bigotimes_x Q_x$. By Lemma~\ref{lem:oper_algebra_freeness} Hilbert degree is $l_x:=\langle\lambda_x,2\rho^\vee\rangle$ at $x$ by summing positive roots. Thus degree $\sum l_x$ spans the socle. Conjugating $a_x$ to principal lowering, $\prod_x a_x^{l_x}$ acts nontrivially on a tensor $v$ of highest vectors by principal strings. Each nonzero ideal meets it by its last nonzero maximal ideal multiple. Thus $Q\to Qv$ is injective, hence bijective by Lemma~\ref{lem:oper_algebra_freeness}. Lift $v$ to an equal-rank bundle map invertible nearby. At the canonical pair (Lemma~\ref{lem:regular_nilpotent_lagrangian}) the local ring of $T_Y^\flat$ is faithfully flat over $(\operatorname{gr}R)_{(h_i)}$ by Lemma~\ref{lem:hitchin_flatness_along_nilpotents}. Thus $\operatorname{gr}R$ embeds there, also after tensoring with free $\operatorname{gr}A$, detecting leading forms.
\end{proof}

\begin{lemma}\label{lem:higher_tor_support}
For Borel bundle $E_B$ let $s(\phi)$ denote $\phi\in H^0(C,\mathfrak u_{E_B}\otimes\omega_C)$ modulo the derived radical, a line section on the simple-root cover $C_s\to C$. For $B=R,A$ give finite dimensional $B$-modules $E$ degree zero. On $T^*Y$ put $T_i(B):=\operatorname{Tor}_i^{\operatorname{gr}B}(\operatorname{gr}P,\mathbb C)$ at zero, $T_{-1}(B):=0$. For a good filtration $\operatorname{gr}\operatorname{Tor}_i^B(P,E)$ is a subquotient of $T_i(B)\otimes E$, equal to it wherever both adjacent $T_{i\pm1}(B)$ vanish. For finite dimensional $A$-modules $E$, all $\operatorname{Tor}_i^A(P,E)$ are holonomic with nilpotent characteristic variety. For $E=A\otimes_R E'$ with $\dim E'<\infty$ the higher terms vanish. For finite $E$ over $\mathbb C$ with $A$-action, higher Tor excludes generically regular fields. On the locus regular at the marks, $\operatorname{gr}(P\otimes_A E)\simeq\mathcal O_{\mathcal N_Y}\otimes E$.
\end{lemma}
\begin{proof}
Lift graded syzygy generators successively from $B\otimes E$. Noetherianity and decreasing order give a strict filtered free resolution of finite rank per term. After tensoring with $P$ (Lemma~\ref{lem:hitchin_symbols}) graded homology is $T_i(B)\otimes E$, coherent over $\operatorname{gr}D_Y$. The order spectral sequence converges locally. Indeed incoming boundaries stabilize by Noetherianity, so outgoing differentials stop when target boundaries stabilize. At each order cycle corrections terminate by the lower bound in the next term. Thus the limit gives a good filtration on homology, unchanged where both neighbors vanish. Over $R$ higher graded Tor vanishes by Lemmas~\ref{lem:vertical_spencer_resolution} and~\ref{lem:hitchin_flatness_along_nilpotents}, hence higher Tor by the filtration. Extend by freeness (Lemma~\ref{lem:oper_algebra_freeness}). Over $A$, $h_i$ kill graded Tor, so Lemma~\ref{lem:hitchin_symbols} and the filtration give nilpotent support of dimension $\le\dim Y$, hence holonomicity.

Near nilpotents regular at marks, Lemmas~\ref{lem:hitchin_symbols} and~\ref{lem:hitchin_flatness_along_nilpotents} give $\operatorname{gr}A$-flatness by base change, with fiber $\mathcal O_{\mathcal N_Y}$ using Lemma~\ref{lem:oper_algebra_freeness}. Use the filtration. Higher characteristic components are nilpotent components by nilpotent support and \cite[2.3.2]{htt08}. Any such component meeting the generically regular open does so off the others, contradicting density of regularity at marks.

Extend the unique generic Borel (Lemma~\ref{lem:regular_nilpotent_lagrangian}) by properness, radical containment by density. By the permuted simple-root basis, divisors of $s(\phi)$ classify adjoint torus bundles with simple sections. Finite \'etale kernel gives formally \'etale torus lifting. Fix torus and sections. Varying transitions and fields on overlaps gives $\mathfrak u_{E_B}\xrightarrow{\operatorname{ad}\phi}[\mathfrak u,\mathfrak u]_{E_B}\otimes\omega_C$ in degrees $0,1$. Principal centralizers give generic kernel dimension $\operatorname{rank}G$, hence torsion cokernel, surjectivity on $H^1$ and zero degree-two obstruction hypercohomology. Hence on charts the divisor map is smooth. Nonempty field opens receive pairs over opens in products of symmetric powers meeting divisors off $X$.
\end{proof}

\begin{definition}\label{def:specialization_of_localized_oper_modules}
Use $A$ on $P$ (Lemma~\ref{lem:global_oper_algebra_action}) and universal oper connection $E_A$. For quotient algebras $Q$ put $F_Q:=\operatorname{DR}(P\otimes_A Q)$ perversely normalized, $F_\chi:=F_{\mathbb C_\chi}$ for characters. If $0<\dim Q<\infty$ and $\operatorname{Tor}^A_{>0}(P,Q)=0$, set $M_Q:=P\otimes_A Q$, $E_Q:=E_A\otimes_A Q$ off $X$, also for horizontal sections. On a framed split disc put $K:=G[[t]]$, $\operatorname{Gr}:=G((t))/K$, $K_m:=\ker(K\to G(\mathbb C[t]/t^m))$. For $\mathbb V,\mathfrak z$ of Lemma~\ref{lem:vacuum_insertions}, universal $E^u$ (Lemma~\ref{lem:critical_center_and_opers}) and $V\in\operatorname{Rep}\widehat G$ put $V^u:=(V_{E^u})_0$, $B(V):=(\operatorname{Sat}(V)\star\mathbb V)^K$ by \cite[\S\S7.8.2 and~7.14.1]{bd}, orbit $Kt^\lambda K/K$ of highest weight $\lambda$.
\end{definition}

\begin{lemma}\label{lem:spherical_convolution_on_vacuum}
In Definition~\ref{def:specialization_of_localized_oper_modules}, $\operatorname{Sat}(V)\star\mathbb V\simeq\mathbb V\otimes_{\mathfrak z}V^u$ respects coordinates, diagrams, $\mathfrak z,\star,-\partial_t$.
\end{lemma}
\begin{proof}
For split simply connected groups \cite[1.3, 1.4, 4.1, \S5.5, arXiv]{r12} gives the degree-zero tensor formula by evaluation on $K$-invariants with $Kt^\lambda K/K$ labelled by $\lambda$. Nilpotent disc translations give $-\partial_t$ for $t=z-z(y)$. Pinned transport preserves evaluation and orbit lines, so Lemma~\ref{lem:critical_center_and_opers} identifies $B(V)$ with $V^u$ equivariantly by gauge uniqueness.
\end{proof}

\begin{lemma}\label{lem:quasi_affine_frame_bundles}
For faithful $G_{\rm split}\rtimes\Delta$-module $V$ put $E:=V(\mathcal E)$, $E_i:=E|_{x_i}$ at projections on $\Xi:=C^{a+b}$, $a,b\ge0$, $P_\Xi:=\operatorname{Ind}(\mathcal L^{-1}\otimes\bigotimes_{i\le a}E_i\otimes\bigotimes_{i>a}E_i^\vee)$ relative to $\Xi$. Fix very ample $\mathcal O_C(1)$. For large $r$ let $U_r$ impose global generation of $E(r)$ with $H^1=0$, $B_r$ frame its section bundle $W_r$. The opens $U_r$ exhaust $\mathcal B$, are quasi-compact, and $B_r$ is quasi-affine.
\end{lemma}
\begin{proof}
Generation and vanishing persist by hyperplane sections and exhaust by Serre. Semisimplicity fixes $\det E$, hence $N:=\operatorname{rank}W_r$ by Riemann--Roch. Bundle quotients $\mathcal O_C(-r)^N\to Q$ of prescribed rank and degree with section bases and $H^1(C,Q(r))=0$ form a Quot open $B_0$ with $\det H^0(C,Q(s))$ ample for $s\gg0$ by \cite[5.14, 5.15]{nit05}. Upstairs the $\Delta$-equivariant sections of $\operatorname{Isom}(V,Q)/G_{\rm split}$ are affine over $B_0$. Affineness \cite[2.2]{arz08} gives finite stable generators embedding the quotient in a representation. Descent and factorization are closed on affine section schemes \cite[5.8]{nit05}. Thus $U_r=[B_r/\operatorname{GL}_N]$ is quasi-compact. A reduced divisor of $\mathcal O_C(s-r)$ expresses ample $\det W_s$ by fixed determinants of $E(s)$ and framed $\det W_r$, trivializing it.
\end{proof}

\begin{lemma}\label{lem:critical_loop_action}
For smooth affine $\Xi$ and framed $x_i:\Xi\to C$ allowing collisions put $U:=(C\times\Xi)-\bigcup_i\operatorname{graph}(x_i)$, $W:=\bigotimes_i V_{\lambda_i}(\mathcal E_{x_i})$ for dominant $\lambda_i$, $P_\Xi:=\operatorname{Ind}(\mathcal L^{-1}\otimes W)$ over $\Xi$ by Lemma~\ref{lem:current_module_localization}. Let $\mathcal Y$ classify $(y,b)\in U$ with $y$ lifted to a splitting $C_0$, parameter $t$ and bundle $E$ with disc frame $j$. Modify only at $y$ to $E^g$ with lattice $jg$. Use the left action by $jg^{-1}$ on $E^{g^{-1}}$. The critical loop extension acts on $\mathcal L^{-1}\otimes W$ on $\mathcal Y$ with inverse central character, compatibly with coordinate and diagram changes and motion of $y$. Over a quasi-compact open of $\mathcal B$, the quotient of $\mathcal Y$ by $K_m$ and coordinate changes is smooth quasi-projective for $m$ sufficiently large.
\end{lemma}
\begin{proof}
Modifications fix marked fibers. Infinitesimal motion identifies completions. Lattice cancellation (Lemma~\ref{lem:square_root_of_the_determinant_line}) identifies $(\mathcal L^{-1}(E^g)\otimes\mathcal L(E))^2$ with the relative determinant of the lattices $\mathfrak g[[t]]$ and $\operatorname{Ad}(g)\mathfrak g[[t]]$. Take its rigidified root on $\operatorname{Gr}$ by \cite[2.4.2, 2.4.4]{zhu17}. Root isomorphisms form an \'etale double cover trivial fiberwise by rigidified Picard group $\mathbb Z$ and constant units on connected reduced projective Schubert exhaustions. Proper base change extends rigidification uniquely termwise. Comparing translates at identity lifts multiplication uniquely, giving associativity, splitting over $K$ and standard central action on $\mathcal L$. Infinitesimal lifts differ from Lemma~\ref{lem:critical_current_lifts} by loop scalars by determinant comparison, giving the same critical class. Level determines extension (\cite[\S4.4.7 and Prop.~4.4.11]{bd}). Dualize. Use $E,W_r,B_r$ of Lemma~\ref{lem:quasi_affine_frame_bundles} with $r$ common on the given open. For $m>\deg E(r)$ jets at $y$ embed $W_r$ since generated quotients have nonnegative degree. A framed jet thus determines a subbundle of the model jet bundle over $U$ with the chosen lift. Choose local bases of the tautological subbundle on the relative Grassmannian. This frames $W_r$, so matching the two injections cuts out the preimage in the affine torsor of jet frames over the corresponding open of $B_r$ times the chart. Hence the map is quasi-affine, and the source quasi-projective since the Grassmannian is. The torsor of jet frames is smooth over the bundle stack, which is smooth by \cite[Prop.~1]{hei10}.
\end{proof}

\begin{lemma}\label{lem:localization_and_hecke_modification}
Use $\operatorname{Loc}$ for localization on $\mathcal Y$ with coefficient $\mathcal L^{-1}\otimes W$ of a critical module with compatible $K$, coordinate and infinitesimal translation actions. Let $\mathfrak z_C,V_{\mathfrak z}$ be the bundles of disc centers and universal fibers, with connections from moving $y$. Put $M^+:=D_\Xi\otimes_{\mathcal O_\Xi}M$. Localization intertwines spherical convolution with Hecke modification at $y$, and tensoring by $V^u$ over $\mathfrak z$ with tensoring by $V_{\mathfrak z}$ over $\mathfrak z_C$. Off the marks $\operatorname{Loc}(\mathbb V)\simeq(P_\Xi\boxtimes\mathcal O_{C_0})^+$ with central action by insertion at $y$. On $U$, $H_V(P_\Xi)\simeq(P_\Xi\boxtimes\mathcal O_C)\otimes_{\mathfrak z_C}V_{\mathfrak z}$ is $\Xi$-flat, compatibly with $\mathcal D$-module convolution. Off $X$, $H_V(P)\simeq P\boxtimes_A V_{E_A}$ $A$-linearly, compatibly with weight-zero insertion.
\end{lemma}
\begin{proof}
Apply \cite[\S\S7.9.4--7.9.8, 7.11.17--7.11.18 and~7.14.1--7.14.10]{bd} with the data of Lemma~\ref{lem:critical_loop_action}. Group factors in frames at $x_i$ and tensor by $\bigotimes_iV_{\lambda_i}$. Only descended $W$ with actions enters even at collisions, hence naturality. By \cite[Prop.~7.14.10]{bd} convolution computes Hecke retaining $y$ compatibly with composition since $gK$ acts by $g^{-1}$ on the framed target, giving source lattice $jg$. Apply to $M\boxtimes\mathcal O_{C_0}$. Finite freeness in distinguished gauge lets tensor by $V^u$ commute with localization with induced connection on $V_{\mathfrak z}$ by \cite[\S\S7.9.5--7.9.7]{bd}. On charts (Lemma~\ref{lem:critical_loop_action}) central characters cancel. Use \cite[\S\S7.9.6, 7.14.4, (383) and Lemma~7.14.8]{bd} for the Chevalley complex relative to $K_m$ on $D_{Y/C_0}\otimes\mathcal L^{-1}\otimes W\otimes\mathbb V$ with frame descent and exterior factors from $\mathfrak g((t))/t^m\mathfrak g[[t]]$. Count negative factors in exterior and vacuum words. Grading gives nonnegative relative Chevalley differential on the multiplication Koszul resolution over $\operatorname{Sym}(\mathfrak g((t))/\mathfrak g[[t]])$. Koszul homology consists of constants by union over finite variable sets. Thus nonnegative loops with vacuum $v$ give a quasi-isomorphic subcomplex by filtration induction and exact unions. Apply Lemma~\ref{lem:vertical_spencer_resolution} with free $\Xi$ derivatives.

Use full frames since translation may move $K_m$. Degree zero is completed tensor over the affine enveloping algebra (\cite[\S7.9.6, (382)]{bd}). For $\sigma$ independent of $y$, $1\otimes\sigma\otimes v$ and its image $(1\otimes\sigma)\boxtimes1$ are horizontal and generate over relative operators, over which the derivative difference is linear. Frame marks and untwist by $\mathcal L$. For marked tensor $w'$ and vacuum state $w$, tensor relations intertwine currents under $w'\otimes w\mapsto w'\otimes(1\otimes w)$. This agrees with Lemma~\ref{lem:current_module_localization} at $w=v$, hence everywhere by generation. Replacing $w$ by $sw$ gives insertion (Lemma~\ref{lem:vacuum_insertions}).

Apply intertwining to Lemma~\ref{lem:spherical_convolution_on_vacuum} and the vacuum calculation to compare $(-)^+$ over $C_0$, since correspondence and disc bundles are independent of $\Xi$. Right multiplication commutes as loops and leg motion fix $\Xi$ functions. In \'etale coordinates $z_j$, $M^+=\bigoplus_m\partial^m\otimes M$ with left minus right $z_j$ sending $\partial^m$ to $-m_j\partial^{m-e_j}$. Thus $(-)^+$ is exact conservative and common equalizers recover $M$. The right side before induction is $\Xi$-flat by local freeness and Lemma~\ref{lem:vertical_spencer_resolution}, so the left has only degree zero. Take equalizers. Descend coordinates and diagrams by Lemmas~\ref{lem:spherical_convolution_on_vacuum} and~\ref{lem:critical_loop_action} with naturality and convolution. For trivial $\widehat G$-action use the unit with diagram bundle. For point $\Xi$, Lemma~\ref{lem:global_oper_algebra_action} factors insertion by Definition~\ref{def:specialization_of_localized_oper_modules}, extending $V_{\mathfrak z}$ to $V_{E_A}$ horizontally. Lift $a\in A$ to disc centers off $X$. Commutators vanish fiberwise, hence globally since the target is locally copies of $P\boxtimes\mathcal O_{C-X}$. Weight zero preserves ring, coefficients and induction (Lemma~\ref{lem:oper_extension_at_marks}), with trivial unmarked insertion and restricted frames.
\end{proof}

\begin{lemma}\label{lem:de_rham_hecke_compatibility}
On smooth $Y$ take differential graded $\Omega_Y^\bullet$-modules $T$ with quasi-coherent terms. Put $T_D:=T\otimes_{\mathcal O_Y}D_Y$ with linearized differential, $T^{\rm hol}:=\mathcal O_{Y^{\rm an}}\otimes_{\mathcal O_Y}T$. Invert quasi-isomorphisms on $T_D$. Use holonomic cohomology bounded on quasi-compact opens. On locally bounded holonomics $\operatorname{DR}H_{I,V}\simeq H_{I,V}\operatorname{DR}[|I|]$ ($[0]$ at fixed framed legs).
\end{lemma}
\begin{proof}
Use smooth charts with projective Schubert bounds (Lemma~\ref{lem:covectors_under_hecke_modifications}). A left module $M$ gives $T:=(\Omega_Y^\bullet\otimes M)[\dim Y]$ \cite[\S\S7.2.1--7]{bd}, analytically $T_D\otimes^{\mathbf L}_{D_Y}\mathcal O_{Y^{\rm an}}$ by Spencer \cite[1.5.27]{htt08}. Embed bounds in projective space over the target. On support de Rham realization respects proper image by \cite[\S1.5, 2.2, (3.3.4)]{s91}. For ambient projection use proper analytic comparison, products and shifted smooth pullback \cite[4.7.2(ii), 4.7.5--6, 4.7.8]{htt08}. Compare embeddings by their product as both projections preserve support isomorphically. Closed-support equivalence \cite[\S\S7.11.14--16]{bd} compares the formal model. Multiplying forms and using relative de Rham complexes for projections respects composition, smooth base change and projection formula. Descend smoothly and exhaust by opens \cite[\S\S7.3.1--2, 7.3.12]{bd}.

Intersection modules realize intersection complexes (\cite[7.2.5, 7.2.10]{htt08}). Smooth frames give exterior products, hence proper convolution with associativity. Both Grassmannian pullbacks stay smooth on the two-leg diagonal, where symmetry restricts the unique exchange extension (\cite[\S\S5.3.13--5.3.17]{bd}, \cite[(5.10)--(5.11)]{mv07}). Highest weights uniquely match tensor equivalences, hence diagrams (Lemma~\ref{lem:spherical_convolution_on_vacuum}). Connected frame and parameter groups give equivariance since identity determines perverse maps on group times orbit closure. Extend products intermediately up to base shift by \cite[5.4.2]{zhu17} and \cite[7.2.10]{htt08} for permutations and fusion by uniqueness. For source and target $p_1,p_2$ with legs take kernel forms $B$ normalized to identity image for the unit, proper over $p_2$ on support (\cite[3.1.3, 3.1.4]{zhu17}). In source frames $p_1^*T\otimes_{\Omega^\bullet}B$ pulls smoothly from exterior product with Grassmannian kernel by \cite[\S\S7.11.12 and~7.11.17]{bd}, realizing ordinary tensor by multiplication. Iterate at one moving point including input leg since locally the Grassmannian is fixed. Push by $p_2$ for $H_{I,V}(M)[-|I|]$ by \cite[\S\S7.6.1, 7.9.4 and~7.11.18]{bd} since legs add dimension $|I|$, zero for fixed legs. The unit gives $\operatorname{DR}(\mathcal O_C)=\mathbb C_C[1]$ with tautological diagram comparisons. Naturality on representatives includes shifts and equivariant kernel maps in all degrees. Compose by base change and projection formula. Permutations preserve forms and shift. Analytic frames give horizontal sections of flat factors. Project to $\mathcal B$ by properness of $C^I$ and \cite[1.5.28]{htt08}.
\end{proof}

\begin{lemma}\label{lem:hecke_isomorphisms_across_marks}
Off $X$ in Definition~\ref{def:specialization_of_localized_oper_modules} one has $H_V(M_Q)\simeq M_Q\boxtimes_Q V_{E_Q}$, naturally and $Q$-linearly with convolution. Also $F_Q$ is nilpotent perverse with $\mu(F_Q)\simeq Q$. The flat bundle $E_Q$ and one-leg isomorphisms extend uniquely over $X$ before and after de Rham realization.
\end{lemma}
\begin{proof}
Resolve $Q$ by finite free $A$-modules (Lemma~\ref{lem:oper_algebra_freeness}), hence $M_Q$ by tensoring with $P$ by hypothesis. On quasi-compact charts bounded modifications (Lemma~\ref{lem:covectors_under_hecke_modifications}), smooth products and finite relative de Rham length bound amplitude, so long truncations suffice degreewise. Off $X$ the transform tensors the resolution with $P\boxtimes_A V_{E_A}$ (Lemma~\ref{lem:localization_and_hecke_modification}). Local freeness leaves degree zero, preserving compatibilities. Use Lemmas~\ref{lem:higher_tor_support} and~\ref{lem:de_rham_exactness} for nilpotence and perversity, Lemma~\ref{lem:de_rham_hecke_compatibility} for Betti comparison cancelling shifts.

For finite dimensional $A$-modules $E$ apply $\mu\operatorname{DR}$ to $\operatorname{Tor}_i^A(P,E)$, exactly by Lemmas~\ref{lem:higher_tor_support}, \ref{lem:de_rham_exactness}, and~\ref{lem:transverse_microstalks}. At the canonical pair of Lemma~\ref{lem:regular_nilpotent_lagrangian}, a smooth point of the nilpotent scheme, transverse intersection of characteristic cycles \cite[3.44 and (77)]{ms22} gives graded multiplicity, hence zero for $i>0$ and $\dim E$ at zero by Lemma~\ref{lem:higher_tor_support}. For each local factor $Q'$ apply right exact $E\mapsto\mu\operatorname{DR}(P\otimes_A E)$ to a finite $Q'$-presentation of its residue field. Thus $\mu(F_{Q'})$ reduces to a line. Nakayama gives $Q'\twoheadrightarrow\mu(F_{Q'})$, bijective by dimension. Sum over factors.

Extend $E_Q$ by Lemma~\ref{lem:oper_extension_at_marks}. On discs the Betti sides pull back from $B_i$ on $\mathcal B$ (Lemmas~\ref{lem:isolated_covector} and~\ref{lem:singular_support_of_products_and_pushforwards}), perverse by comparison with sums of $F_Q$ off center. By adjunction puncturing adds only $\operatorname{Hom}(B_i,B_j[-1])$ times first cohomology, zero by perversity. Thus both maps extend uniquely with linearity, naturality and convolution. Holonomic cohomology \cite[3.2.2--3.2.3]{htt08} lies in degree zero since realizations are $\operatorname{pr}^*B_i[1]$ (Lemmas~\ref{lem:de_rham_hecke_compatibility} and~\ref{lem:de_rham_exactness}). Restrictions $B_i[1],B_i[-1]$ exclude marked quotients and subobjects by adjunction, also for modules. In their sum, sections in the graph off $X$ project isomorphically as kernels and cokernels are marked. Differences have marked image, giving uniqueness and agreement on realization.
\end{proof}

\subsection{Whittaker averaging and relative Hecke transforms}\label{subsec:whittaker_averaging_and_hecke_transforms}

\begin{lemma}\label{lem:adjoint_monodromy_average}
On $\mathcal B$ of Lemma~\ref{lem:irreducible_betti_monodromy} put $c_1:=c_1(\det R\Gamma(C,\operatorname{ad}\mathcal E))$. For locally bounded nilpotent Betti $F$ set $e_V:=H_V(c_1)-c_1$ on $H_VF$. For $u\in\operatorname{End}(\mathfrak h)$ use Killing pairing $(P_0u,w):=\tr[u\operatorname{ad}w]$. Define $c_F:F\boxtimes\mathbb C_C\to H_{\mathfrak h}F[2]$ by coevaluation into $H_{\mathfrak h}H_{\mathfrak h^\vee}F$ at one leg, outer $e_{\mathfrak h}$, convolution and $H_{P_0}[2]$. Also use $c_F$ at fixed framed $y$, $H:=H_{y,\mathfrak h}$, $n:=\dim\mathfrak h$. For Lemma~\ref{lem:irreducible_betti_monodromy} some $\tau_j\in\pi_1(C,y)$, $a_j\in\mathbb C$ satisfy $\sum a_j=1$, $\sum a_j\mathfrak h_\rho(\tau_j)=0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:irreducible_betti_monodromy} the Reynolds operator puts $(1,0)$ in the span of left translates of $(1,\mathrm{id})$.
\end{proof}

\begin{lemma}\label{lem:determinant_endomorphism}
For transport $T_\tau$ of $H$ (Lemmas~\ref{lem:adjoint_monodromy_average}, \ref{lem:isolated_covector}, and~\ref{lem:singular_support_of_products_and_pushforwards}) put $b:=1-\sum_j a_jT_{\tau_j}$, $b^{(i)}:=H^{i-1}bH^{m-i}$ on $H^m$ outer first. Use a volume on $\mathfrak h$ (invariant since $\widehat G$ is connected) for $i:\operatorname{Id}\to H^n$, $p:H^n\to\operatorname{Id}$ at $y$, $pi=1$, $ip=\operatorname{Alt}_n$ the alternating projector, $B:=\prod_{j=1}^n b^{(j)}$, $d:=pBi$. The $b^{(i)}$ commute and follow their factors under permutations and exchange with $H_{y,V}$. The natural $d$ commutes with shifts, perverse cohomology and $H_{y,V}$. Given an adjoint eigenisomorphism lifting $\mathfrak h_\rho$ over local Artin $Q$, $d$ acts unipotently, also on perverse cohomology subquotients, and identically over $\mathbb C$. At framed $y$, $c_Fd_F=0$, hence $c_F=0$ if $d_F$ is invertible.
\end{lemma}
\begin{proof}
Leg transports commute by product fundamental groups and proper base change through diagonals (Lemma~\ref{lem:isolated_covector}). By \cite[5.2.6, 5.4.11, arXiv]{zhu17} exchange respects transport and gives Satake symmetry. Use naturality for fixed $\widehat G$-summands of restricted inductions. Apply $^pH^j$ to naturality on $F\leftarrow{}^p\tau_{\le j}F\to{}^pH^j(F)[-j]$, nilpotent by \cite[\S20.1.1]{agk20}. All maps respect shifts. Exchange thus transports $B$, and $i,p$ by naturality. For $H_{\mathfrak h}(F)\simeq F\boxtimes_Q J_Q$ the difference $b_F-1$ acts by $-\sum a_jJ_Q(\tau_j)$, zero modulo $\mathfrak m_Q$ on free coefficients (Lemma~\ref{lem:adjoint_monodromy_average}). If $\mathfrak m_Q^k=0$, the $b^{(i)}-1$ are commuting conjugates of $H^{n-1}(b_F-1)$ with $k$th power zero. Thus $(B-1)^{n(k-1)+1}=0$ by counting. Restrict to $\operatorname{Alt}_n$ and use naturality on perverse subquotients of finite cohomology sums. Over $\mathbb C$ take $k=1$.

Constant source gives $T_\tau[2]c_F=c_F$, hence $b_F[2]c_F=0$ (Lemma~\ref{lem:adjoint_monodromy_average}). For $s_j:=(j,n+1)$, $\operatorname{Alt}_n(1-\sum s_j)=(n+1)\operatorname{Alt}_{n+1}=0$ by cosets and dimension. Apply $pB,i$ on the first $n$ factors. Since $pB\operatorname{Alt}_n=pB$, $d_{H(F)}=\sum pBs_ji$. Moving $b^{(j)}$ across $s_j$ to $b^{(n+1)}$ and past $i$ by naturality factors each term through $b_F$. Thus $c_Fd_F=d_{H(F)}[2]c_F=0$.
\end{proof}

\begin{lemma}\label{lem:derived_satake_action}
Equivariant dg modules over $R:=(\operatorname{Sym}(\mathfrak h[-2]),0)$ act by derived Satake at $y$ on differential modules. Close $M\star F'$ for arbitrary $F'$ and locally nilpotent $\mathfrak h$ on $H^*M$ under cones, sums and shifts for tempered objects, with anti-tempered right orthogonal. Identify regular holonomic and locally bounded constructible complexes chartwise by \cite[7.2.2, 7.2.5]{htt08}. The spherical action comes from a colimit-preserving monoidal functor sending $R\otimes V$ to $\operatorname{Sat}(V)$ and fully faithful on perfect modules.
\end{lemma}
\begin{proof}
Ind-complete the monoidal comparison for perfect equivariant modules in \cite[Theorem~5]{bf08} and \cite[Theorem~12.3.3, Prop.~12.4.2 and Cors.~12.4.5--12.4.6]{ag15}, extending original kernels by sums. Free modules give Definition~\ref{def:specialization_of_localized_oper_modules}. Support at zero corresponds to quasi-coherent spectral Hecke by \cite[Theorem~4.2.6, Cor.~9.1.7 and \S\S12.8.3--12.8.4]{ag15}. Its action generates the tempered part of \cite[\S2.4.1]{ber21}, with anti-tempered right orthogonal.
\end{proof}

\begin{lemma}\label{lem:temperedness_criterion}
If $c_F=0$ at $y$ then $F$ is tempered there.
\end{lemma}
\begin{proof}
By projection formula $e_V$ (Lemma~\ref{lem:adjoint_monodromy_average}) cups with $p_1^*c_1-p_2^*c_1$, the relative adjoint determinant class by cancellation off the leg (Lemma~\ref{lem:critical_loop_action}). Thus $c_F$ acts by a kernel map from the unit to $\operatorname{Sat}(\mathfrak h)[2]$ (Lemma~\ref{lem:de_rham_hecke_compatibility}). On Satake cohomology it sends $1$ to $P_0(\operatorname{ad}e)=e\ne0$ for a principal nilpotent $e$ (\cite[4.2, 5.6]{yz11}), absorbing the determinant sign into $e$. By Lemma~\ref{lem:derived_satake_action} freeness and exact invariants identify degree-two maps from $\operatorname{Sat}(V)$ to $\operatorname{Sat}(V')$ with $(\mathfrak h\otimes\operatorname{Hom}(V,V'))^{\widehat G}$. For our map this is the inverse Killing line by simplicity, with coefficient $\epsilon\ne0$.

Work on the corresponding regular holonomic module. For multiplication $m:R\otimes\mathfrak h[-2]\to R$, the action of $\epsilon m$ is $1\star c_F$ followed by Killing contraction, hence zero. Thus $R\to C:=\operatorname{cofib}(m)$ splits after acting on $F$. Iteration makes $F$ a retract of $C^{\otimes_R n}\star F$, $n:=\dim\mathfrak h$. The symmetric unit map factors in characteristic zero through $\operatorname{Sym}_R^n C$ by symmetry. This is the Koszul resolution of $R/(\mathfrak h)$ since the shifted generators are odd and the differential is multiplication. Hence $F$ is tempered by Lemma~\ref{lem:derived_satake_action} and closure under retracts by telescopes.
\end{proof}

\begin{lemma}\label{lem:antitempered_without_regular_fields}
Let $\mathcal B^{(1)}$ add a frame at $y$. For opposite Borels $B^-,B$ put $I^-:=K_1B^-$, $N:=R_u(B)$ and take a character $\psi:N\to\mathbb G_a$ nonzero on each simple root subgroup. Use translation by $t^{\rho^\vee}$ then $I^-$-star averaging for $A_1$, $(N,\psi)$-shriek averaging of frames for $A_2$. Nilpotent $F$ without generically regular fields in $\operatorname{SS}(F)$ is anti-tempered at $y$ and vanishes if perverse with $d_F$ invertible.
\end{lemma}
\begin{proof}
For the $G((t))$-action by regluing, the quotients by $K$ and $K_1$ are $\mathcal B$ and $\mathcal B^{(1)}$. For differential modules anti-temperedness means $A_2 A_1 F=0$ by Lemma~\ref{lem:derived_satake_action} and \cite[4.2.0.1, 4.3.0.1, (4.3.1)]{fr22}, using cleanness and spherical convolution \cite[1.5(1), Rem.~4]{bbm04}, \cite[2.2.2, 2.2.3(2)]{abbgm05}. Integral $\rho^\vee$ (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}) shifts simple root groups one power for $\psi$. Translate, average by right adjunction from $I^-\cap t^{\rho^\vee}Kt^{-\rho^\vee}$ to $I^-$ and average the $B^-$-equivariant result on frames.

Since $t^{-\rho^\vee}B^-t^{\rho^\vee}\subset K$, $A_1$ uses $K_1t^{\rho^\vee}K/K$ in target frames, the $K$-orbit of $t^{-\rho^\vee}$ in $G((t))/K_1$ in source frames. Star extension of the constant kernel and proper transform give regular holonomic $A_1$ up to shift (\cite[7.1.1, 4.7.8]{htt08}). Target covectors $\phi_2$ lie in $\mathfrak r_{P_2}\otimes\omega(y)$ dual to $\mathfrak r_{P_2}(-y)$ deformations. In extended target frames (Lemma~\ref{lem:covectors_under_hecke_modifications}) finite jets on bounded positions give equality at fixed position and frame (Lemma~\ref{lem:singular_support_of_products_and_pushforwards}). Principal parts match $\phi_2$ off $y$ with a field in $\operatorname{SS}(F)$. Thus $(t\phi_2/dt)(y)$ is nonregular since centralizer dimension gives a closed conic locus. This is the frame moment up to sign since frames vary by the boundary of $\mathfrak r_{P_2}(-y)\subset\mathfrak r_{P_2}$ (Lemma~\ref{lem:canonical_residues}). By $B^-$-equivariance and \cite[Theorem~3.1.2.1]{fr22} $A_2 A_1 F=0$. For invertible $d_F$ on perverses, temperedness (Lemmas~\ref{lem:determinant_endomorphism} and~\ref{lem:temperedness_criterion}) forces $1_F=0$ (Lemma~\ref{lem:derived_satake_action}).
\end{proof}

\begin{lemma}\label{lem:tempered_exactness}
For a strong $G((t))$-action with strongly compatible $t$-structure, projection from spherical invariants to the tempered quotient is $t$-exact (\cite[Proposition~7.3.0.1 and Theorem~7.5.0.1]{fr22}). The induced $\operatorname{Rep}(\widehat G)$-action is also $t$-exact.
\end{lemma}

\begin{lemma}\label{lem:perverse_eigensheaves_from_opers}
In Lemma~\ref{lem:oper_from_borel_reduction}, $\operatorname{Tor}_{>0}^A(P,\mathbb C_\chi)=0$, $F_\chi$ is perverse of eigenvalue $\rho_\chi$ and $\dim\mu=1$.
\end{lemma}
\begin{proof}
At $\chi$ take the local summand $Q$ of $A\otimes_R\mathbb C_{\chi|R}$. By Lemma~\ref{lem:hecke_isomorphisms_across_marks}, $F_Q$ is nilpotent perverse with $\mu(F_Q)=Q$ and one-leg $Q$-linear eigenmaps at $E_Q$. Iterate on exterior products by \cite[5.4.2]{zhu17}, sufficient by semisimplicity. Adjacent exchanges differ on balls by an automorphism from the bundle factor (Lemma~\ref{lem:singular_support_of_products_and_pushforwards}). By connectedness test coincident legs. Convolution respects symmetry by naturality, exactly kernel exchange by \cite[(5.10)--(5.11), 5.1]{mv07} since orbits have even dimension. Hence exchanges agree. Exchange and merging give permutations, diagonals and convolution, units and diagrams by Lemmas~\ref{lem:localization_and_hecke_modification} and~\ref{lem:de_rham_hecke_compatibility} and uniqueness. The adjoint eigenvalue lifts $\mathfrak h_{\rho_\chi}$ (Lemma~\ref{lem:oper_extension_at_marks}). Since Lemmas~\ref{lem:oper_algebra_freeness} and~\ref{lem:higher_tor_support} kill higher Tor of $P$ with $Q$, associativity gives $\operatorname{Tor}_i^A(P,\mathbb C_\chi)=\operatorname{Tor}_i^Q(P\otimes_A Q,\mathbb C_\chi)$. A degreewise finite free resolution realizes this as a perverse subquotient of finite sums of $F_Q$ (Lemma~\ref{lem:de_rham_exactness}) with unipotent $d$ (Lemma~\ref{lem:determinant_endomorphism}), zero for $i>0$ by Lemmas~\ref{lem:antitempered_without_regular_fields} and~\ref{lem:higher_tor_support}. Use faithfulness and reduce the eigenmaps and $\mu(F_Q)$ modulo the maximal ideal.
\end{proof}

\begin{lemma}\label{lem:perverse_exactness_of_hecke_functors}
Fix $\rho$ of Lemma~\ref{lem:irreducible_betti_monodromy} and framed $y$. Write $\mathcal A_\rho$ for perverse Betti eigenobjects at $\rho$, $\mathcal P_d$ for nilpotent perverse sheaves with invertible $d$ of Lemma~\ref{lem:determinant_endomorphism} at $(\rho,y)$. $\mathcal P_d$ contains $\mathcal A_\rho$ after forgetting structure and is closed under subquotients. On $\mathcal P_d$, $H_{I,V}[|I|]$ is perverse exact and locally constant in the leg directions before the shift.
\end{lemma}
\begin{proof}
For Lemma~\ref{lem:tempered_exactness} take differential modules at full level $y$ \cite[\S7.1.1]{fr22}, shifting jet pullbacks by relative dimension. Truncation preserves filtered colimits. For strong compatibility the change $(h,P)\mapsto(h,hP)$ must be $t$-exact over loops and pro-unipotent congruence invariants closed under truncation. At finite jets this is an isomorphism over the group, giving weak compatibility by \cite[B.3.1(5), \S B.4, arXiv]{r21}. For loops, bounded families and finite levels generate $\operatorname{IndCoh}_*(G((t)))$ tensored with the full-level category under colimits. To reglue to level $a$ choose $b$ with $hK_bh^{-1}\subset K_a$ uniformly by the pole bound. The resulting map over the family is smooth with fibers $K_a/hK_bh^{-1}$ of dimension $\dim K/K_b-\dim K/K_a$ since $\det\operatorname{Ad}=1$. Compute Lie ranks modulo a common deeper congruence. Thus shifted smooth pullback is exact over the base, also for $h^{-1}$, hence on the colimit. Congruence invariants descend smoothly to that level compatibly with normalized truncation. Spherical invariants recover modules on $\mathcal B$.

The eigenmap gives $d=1$ by Lemma~\ref{lem:determinant_endomorphism}. Naturality and local finite length pass invertibility to subquotients. For $F\in\mathcal P_d$ and $i\ne0$, $^pH^i H_{y,V}F$ is anti-tempered by Lemmas~\ref{lem:tempered_exactness}, \ref{lem:derived_satake_action}, and~\ref{lem:de_rham_hecke_compatibility}. It is nilpotent with invertible $d$ by Lemmas~\ref{lem:isolated_covector} and~\ref{lem:determinant_endomorphism}, hence tempered by Lemmas~\ref{lem:determinant_endomorphism} and~\ref{lem:temperedness_criterion} and zero by orthogonality. Fuse at $(y,\ldots,y)$ and use local constancy through collisions on connected $C^I$.
\end{proof}

\begin{lemma}\label{lem:central_torsor_over_adjoint_bundles}
For $Z:=Z(G)$ put $p:\mathcal B\to\mathcal B_{\rm ad}:=\operatorname{Bun}_{G_{\rm ad}}(C)$, $\xi$ the image from Lemma~\ref{lem:regular_nilpotent_lagrangian}. Grade $\widehat G_{\rm sc}:=\widehat{G_{\rm ad}}$-simples by $\deg V_\lambda:=[\lambda]\in X_*(T_{\rm ad})/X_*(T_G)\simeq Z$ via endpoints of lifted loops from $1$, $T_{\rm ad}:=T_G/Z$ for pinned $T_G$. For framed $x_i$ (repetitions allowed), $D:=\{x_i\}_{i=1}^n$, simples $V_i$, set $H_{\bf x}:=H_{x_n,V_n}\cdots H_{x_1,V_1}$ on $\mathcal B_{\rm ad}$ and $\mathcal C_{\bf x}:=\{\zeta\in H_1(C,D,Z):\partial\zeta=\sum_i[x_i]\otimes\deg V_i\}$. $H^0(C,Z)=H^2(C,Z)=0$ and $p$ is a finite \'etale torsor under $H^1(C,Z)$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:fundamental_weights_and_central_cocharacters} and~\ref{lem:monodromy_for_varying_forms} some diagram element cycles $Z-\{0\}$. Subtracting identity gives an automorphism, so $H^0=H^2=H_0=0$ by duality. Lifts form an $H^1$-torsor, locally constant by proper base change.
\end{proof}

\begin{lemma}\label{lem:faithfulness_of_the_microstalk}
For generically regular nilpotent $\phi$ on an adjoint bundle define $\lambda_c$ at framed $c$ by $\langle\alpha_i,\lambda_c\rangle:=\operatorname{ord}_c(\phi_i)$ for simple negative components in the negative Borel. Put $h(\phi):=\sum_c\langle2\rho_{\rm rt},\lambda_c\rangle$ using the positive root sum. For nilpotent perverse $K$ on $\mathcal B_{\rm ad}$ admitting such fields in $\operatorname{SS}(K)$ take $(P_0,\phi_0)$ of least height, frames at all $y_j$ with $\lambda_j:=\lambda_{y_j}\ne0$ and $P_\xi$ underlying $\xi$. $\mathcal A_\rho$ is abelian with perverse kernels and cokernels, and $\mu$ is exact and faithful. Hence length is $\le\dim\mu$, with simplicity and scalar endomorphisms for $\dim\mu=1$.
\end{lemma}
\begin{proof}
Exactness (Lemma~\ref{lem:perverse_exactness_of_hecke_functors}) passes eigenmaps and diagrams through fusion to kernels and cokernels. For $K$ use the extended Borel of Lemma~\ref{lem:higher_tor_support} with negative signs. The adjoint torus normalizes generic simple components by conjugacy to $f_-$. Conversely \cite[3.2.1, 3.2.2]{ric17} removes higher terms with opposite signs. Thus $\lambda_c$ are dominant of frame-independent height, almost all zero. Conjugate transitions by $\rho^\vee(r)^{-1}$, scaling the field also by $r^{-1}$. Height $-j$ gains $r^j,r^{j-1}$ respectively. By closed conicity \cite[8.5.5]{ks90} take the limit as $(P_0,\phi_0)$ at unchanged height, induced from the torus without higher terms. As in \cite[Theorem~9.1.0.1 and Prop.~9.2.4.1]{fr22} simple components identify tori off $y_j$ by the simple root basis. Absorb units in frames. Then $t^{\lambda_j}$ sends $\sum_i t^{\langle\alpha_i,\lambda_j\rangle} f_i\,dt$ to $\sum_i f_i\,dt$. Conversely $\phi'\in\operatorname{SS}(K)$ mapping to $\xi$ is regular elsewhere. Its unique negative Borel puts modifications in $N^-((t))t^{\lambda'_j}T_{\rm ad}[[t]]$, simple orders $\langle\alpha_i,\lambda'_j\rangle$ by inverse transport. By \cite[3.2, (3.6)]{mv07}, $\lambda_j-\lambda'_j$ sums positive coroots. Pairing their sum with $2\rho_{\rm rt}$ gives $h(\phi_0)-h(\phi')\le0$, forcing $\lambda'_j=\lambda_j$ and intersection $\{t^{\lambda_j}\}$.

The lift is therefore isolated on the open orbits. Lemma~\ref{lem:isolated_covector} puts $0\ne\xi$ in the singular support of the Hecke image with intersection kernels, giving nonzero transverse cycles by Lemmas~\ref{lem:isolated_covector}, \ref{lem:regular_nilpotent_lagrangian}, and~\ref{lem:transverse_microstalks}. Move to any framed $x$ by connectedness upstairs (Lemma~\ref{lem:singular_support_of_products_and_pushforwards}). Fusion gives a constituent $V_0$ of $\bigotimes_j V_{\lambda_j}$ with $\mu_\xi(H_{x,V_0}K)\ne0$, the unit for no legs.

Take $K=p_*F$ for nilpotent perverse $F$ with generically regular field in $\operatorname{SS}(F)$, using $\operatorname{SS}(K)=p\operatorname{SS}(F)$ by local direct sum. Endpoint lifts by base change split $p^*H_{\bf x}K=\bigoplus_{\zeta\in\mathcal C_{\bf x}}F_\zeta$ (Lemma~\ref{lem:central_torsor_over_adjoint_bundles}). Indeed composite lifts off $D$ form a $Z$-torsor with positive monodromies the degree sums by disc frames since positions drop by coroots. Its class in $H^1(C-D,Z)\simeq H_1(C,D,Z)$ is locally constant. Replace clusters by disjoint closed discs, summing boundaries to identify $H_1(C,Z)$-torsors by the pair sequence. Along subdivided paths $l$ of $x_i$ add $l\otimes\deg V_i$ with transported coefficients, fixing classes off discs through collisions. Summands vary locally constantly (Lemmas~\ref{lem:isolated_covector} and~\ref{lem:singular_support_of_products_and_pushforwards}). At equal framed $x$ convolution \cite[5.4.2]{zhu17} preserves composite and endpoint lifts, hence classes. In degree zero tensors descend to $\widehat G$. Class zero gives unique lift off $x$ since $H^0(C-x,Z)=0$ (Lemma~\ref{lem:central_torsor_over_adjoint_bundles}), locally in families by fiberwise trivial monodromy. Reduced Grassmannians agree on the adjoint neutral component by \cite[1.3.11(1),(3),(4)]{zhu17}, identifying analytic correspondences and kernels, hence this summand with $H_{x,\bigotimes_iV_i}F$.

Pull $H_{x,V_0}K$ to the canonical lift (Lemma~\ref{lem:transverse_microstalks}), giving some $\mu(F_\zeta)\ne0$. Cellulate with sole vertex $x$, writing $-\zeta=\sum l_j\otimes z_j$ on oriented edges. Insert there simples $W_j$ of degrees $z_j$ by dominant lifts, paired with duals to preserve nonvanishing by coevaluation and trace. Move only $W_j$ along framed lifts of $l_j$. The class and boundary vanish, giving degree zero after diagram transport back. For $0\ne F\in\mathcal A_\rho$ apply this at $y$ by Lemma~\ref{lem:antitempered_without_regular_fields}. A constituent $V$ with nonzero cycles lies in $\operatorname{Ind}_{\widehat G}^{\mathcal D}V$, forcing $\mu(F)\ne0$ by the eigenmap. Exactness detects images (Lemmas~\ref{lem:regular_nilpotent_lagrangian} and~\ref{lem:transverse_microstalks}), so strict inclusions raise $\dim\mu$ and endomorphisms act faithfully.
\end{proof}

\begin{definition}\label{def:adjoint_hecke_transform}
For perverse $A\subset F\in\mathcal A_\rho$ put $A_V:=H_{y,V}A\subset F\otimes V$ by trivializing $\rho$ above the frame. Set $S(A):=\sum_{V,u}(1\otimes u)A_V$ in $F$ over $\mathcal D$-modules $V$ and $u\in V^\vee$.

For distinct simples $I_j$ in $\mathfrak h_\rho$ put $d:=\dim\mathfrak h$, $T:=\bigoplus_j I_j^{\oplus\operatorname{rank} I_j}$. Let $\mathscr P$ consist of $\widehat G$-classes with given diagram cover and adjoint systems sums of $I_j$. Set $l:=2d$, $l':=l+(2g-2)d\operatorname{rank}T$, $I:=\{1,\ldots,ll'\}$. For rank $d$ system $J$ set $L(J):=eR\Gamma(C,T^\vee\otimes J)^{\otimes I}$ with graded permutations and primitive idempotent $e\in\mathbb Q[\mathfrak S_I]$ of shape with $l$ rows of length $l'$. For $p:\mathcal B\times C^I\to\mathcal B$ put $\mathcal T M:=eRp_*(H_{I,\mathfrak h^{\boxtimes I}}M\otimes(T^\vee)^{\boxtimes I})$ by leg exchange. Use Satake and flat twists on modules, relative de Rham functions in degree $0$.
\end{definition}

\begin{lemma}\label{lem:adjoint_hecke_transform_on_eigenobjects}
For $F\in\mathcal A_\rho$ one has $\mathcal T F\simeq F\otimes L(\mathfrak h_\rho)$. On holonomic modules $\mathcal T$ preserves holonomicity and commutes with de Rham realization.
\end{lemma}
\begin{proof}
In Definition~\ref{def:adjoint_hecke_transform} exchange extends by \cite[5.4.2]{zhu17} without parity twist by even coroot orbit dimensions. Apply $e$ to the eigenmap and graded K\"unneth. On charts smooth pullback, exterior products, flat twists, projective pushforward and summands preserve holonomicity by \cite[3.2.2, 3.2.3]{htt08}. In Lemma~\ref{lem:de_rham_hecke_compatibility} the moving shift cancels $[-|I|]$ from relative functions in degree zero by \cite[1.5.28]{htt08}, compatibly with exchanges and $e$.
\end{proof}

\begin{definition}\label{def:relative_oper_coefficients_and_jets}
For $\mathcal T,H_V$ use smooth parameters $\Xi$ with derivatives only along $\mathcal B$ and legs. Let $\pi$ forget $\Xi$, $\mathcal N$ denote the nilpotent cone. On smooth charts $Y$ set $\operatorname{Ch}_\Xi M:=\operatorname{Supp}(\operatorname{gr}M)\subset T^*Y\times\Xi$ by good order filtration for coherent $M$, taking unions over cohomology. Drop point parameters. Fix framed $x_0$ with coordinate $t$ and regular oper coefficients $u_j^0$. On affine open $B\subset(C-\{x_0\})^m$, $m\ge0$, put $Y_b:=\sum_i[b_i]$, $\mathcal V_b:=\bigoplus_jH^0(C,\omega_C^{j+1}((j+1)Y_b)\otimes C_j)$ (Lemma~\ref{lem:oper_gauge}). Allow all frames, finitely many dominant weights per mark. Of $u_{j,\theta,l}:=[t^l]\theta(u_j)$ at $x_0$ for dual basis $\theta$ of degree $j$, $l\ge0$, take $u_1,\ldots,u_s$ of exponents $j_i$ with linear parts a basis of $\mathsf H^\vee$ (Lemma~\ref{lem:oper_algebra_freeness}).
\end{definition}

\begin{lemma}\label{lem:oper_coefficient_bundle}
Allowed $(u_j-u_j^0)_j$ lie in a bundle $\mathcal V=(\mathcal V_b)_{b\in B}$ with regular jets at $x_0$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:relative_oper_coefficients_and_jets} unmarked jets span by injectivity of completion on the connected curve (Lemma~\ref{lem:oper_algebra_freeness}). Upstairs degrees $\ge(j+1)|\Delta|(2g-2)$ exceed canonical degree. Duality and trace kill $H^1$, giving base change at collisions. Lemmas~\ref{lem:oper_gauge} and~\ref{lem:oper_extension_at_marks} cancel inhomogeneous terms and bound poles by $j+1$. Jets at $x_0$ are linear since graphs miss it.
\end{proof}

\begin{lemma}\label{lem:evaluation_modules_at_colliding_marks}
For smooth affine $\Theta$, lifts $x_i:\Theta\to C-\{x_0\}$ allowing collisions and $G_{\rm split}$-modules $V_i$ put $W:=\mathcal L^{-1}\otimes\bigotimes_i V_i(\mathcal E_{x_i})$, $P_\Theta:=\operatorname{Ind}(W)$. Align frames by diagrams on $X_b:=\{x_i(b)\}$. For dominant $\nu$ set $(P_\nu,A_\nu):=(P_{X_b,\nu},A_{X_b,\nu})$, $M_\nu:=\bigotimes_{x\in X_b}\operatorname{Hom}_{G_{\rm split}}(V_{\nu_x},\bigotimes_{i:x_i(b)=x}V_i)$. $P_\Theta$ is flat over $\Theta$ with fiber $\bigoplus_\nu P_\nu\otimes M_\nu$. Dense closed fibers detect endomorphisms.
\end{lemma}
\begin{proof}
On affine charts Lemma~\ref{lem:vertical_spencer_resolution} filters $P_\Theta$ compatibly with base change, graded by $W$ on Higgs fields times $\Theta$, hence flat. Group by semisimplicity. Flat graded pieces detect leading differences on fibers. Embed symbols in a free module. In entries $\sum f_l\otimes a_l$ with independent Higgs functions $f_l$, reducedness and density kill each $a_l$. Descend in order.
\end{proof}

\begin{lemma}\label{lem:oper_jet_operators}
The $u_{j,\theta,l}$ act by commuting operators on $P_\Theta$ and through $A_\nu$ on $P_\nu\otimes M_\nu$. Their degree $j+1$ symbols are the corresponding Hitchin coefficients at $c\phi$.
\end{lemma}
\begin{proof}
In common \'etale frames at graphs insert the critical center (Lemmas~\ref{lem:divisor_frames_and_principal_parts} and~\ref{lem:vacuum_insertions}). By Lemmas~\ref{lem:vacuum_insertions} and~\ref{lem:global_oper_algebra_action} and naturality this acts via $A_\nu$ on $P_\nu$ alone, invariant under diagram shifts. Use Lemma~\ref{lem:evaluation_modules_at_colliding_marks} for descent and commutation, Lemma~\ref{lem:hitchin_symbols} for symbols.
\end{proof}

\begin{lemma}\label{lem:hecke_transforms_and_derived_tensor}
$H_V,\mathcal T$ commute with sums and derived tensor over commuting algebras. For projective $\Xi$ they commute with $R\pi_*$ after bundle twists on $\Xi$.
\end{lemma}
\begin{proof}
For Definition~\ref{def:relative_oper_coefficients_and_jets} iterate one leg by convolution. Smooth pullback, exterior kernels, flat twists and summands are exact up to shift. Projective image uses closed image, relative de Rham and finite affine \v Cech \cite[1.5.28]{htt08}. These bounded operations preserve sums, hence tensor by free resolutions. Affine projection forgets parameters. Glue by \v Cech.
\end{proof}

\begin{lemma}\label{lem:relative_hecke_amplitude}
On quasi-compact opens $U$, $\mathcal T,H_V$ preserve relative $D^b_{\rm coh}$ and use a quasi-compact input $U'$ with uniform finite amplitude.
\end{lemma}
\begin{proof}
Bounded positions are projective over target charts (Lemma~\ref{lem:covectors_under_hecke_modifications}), bounding inputs backwards over finitely many legs. The finite chart computation in Lemma~\ref{lem:hecke_transforms_and_derived_tensor} bounds amplitude. With all derivatives, exterior products and smooth pullbacks preserve coherence by product filtrations, projective image by \cite[2.5.1]{htt08}. Induction $D_\Xi\otimes_{\mathcal O_\Xi}(-)$ to all operators commutes with these operations by the right derivative basis and linearity over the parameter ring (Lemma~\ref{lem:localization_and_hecke_modification}). It is faithfully exact. It preserves and detects coherence on noetherian charts since finitely many generators use finitely many coefficients.
\end{proof}

\subsection{Oper flags, connected fibers and generation}\label{subsec:oper_flags_and_generation}

\begin{lemma}\label{lem:constancy_in_families_of_oper_flags}
For the flat bundle $D$ of $\rho$ take $\mathcal A_\rho^1$ of nilpotent holonomic modules with independent $H_VM\simeq M\boxtimes V_D$ per $\mathcal D$-module class and maps respecting them. Take an oper flag on $O\subset C\times S$, $O^c$ finite over a smooth connected projective curve $S$. At $b\in S$ use $O_b$, types $\lambda_x(b)$ on $Y_b$, character $\chi_b$, $M_b^\circ:=P_{Y_b,\lambda(b)}\otimes_{A_{Y_b,\lambda(b)}}\mathbb C_{\chi_b}$ and specialization $F_b$ (Definition~\ref{def:specialization_of_localized_oper_modules}). Then all $M_b^\circ$ are isomorphic in $\mathcal A_\rho^1$, and all $F_b$ in $\mathcal A_\rho$.
\end{lemma}
\begin{proof}
Adjoint exactness and detection (Lemmas~\ref{lem:perverse_exactness_of_hecke_functors} and~\ref{lem:faithfulness_of_the_microstalk}) need only independent one-leg maps. Thus their Betti category is abelian with length $\le\dim\mu$, and the forgetful functor from $\mathcal A_\rho$ is full by convolution and summands. On perverse cohomologies of bounded nilpotent complexes with these maps $d=1$ (Lemma~\ref{lem:determinant_endomorphism}), so both shifted functors respect truncations by Lemma~\ref{lem:perverse_exactness_of_hecke_functors}. Exact faithful de Rham realization (Lemmas~\ref{lem:de_rham_exactness}, \ref{lem:de_rham_hecke_compatibility}, and~\ref{lem:adjoint_hecke_transform_on_eigenobjects}) transfers kernels, lengths and cohomology to $\mathcal A_\rho^1$ with module shifts. By Lemmas~\ref{lem:oper_from_borel_reduction}, \ref{lem:perverse_eigensheaves_from_opers}, and~\ref{lem:hecke_isomorphisms_across_marks}, $M_b^\circ$ realizes $F_b$, is simple since $\dim\mu=1$ and carries $\beta_{b,V}:H_V(M_b^\circ)\simeq M_b^\circ\boxtimes V_D$.

Properness extends the flag in codimension one. Simple terms vanish only over $O^c$, other negative terms everywhere by density. Normalize $S$ to split the generic framed zeros. Properness gives sections, one $x_i$ per diagram orbit, with fixed types $\lambda_i$ away from collisions and finitely many exceptions (Lemma~\ref{lem:oper_from_borel_reduction}). In Lemma~\ref{lem:evaluation_modules_at_colliding_marks} use affine $\Theta\subset S$, $x_0\times\Theta\subset O$, $V_{\lambda_i}$ at generically distinct framed $x_i$ off $O$. For Taylor coefficients $u$ at $x_0$ of flag value $\zeta_u$ set $P':=P_\Theta/\sum_u(u-\zeta_u)P_\Theta$, $Q:=P'/K$ for base torsion $K$, $(P_\Theta)_b\xrightarrow{t_b}P'_b\xrightarrow{s_b}Q_b$ the projections. Put $N_b:=M_{\lambda(b)}$ if $Y_b\subseteq X_b$, else $0$. On $O_\Theta:=O\cap(C\times\Theta)$ let $q_V,p_V$ denote passage to $H_V(Q)$ and flag evaluation (Lemma~\ref{lem:localization_and_hecke_modification}). The $\zeta_u$ are regular by Lemma~\ref{lem:oper_gauge}, so $P'$ is coherent by noetherianity. In its quotient filtration (Lemma~\ref{lem:evaluation_modules_at_colliding_marks}) the symbols of Lemma~\ref{lem:oper_jet_operators} vanish. They give Hitchin coordinates at $c\phi$, $c\ne0$, hence nilpotence by Lemma~\ref{lem:hitchin_flatness_along_nilpotents}. Taylor specialization on $A_\nu$ gives zero or a character (Lemmas~\ref{lem:evaluation_modules_at_colliding_marks}, \ref{lem:oper_jet_operators}, and~\ref{lem:global_oper_algebra_action}). Off $X_b\cup Y_b$ connectedness recovers coefficients from jets (Lemma~\ref{lem:oper_coefficient_bundle}). Leading terms give $Y_b\subseteq X_b$, $\nu=\lambda(b)$ (Lemma~\ref{lem:oper_extension_at_marks}). For this flag character remove zero weights (Lemma~\ref{lem:oper_extension_at_marks}) to get $P'_b=M_b^\circ\otimes N_b$.

On affine $Y$ with quasi-projective parameters, ample twists extend generators for good filtrations (Definition~\ref{def:relative_oper_coefficients_and_jets}). The relative characteristic variety is intrinsic by \cite[\S2.1, p.~612]{bvv24} on affine charts. It pulls back smoothly since projections and \'etale maps give graded flat pullback, new symbols zero by differentiation. By generic freeness of the graded module \cite[6.9.2]{gro65}, the filtration splits on a dense principal open of each affine curve chart. Dense closed fibers detect sections there, hence everywhere for flat modules by torsion freeness. If all closed fibers vanish, finite generation leaves torsion killed by a product of maximal ideals acting surjectively, hence zero. Choose local framed $x_0\in O_b$. On overlaps Lemma~\ref{lem:oper_jet_operators} and equality of surviving characters give both relations on both quotients fiberwise, hence globally by torsion freeness. Thus $Q$ glues, coherent and flat with $\operatorname{Ch}_S Q\subset\mathcal N\times S$. Generic distinctness and finitely generated torsion on a finite base cover and countably many charts give $s_b$ invertible, $\dim N_b=1$ off a countable set (Lemma~\ref{lem:quasi_affine_frame_bundles}). Flatness gives $0\to K_b\to P'_b\to Q_b\to0$, holonomic with realizations in $\mathcal P_d$ as subquotients of sums of $F_b$ (Lemmas~\ref{lem:higher_tor_support} and~\ref{lem:perverse_exactness_of_hecke_functors}). For $\mathcal D$-modules $V$, $H_V$ and $(-)\boxtimes V_D$ preserve holonomicity (Lemma~\ref{lem:adjoint_hecke_transform_on_eigenobjects}) and exactness (Lemmas~\ref{lem:de_rham_hecke_compatibility}, \ref{lem:perverse_exactness_of_hecke_functors}, and~\ref{lem:de_rham_exactness}). On leg discs both realize as $p^*A[1]$ for perverse $A$, excluding punctual quotients and subobjects (Lemma~\ref{lem:hecke_isomorphisms_across_marks}). For $A^i:=H^i(H_VQ)$, locally bounded coherent by Lemma~\ref{lem:relative_hecke_amplitude}, the parameter resolution embeds $A^i_b$ in $H^i(H_V(Q_b))$ with cokernel $\operatorname{Tor}_1^{\mathcal O_S}(A^{i+1},\mathbb C_b)$. Thus $A^i=0$ for $i\ne0$ by the fiber test, degrees $-1,0$ giving flatness and base change, clear for products.

On $O_\Theta$, Lemma~\ref{lem:localization_and_hecke_modification} specializes to the sum with multiplicities even at collisions. Right $\Xi$-flat terms and cohomology give Koszul base change in Lemma~\ref{lem:localization_and_hecke_modification}. The reduced differential commutes with left coordinates and derivatives, splitting into translates of its restriction to the common kernel of left minus right coordinates, computing localization with $W_b$. Apply naturality under diagonal decomposition off marks (Lemmas~\ref{lem:vacuum_insertions} and~\ref{lem:localization_and_hecke_modification}). Horizontal flag evaluation gives $V_D$. Projection to $Q\boxtimes\mathcal O_C$ respects evaluation fiberwise by insertion at this character (Lemmas~\ref{lem:oper_jet_operators} and~\ref{lem:global_oper_algebra_action}), hence globally by flatness. Tensor by $V_{\mathfrak z}$ for the surjection $p_V$. On $O_b$ the splitting and Lemma~\ref{lem:hecke_isomorphisms_across_marks} at $\chi_b$ give $(p_V)_b=(s_b\boxtimes1)(\beta_{b,V}\otimes1_{N_b})H_V(t_b)$ after removing zeros (Lemma~\ref{lem:localization_and_hecke_modification}). By Lemma~\ref{lem:relative_hecke_amplitude}, $(q_V)_b=H_V(s_b)H_V(t_b)$, onto by exactness for $s_b$ and character specialization for $t_b$. Thus fiber kernels agree for invertible $s_b$. Testing maps and cokernels gives $\ker q_V=\ker p_V$ and $q_V$ onto. The resulting $\beta_V:H_V(Q)\simeq Q\boxtimes V_D$, $\beta_Vq_V=p_V$, glues by fiber agreement and flatness.

Flatness excludes boundary subobjects, right exactness and punctual exclusion rule out boundary quotients. Pull back the graph (Lemma~\ref{lem:hecke_isomorphisms_across_marks}) for the unique extension, coherent by quasi-compactness and noetherianity. Cancel $H_V(t_b)$ for compatibility with $s_b$ on $O_b$, then use uniqueness. Thus $Q_z$ in $\mathcal A_\rho^1$ is a quotient of copies of $M_z^\circ$, isomorphic to $M_z^\circ$ off a countable set. For divisors $a$ on $S$, Lemma~\ref{lem:hecke_transforms_and_derived_tensor} gives one-leg maps on $R\pi_*Q(a)$. On affine charts twist a good filtration of $Q$ and take cohomology images, exhaustive by finite affine \v Cech. Exact sequences give graded subquotients of $R^i\pi_*((\operatorname{gr}Q)(a))$, coherent by projectivity on $T^*Y$ with support in $\mathcal N_Y$ of dimension $\le\dim Y$ (Lemma~\ref{lem:isotropic_nilpotent_strata}), hence holonomicity and nilpotence. The Euler class $c(a)\in K_0(\mathcal A_\rho^1)$ depends only on $\mathcal O_S(a)$. By flatness the point sequence gives $c(a)-c(a-z)=[Q_z]$, so $c-c(0)$ is additive and kills degree zero by divisibility and freeness on simples. Uncountability gives a simple class, hence $Q_z\simeq M_z^\circ$ everywhere. Apply realization, fullness and surjective base change.
\end{proof}

\begin{definition}\label{def:opers_with_minuscule_marks}
Let $C_{\min}\to C$ label nonzero dominant minuscule weights, $U_n\subset\operatorname{Sym}^n C_{\min}$ the locus of $y=\sum_i(x_i,\lambda_i)$ with distinct $x_i$, $n>0$. Let $\operatorname{Op}_n^\circ$ classify regular connections with Borel flags of these types. Use $f=f_-$ and differences at $Y:=\sum_i[x_i]$ (Lemma~\ref{lem:oper_gauge} and Definition~\ref{def:relative_oper_coefficients_and_jets}). For $H:=\widehat G$ of Lemma~\ref{lem:irreducible_betti_monodromy} use pinned $B=TN$, roots $\Phi$, simples $\alpha_j$, Weyl group $W$ and diagram twists split on $\widetilde C_*$. Set $\omega:=\omega_C$, $\mathsf X:=X_*(T)$, $\mathsf X_0:=\sum_j\mathbb Z\alpha_j^\vee$, $\Omega:=W\rtimes\Delta$, $M:=\{\lambda\in\mathsf X-\{0\}:|\langle\alpha,\lambda\rangle|\le1,\ \alpha\in\Phi\}$. Grade by $\varrho$ with $\langle\alpha_j,\varrho\rangle=1$.
\end{definition}

\begin{lemma}\label{lem:determinant_characters_and_minuscule_weights}
Set $C_I:=\widetilde C_*\times^\Delta I$ for tips in Definition~\ref{def:trace_enlargement}. On central $C_0$ take $\nu_i$ dual to $\epsilon_i$. Set $\epsilon'_i:=-\epsilon_i+\sum_{j\ne i}\epsilon_j$ in $D_4$ and $2\epsilon_i-\epsilon_j$ in $E_6$ for $j\ne i$. The $\epsilon'_i$ give a permutation basis for $X^*(T)$ with $\sum_j\langle\epsilon'_j,\nu_i\rangle=1$. The induced map on central bundles is a degree-preserving finite \'etale torsor under $H^1(C_*,Z(G))$. $M$ generates $\mathsf X$ with $W$-orbits indexed by nonzero classes modulo $\mathsf X_0$ and permuted transitively by $\Delta$. Thus $C_{\min}$ is connected.
\end{lemma}
\begin{proof}
Tips exhaust nonzero classes of $(\mathbb Z/2)^2$ or $\mathbb Z/3$ (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}). Descent requires equal coefficients mod two or three. Determinants equal the indices four and three. Unit column sums preserve degree since both tori come by restriction from connected $C_I$ (Lemma~\ref{lem:monodromy_for_varying_forms}). For kernel $Z(G)$, Lemma~\ref{lem:central_torsor_over_adjoint_bundles} kills obstruction and stabilizer. Apply Lemma~\ref{lem:finite_dynkin} to the dual system in Definition~\ref{def:opers_with_minuscule_marks}. Differences $\lambda-s_\alpha\lambda$ give all coroots by transitivity. Apply Lemmas~\ref{lem:monodromy_for_varying_forms} and~\ref{lem:irreducible_betti_monodromy} for monodromy.
\end{proof}

\begin{lemma}\label{lem:regular_slice_and_discriminant}
In Definition~\ref{def:opers_with_minuscule_marks} put $d:=(g-1)\dim H$, $\mathfrak s:=\ker\operatorname{ad}e$, $S:=f_-+\mathfrak s$, $\mathfrak c_\omega:=\bigoplus_{j>0}\omega^{j+1}\otimes C_j$, $\mathcal H_0:=H^0(C,\mathfrak c_\omega)$, $E_0:=\varrho(\omega)\times^T H$, $\phi_h:=f_-+h$ for $h\in\mathcal H_0$. Take $\delta$ on $\mathfrak h//H=\mathfrak t/W$ by $\prod_{\alpha\in\Phi}\alpha$, $C^h:=C-V(\delta(h))$, $\mathcal H^\diamond$ given by $0\ne\delta(h)$ with simple zeros. Conjugation gives $N\times S\simeq f_-+\mathfrak b$ and a smooth surjection $H\times S\to\mathfrak h_{\rm reg}$. Over $\mathfrak h_{\rm reg}$ the Borel incidence pulls back $\mathfrak t\to\mathfrak t/W\simeq\mathfrak h//H\simeq S$. $\dim\mathcal H_0=d$, point evaluations are onto and $\mathcal H^\diamond$ is dense open.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:regular_nilpotent_lagrangian}, $\mathfrak b=[f_-,\mathfrak n]\oplus\mathfrak s$. Use \cite[(3.1.1), 3.2.1--2, 3.3.1, 3.5.3]{ric17} with signs reversed. Diagrams and $a\operatorname{Ad}(\varrho(a))$ give invariants in $\mathcal H_0$ with $\phi_h$ over $h$. Upstairs the Serre dual bundles for $\omega^{j+1}\otimes C_j(-x)$ split in degree $|\Delta|(1-j(2g-2))<0$. Thus $H^1=0$, giving evaluation. Use Lemma~\ref{lem:hitchin_flatness_along_nilpotents} for dimension. Root hyperplanes have multiplicity and generic ramification two. The discriminant thus pulls back smoothly to a reduced divisor on $\mathcal H_0\times C$, proper and generically \'etale over $\mathcal H_0$ by generic smoothness off the smaller singular locus. The curve derivative cuts out the excluded branch image.
\end{proof}

\begin{lemma}\label{lem:local_cameral_ramification}
At a transverse discriminant crossing the cameral cover is smooth with reflection inertia and one vanishing root pair (\cite[Prop.~4.2]{n06}, \cite[proof of 4.6.3]{n10}). Put $R:=\mathbb C[[t]]$, $K:=\mathbb C((t))$, $T(K)_{\rm bdd}$ maximal bounded for $K$-tori. For $v\in\mathfrak h(R)$ with $\operatorname{ord}_t\delta(v)\le1$ use $T_v:=Z_{H_K}(v)$, $T_v^0:=\bigcap_\chi\ker(\operatorname{ord}_t\circ\chi|_{T_v(K)})$ for geometric characters. $v(0)$ is regular and $\operatorname{Ad}(a^{-1})v$ is integral iff $a\in T_v(K)H(R)$. $T_v^0=T_v(K)\cap H(R)$. The torus splits over $K$ for unit discriminant. For order one it splits over $K(\sqrt t)$ with inertia a root reflection.
\end{lemma}
\begin{proof}
Unit discriminant gives regular semisimple reduction. At a simple zero any rank drop of $\operatorname{ad}v$ is at least two by orbit parity, forcing the degree-$\operatorname{rank}H$ characteristic coefficient $\pm\delta(v)$ into $(t^2)$. Smooth conjugation to the same slice point (Lemma~\ref{lem:regular_slice_and_discriminant}) gives the coset identity. Thus $v$ is regular with local cameral rings $R$ or $R[t^{1/2}]$, respectively. By \cite[11.6]{dg02} its centralizer consists of equivariant torus maps with $\alpha=1$ on reflection divisors. Unit character values suffice and are necessary since there $s_\alpha(a)=a$ gives $\alpha^\vee(\alpha(a))=1$. Conjugate $\alpha$ to a simple root. A neighbor pairs to $-1$ in $D_4,E_6$, so $\alpha(a)=1$.
\end{proof}

\begin{lemma}\label{lem:cameral_cover_connectedness}
For $h\in\mathcal H^\diamond$ let $\widetilde C_h$ be the smooth completion of the cover of $C^h$ by diagram frames and lifts of $h(x)$ to $\mathfrak t\otimes\omega_x$. Put $C_h:=(\widetilde C_h\times M)/\Omega$, $\lambda_c:=[c,\lambda]$, $g_{\min}:=g(C_h)$. $\widetilde C_h$ is connected with group $\Omega$ and nontrivial stabilizers precisely $\langle s_\alpha\rangle$, $\alpha\in\Phi$.
\end{lemma}
\begin{proof}
Over the connected diagram cover use Lemma~\ref{lem:local_cameral_ramification} for smoothness and inertia. Each root has a zero on each component by positive degree. Its reflection thus fixes a point, preserving that component by smoothness. Now $W$ acts transitively.
\end{proof}

\begin{lemma}\label{lem:connection_stack_smoothness}
Let $\mathcal S^\natural$ classify $H$-bundles with $z$-connection $\nabla=z d_C+A$, $z\in\mathbb A^1$, with $z^{-1}\nabla$ relatively irreducible off zero (Lemma~\ref{lem:irreducible_betti_monodromy}), characteristic in $\mathcal H^\diamond$ at zero. Use fibers $\mathcal S,\mathcal Z$ at $1,0$. Over the generic point of the diagram cover no proper parabolic Lie algebra contains a field in $\mathcal Z$. Over $C$ its automorphism group is trivial. $\mathcal S^\natural$ is open in the stack of $z$-connections, locally of finite type, with $\mathcal S^\natural|_{\mathbb G_m}=\mathcal S\times\mathbb G_m$. It is Deligne--Mumford and smooth over $\mathbb A^1$ of relative dimension $2d$.
\end{lemma}
\begin{proof}
Cartan lifts identify the generic centralizer with $T$ independently of conjugator. Full Weyl monodromy by Lemma~\ref{lem:cameral_cover_connectedness} excludes proper parabolics containing it over the diagram cover. Automorphisms give torus elements $a$ with characters units on $\widetilde C_h$ by Lemma~\ref{lem:local_cameral_ramification}, hence constant. Thus $a$ is $W$-fixed and $\alpha^\vee(\alpha(a))=1$ for all roots, giving $a=1$ by primitivity and adjointness. Use density and characteristic-zero smoothness. Apply \cite[Theorem~1.3]{hr19} to the classifying stack, \cite[5.8]{nit05} to symbol-$z$ Atiyah lifts. Delete the closed complement of $\mathcal Z$ at zero (Lemma~\ref{lem:regular_slice_and_discriminant}). For diagram-stable proper standard $P$ take projective Quot of degree-zero quotients of $\mathfrak h_E$ of rank $\dim H-\dim P$ \cite[5.14]{nit05}. Kernel preservation is closed by the second fundamental form into the flat quotient after high twist. On its locally free locus failure of type $P$ is open by orbit projectivity, hence projects openly. Off zero preserved quotients are bundles since torsion has derivation-stable annihilator. Horizontal reductions give degree-zero quotients. At zero self-normalization forces generic parabolics to contain the field, contradicting full Weyl monodromy. Delete closed images and divide by $z$ off zero. At zero use triviality of automorphisms. Elsewhere invariance of a parabolic gives a horizontal reduction by GAGA. Thus Lemma~\ref{lem:irreducible_betti_monodromy} kills infinitesimal stabilizers. Fix lifted $z$. For square-zero extensions linearized triple overlap and gauge errors define a total two-cocycle of $\mathfrak h_E\xrightarrow{\nabla_{\rm ad}}\mathfrak h_E\otimes\omega$ modulo coboundaries. Degrees two and one govern obstructions and deformations. Killing and Serre duality pair degrees two and zero perfectly since the pairing sum is $z$ times an exact differential of zero residue. Apply Riemann--Roch.
\end{proof}

\begin{lemma}\label{lem:marked_oper_dimension_bound}
For $y\in U_n$ put $D_j:=\sum_i\langle\alpha_j,\lambda_i\rangle x_i$ in local frames, $\alpha_j(E_y):=\omega(-D_j)$. Let $P_n$ classify $B$-bundles with torus identified with $E_y$ and $z$-connection on the induced $H$-bundle equal modulo $\mathfrak b$ to $\sum_j f_j$ with canonical sections of $\mathcal O(D_j)$. In $P_n^\diamond$ impose $z=0$, $h\in\mathcal H^\diamond$, $x_i\in C^h$. For dominant $\lambda\in M$ let $\mathfrak p_\lambda$ consist of $\mathfrak t$ and root spaces pairing $\le0$ with $\lambda$. $P_n/U_n$ is affine of finite type. Every component meets $z=0$ and has dimension $\ge d+n+1$.
\end{lemma}
\begin{proof}
Allow Borel poles on large ample $A$. Keep bundle heights $\le m$ and connection heights $<m$, starting on $\mathbb A^1\times U_n$ at $m=0$. For $V_j:=(\mathfrak h_j)_{E_y}$, lifts at $m\ge1$ use $K_m:=[V_m\xrightarrow{[-,f_-]}V_{m-1}\otimes\omega(A)]$ in degrees $0,1$ by Lemma~\ref{lem:connection_stack_smoothness} since derivatives preserve height. Generic injectivity (Lemma~\ref{lem:regular_slice_and_discriminant}) and Serre vanishing give fiberwise $\mathbb H^0=\mathbb H^2=0$. Invertible minors in the acyclic twist and divisor presentation leave a bundle in degree one, so lifts form a smooth affine tower of vector bundle torsors. Riemann--Roch gives $-\sum_m\chi(K_m)=d+\deg A\dim\mathfrak b$ by telescoping degrees ($\deg V_0=0$) and $\dim H=\dim\mathfrak b+\dim\mathfrak n$. Polar parts transform adjointly by regularity of gauge derivatives, giving $\deg A\dim\mathfrak b$ equations, hence the bound and affineness.

Scale connection and $z$ by $a$, torus frame by $\varrho(a)$, fixing simple sections and scaling stage differences by $a^m$. Over affines homogenize to $Lv+rb$. Exact sections and torus invariants lift $r=1$ equivariantly. Nonnegative grading makes $z$ a nonunit per stable component.
\end{proof}

\begin{lemma}\label{lem:minuscule_divisors_and_flatness}
Over $(h,y)$ the zero fiber of $P_n$ classifies parabolics of type $\mathfrak p_{\lambda_i}$ containing $\phi_h(x_i)$ at the marks. It is quasi-finite over $\mathcal H_0\times U_n$. $P_n^\diamond$ is smooth irreducible of dimension $d+n$. Its fiber over $h$ consists of divisors of degree $n$ on $C_h$ with distinct images in $C^h$. $P_n$ is integral and flat over $\mathbb A^1$. Its zero fiber is integral with dense open $P_n^\diamond$.
\end{lemma}
\begin{proof}
Off marks the torus frame in Lemma~\ref{lem:marked_oper_dimension_bound} recovers the pair by Lemma~\ref{lem:regular_slice_and_discriminant}. In a $dt$ frame use $ut^\lambda$ modulo $B(\Lambda[[t]])$ with $u\in N(\Lambda((t)))$. Regularity for $b:=\operatorname{Ad}(u^{-1})(f_-+h)-f_-$ requires integral toral terms and $t^{\langle\beta,\lambda\rangle}\mid b_\beta$ on positive roots. Thus $b$ and hence $u$ are integral. As exponents are $0,1$ this means $\phi_h(x)\in\operatorname{Ad}(u(0))\mathfrak p_\lambda$. By Lemma~\ref{lem:dual_levi} conjugation divides only pairing-one coordinates by $t$. Frames thus agree modulo precisely $Z_N(\lambda)$ at zero. Order pairing-zero roots last, lift representatives constantly and glue by \cite[th\'eor\`eme de descente]{bl95}. This open orbit ($\mathfrak n+\mathfrak p_\lambda=\mathfrak h$) contains all geometric solutions. Use $N$ to move a Cartan common to the parabolic and $B$ to $T$. Nonzero simple negative terms persist, forcing the opposite Borel and thus $\mathfrak p_\lambda$. Each contains a Borel through the element, finitely many by Lemma~\ref{lem:regular_slice_and_discriminant}. By Lemmas~\ref{lem:cameral_cover_connectedness} and~\ref{lem:determinant_characters_and_minuscule_weights}, $C_h$ is the smooth connected quotient by a label stabilizer. All reflections are conjugate. Each of the $|\Phi|(2g-2)$ branch points contributes $|M\setminus M^{s_\alpha}|/2$, so Riemann--Hurwitz gives $g_{\min}=1+(g-1)(|M|+|\Phi||M\setminus M^{s_\alpha}|/2)$ independently of $h$. Regular semisimple Borels are \'etale Cartan lifts (Lemma~\ref{lem:regular_slice_and_discriminant}). Parabolics retain the label $\tilde\lambda\in W\lambda$ in the centralizer with nonpositive root spaces, respecting scaling and diagrams (Lemma~\ref{lem:cameral_cover_connectedness}). Their incidence is a Lie algebra bundle of dimension $\dim H$ with tangent kernel $\ker(\operatorname{ad}v|\mathfrak h/\mathfrak p)=0$ over $v$. Thus geometric bijectivity of \'etale covers suffices. Use the parabolic description at ordered marks and descend. Projection to $\mathcal H^\diamond$ is smooth of relative dimension $n$ with irreducible nonempty fibers by connectedness of $C_h$, so distinct component images would disconnect the base of Lemma~\ref{lem:regular_slice_and_discriminant}.

By Lemma~\ref{lem:marked_oper_dimension_bound} and quasi-finiteness each component meets $z=0$, with dimension $\ge d+n+1$ overall and $\le d+n$ there. Codimension makes the polar equations followed by $z$ regular. Thus the zero fiber is Cohen--Macaulay, pure of dimension $d+n$. Outside $P_n^\diamond$ it maps quasi-finitely to a proper closed subset. Hence the smooth open gives integrality by density and generic reducedness. In affine charts remove maximal $z$-powers from zero divisors by nonnegative grading, contradicting integrality modulo $z$. Charts meet by connectedness of $C_{\min}$ and general discriminants avoiding marks (Lemma~\ref{lem:regular_slice_and_discriminant}). Torsion freeness over $\mathbb C[z]$ gives flatness.
\end{proof}

\begin{lemma}\label{lem:projective_closure_of_marked_opers}
Over $\mathcal S^\natural$ let $Q_n$ classify lines $L\subset\bigwedge^{\dim B}\mathfrak h_E$ of degree $d_n:=\langle2\rho_{\rm rt},(2g-2)\varrho-\sum_i\lambda_i\rangle$ with flat quotient. Let $B_n$ be the reduced closure of $P_{n,\mathcal S}:=P_n|_{\mathcal S^\natural}$ in $Q_n\times\operatorname{Sym}^n C_{\min}$ via Borel Lie determinants and marks. Normalize $B_n,\overline{\operatorname{Op}}_n:=B_n|_{z=1}$ to $\widetilde B_n,N_n$ respectively. $B_n$ is integral, projective on charts over $\mathcal S^\natural$, and $P_{n,\mathcal S}\to B_n$ is a monomorphism.
\end{lemma}
\begin{proof}
Summing positive roots over the cover and dividing by its degree fixes $d_n$ (Lemma~\ref{lem:determinant_characters_and_minuscule_weights}). The Pl\"ucker stabilizer $B$ recovers flags and simple terms recover frames on the integral open (Lemma~\ref{lem:minuscule_divisors_and_flatness}). Use \cite[5.14]{nit05} over the projective symmetric power.
\end{proof}

\begin{definition}\label{def:oper_degeneration_over_a_trait}
Take a discrete valuation ring $A$ mapping to $Q_n\times\operatorname{Sym}^n C_{\min}$ over $\mathcal S^\natural$ with generic lift to $P_{n,\mathcal S}$. Split the divisor into sections $(x_i,\lambda_i)$ after finite extension. Denote the special curve by $C_0$, the failure locus of $L$ to be a subbundle by $\Theta$.

In Definition~\ref{def:opers_with_minuscule_marks} put $R_M:=\ker(\mathbb Z[M]\to \mathsf X)$ via $[\lambda]\mapsto\lambda$, $R'_M:=\sum_{w\in\Omega}(w-1)R_M+\sum_{\alpha\in\Phi}(R_M\cap(1-s_\alpha)\mathbb Z[M])$. Degree sums coefficients. For $h\in\mathcal H^\diamond$ let $T_h$ centralize $\phi_h$ over $F:=\mathbb C(C)$. At $x$ in a local frame of $E_0$ with parameter $t$ put $Q_x:=T_h(K)/T_{\phi_h}^0$ dividing by $dt$. For $a\in\bigoplus_xQ_x$ let $E_0(a)$ modify $(E_0,\phi_h)$ by frame cosets $a_xH(R)$. The map $\operatorname{Res}_{\mathbb C(C_h)/F}\mathbb G_m\to T_h$ via $\mathbb Z[M]\to\mathsf X$ induces $\psi:=\bigoplus_x\psi_x$ by orders, $\psi_x:\operatorname{Div}_x(C_h)\to Q_x$. Set $m_c:=\sum_\lambda m_\lambda\lambda_c$ for $m=\sum_\lambda m_\lambda[\lambda]$.
\end{definition}

\begin{lemma}\label{lem:eigenobject_independence_of_flag}
Generic oper flags exist in Definition~\ref{def:generic_oper_flags} and yield isomorphic objects in $\mathcal A_\rho^1,\mathcal A_\rho$.
\end{lemma}
\begin{proof}
Fix $n\ge2g_{\min}+1$. In Definition~\ref{def:oper_degeneration_over_a_trait} flatness gives special injectivity, hence finite $\Theta$. Off $\Theta$ closedness (Lemma~\ref{lem:projective_closure_of_marked_opers}) and density leave only negative simple terms modulo $\mathfrak b$. In diagram frames extend $\alpha_j(E_B)^{-1}\otimes\omega$ by divisor closure on the regular surface, sections by normality. An identically zero component on the geometric special curve upstairs gives, via nonzero indices, a diagram-stable generically preserved proper parabolic (Lemma~\ref{lem:oper_from_borel_reduction}). Use Lemma~\ref{lem:connection_stack_smoothness} at zero, else proper extension, density and relative irreducibility. Descend to finitely generated subfields of $\mathbb C$. Thus the divisors are $D_j$ of Lemma~\ref{lem:marked_oper_dimension_bound} with no vertical part. Extend the special flag by properness. In \'etale frames similarly extend fundamental highest lines $\ell_k$ of the simply connected cover and their maps by normality. Saturating on $C_0$ adds the common coordinate orders $m_{k,x}\ge0$. Thus
$\nu_x:=\sum_{x_i(0)=x}\lambda_i-\sum_k m_{k,x}\alpha_k^\vee$ is dominant since its simple pairings are the saturated component orders by fundamental weight expansion. Without marks $2\rho_{\rm rt}$ gives $0\le-2\sum_k m_{k,x}$. With one mark minimality forces equality $\nu_x=\lambda_i$ (Lemmas~\ref{lem:finite_dynkin} and~\ref{lem:determinant_characters_and_minuscule_weights}). In either case all $m_{k,x}=0$, so the closed product embedding extends the flag with determinant $L$ by extension of line isomorphisms. Over $U_n$ this rules out $\Theta$ and uniquely extends torus frames. Descend subbundle and Cartier conditions faithfully flatly. Thus Lemma~\ref{lem:projective_closure_of_marked_opers} gives a proper monomorphism by the valuative criterion, identifying $P_{n,\mathcal S}$ with $B_n$ there. Reach boundary points on normalized curves from this open after field extension. Off the universal divisor, finite over $B_n$, simple negative components are units, the rest modulo $\mathfrak b$ zero, universally by openness and reducedness.

At $h$ the pairs in $\mathcal Z$ form $(\bigoplus_xQ_x)/T_h(F)$. Tsen and \cite[1.9]{ste65} split the generic isomorphism torsor with the canonical pair. Frames give finitely supported cosets (Lemma~\ref{lem:local_cameral_ramification}) glued as in Definition~\ref{def:oper_degeneration_over_a_trait} by \cite[th\'eor\`eme de descente]{bl95}. Rational centralizers extend exactly for matching cosets. At each mark of Lemma~\ref{lem:minuscule_divisors_and_flatness} split the canonical centralizer by $k\in H(R)$ carrying $\lambda$ to $\tilde\lambda$. Since $k(0)^{-1}u(0)$ stabilizes $\mathfrak p_\lambda$, $ut^\lambda H(R)=kt^\lambda H(R)=t^{\tilde\lambda}H(R)$ by \cite[2.1.13, arXiv]{zhu17}. For inertia $I$ local divisors give $\mathbb Z[M]_I$ by orders (Lemma~\ref{lem:connection_stack_smoothness}). Zero geometric orders mean boundedness. Invariant valuations identify $T(K)/T(K)_{\rm bdd}$ functorially with $X_*(T)_I/\mathrm{torsion}$ \cite[opening formula, Rem.~10, arXiv]{hr08}. At reflection inertia $\mathsf X_I=\mathsf X/\mathbb Z\alpha^\vee$ is torsion-free by primitivity (Lemmas~\ref{lem:determinant_characters_and_minuscule_weights} and~\ref{lem:cameral_cover_connectedness}). Right exactness thus gives surjective $\psi_x$ with kernel $\{m_c:m\in R_M\}$ for any $c$ over $x$, sending unbranched $\lambda_c$ to its cocharacter.

For basis relations in Definition~\ref{def:oper_degeneration_over_a_trait} $m\in R_M$ sum the norms $\operatorname{Jac}(\widetilde C_h)\to\operatorname{Jac}(C_h)$ with coefficients $m_\lambda$. Their images generate an abelian subvariety $J_h$ represented by degree-zero elements of $\ker\psi$. Modulo it $[m_c]$ is independent of $c$ and kills $R'_M$ by $(wm)_{wc}=m_c$ and reflection fixed points. Indeed $\deg:R_M/R'_M\simeq\mathbb Z$. In $\mathbb Z[M]/R'_M$ put $u(\alpha^\vee):=[\lambda]-[s_\alpha\lambda]$ for simple $\alpha$ and $\langle\alpha,\lambda\rangle=1$. Generation gives existence, reflection relations independence and diagram equivariance. Reflecting to dominant $\lambda_i$ gives $[\lambda]=[\lambda_i]+u(\lambda-\lambda_i)$ since pairings are $0,\pm1$. Thus every relation comes from a vector $b$ with $\sum b_i\lambda_i\in\mathsf X_0$ via $\sum b_i[\lambda_i]-u(\sum b_i\lambda_i)$, modulo diagrams. This lattice is $X^*(J/D)$ by Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}. Its transitive degree-one basis (Lemma~\ref{lem:determinant_characters_and_minuscule_weights}) gives cyclic coinvariants mapping onto $R_M/R'_M$, with degree one since $\deg R'_M=0$. Hence degree-zero relations give precisely $J_h$.

Degree adjustment represents each pair by $E_0(\psi(a))$, $\deg a=n$. Rational centralizers lift to functions on $C_h$ by Tsen and \cite[1.9]{ste65} for the torus kernel. Thus by Lemma~\ref{lem:minuscule_divisors_and_flatness} and the frames each fiber is the open over $[a]+J_h$ in the Abel projective bundle \cite[\S5.1]{jia23} since $\mathcal Z$ is an algebraic space. By Lemma~\ref{lem:cameral_cover_connectedness} and Riemann--Hurwitz, $C_h$ is smooth connected of genus $\ge2$. Duality for $n-2>2g_{\min}-2$ separates lengths one and two, so avoiding branch fibers and the curve of equal-image pairs gives a dense open. Over larger algebraically closed fields embed finitely generated data in $\mathbb C$. Thus $P_n^\diamond$ covers $\mathcal Z$ with geometrically irreducible fibers, so $\mathcal Z$ is irreducible.

Identify $H=G_{\rm ad}$ by simple lacing and pinning. Hitchin flatness on the nilpotent cone (Lemmas~\ref{lem:hitchin_flatness_along_nilpotents} and~\ref{lem:central_torsor_over_adjoint_bundles}) extends by scaling the closed nonflat locus to zero. By openness $\mathcal Z$ is dense in the Higgs stack, thus irreducible of dimension $2d$. By Lemma~\ref{lem:connection_stack_smoothness} each component of $\mathcal S^\natural$ is open of dimension $2d+1$. Connected scaling of $(z,\nabla)$ preserves it, so its closure among $z$-connections meets zero in dimension $\ge2d$ by the principal ideal theorem on smooth charts after subtracting relative dimension. Every closure thus contains $\mathcal Z$, giving irreducibility by smoothness.

At zero off $U_n$, $(h,y)$ vary in dimension $\le d+n-1$ (Lemma~\ref{lem:regular_slice_and_discriminant}). For fixed complex $(h,y)$ the positive root sum bounds $2\sum_k m_{k,x}$ by the saturation formula. Fixed degree and support leave finitely many types and determinant defects. Off marks simple terms recover torus frames and the canonical pair. Local $ut^{\nu_x}B(R)$ inject into $H(K)/H(R)$ since $B(K)\cap H(R)=B(R)$. Local cosets embed integral positions in a lattice. Countable finite type \'etale fiber charts have dimension zero by Noether normalization over $\mathbb C$. The $(d+n+1)$-dimensional closure is smooth along $P_n^\diamond$ by flatness and fiber smoothness (Lemmas~\ref{lem:minuscule_divisors_and_flatness} and~\ref{lem:projective_closure_of_marked_opers}), hence unchanged there by finite normalization. At zero the rest has dimension $<d+n$ by the bound and integrality of the open zero fiber. Purity, density and $S_2$ give an integral divisor upstairs. Scaling (Lemma~\ref{lem:marked_oper_dimension_bound}) preserves marks and determinant, giving $N_n\times\mathbb G_m$ elsewhere by smooth base change for normalization.

On an \'etale chart, $z$ stays regular so the projective $\widetilde B_n\to\mathcal S^\natural$ is flat over the discrete valuation ring at generic $\mathcal Z$. The special fiber is reduced by localization, geometrically integral by characteristic zero and the dense open from $P_n^\diamond$. Hence so is the generic fiber \cite[12.2.4(viii)]{gro66}. Over connected charts the normal source is integral since openness over $\widetilde B_n$ makes every component dominant. Projectivity gives surjectivity. The finite Stein factor is birational over a normal chart, so $N_n(D)$ is connected \cite[4.3.2]{gro61}. Each point gives a flag off the marks.

For two flags express each type as a sum from $M=-M$. Pad by opposite pairs and an odd zero sum obtained by absorbing signs in a degree-one relation above. Both lists admit any common large $n$, allowing a zero type (Lemma~\ref{lem:oper_extension_at_marks}). Iterating the extremal weight rule $a,b\mapsto a+b$ \cite[\S1.1, Theorem~1]{mpr11} realizes each type in the corresponding minuscule tensor product. Separate each list on a smooth affine curve $(S,0)\subset\widetilde C_*^n$ through the lifts transverse to coincidence diagonals. Shrink for distinct $x_i(s)$ off zero avoiding framed $y$. At $z=1$ simple terms fix torus frames by the root basis, so $P_n=\operatorname{Op}_n^\circ$ there with fibers $\operatorname{Spec}A_{\{x_i\},\lambda}$ over framed marks even on nonreduced tests. Take the scheme-theoretic image of separated opers in the bundle of Lemma~\ref{lem:oper_coefficient_bundle} at $\sum_i x_i(s)$. Finite jets at $y$ embed it as a closed coefficient bundle by the upstairs degree bound. Each equation kills moving induction off zero by Lemma~\ref{lem:oper_jet_operators}, hence everywhere by Lemma~\ref{lem:evaluation_modules_at_colliding_marks}. At zero faithfulness of the summand $P_{X,\nu}$ over $A_{X,\nu}$ (Lemma~\ref{lem:hitchin_symbols}) puts the given character in the closure.

Cut a curve through it generically in the constructible image, lift after finite extension, normalize and shrink. Glue coefficients off graphs to the punctured family. On the smooth complex surface bundles extend by direct image over missing points, also reductive torsors after \'etale splitting \cite[6.14]{cts79}, \cite[\S1.3.9, (1.3.9.1)--(1.3.9.2)]{c22}. Extend relative Lie forms by normality and descend by uniqueness. The special connection is $D$ by Lemma~\ref{lem:oper_extension_at_marks}. Shrink by Lemma~\ref{lem:connection_stack_smoothness} and lift to the normalization after finite extension by properness. Separatedness recovers both flags off marks. Join lifts in $N_n(D)$ along components by normalized curves through distinct endpoints \cite[\S6, Lemma]{mum70}. Apply Lemma~\ref{lem:constancy_in_families_of_oper_flags} on each to flags off marks on fixed $D$ and compose.
\end{proof}

\begin{lemma}\label{lem:simple_eigenobjects_from_oper_flags}
Each simple in $\mathcal A_\rho$ is $F_\chi$ for a generic oper flag via $\rho_\chi\simeq\rho$ over the diagram cover.
\end{lemma}
\begin{proof}
In Definition~\ref{def:adjoint_hecke_transform} rank bounds multiplicities, hence linear orbits on generators. Outerness makes the adjoint action faithful, so Lemma~\ref{lem:reductive_action} and finite index give finitely many $\widehat G$-orbits. The unipotent radical fixes each simple and the $I_j$ are nontrivial (Lemma~\ref{lem:irreducible_betti_monodromy}). Thus $\mathscr P$ is finite with reductive closures and finite centralizers. Fix a quasi-compact open $U\subset\mathcal B$. The characters $\chi$ give flags on fixed flat bundles by Lemmas~\ref{lem:oper_extension_at_marks} and~\ref{lem:oper_algebra_freeness} and \cite[Th\'eor\`eme~2]{ser56}. Remove zero weights by Lemma~\ref{lem:localization_and_hecke_modification}. Lemma~\ref{lem:eigenobject_independence_of_flag} leaves finitely many $M_{\mathbb C_\chi}|_U$ up to isomorphism.

Let $\mathcal H$ consist of unions of holonomic submodules whose simple factors occur in some $M_{\mathbb C_\chi}|_U$ for $\rho_\chi\in\mathscr P$ (Definitions~\ref{def:specialization_of_localized_oper_modules} and~\ref{def:adjoint_hecke_transform}). On quasi-compact opens of $U_r$ differential modules are generated by $\operatorname{Ind}(\mathcal L^{-1}\otimes W_r^{\otimes a}\otimes(W_r^\vee)^{\otimes b})$, $a,b\ge0$. On the quasi-affine frame open (Lemma~\ref{lem:quasi_affine_frame_bundles}) sections generating $\mathcal L\otimes M$ lie in finite-dimensional $\operatorname{GL}_N$-modules, summands of finite mixed tensor sums by \cite[2.20(b)]{dm82} and semisimplicity. Descend, untwist and induce by Lemma~\ref{lem:vertical_spencer_resolution}. Thus modules are unions of coherent ones, noetherian on finite charts. Intersect coherent submodules with the first term and project to the last for Serre closure of $\mathcal H$. Finite generation gives closure under sums.

For an affine parameter ring $B$ consider $X:=\mathcal T P|_U$ with $P$ a fixed-mark induction over $B:=R$ (Lemma~\ref{lem:oper_algebra_freeness}) or $P_\Xi\otimes W$ on an affine open of $\Xi$ (Lemma~\ref{lem:quasi_affine_frame_bundles}), $W$ a bundle. To put $H^*X$ in $\mathcal H$ it suffices to check derived closed fibers. Descend the data and finite list with filtrations to countable $k\subset\mathbb C$ by counting coefficients on charts, overlaps and kernels. Write subscript $0$ for models. By Lemma~\ref{lem:hecke_transforms_and_derived_tensor} the $N\in D(B_0)$ with $H^*(\mathbb C\otimes_k(X_0\otimes_{B_0}^{\rm L}N))$ in $\mathcal H$ form a localizing subcategory. Finite transcendence degree embeds each residue field $\kappa$ into $\mathbb C$ over $k$. For $N=\mathbb C$ the inner tensor is the closed fiber at $b\otimes c\mapsto\bar b c$ restricted to $k$. Re-extending repeats the listed factors over a $k$-basis of $\mathbb C$ by descent and exactness. Thus the subcategory contains $\mathbb C$, its $\kappa$-summand $\kappa$ and hence $B_0$ by \cite[Proposition~4.7, arXiv]{ds13}.

For $L(J)$ in Definition~\ref{def:adjoint_hecke_transform} duality gives even rank $h:=\dim\operatorname{Hom}(T,J)+\dim\operatorname{Hom}(J,T)$ before tensor powers. The Euler characteristic gives odd rank $h+l'-l$. Schur counts the $I_j$-ranks of socle and head, each $\le d$ with equality for both precisely for sums of $I_j$. Thus the rectangle occurs iff $h\ge l$ or $h+l'-l\ge l'$ \cite[Cor.~1.9]{del02}, equivalently $h=l$.

For this $U$ take $U_r\supset U'$ (Lemma~\ref{lem:relative_hecke_amplitude}). There these induced generators are shifts of $R\pi_*(P_\Xi\otimes\mathcal O_C(r)^{\boxtimes a}\boxtimes\omega_C(-r)^{\boxtimes b})$ (Lemma~\ref{lem:quasi_affine_frame_bundles}) by K\"unneth and relative duality $R\Gamma(C,E^\vee\otimes\omega_C(-r))=W_r^\vee[-1]$, termwise in the Spencer resolution (Lemma~\ref{lem:vertical_spencer_resolution}) by adjunction. For fixed marks, Lemmas~\ref{lem:oper_algebra_freeness} and~\ref{lem:higher_tor_support} give derived fibers over $R$ as sums of $M_Q$ for local factors $Q$ of $A\otimes_R\mathbb C_c$, with residue $\chi$. By Lemmas~\ref{lem:hecke_isomorphisms_across_marks} and~\ref{lem:adjoint_hecke_transform_on_eigenobjects}, $\mathcal T M_Q$ tensors $M_Q$ over $Q$ with the $e$-summand of de Rham cohomology on $C^I$ for $(T^\vee\otimes\mathfrak h_{E_Q})^{\boxtimes_Q I}$. Perfect by projectivity and local freeness, the complex reduces to $L(\mathfrak h_{\rho_\chi})$ by proper comparison, hence vanishes off $\mathscr P$ by Nakayama. Inside, filter $M_Q$ by maximal ideal powers on each term of a finite free representative. Layers are quotients of sums of $M_{\mathbb C_\chi}$. Apply the fiber test over $R$. With $x_0$ off the marks, moving fibers are sums of fixed-mark inductions even at collisions (Lemma~\ref{lem:evaluation_modules_at_colliding_marks}). Repeat on affine opens using finite affine \v Cech and Lemma~\ref{lem:hecke_transforms_and_derived_tensor}. Thus $\mathcal T M|_U$ has cohomology in $\mathcal H$ for generators, hence for all modules by sums and descent from uniform amplitude using presentation kernels one degree higher. Write simple $F$ nonzero on $U$ as $\operatorname{DR}(M)$ for regular holonomic $M$ by \cite[7.2.5]{htt08} and chart descent. Some $\operatorname{DR}(H^j(\mathcal T M))|_U$ is a nonzero sum of copies of $F|_U$ by Lemma~\ref{lem:adjoint_hecke_transform_on_eigenobjects} and the rectangle test. Thus $F$ shares on $U$ a constituent with $F_\chi$, $\rho_\chi\in\mathscr P$ (Lemma~\ref{lem:de_rham_exactness}), simple as eigenobject by Lemmas~\ref{lem:perverse_eigensheaves_from_opers} and~\ref{lem:faithfulness_of_the_microstalk} since $\rho_\chi$ satisfies Lemma~\ref{lem:irreducible_betti_monodromy}.

By Lemma~\ref{lem:perverse_exactness_of_hecke_functors} the images of Definition~\ref{def:adjoint_hecke_transform} are perverse. Fusion to $(y,\ldots,y)$ gives separate monodromy stability of $A_{\bigotimes_iV_i}$. Each $\widehat G$-map $\psi:V\to W$ carries $A_V$ into $A_W$ by naturality for $v\mapsto(\delta\mapsto\delta\psi(\delta^{-1}v))$ into $W\otimes\mathcal O(\Delta)$ and evaluation at $1$. For generators $\gamma_i$ of $\pi_1(C,y)$ the tuple $(s_i):=(\rho(\gamma_i))$ has closed orbit $\widehat G/Z_\rho\subset\mathcal D^m$ by Lemma~\ref{lem:irreducible_betti_monodromy}. Extend $gZ_\rho\mapsto gu$ for $u\in(V^\vee)^{Z_\rho}$ equivariantly by exact invariants. The resulting $V\to\mathcal O(\mathcal D^m)$ lifts through finitely many matrix coefficients $\bigotimes_i(V_i^\vee\otimes V_i)$ by semisimplicity. Acting by $s_i$ on second factors and contracting evaluates at the tuple, so $u$ carries $A_V$ into $A$. On quasi-compact opens $S(A)$ is a finite sum by finite length, so Lemma~\ref{lem:perverse_exactness_of_hecke_functors} applies termwise since bounded positions require quasi-compact inputs. By convolution contracting $V$ in $A_{W\otimes V}$ gives $H_{y,W}S(A)\subset S(A)\otimes W$. Applying $H_{y,W}$ to the inclusion for $W^\vee$ puts coevaluation into $H_{y,W}S(A)\otimes W^\vee$. Evaluate for equality. Extend by convolution, local constancy and summands. Inclusion gives compatibility, unit and contractions minimality among eigenobjects containing $A$.

For the diagonal $i:F\to\bigoplus_{z\in Z_\rho} F^z$ into the simple twists of eigenmaps and average $a$, $aS(iA)=A$ since averaging contractions makes them invariant and $ai=1$. Hence $A\mapsto S(iA)$ preserves strict chains by minimality, bounding length by $|Z_\rho|$. Projecting onto this eigenobject summand between $i$ and $a$ splits $A$. Thus both objects are semisimple. Summands sharing the simple factor on $U$ coincide by intermediate extension, whose perverse image formula preserves simplicity and restriction on quasi-compact charts. Hence $M:=\operatorname{Hom}(F,F_\chi)$ on underlying objects is nonzero, finite dimensional by finite length and restriction of simples to dense strata.

In frames, applying the one-leg transform to a map and conjugating by eigenmaps gives $T_W:M\to M\otimes\operatorname{End}(W)$ natural on $\mathcal D$-modules. Its values intertwine $\rho,\rho_\chi$ by transport, and $T_W(m)=m\otimes1$ for diagram modules. Diagonal convolution and flip give matrix products on tensors in both orders. Thus the coefficients commute. On a common eigenline they define a tensor endomorphism, hence $W(g)$ by Lemma~\ref{lem:tensor_reconstruction}. The regular diagram module gives $g\in\widehat G$ and a faithful module gives $g\rho=\rho_\chi g$. Negative perverse Ext vanishing extends identities in lisse frames. Apply convolution and permutations to products. A generator of the line is therefore an eigenisomorphism over the cover by simplicity. This preserves reductions and connection, transporting flags algebraically by projectivity and \cite[Th\'eor\`eme~2]{ser56}.
\end{proof}

\subsection{Descent for varying forms and specialization of Hecke isomorphisms}\label{subsec:descent_and_hecke_specialization}

\begin{lemma}\label{lem:uniqueness_of_simple_eigenobjects}
At $\rho_G$ the simple perverse $G$-eigenobject $F$ is unique up to isomorphism, with scalar eigenendomorphisms and $\dim\mu(F)=1$.
\end{lemma}
\begin{proof}
Use Betti singular support as in Lemma~\ref{lem:isolated_covector}, the zero section $0_C$ and $p,q$ of Lemma~\ref{lem:covectors_under_hecke_modifications}. Suppose $\operatorname{SS}(H_VK)\subset T^*\mathcal B\times0_C$ for Betti $K$ and every $\mathcal D$-module $V$, but $(P_1,A(t)\,dt)\in\operatorname{SS}(K)$ has $z:=A(0)_{\rm ss}\ne0$ in a framed Cartan at $x$. Grade $\mathfrak g:=\operatorname{Lie}G_{\rm split}$ by $\lambda$ with $(z,\lambda)\ne0$, $\mathfrak g_0=\ker\operatorname{ad}z$. Indeed the intersection of root hyperplanes through $z$ is rational and nondegenerate, so avoid finitely many hyperplanes. On nonzero weights $\operatorname{ad}A(0)$ is invertible by Jordan decomposition. Successive $\exp(t^m w)$ remove these terms by adding $[w,A(0)]$ in degree $m>0$.

Glue by $t^\lambda$ retaining the field. By Lemma~\ref{lem:covectors_under_hecke_modifications}, $(P_2,\phi_2)$ has leg covector $\pm(z,\lambda)\,dt\ne0$ since commuting nilpotents pair trivially with $\lambda$. Induction to $\mathcal D$ gives the local simple summand of highest weight conjugate to $\lambda$. Our lift is on the open orbit. By Lemma~\ref{lem:covectors_under_hecke_modifications} lifts over $(P_2,x)$ require $\operatorname{Ad}(b^{-1})A\in\mathfrak g[[t]]$ for gluing $b$. At $b=(1+\epsilon w)t^\lambda$ this cuts out $\ker[A,-]$ on the orbit tangent $\bigoplus_{j>0}\mathfrak g_j\otimes\mathbb C[t]/(t^j)$, zero by filtration. Bounded poles give closedness, isolating the lift. Lemma~\ref{lem:isolated_covector} forces a nonzero leg covector in the image, a contradiction. Hence $K$ is nilpotent.

Call objects in the image of \'etale realization $\mathsf a$ realized. Presentability and chartwise cocontinuity give a right adjoint $\mathsf a^R$. Set $K^\perp:=\operatorname{cone}(\mathsf a\mathsf a^RK\to K)$ by counit. A realized first term and right orthogonal cone characterize the triangle (Lemma~\ref{lem:betti_realization_and_singular_support}). Thus $(-)^\perp$ commutes with operations preserving realization together with their left adjoints. For representable smooth pullback use proper-support image with smooth shift and twist, for realized finite rank tensor factors their duals by chart comparison. For Hecke with $(p,\operatorname{leg})^*$ on $\mathcal B\times C$ use Lemma~\ref{lem:satake_realization_and_fusion} and dual module by convolution and one-leg duality after smooth pullback for moving legs. The \'etale system realizes $V_{\rho_G}$, so Betti eigenobject $F$ gives $H_V(F^\perp)\simeq F^\perp\boxtimes V_{\rho_G}$. Its shifted perverse cohomologies are filtered unions of products with local systems, giving zero leg covectors. Thus $F^\perp$ is nilpotent.

On smooth affine charts stratify projection of the isotropic bound (Lemma~\ref{lem:isotropic_nilpotent_strata}) into submersions. The tautological form vanishes, bounding covectors by finitely many conormal closures. Thus finitely many costalks detect vanishing \cite[\S16.2.1]{agk20}. They vanish by adjunction with realized points $i_!\mathbb C$ since smooth pullback preserves right orthogonality. Hence $F^\perp=0$. Chartwise full faithfulness and cocontinuity reflect compactness, giving bounded constructible perverse preimage (Lemma~\ref{lem:betti_realization_and_singular_support}). Both sides realized (Lemma~\ref{lem:satake_realization_and_fusion}), eigenmaps, compatibilities and eigenmorphisms lift uniquely. Nilpotence is detected by Lemma~\ref{lem:betti_realization_and_singular_support} and $\mu$ computed after realization by Lemma~\ref{lem:regular_nilpotent_lagrangian}. An oper flag exists by Lemma~\ref{lem:eigenobject_independence_of_flag} and gives $\dim\mu=1$ (Lemma~\ref{lem:perverse_eigensheaves_from_opers}), hence simplicity and scalars (Lemma~\ref{lem:faithfulness_of_the_microstalk}). Such flags exhaust simples with diagram identification (Lemma~\ref{lem:simple_eigenobjects_from_oper_flags}), giving uniqueness by Lemma~\ref{lem:eigenobject_independence_of_flag} and descent by comparison.
\end{proof}

\begin{lemma}\label{lem:eigenobjects_on_determinant_fibers}
For $\det:\operatorname{Bun}_J\to\operatorname{Pic}(C_I)$ (Lemma~\ref{lem:determinant_characters_and_minuscule_weights}) write $\mathcal B^d,\mathcal B_L$ for degree and fiber with perverse shifts $(g(C_*)-1)|I|,0$, $\tau_{P*}$ for central translation. Use Lemma~\ref{lem:monodromy_for_varying_forms} at $\rho_G$ on determinant-preserving kernels. At framed $\tilde x$ take $H_{V,\tilde x},V_{\tilde x}$ via $\widehat J,\rho_J$, weights in $X^*(A)=X_*(T)$ with basis $\lambda_i$ dual to $\epsilon'_i$. The product $(E,P)\mapsto EP$ is the base change of the cover of Lemma~\ref{lem:determinant_characters_and_minuscule_weights} by $\det$. Eigenobjects on $\mathcal B^d$ are locally constant along $P$. Perversity is detected on the fibers $\mathcal B_L$.
\end{lemma}
\begin{proof}
Given $\det B\simeq\det P$, $BP^{-1}$ has trivialized determinant and gives the inverse $G$-bundle. Thus $\mathcal B_{\mathcal O}=\operatorname{Bun}_G$. Unramified Riemann--Hurwitz gives Picard dimension $g(C_I)-1=|I|(g(C_*)-1)$. The differential adds derived and central directions. Nilpotent covectors vanish centrally (Lemma~\ref{lem:isotropic_nilpotent_strata}), giving pullback from nilpotent fiber objects over smooth central chart balls (Lemmas~\ref{lem:betti_realization_and_singular_support} and~\ref{lem:singular_support_of_products_and_pushforwards}). Shifts add Picard and relative dimensions. Labels of $\mathcal D$-kernels vanish in $X_*(T)$, uniquely transporting determinant frames. Cancel $P$ for $G$-modifications. On split discs $T_J\to T$ splits (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}), so integral $J$-loops factor into $G$-loops and torus loops fixing the cocharacter point. Thus orbits and closures agree, hence kernels by middle extension from disjoint legs with trivial central frame action. Use Lemma~\ref{lem:satake_realization_and_fusion} for convolution and diagrams with common pinning, Lemma~\ref{lem:singular_support_of_products_and_pushforwards} for full faithfulness on eigenmaps.
\end{proof}

\begin{lemma}\label{lem:central_weight_hecke_equivalences}
On eigenobjects there are equivalences $H_{\lambda,\tilde x}$ additive in $\lambda$ under composition, with $H_{V,\tilde x}(K)\simeq H_{\lambda,\tilde x}(K)\otimes V_{\tilde x}$ naturally for $V$ of central character $\lambda$.
\end{lemma}
\begin{proof}
As $\rho^\vee$ is a coroot sum (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}), simple lacing makes $\rho_{\rm rt}$ a root sum, removing signs in Lemma~\ref{lem:fusion_symmetry_and_pinning}. Induce from $\widehat D^R$ to $\mathcal D^R$, selecting the identity summand on $\widetilde C_*^R$. Functions on $\Delta^R$ act equivariantly with tautological eigenmap, so Definition~\ref{def:hecke_family} respects projections permuted by diagrams. Tensor identity recovers restrictions, equal indices product and diagonal compatibility. Suppress $\tilde x$ in Lemma~\ref{lem:eigenobjects_on_determinant_fibers}. For $V,V'$ of weight $\lambda$, $V^\vee\otimes V'$ factors through $\widehat D$. Thus $w:V_{\tilde x}\to V'_{\tilde x}$ gives $K\to H_{V^\vee\otimes V'}K$ by eigenmap. Apply $H_V$ and evaluate for $H_VK\to H_{V'}K$. Convolution contracts pairs by matrix multiplication, giving $H_w$ on module maps by naturality and triangle identity, including the unit. Matrix units on sums identify multiplicities coherently for $V\ne0$. Every weight extends to a maximal torus and admits a dominant translate. Leg interchange through collisions \cite[5.4.2]{zhu17} preserves eigenmaps under contraction. Exchange middle factors to convolve insertions and evaluations. Tensor matrices span, so multiplicities compose additively, zero giving identity and negation inversion. Central translations commute (Lemma~\ref{lem:eigenobjects_on_determinant_fibers}). Transforms and summands retain nilpotence on degree components (Lemmas~\ref{lem:satake_realization_and_fusion}, \ref{lem:isolated_covector}, and~\ref{lem:betti_realization_and_singular_support}). Labels project to $\lambda=\sum_i m_i\lambda_i$, so source determinants subtract $\sum_i m_i[\tilde x,i]$ from target even on closures (Lemma~\ref{lem:monodromy_for_varying_forms}). Apply proper base change and translate to $\operatorname{Bun}_G$ via $\det P=L$ (Lemma~\ref{lem:determinant_characters_and_minuscule_weights}). Extend constantly along central bundles of degree $\deg L$, pushing by finite \'etale product (Lemma~\ref{lem:eigenobjects_on_determinant_fibers}). Determinant-preserving kernels commute, giving a nilpotent sheet sum with eigenmaps, hence likewise on the transformed $P$-summand.
\end{proof}

\begin{definition}\label{def:tip_equivalence}
For $y=[\tilde x,i]\in C_I$ set $H_y:=H_{\lambda_i,\tilde x}$ by Lemma~\ref{lem:central_weight_hecke_equivalences} with moving transform $\mathcal H(K)$ on perverse $K$ over $\mathcal B^d$. Fix $y_1'\in C_I$. View $\mathcal O(y)$ as central bundle via $\epsilon_i$. At $P_0:=\rho^\vee(\omega)$ take chart $Y$ of Lemma~\ref{lem:equivariant_etale_bundle_chart} on $\operatorname{Bun}_J$ with \'etale coordinates $(t,z)$ of weights $1,m_j\le0$ respectively, dual $(t^*,z^*)$, nilpotent locus $\mathcal N_Y$ and $a_*$ at $z=0$. Set $h:=\operatorname{Re}\sum_i t_i-\sum_j|z_j|^2$, $p_0:=dh(0)$, $\mathfrak q:=[\operatorname{Lie}U,f_-]\subset T_0^*Y$ for $U$ the sections of twisted $N$.
\end{definition}

\begin{lemma}\label{lem:nonzero_trace_for_varying_forms}
In the varying case $C_*$ has an eigenfamily as in Definition~\ref{def:family_transport} of nonzero trace.
\end{lemma}
\begin{proof}
Extend $F$ on $\mathcal B_{\mathcal O}$ to a perverse $\mathcal D$-eigenobject $F_J\simeq u^*F_J$ on all degrees with one-leg eigenvalues $V_{\rho_J}$ upstairs for every $\widehat J$-module. Between perverse eigenobjects with finite semisimple fiber restrictions, eigenmorphisms form a finite rank local system. Pullback on balls (Lemma~\ref{lem:eigenobjects_on_determinant_fibers}) preserves maps, gluing by negative Ext vanishing after perverse shifts. Translation to $\mathcal B_{\mathcal O}$ gives constant linear eigenconditions in finite dimension (Lemma~\ref{lem:uniqueness_of_simple_eigenobjects}). Descend on fibers and components (Lemma~\ref{lem:betti_realization_and_singular_support}). In Definition~\ref{def:tip_equivalence} for $y=[\tilde x,i]\in C_I$ set $H_y:=H_{\lambda_i,\tilde x}$ by Lemma~\ref{lem:central_weight_hecke_equivalences} with moving transform $\mathcal H(K)$ on perverse $K$ over $\mathcal B^d$. Fix $y_1'\in C_I$. View $\mathcal O(y)$ as central bundle via $\epsilon_i$. Then $H_y$ sends $L$ to $L(y)$ by $\langle\epsilon'_j,\lambda_i\rangle=\delta_{ij}$, depending only on $y$ by diagram transport of weights, fibers, projections and contractions. The full transform is locally constant on $\widetilde C_*$ (Lemmas~\ref{lem:satake_realization_and_fusion}, \ref{lem:isolated_covector}, and~\ref{lem:singular_support_of_products_and_pushforwards}). Transport respects matrices by variation of insertions in $(V^\vee\otimes V')_{\rho_J}$ and eigenmaps by leg interchange through collisions. All $y$ lift for fixed $i$ on one connected cover (Lemma~\ref{lem:monodromy_for_varying_forms}). Paths thus identify multiplicities before realization. At $y'_1=[\tilde x,i]$, $\nu_i$ has point orbit, giving unshifted translation by $\mathcal O(y'_1)$ after trivializing its line. Since $\sum_j\langle\epsilon'_j,\nu_i\rangle=1$ (Lemma~\ref{lem:determinant_characters_and_minuscule_weights}), Lemma~\ref{lem:central_weight_hecke_equivalences} and paths also for inverses give $H_y(K)\simeq\tau_{\mathcal O(y'_1)*}K$ on degree components. Hence moving $\lambda_i$ preserves perversity after component shift plus one. Project maps out of $V_{\rho_J}$ by $f\mapsto(\dim V)^{-1}\sum_{a,b}e_{ab}fe_{ba}$ in matrix units, intrinsic by trace duality. Matrix linearity gives locally constant multiplicity descending perversely to $C_I$ by three-module compatibility. Proper base change identifies the fiber at $L(y)$ with the transform at $L$, naturally on eigenmorphisms.

Push $F$ on degree zero, preserving shifted perversity. Sheets over $\mathcal O$ give central translates, hence copies of $F$. Matrix endomorphisms thus have finite inner monodromy with finite preimage in the special linear group, hence semisimple commutant by complete reducibility. A primitive idempotent gives $F^0$ with scalar eigenendomorphisms, nonzero on fibers by local constancy. Write $F^{\oplus b}$ for restriction at $\mathcal O$, $F'|_{\mathcal B^d}:=\tau_{\mathcal O(dy'_1)*}F^0$. Thus $H_yF'\simeq F'$. Degree-zero Betti eigenmorphisms $F'\to H_yF'$ give a line system $\chi$ on $C_I$, evaluation giving $\mathcal H(F')\simeq F'\boxtimes\chi$ in all degrees by translation. Under the finite \'etale surjection $\gamma:\tilde x\mapsto[\tilde x,i]$, Lemmas~\ref{lem:central_weight_hecke_equivalences} and~\ref{lem:satake_realization_and_fusion} realize $F'\boxtimes(\gamma^*\chi\otimes V_{\rho_J})$ for $V\ne0$ of weight $\lambda_i$. Extract the second factor at a nonzero stalk cohomology of $F'$ and tensor by $V_{\rho_J}^\vee$. Normalized traces split off $\gamma^*\chi$, then $\chi$ from $\gamma_*\gamma^*\chi$. Lift summands, evaluation and compatibilities by Lemma~\ref{lem:betti_realization_and_singular_support}. The analytic zero section bound implies lissity by that lemma and \cite[\S4.3, first lemma (ii)]{bar24}.

On smooth connected projective $C_I$, $y\mapsto L(y)$ abelianizes $\pi_1$. Thus $\chi$ gives a Picard system $\mathcal L_{L(y)}\simeq\mathcal L_L\otimes\chi_y$ by \cite[\S4.4, (4.3) and \S6.2]{fre04}, \'etale by profinite factorization and connected scalar stabilizers, normalized at identity. Set $F_J:=F'\otimes\det^*\mathcal L$. This preserves perversity, nilpotence and endomorphisms and commutes with determinant-preserving kernels by projection formula. Since $L_{\rm src}=L_{\rm tgt}(-y)$ the twist cancels $\chi_y$, giving $\mathcal H(F_J)\simeq F_J\boxtimes E$.

Between objects so trivialized $H_y$ transports maps at $L$ to sections trivializing the eigenmorphism system on $y\mapsto L(y)$. Thus it is constant on each Picard component by surjectivity on $\pi_1$. Evaluating scalar degree-zero endomorphisms at $\mathcal O$ gives the full size-$b$ matrix algebra, so $b=1$. Pullback along $\tilde x\mapsto[\tilde x,i]$, composition and inversion give all one-leg maps by central weights. The lift of $u$ preserves diagrams (Lemma~\ref{lem:balanced_torsor_gluing}), modifications, normalized kernels, degrees and trivialized transforms. Hence via $u^*\rho_G\simeq\rho_G$ it preserves the unique simple $F$ up to isomorphism. Extend this isomorphism uniquely by constancy from $\mathcal O$ to degree zero, then by powers of $H_{y'_1}$.

In Definition~\ref{def:tip_equivalence} use $\kappa$ by Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}. Pair opposite simple vectors invariantly to one by simple lacing. By Lemmas~\ref{lem:tangent_map_of_the_bundle_chart} and~\ref{lem:extension_classes}, $T_0Y=H^1(C,\mathfrak r_{P_0})$ with $dt_i$ dual to its simple orbit by constant one. Thus $dh(0)$ corresponds to $\sum_i dt_i$, zero on nonpositive weights, precisely $f_-$ by Lemma~\ref{lem:canonical_residues}. Apply Lemma~\ref{lem:regular_nilpotent_lagrangian} to everywhere regular nilpotent $f_-$. Impose $z=0$, $t_i^*=1$ over dual numbers at $p_0$. Higher heights of the positive Lie bundle on $a(t)$ have $H^1=0$ (Lemma~\ref{lem:extension_classes}), leaving $H^1(C,\mathfrak a_1)$ even infinitesimally with standard basis the $t$-derivatives. Serre duality puts the field in $f_-+\mathfrak b$ since $\mathfrak b$ annihilates the positive radical. Positive-degree invariants including central coordinates vanish on the reduced cone, thus also infinitesimally. By \cite[3.2.1, 3.2.2]{ric17} with opposite roots, their common zero scheme in $f_-+\mathfrak b$ is the free $N$-orbit of $f_-$. Unique conjugators to $f_-$ trivialize the positive extension compatibly with diagrams and combined cocharacter and differential twists. Hence $t=0$, leaving exactly the solutions $Uf_-$ and infinitesimally only $\dot z^*$. Scale cotangent transport by the acting scalar to fix $p_0$. Weights $1,m_j,0,1-m_j$ on $(\dot t,\dot z_j,\dot t^*,\dot z_j^*)$ split common tangents $(\dot t,\dot z,0,-2\overline{\dot z})$ in the invariant Lagrangian. The positive part lies in $\mathfrak q$, so $\dot t=0$. Pairing with the nonpositive gives $-2\sum_j|\dot z_j|^2=0$, proving transversality by dimensions.

For locally bounded nilpotent constructible $K$ on $\operatorname{Bun}_J$, Betti comparison preserves total cofibers (Lemma~\ref{lem:betti_realization_and_singular_support}). On the chart $K_Y$ is monodromic (Lemma~\ref{lem:equivariant_etale_bundle_chart}). Weights give attracting fiber $e:\{z=0\}\hookrightarrow Y$ and $h<0$ off zero on $t=0$. Up to shifts the stalk with support $h\ge0$ computes vanishing cycles of $\sum_i t_i$ on $e^!K_Y$ \cite[2.2.2]{nt23} and \cite[4.14]{ms22} and $\mu(K)$ by transversality and Lemma~\ref{lem:transverse_microstalks}. Smooth duality gives $e^!K_Y\simeq\mathbb D a_*^*\mathbb D K$ up to shift, independently equivariant by Lemma~\ref{lem:equivariant_unipotent_torsor_twists}. Thus Lemma~\ref{lem:cube_duality} gives $\dim\mu(K)=\dim\mathscr W(a_*^*\mathbb D K)$. Replace $K$ by $\mathbb D K$ for $\dim\mathscr W(a_*^*K)=\dim\mu(K)$, preserving nilpotence by \cite[Exercise~V.13]{ks90} and total microstalk dimension by \cite[2.3.4]{nt23}. On smooth central charts $F_J$ is locally shifted pullback of $F$ (Lemma~\ref{lem:eigenobjects_on_determinant_fibers}). The cone gains the central zero section, the field becoming $(cf_-,0)$, $c\ne0$, by proportionality of invariant forms. The shifted constant ball factor and connected regular orbit under scaling give $\dim\mu(F_J)=\dim\mu(F)=1$ (Lemmas~\ref{lem:betti_realization_and_singular_support}, \ref{lem:transverse_microstalks}, and~\ref{lem:uniqueness_of_simple_eigenobjects}). In Definition~\ref{def:semilinear_functor} the orbit of $t^\lambda$ has label $-w_{\rm long}\lambda$. Precompose by $\theta_J$, respecting fusion and transport (Lemma~\ref{lem:satake_descent_and_opposition}). Oppositions cancel, fixing diagrams (Lemma~\ref{lem:monodromy_for_varying_forms}). Since $Z'=1$, this gives eigenmaps and by inversion $\gamma$. Transport on the shifted cofiber line has nonzero supertrace.
\end{proof}

\begin{lemma}\label{lem:generic_restriction_of_ula_complexes}
For $\mathcal C/S_1,\mathcal X/S_2$ over $S_b$ (Lemma~\ref{lem:orbit_curves}) use fiber inclusions $j_\eta,i_s$, split Grassmannian orbit inclusion $j_\lambda$ at $t^{-\lambda}$ (Lemma~\ref{lem:split_satake_normalization}). For $K\in D^b_c$ on quasi-compact smooth charts set $\operatorname{van}(K):=\operatorname{cofib}(i_s^*K\to i_s^*Rj_{\eta*}j_\eta^*K)$. ULA means universally locally acyclic, AIC absolutely integrally closed. In the next two lemmas use separated finitely presented schemes and smooth legs. Over an AIC valuation ring $j_\eta^*,Rj_{\eta*}$ identify ULA and generic complexes, preserving duality, exterior products and perverse truncations (\cite[4.1, 6.1, 6.7, 4.2]{hs23}). Over $S_b$ this extends to the bundle stack times any smooth leg space. On schemes over $S_b$ or the legs, proper images and exterior products preserve ULA.
\end{lemma}
\begin{proof}
In Lemmas~\ref{lem:vertical_patch} and~\ref{lem:reverse_monodromy} use AIC by construction and Puiseux. Descend this equivalence on smooth affine charts and affine covers of overlaps by Lemma~\ref{lem:tangent_map_of_the_bundle_chart} and smooth base change. Apply \cite[after 3.3 including (C), 3.2]{hs23} for proper images and dualizable products.
\end{proof}

\begin{lemma}\label{lem:ula_extension_of_satake_kernels}
For a reduced step $vs$ on the split affine flag, write $J_v$ for the constant cell sheaf extended by zero and $\pi_s$ for minimal projection. There is a triangle $J_{vs}\to\pi_s^*R\pi_{s*}J_v\to J_v$ and its dual for star extensions (\cite[(5.1.2)]{rs20}, \cite[Lemma~2.12, (2.13)]{rs21}). Each normalized orbit complex in Lemma~\ref{lem:generic_restriction_of_ula_complexes} has a relatively perverse ULA middle extension restricting to IC on both fibers. On the split affine line the iterated kernels extend as ULA complexes over the legs with the same Satake normalization, convolution and fusion on both fibers. The two functors of Definition~\ref{def:semilinear_functor} extend over $S_b$, respecting fiber restrictions and taking ULA inputs to complexes ULA over the legs and $S_b$.
\end{lemma}
\begin{proof}
The projection is smooth proper, with the two cells forming a section over the image and its complement. Starting at closed length-zero cells, the triangles give ULA by Lemma~\ref{lem:generic_restriction_of_ula_complexes}. Filter the orbit preimage by cells and descend along the smooth flag projection. Duality gives the star extension and relative perverse image gives both normalized fiber ICs.

Push twisted products of these extensions by composition and take sums. Smooth frame charts and properness on bounds give ULA (Lemma~\ref{lem:generic_restriction_of_ula_complexes}). Fibers are products of perverse cluster convolutions \cite[5.1.4]{zhu17}. Smooth legs and diagonals over $S_b$ extend tensor maps, permutations, jet actions and identities uniquely (Lemma~\ref{lem:generic_restriction_of_ula_complexes}). By properness and ULA normalized cohomology is lisse, extending Lemma~\ref{lem:split_satake_normalization} by normality and connectedness. At one special leg restriction matches simples, giving tensor equivalence \cite[5.1.1, 5.2.9, arXiv]{zhu17}. Grading fixes torus and Borel, labels fix dominant weights and relative determinant class fixes the pinned sum, hence each root component (Lemmas~\ref{lem:fusion_symmetry_and_pinning} and~\ref{lem:split_satake_normalization}). Proper base change specializes convolution to middle extension of the disjoint product after leg shift \cite[5.4.2(2)]{zhu17}. Density gives identity on lisse cohomology. By faithfulness (Lemma~\ref{lem:split_satake_normalization}) tensor, symmetry and fusion persist on diagonals.

Split frames and \'etale coordinates separate clusters and detect collisions locally by the open diagonal. Graph completions give affine-line models \cite[\S5.4]{zhu17}. Transitions and cocycles extend uniquely by Lemma~\ref{lem:generic_restriction_of_ula_complexes}, with negative Ext zero by relative perversity. Smooth finite-jet descent preserves $u$-transport, cohomological diagram actions and each upstairs one-leg functor for $\widehat J$. Bounded chains have proper target support and local exterior products in source frames. Apply Lemma~\ref{lem:generic_restriction_of_ula_complexes}, proper base change and leg smoothness.
\end{proof}

\begin{lemma}\label{lem:specialization_of_hecke_eigenfamilies}
ULA extension specializes eigenfamilies with transport (Definition~\ref{def:family_transport}).
\end{lemma}
\begin{proof}
Extend lisse factors by Lemmas~\ref{lem:vertical_patch} and~\ref{lem:balanced_torsor_gluing}, $Z'$ acting by Lemma~\ref{lem:split_basepoint} if split, trivially otherwise. Use Lemma~\ref{lem:frobenius_on_monodromy_centralizers} for lisse multiplicities, Lemma~\ref{lem:generic_restriction_of_ula_complexes} for coefficients. By Lemma~\ref{lem:ula_extension_of_satake_kernels} finite sums stay ULA under $u^*$, so maps and identities extend uniquely and specialize.
\end{proof}

\begin{definition}\label{def:cofiber_test}
In relative coordinates $(t,z)$ on $Y$ extending $a$ at $z=0$ add $y_j$ per $z_j$, $1\le j\le l$. Set $f_Y:=\sum_i t_i+\sum_j z_jy_j$, $\mathcal V_Y(K):=\operatorname{van}(K|_{f_Y=0})$ after pullback. At $\kappa(L)_s$ let $\mathcal E$ parametrize dual Higgs fields taking value one on simple positive vectors, zero on higher ones. Write $\beta$ for the $U_+:=\Gamma(C_s,\mathcal U_s)$-orbit map of $\xi\in\mathcal E$ zero elsewhere.
\end{definition}

\begin{lemma}\label{lem:smooth_vanishing_cycle_criterion}
Over $S_b$ (Lemma~\ref{lem:generic_restriction_of_ula_complexes}) fix smooth $h_1,h_2:Z\to Y'$ of separated schemes of finite presentation, $f\in\Gamma(Y',\mathcal O)$, geometric special $x\in Z$, ULA $B$ on $Y'$ with $h_1^*B\simeq h_2^*B$ over $\eta$. $fh_1(x)=0$ and $d(fh_1)_x|_{\ker(dh_2)_x}\ne0$ give $\operatorname{van}(B|_{f=0})_{h_1(x)}=0$.
\end{lemma}
\begin{proof}
Extend the isomorphism by Lemma~\ref{lem:generic_restriction_of_ula_complexes}. On $V(fh_1)$ near $x$, $h_2$ remains smooth by hypothesis, so $h_1^*B$ stays ULA. Descend by smooth base change along $h_1$.
\end{proof}

\begin{lemma}\label{lem:support_of_the_cofiber_test}
For $K$ ULA on $\mathcal B_C$, the test in Definition~\ref{def:cofiber_test} on the chart of Lemma~\ref{lem:equivariant_etale_bundle_chart} is supported over $t=z=0$. This holds also for relative perverse cohomology on $Y$. At $t=z=0$, $y\mapsto df_Y$ identifies $(\mathbb A^l,0)$ with $(\mathcal E,\xi)$ of Definition~\ref{def:cofiber_test}.
\end{lemma}
\begin{proof}
Relative perverse cohomology preserves ULA by Lemma~\ref{lem:generic_restriction_of_ula_complexes} and $H$-equivariance by shifted smooth exactness on fibers. For $z_j\ne0$ solve for $y_j$, a smooth projection. For $z=0$, $t_i\ne0$, use Lemma~\ref{lem:smooth_vanishing_cycle_criterion} with projection and $i$-th scaling (Lemma~\ref{lem:tangent_map_of_the_bundle_chart}) fixing $y$, as $f_Y$ has derivative $t_i$. Dualize $T_0Y=H^1(C_s,\mathfrak a_s)$ (Lemmas~\ref{lem:tangent_map_of_the_bundle_chart}, \ref{lem:equivariant_etale_bundle_chart}, and~\ref{lem:canonical_residues}), taking invariants with trace scaled by $1/|\Gamma|$ on the characteristic-zero quotient. In $df_Y=\sum_i dt_i+\sum_j y_j dz_j$ the sums prescribe simple orbit ones and arbitrary free values elsewhere, higher positive heights zero (Lemmas~\ref{lem:extension_classes} and~\ref{lem:tangent_map_of_the_bundle_chart}).
\end{proof}

\begin{lemma}[Split orbit]\label{lem:split_finite_orbit}
For split $J$ over an algebraically closed field let $\mathfrak j:=\operatorname{Lie}J$, $B^\pm$ the pinned and opposite Borels, $\mathfrak n^-$ the negative radical and $P\subset\mathfrak j^\vee$ the forms taking value one on simple positive vectors $e_\alpha$, zero on higher ones. Define $\xi_0\in P$ by $\xi_0|_{\operatorname{Lie}B^-}=0$ and $b(v):=v\xi_0:=\xi_0\circ\operatorname{Ad}(v^{-1})$ on $N_+$ of Lemma~\ref{lem:smooth_group_scheme_and_open_cell}, with coordinates $v_\gamma$ ordered by height then orbit. Each $\phi\in P$ kills finitely many Borel nilradicals and $\xi_0$ only that of $B^-$. The map $b:N_+\to P$ is finite and injective on geometric points. The orbit map $\beta$ on $\mathcal E$ is a finite universal homeomorphism onto its image.
\end{lemma}
\begin{proof}
Write a nilradical as $\operatorname{Ad}(c\dot w)\mathfrak n^-$ with $c\in B^-$. A left descent $\alpha$ of $w$ puts $\operatorname{Ad}(c)e_\alpha$ there, a nonzero multiple of $e_\alpha$ modulo $\operatorname{Lie}B^-$ by simplicity. Thus $\xi_0$ forces $w=1$. Finiteness is open by proper flag incidence and semicontinuity. The contraction $u\kappa(u)\phi$ preserves it for $u\ne0$ and tends to $\xi_0$ by the height factors $u^{1-j}$ of Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}. Conjugation adds only higher positive terms. By uniqueness the geometric stabilizer lies in $N_+\cap B^-=1$. For $\kappa$-conjugation and the preceding contraction, $b$ is equivariant with positive weights. In the graded map $A\to D$, $D/A_{>0}D$ is finite dimensional by support at identity. Homogeneous lifts of a basis generate by degree induction.

By Lemmas~\ref{lem:orbit_pinning} and~\ref{lem:smooth_group_scheme_and_open_cell}, $U_+$ is affine space in root sections determined at geometric generic points by local freeness and reducedness. There the orbit calculation gives the action and injectivity. Repeat the graded argument using Lemma~\ref{lem:tangent_map_of_the_bundle_chart} for finiteness, hence the claim.
\end{proof}

\begin{lemma}\label{lem:generic_flag_lift}
Over algebraically closed extensions of the special field let $\phi\in\mathcal E$ kill $\operatorname{Lie}B_\phi$ for a Borel at each geometric generic point of $C_s$. Rational means defined over the component fields. $B_\phi$ is unique, opposite to $B^+$, with $\phi$ detecting simple lines modulo $\operatorname{Lie}B_\phi$.
\end{lemma}
\begin{proof}
Split and frame $L$. Write $B_\phi={}^{v\dot w}B^-$, $v\in N_+$. For $w\ne1$ a descent (Lemma~\ref{lem:split_finite_orbit}) puts $\operatorname{Ad}(v)e_\alpha$ of value one in $\operatorname{Lie}B_\phi$. Thus $w=1$, so $v^{-1}\phi=\xi_0$ by the prescribed values.
\end{proof}

\begin{definition}\label{def:specialization_cofiber_and_attracting_locus}
On $Y/S_b$ (Lemma~\ref{lem:equivariant_etale_bundle_chart}) use $a_Y$ for $z=0$, $o$ for zero, $p:Y':=Y\times\mathbb A_y^l\to Y$, $i:D:=V(f_Y)\hookrightarrow Y'$ (Definition~\ref{def:cofiber_test}), $j$ complementary. Set $\mathbf U:=\Gamma(C,\mathcal U)$ with special fiber $U_+$. Trivialize $P_t$ at zero (Lemmas~\ref{lem:equivariant_unipotent_torsor_twists} and~\ref{lem:tangent_map_of_the_bundle_chart}). Denote the bundle at $y$ by $P(y)$.

Over $S_b$ use $\Psi:=d^*Rg_*$ for generic and special inclusions $g,d$, indexing $i,j$ by fiber. For ULA $B$ on $Y$ put $P:=(p^*B)_\eta[l]$, $Q:=\mathcal V_Y(B)[l-1]$ on $D_s$. Set $\Lambda:=Rj_{0*}E$, $j_0:\mathbb G_m\hookrightarrow\mathbb A^1$, $\Lambda_0:=0^*\Lambda$, $B':=p^*B\otimes f_Y^*\Lambda$ for $B$ pulled from ULA $K$ on $\mathcal B_C$ or its relative perverse cohomologies on $Y$. Give $t_i,z_k,y_k$ on $Y'$ weights $1,-m_k,1+m_k$ for $\kappa$, $m_k\ge0$. For fixed and attracting loci $F,A^+$, limit $q:A^+\to F$, section $o_F$, put $\Phi(M):=Rq_!(M|_{A^+})$. Set $M:=\mathscr W(a_Y^*B)$ (Lemma~\ref{lem:cofiber_cube}), $W_B:=\operatorname{cofib}(M_s\to M_\eta)$ by specialization via contraction.
\end{definition}

\subsection{Isolated modifications, gluing and trace at congruence level}\label{subsec:isolated_modification}

\begin{lemma}\label{lem:coweight_for_an_isolated_modification}
For split $J/k$ of Lemma~\ref{lem:split_finite_orbit} use $R:=k[[t]]$, $\mathfrak j_R:=\mathfrak j\otimes R$, $d\lambda:=d_1\lambda(1)$, $[e_\alpha,e_{-\alpha}]=d\alpha^\vee$, $\operatorname{Gr}_\lambda:=J(R)t^\lambda J(R)/J(R)$. Call $x\in J(k((t)))/J(R)$ regular for $\varphi\in\mathfrak j_R^\vee$ if $\varphi(\operatorname{Ad}(x)\mathfrak j_R)\subset R$. Let $\psi:=\varphi(0)$ kill finitely many Borel nilradicals, no Borel algebra, $h:=\psi|_{\operatorname{Lie}T_J}$. Each form on $\operatorname{Lie}M$ for Levi $M\supset T_J$ kills some Borel nilradical of $M$. After constant conjugation some $\lambda$ has $h(d\lambda)\ne0$ and $\psi(e_{-\alpha})=0$ for $\langle\alpha,\lambda\rangle>0$. It is the coroot of a long root or lifts a nonzero minuscule adjoint coweight.
\end{lemma}
\begin{proof}
Coroot differentials are nonzero by saturation (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}) and Weyl conjugacy. At a torus form detecting all, zero on roots, the action on the positive nilradical annihilator is submersive since opposite roots pair diagonally nontrivially. Proper flag incidence closes the image. Kill the positive radical, so $h\ne0$. Conjugation by $x_\alpha(c)$ preserves both restrictions, adding $-ch(d\alpha^\vee)$ on $e_{-\alpha}$ by rank one. For other positive $\gamma$ of at most this height, correction weights $i\alpha-\gamma$ ($i>0$) are positive if roots. Kill $\psi(e_{-\alpha})$ in increasing height for $h(d\alpha^\vee)\ne0$. Long-root coroots span the coroot lattice by Weyl stability and $s_j\alpha_i^\vee-\alpha_i^\vee=\alpha_j^\vee$ for adjacent $\alpha_j$ no longer than $\alpha_i$ (Lemma~\ref{lem:finite_dynkin}). Choose detected $\lambda=\delta^\vee$ minimizing $\langle\rho_{\rm rt},\lambda\rangle$. Failure requires $0<\alpha\ne\delta$, $h(d\alpha^\vee)=0$, hence $\langle\alpha,\lambda\rangle=1$ by length. Thus $s_\alpha\lambda=\lambda-\alpha^\vee$ contradicts minimality.

If no coroot is detected, $h\circ d$ descends nontrivially modulo coroots since differentials span. Now $h\ne0$ forces $I\ne\varnothing$ (Definition~\ref{def:trace_enlargement}), so Lemma~\ref{lem:fundamental_weights_and_central_cocharacters} give a liftable nonzero adjoint class by transposing the Cartan matrix. If needed, add an undetected lift to a detected lift of zero class. Apply Lemma~\ref{lem:finite_dynkin} dually, adding coroots to reach a minuscule projection without affecting detection. Its antidominant representative pairs positively only with negative roots.
\end{proof}

\begin{definition}[Smooth maps]\label{def:isolated_modification_correspondence}
Over $S_b$ (Lemma~\ref{lem:generic_restriction_of_ula_complexes}) fix smooth separated finitely presented $Y_0,Y_1,T,Z$, proper finitely presented $h:\overline Z\to Y_1$, \'etale $e_0:Z\to\overline Z$ and ULA $B,\overline B$ on $Y_0,\overline Z$. Require $b:=he_0$ and $(a,c):Z\to Y_0\times T$ smooth of relative dimension $d\ge1$ and $e_0^*\overline B\simeq a^*B$. Take $f:Y_0\to\mathbb A^1$ smooth along zero. Set $F:=fa$, $Z_f:=V(F)$, $D:=V(d_{Z/Y_1}F)|_{Z_{f,s}}$, $M:=\operatorname{van}((a^*B)|_{Z_f})$. Fix a geometric closed $z\in D$. Set $P:=Z_f\times_{Y_1}\overline Z$ with projection $q$ to $Z_f$, section $e$ induced by $e_0$ and $A$ pulled back from $\overline B$.

For a complex $A$ on $P$ and a regular closed immersion $e:P_0\hookrightarrow P$ of codimension $d$ use the Gysin map $e_*e^*A(-d)[-2d]\to A$ of \cite[2.3.1]{rio14} and derived sections $R\Gamma_D$ with support as a sheaf. Define $Q\subset Z\times\mathbb P^{2d}$ by $\sum_i y_ir_i+Fw^2=0$ in $[y:r:w]$, $Q_0:=V(y,F)=Z_f\times\mathbb P^d$, $\pi:Q_0\to Z_f$ projection, $v$ its section $r=0$ and $A_Q$ the pullback of $a^*B$. Near $z$ let $r:Z_{f,s}\to\mathbb A^d$ give $d_{Z/Y_1}F$ in relative \'etale coordinates $u_i$ of $b$. Locally $D=V(r)$.
\end{definition}

\begin{lemma}[Test]\label{lem:nonzero_residue_at_an_isolated_leg}
Fix $K$ from Lemma~\ref{lem:specialization_of_hecke_eigenfamilies}, closed $p_0=(o_s,y)$ in Definition~\ref{def:specialization_cofiber_and_attracting_locus} and bundle $E_0$ there. Let $\phi_y$ in Lemma~\ref{lem:support_of_the_cofiber_test} kill no Borel algebra at some geometric generic point. Then at some $x\in C_s^\circ$ on that component there is an isolated regular modification $E_1$ via $gt^\lambda$ satisfying $\operatorname{Res}_x\langle\phi_y,\operatorname{Ad}(g)d\lambda/t\rangle\ne0$.
\end{lemma}
\begin{proof}
Use a frame compatible with $\kappa(L)$ on an \'etale splitting open. By Lemma~\ref{lem:split_finite_orbit} and properness of flag incidence choose a closed geometric leg $x$ where $\phi_y=\varphi(t)\,dt$ satisfies the hypotheses of Lemma~\ref{lem:coweight_for_an_isolated_modification}. Take the conjugation and $\lambda$ it supplies. Regularity at $t^\lambda$ requires $t^{\langle\alpha,\lambda\rangle}\mid\varphi(e_{-\alpha})$ for positive pairings. This gives one power. By root lengths only $\lambda=\delta^\vee$, $\alpha=\delta$ needs a second. Conjugating by $x_\delta(ct)$ fixes $\psi$ and subtracts $ch(d\delta^\vee)$ from the linear coefficient by differentiation. Solve uniquely for $c$ and undo conjugations by $g$, obtaining residue $\varphi(0)(\operatorname{Ad}(g(0))d\lambda)=h(d\lambda)\ne0$.

For the nonpositive parabolic $P$ of $\lambda$, the fiber of $rt^\lambda\mapsto r(0)P$ at $P$ is a point for minuscule projection, a line for long coroots \cite[\S9.3, Rem.~9.7]{fg21}. In normalized frames regularity forces $r(0)^{-1}\psi$ to kill the radical by divisibility. By Lemma~\ref{lem:coweight_for_an_isolated_modification} on the Levi, $r(0)Pr(0)^{-1}$ contains a Borel whose nilradical $\psi$ kills. These finitely many Borels determine the parabolics. Regularity is closed by polar jets and excludes $x_\delta(ct)t^\lambda$ for $c\ne0$ by uniqueness, giving isolation.
\end{proof}

\begin{lemma}[Hecke charts]\label{lem:etale_chart_for_isolated_modifications}
Over an affine \'etale neighborhood $T$ of $x$ on the splitting cover let $\overline H$ parametrize modifications bounded by the dominant conjugate of $\lambda$ in Lemma~\ref{lem:nonzero_residue_at_an_isolated_leg}, with open orbit $H$, source $p_0'$, target $p_1'$ and $d:=\dim\operatorname{Gr}_\lambda$. Put $Y_0:=Y'$ near $p_0$, $f:=f_Y$. Take a smooth affine bundle chart $Y_1'$ at $E_1$, $Y_1:=Y_1'\times T$, $\overline Z:=\overline H\times_{p_1',\mathcal B_C}Y_1'$. After shrinking and adding affine factors, this gives an \'etale chart as in Definition~\ref{def:isolated_modification_correspondence} at the modification, with source $a$ and leg $c$.
\end{lemma}
\begin{proof}
In jet frames both projections including the leg give projective bounded Grassmannians with smooth open jet orbits \cite[Definition~4.3.4 and Lemma~4.3.7]{rs20} of dimension $d>0$ by noncentrality (Lemma~\ref{lem:coweight_for_an_isolated_modification}). Equalize chart dimensions over $\mathcal B_C$ by smooth base change preserving test stalks (Lemmas~\ref{lem:tangent_map_of_the_bundle_chart} and~\ref{lem:equivariant_etale_bundle_chart}). On $Y_0\times_{\mathcal B_C}H\times_{\mathcal B_C}Y_1'$ forgetting either chart is smooth of equal dimension. Cut out $Z$ by functions vanishing at the point whose differentials give bases on both relative tangents, two dense open conditions over an infinite field. Apply the Jacobian criterion.
\end{proof}

\begin{lemma}\label{lem:regular_lattices_for_nonrational_flags}
On $C:=\mathcal X_{S_2}$ (Lemma~\ref{lem:vertical_patch}) fix $p_*=(o_s,y)\in Y'(k)$ (Definition~\ref{def:specialization_cofiber_and_attracting_locus}), $k:=k(s)$, $P^\flat:=\kappa(L)_s$ its bundle. Let $\phi:=\phi_y$ (Lemma~\ref{lem:support_of_the_cofiber_test}) have a nonrational flag (Lemma~\ref{lem:generic_flag_lift}). At geometric $x\in C_s^\circ$ (Lemma~\ref{lem:orbit_curves}) a disc bundle identified with $P^\flat$ off $x$ is a regular lattice if $\phi$ extends in its canonically twisted dual adjoint bundle, with value $\phi_x$. On the smooth completion $X'$ of a splitting cover component, genus $g'$, pull back $\omega_{C_s}$ to $M$, $L_s$ via $\kappa$ to $P'$. Fix an effective boundary divisor $A'$ clearing poles of $\phi$ in $(\operatorname{ad}P')^\vee\otimes M$. There is an affine open $\Omega\subset\widetilde C^\circ$ with connected nonempty fibers and an \'etale coordinate $u$ such that every regular lattice over $\Omega_s$ has $\phi_x\ne0$ killing a Borel algebra.
\end{lemma}
\begin{proof}
By uniqueness (Lemma~\ref{lem:generic_flag_lift}) the flag has nontrivial finite purely inseparable defining field. Enlarging constants gives separable function field extensions by perfectness of $k$ and geometric integrality on finitely generated subextensions. Thus the flag stays nonrational on each component of the \'etale splitting cover. After any algebraically closed extension of $k$, glue regular lattices with $\phi_x=0$ at $N$ distinct points upstairs to $P'$ by \cite[1.4.3]{zhu17}, obtaining $P^\sharp$ with field twisted by $M_N:=M(A'-\sum x_i)$. Suppose $\deg M_N<\min(0,2-2g')$. For the enlarged function field $K'$ take minimal $r>0$ defining the flag over $(K')^{1/p^r}$. Properness extends it to $\sigma:X'_r\to\operatorname{Fl}(P^\sharp)$ over the degree $p^r$ Frobenius cover $\pi_r:X'_r\to X'$ of genus $g'$. Since $d\pi_r=0$, $d\sigma$ is vertical. Filter the relative tangent by negative height. By density the field kills the Borel and gives nonzero maps from the simple lines to $\pi_r^*M_N$ (Lemma~\ref{lem:generic_flag_lift}). Thus all negative root degrees, sums of degrees $\le p^r\deg M_N$, are below $2-2g'$. Hence $d\sigma=0$ by the tangent line degree. A separating $p$-basis descends the flag to the differential kernel $(K')^{1/p^{r-1}}$, impossible.

At most $\deg M+\deg A'+\max(0,2g'-2)$ points upstairs are exceptional by embedding finitely many witnesses in common algebraically closed constants. Varying a transcendence basis gives infinitely many conjugates unless $k$-rational. Proper flag incidence specializes the annihilated Borel on each disc. Choose an affine \'etale coordinate neighborhood in the smooth cover over $S_2$ with irreducible special fiber avoiding exceptions. Flatness gives generic density and smoothness over a normal base gives local domains. Shrink affinely off other generic component closures.
\end{proof}

\begin{lemma}[Sites and chains]\label{lem:projectivity_of_modification_chains}
Set $m:=|\Phi_J|$, $\lambda:=\sum_{\gamma>0}\gamma^\vee$ and inflate the simple $\widehat D$-module $V$ of highest weight $\lambda$ to $\widehat J$. Let $X_m\subset\Omega^{m+1}$ require $x_i\ne\sigma x_j$ for $i\ne j$, $1\ne\sigma\in\Gamma$. Over $Y'\times X_m$ let $\pi:\mathcal H\to Y'\times X_m$ parametrize chains from $P_0$ on $Y'$ modifying once at each $x_1,\ldots,x_m$ in prescribed order, source $P_h$ bounded by $\lambda$ relative to target $P_{h-1}$ as in Lemma~\ref{lem:generic_restriction_of_ula_complexes}. $\pi$ is projective, finitely presented, with split disc steps.
\end{lemma}
\begin{proof}
Equal images force equal sites. Discs split and frames lift smoothly. Gluing \cite[1.4.3]{zhu17} gives locally one proper finitely presented bounded Grassmannian (Lemma~\ref{lem:etale_chart_for_isolated_modifications}) per step. Embed in $\mathrm{GL}_n$. Between $t^{\pm N}$ times the previous lattice, lattices give subbundles modulo the lower bound \cite[1.1.5, proof of 3.1.3]{zhu17} in frames. Extensions preserve closed reductions by schematic density off $t=0$, giving a proper monomorphism into a relative Grassmannian, hence a closed immersion.
\end{proof}

\begin{definition}\label{def:chain_kernels_and_diagonal_projector}
On $\mathcal H$ let $B_W$ be the ULA extension (Lemma~\ref{lem:specialization_of_hecke_eigenfamilies}) of generic step kernels $\operatorname{Sat}_V\otimes P_m^*F_{W,\eta}$. Put $f:=f_Y$, $f_{\mathcal H}:=f\operatorname{pr}_{Y'}\pi$. In $\mathcal R$ over $p_*$ require $\phi$ regular on all $P_h$ at all sites via identification elsewhere. Put $D_b:=b\sum_{i=1}^m[x_i]$ ($b\ge1$). For $b\gg0$, $1\le h\le m$, jets of $A_h:=\operatorname{Res}_{D_b/\mathcal H}\operatorname{Aut}(P_h)|_{D_b}$ translate formal lattices $P_j$ for $j<h$ along the graphs, fixing $P_h,\ldots,P_m$. Glue two copies $\pm$ of $X_m$ off $L_i:=\bigcup_{0\le j<i}V(x_i=x_j)$ ($1\le i\le m$). On the fiber product $r:\mathscr D\to X_m$ put $\nabla:=V(x_0=\cdots=x_m)$, $\Pi:=\prod_i(1-b_i^*)$ for minus retractions on individual factors. Order chains (Lemma~\ref{lem:projectivity_of_modification_chains}) by decreasing plus then increasing minus indices. For $a$ plus sites put $P_{\rm mid}:=P_a$, $G_0:=\operatorname{ad}(P_a|_{x_0})$ in the splitting.
\end{definition}

\begin{lemma}\label{lem:projection_onto_diagonal_cohomology}
For a bounded below complex $H$ on $X_m$, $\Pi$ projects $R\Gamma(\mathscr D,r^*H)$ onto $R\Gamma_\nabla(X_m,H)$ by extension from the all-plus chart, also after base change. Chains, endpoints, generic kernel products, regular loci and $P_{\rm mid}|_{x_0}$ glue over $\mathscr D$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:chain_kernels_and_diagonal_projector} pullback splits minus restriction with projector $b_i^*$. By excision its fiber is cohomology on the plus chart supported on $L_i$. Open restriction respects supports, leaving after iteration $\bigcap_iL_i=\nabla$ since each site repeats an earlier one. This works universally. Count the cut as step zero. For $j<i$, $i$ precedes $j$ exactly for plus at $i$. Sign changes avoid $L_i$, preserving order within coincident clusters. Distinct clusters separate locally downstairs (Lemma~\ref{lem:projectivity_of_modification_chains}). Formal gluing (Lemma~\ref{lem:projectivity_of_modification_chains}) canonically matches chains per cluster, preserving endpoints, kernels, regularity and at zero the cut and middle fiber.
\end{proof}

\begin{lemma}\label{lem:fusion_of_modification_chains}
For smooth separated $T\to X_{m,\eta}$ of finite type fix a split $J$-bundle $P_0$ on the formal neighborhoods of the sites. Let $H\to T$ be the reduced image of chains in endpoint modifications and $\mathscr S$ the fusion kernel for $V^{\boxtimes m}$ from distinct moving sites. The endpoint image $H$ is chart independent. Composition pushes the generic kernel product to $r^*\mathscr S$ on $H\times_{X_m}\mathscr D$ with diagonal Satake fiber $V^{\otimes m}$.
\end{lemma}
\begin{proof}
Smoothness of finite flat restriction lifts frames on the graph sum \'etale locally, then smoothness lifts them formally. Over $X_{m,\eta}$ local products with irreducible Schubert varieties give irreducible chains (Lemma~\ref{lem:regular_lattices_for_nonrational_flags}). Their proper image is the closure from disjoint legs in any order, preserved by smooth base change. In coordinates of Lemma~\ref{lem:ula_extension_of_satake_kernels} with $x_0$ an extra smooth variable, \cite[3.20]{ric14} gives the twisted product in frames. On $\mathbb A^1$ convolution is ULA middle extension up to base shift with diagonal tensor product \cite[3.22, 3.24, 1.1]{ric14}. Agreement on disjoint legs (Lemma~\ref{lem:projection_onto_diagonal_cohomology}) gives descent by uniqueness and shifted smooth pullback.
\end{proof}

\begin{lemma}\label{lem:diagonal_gysin_map_and_satake_endomorphism}
For $i:\nabla_\eta\times_{X_m} H\hookrightarrow H$, $e\in\operatorname{End}(i^*\mathscr S)$ let $\mathcal G(e):r^*\mathscr S\to r^*\mathscr S[2m](m)$ compose restriction to the all-plus lift $i_+$, $e$ and diagonal Gysin. Let $A$ push $c_m(G_0)\cup-$ to these terms by Lemma~\ref{lem:fusion_of_modification_chains}. Pullbacks in Definition~\ref{def:chain_kernels_and_diagonal_projector} use descent from $H$. One $e\in\operatorname{End}_{\widehat D}(V^{\otimes m})$ in Lemma~\ref{lem:fusion_of_modification_chains} gives $\Pi A=\mathcal G(e)$ for all initial bundles.
\end{lemma}
\begin{proof}
For the diagonal we have $i^*\mathscr S\simeq i^!\mathscr S[2m](m)$ by its class. Check before proper composition in Lemma~\ref{lem:fusion_of_modification_chains} by base change, duality and the projection formula. By successive jet frames and the coordinate $u$, locally the chain is the product of the base and Schubert varieties, the kernel pulled from those factors. Tensor with purity for the smooth codimension-$m$ base diagonal. Its class is the product of the coordinate classes by \cite[2.3.3]{rio14}. Apply Lemma~\ref{lem:projection_onto_diagonal_cohomology} to $R\mathcal Hom(\mathscr S,\mathscr S(m))$ on $H$. By adjunction and this purity isomorphism the supported group in degree $2m$ is $\operatorname{Hom}(i^*\mathscr S,i^!\mathscr S[2m](m))=\operatorname{End}(i^*\mathscr S)$ with inclusion $\mathcal G$. For trivial initial bundle over $X_{m,\eta}$ the diagonal family has constant Satake fiber $V^{\otimes m}$ in coordinate $u$ by Lemma~\ref{lem:fusion_of_modification_chains}. Perversity up to shift kills negative self-maps. Hence by connectedness (Lemma~\ref{lem:regular_lattices_for_nonrational_flags}) endomorphisms are those of one fiber, the $\widehat D$-endomorphisms by Satake and surjectivity in Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}. Equivariance makes $e$ frame independent. Pull back in smooth frames by Lemma~\ref{lem:fusion_of_modification_chains} and descend by the same vanishing on overlaps.
\end{proof}

\begin{lemma}\label{lem:vanishing_for_nonrational_flags}
In Lemma~\ref{lem:regular_lattices_for_nonrational_flags}, $\mathcal V_Y(F_W)_{p_*}=0$ for all coefficients of Lemma~\ref{lem:specialization_of_hecke_eigenfamilies}.
\end{lemma}
\begin{proof}
For the graph equation $\tau$ in Definition~\ref{def:chain_kernels_and_diagonal_projector}, boundedness gives $\tau^b\operatorname{ad}P_h\subset\operatorname{ad}P_0$ for all $h$ and large $b$. Since $D_b$ is finite flat of additive degree even at collisions, $\tau^b\phi|_{P_h}\bmod\tau^b$ are bundle sections cutting out $\mathcal R$. Cartier division extends $\phi$ on $\mathcal R_{\rm red}$.

Over $p_*$ the cofiber $\operatorname{van}(B_W|_{f_{\mathcal H}=0})$ is supported on $\mathcal R$. Indeed translations (Definition~\ref{def:chain_kernels_and_diagonal_projector}) preserve generic kernel products independently of lifts. Finite flat restriction makes $A_h$ smooth affine, so jets lift locally through successive affine thickenings. Induce the faithful representation in Lemma~\ref{lem:projectivity_of_modification_chains} over the finite diagram group for descent. Uniformly $\tau^NM_h\subset M_j\subset\tau^{-N}M_h$. For the ratio $u$ of lifts, $(u-1)M_j\subset\tau^{b-N}M_h\subset\tau^{b-2N}M_j$, likewise for its inverse. Hence lattices and closed reductions agree. Glue off graphs. In formal frames lifts identify steps through $h$ and fix later ones canonically for $b-2N$ beyond the equivariance orders (Lemma~\ref{lem:ula_extension_of_satake_kernels}). Extend by ULA (Lemmas~\ref{lem:generic_restriction_of_ula_complexes} and~\ref{lem:projectivity_of_modification_chains}).

By constructibility and closedness test a closed point with a pole on $P_h$. Forgetting an $A_h$-jet and chart lift of the translated initial bundle is smooth by jet and chart smoothness. Inversion exchanges this projection $h_2$ and translate $h_1$ since $P_h$ and sites stay fixed. Generic pullbacks agree since translation preserves $P_m$. Chart smoothness lifts infinitesimal jets at identity in the $h_2$-fiber. Gluing by $1+\epsilon v$, $\epsilon^2=0$, changes $P_0$ by principal part $\pm v$ for $v\in\operatorname{ad}P_h$. Thus $d(f_{\mathcal H}h_1)$ is $\pm\operatorname{Res}\langle\phi,v\rangle$ (Lemmas~\ref{lem:support_of_the_cofiber_test} and~\ref{lem:canonical_residues}), depending only on the jet by the pole bound. Frame vectors times nonnegative powers detect poles. Apply Lemma~\ref{lem:smooth_vanishing_cycle_criterion} on an affine \'etale neighborhood.

Let $V_1\subset V^{\otimes m}$ be the constituent of highest weight $m\lambda$. Put $\operatorname{ht}(\gamma):=\langle\gamma,\rho^\vee\rangle$ and let $N_i$ be the preimage of $x_i=x_0$ in the plus chart of double $i$ on $\mathscr D_\eta$. For finite $I$ and a $\widehat D^I$-module $Q$ take $\mathcal L_Q$ lisse on $(\widetilde C^\circ)^I$ from the lifted torsor via $\widehat J\to\widehat D$ and the transform $H^{\rm sp}_{I,Q}$ with the target convention of Definition~\ref{def:semilinear_functor} in the site splittings. For a finite dimensional $Z'$-module $W$ and simple $U$ put $\mathcal M_U:=\operatorname{Hom}_{Z'}(U,W\otimes\bigotimes_i x_i^*\mathcal L_V)$ on $X_m$ ($1\le i\le m$). On $r^*\mathcal M_U$ let $G(e_U)$ restrict to the all-plus diagonal, apply $e_U$ induced by Lemma~\ref{lem:diagonal_gysin_map_and_satake_endomorphism} and take Gysin of degree $2m$, twist $m$, also on fibers. Set $A_W:=R\pi_*(c_m(G_0)\cup-)$ on the glued image of $B_W$ over $Y'\times\mathscr D$. Over $S_2$, $R\pi_*B_W\simeq\bigoplus_U F_U|_{Y'}\boxtimes r^*\mathcal M_U$ with $\Pi A_W$ acting by $\bigoplus_U\operatorname{id}\boxtimes G(e_U)$. Indeed induce $Q$ to $(\widehat D\rtimes\Gamma)^I$ and project at the identity as in Lemma~\ref{lem:central_weight_hecke_equivalences}. Diagram sections trivialize functions on $\Gamma^I$ equivariantly for $Z'$. Thus the generic split eigenmap to $F_\eta(W\otimes\mathcal L_Q)$ respects permutations, products and repeated indices by naturality (Definitions~\ref{def:family_transport} and~\ref{def:hecke_family}). By formal gluing and fusion (Lemmas~\ref{lem:projectivity_of_modification_chains} and~\ref{lem:fusion_of_modification_chains}), tensoring by the $P_m$-factor of Definition~\ref{def:chain_kernels_and_diagonal_projector} and pushing to $P_0$ and sites gives precisely this transform on doubles. Proper base change preserves folds and projection formula preserves supported classes, sending $e$ to $e_U$ by naturality (Lemma~\ref{lem:diagonal_gysin_map_and_satake_endomorphism}). Multiplicities extend lisse with finite support by Lemma~\ref{lem:specialization_of_hecke_eigenfamilies}. Both sides are ULA by properness, smooth pullback and lisse tensor. Thus the comparison extends uniquely with its actions by Lemmas~\ref{lem:projection_onto_diagonal_cohomology} and~\ref{lem:generic_restriction_of_ula_complexes}, since the bundle and folds extend and transverse products specialize \cite[2.3.2--3]{rio14}.

For $K_U:=\mathcal V_Y(F_U)_{p_*}$ we claim $\operatorname{id}_{K_U}\otimes G(e_{U,s})=0$ for all $U,W$. Take specialization cofiber on $f=0$ at $p_*$. Base change and naturality preserve proper pushforward, \'etale folds and Chern action. Before pushforward this complex comes from $\mathcal R_{\rm red}$ by support and Lemma~\ref{lem:projection_onto_diagonal_cohomology}. Here evaluation on $P_{\rm mid}$ at $x_0$ divided by $du$ gives a nowhere zero section of $G_0^\vee$ killing a Borel algebra fiberwise by extension and Lemma~\ref{lem:regular_lattices_for_nonrational_flags}. Thus $c_m(G_0)=0$, killing the action by projection formula. Indeed for split $J$-bundles $P$ over finite type $k$-schemes, pullback to $P/T_J$ is injective in rational cohomology by integrating a top power of the relatively ample anticanonical class on flags and affine bundle invariance. Whitney \cite[1.3]{rio14} expresses $c_m(\operatorname{ad}P)$ there as the root class product. Under the stated section condition its dual root projection never vanishes. Otherwise the value is torus-fixed. A regular cocharacter limit in the nonempty projective locus of annihilated flags gives a Borel containing the torus, the centralizer of that cocharacter. Thus the value vanishes, impossible. The dual root bundle has a trivial subline, so Whitney gives zero. For $N$ on $f=0$ and lisse $M$ on the doubles, $\operatorname{van}(N)\boxtimes M_s\simeq\operatorname{van}(N\boxtimes M)$ by smooth base change and tensor compatibility, also for images from the smooth all-plus diagonal by proper base change. Naturality for restriction, endomorphism and class gives the claim. If $K_U\ne0$ for simple $U$, it contains a shifted field summand, forcing $G(e_{U,s})=0$ for every finite $W$. Purity identifies diagonal endomorphisms with $H^{2m}_{\nabla_s}(X_{m,s},\operatorname{End}(\mathcal M_{U,s})(m))$ with injective extension $G$ (Lemma~\ref{lem:projection_onto_diagonal_cohomology}). For the nonzero $Z'$-module fiber $L$ of $\mathcal L_{V_1}$ at a geometric diagonal point, take $W:=U\otimes L^\vee$. The multiplicity stalk contains the nonzero coevaluation in $\operatorname{Hom}_{Z'}(U,W\otimes L)$.

Compute its scalar by Lemma~\ref{lem:diagonal_gysin_map_and_satake_endomorphism} on the torus section modifying the trivial bundle by $\lambda$ at every site. A cluster of size $a$ has position $a\lambda$, over whose orbit composition is an isomorphism \cite[p.~232, before 5.3]{ric14}, giving a unique chain with open steps. The kernel there is a shifted constant line, so $A$ is ordinary Chern action. Only plus sites precede the cut. Their graphs meet $x_0$ in $N_i$, closed since the base divisor lies in $L_i$. Thus each root divisor is $\langle\gamma,\lambda\rangle\sum_i N_i$ up to common sign. For even $m$ and $\lambda=2\rho^\vee$, the root product gives $c(\sum_i[N_i])^m$, $c:=\prod_{\gamma\in\Phi_J}2\operatorname{ht}(\gamma)$. Each $b_i^*$ kills only $[N_i]$, fixing the others. Thus $\Pi$ retains $m!$ products transverse along the plus diagonal by coordinates $u(x_i)-u(x_0)$. This gives $m!c[\nabla_\eta]\ne0$ by Lemma~\ref{lem:projection_onto_diagonal_cohomology}, purity and nonzero heights in characteristic zero. Only $V_1$ meets the top orbit there, once by highest weights. Comparison with $\mathcal G(e)$ gives $e|_{V_1}=m!c\,\mathrm{id}$. Hence $e_{U,s}$ acts on the chosen element by $m!c\ne0$, a contradiction. Use semisimplicity by Lemma~\ref{lem:frobenius_on_monodromy_centralizers}.
\end{proof}

\begin{lemma}\label{lem:support_on_the_unipotent_orbit}
For $K$ of Lemma~\ref{lem:specialization_of_hecke_eigenfamilies} on $Y$ of Lemma~\ref{lem:equivariant_etale_bundle_chart}, $\operatorname{supp}\mathcal V_Y(K)\subset\beta(U_+)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:support_of_the_cofiber_test} reduce to $t=z=0$, identifying $y$-space with $\mathcal E$ by differentials. By constructibility and closedness (Lemma~\ref{lem:split_finite_orbit}) test closed points off the orbit. Suppose some geometric generic component lacks an annihilated Borel algebra (Lemma~\ref{lem:nonzero_residue_at_an_isolated_leg}). In Lemma~\ref{lem:etale_chart_for_isolated_modifications} the first simple coordinate gives $df$ a unit coefficient. At a modification $E_2$ in the source and leg fiber put $\Lambda_i:=\Gamma(D_x,\operatorname{ad}E_i)$ in the common punctured disc. Fixing target and leg gives tangent $\Lambda_2/(\Lambda_2\cap\Lambda_0)$, since the stabilizer preserves both lattices of frames. Gluing by $1+\epsilon u$, $u\in\Lambda_2$, $\epsilon^2=0$, gives principal part $\pm u$. Hence $dF=\pm\operatorname{Res}_x\langle\phi_y,u\rangle$ (Lemmas~\ref{lem:support_of_the_cofiber_test} and~\ref{lem:canonical_residues}), the free orbit canceling trace normalization. Testing $t^ju$ for all $j\ge0$ detects regularity on $\Lambda_2$. The fiber is \'etale over the orbit, giving isolation (Lemma~\ref{lem:nonzero_residue_at_an_isolated_leg}). Fix $E_1$ and move the leg to $t=\epsilon$. Multiply source gluing by $gt^\lambda(t-\epsilon)^{-\lambda}g^{-1}=1+\epsilon\operatorname{Ad}(g)d\lambda/t$ so multiplication by $g(t-\epsilon)^\lambda$ restores the target frame. Lift by \'etaleness. The derivative gives the nonzero residue in Lemma~\ref{lem:nonzero_residue_at_an_isolated_leg} up to sign, hence smoothness by the Jacobian criterion.

Set $B:=K|_{Y_0}$ and take $\overline B$ the ULA integrand of Lemma~\ref{lem:ula_extension_of_satake_kernels} for the simple with highest weight conjugate to $\lambda$, since target frames invert $gt^\lambda$ (Definition~\ref{def:hecke_kernels_and_shtuka_cohomology}). Undo the orbit shift and twist (Lemma~\ref{lem:split_satake_normalization}), giving $a^*B$ on $Z$. By Lemma~\ref{lem:specialization_of_hecke_eigenfamilies} and Definition~\ref{def:family_transport} the one-leg image is a finite sum of ULA coefficients on $Y_1'$ tensored with lisse multiplicities on $T$. Smooth pullback and lisse tensoring give ULA on $Z_f$ near $z$, hence $\operatorname{van}((b|_{Z_f})^*Rh_*\overline B)=0$. We deduce $\operatorname{van}(B|_{f=0})_{a(z)}=0$ from isolation in $D$ on the $(a,c)$-fiber (Definition~\ref{def:isolated_modification_correspondence}).

For the regular immersion $e$ put $M_e:=\operatorname{van}(e^*A)$. Proper base change gives Gysin and restriction $e_{s*}M_e(-d)[-2d]\to\operatorname{van}(A)\to e_{s*}M_e$. The latter factors uniquely through $e_{s*}R\Gamma_{e_s^{-1}L}M_e$ for closed $L\supset\operatorname{supp}\operatorname{van}(A)$ by adjunction. Pullback preserves the class in unchanged regular codimension, with top normal Chern class on forgetting support (\cite[2.3.2]{rio14} and inverse limit). Specialization exchange is natural, invertible for smooth pullback. Here \'etale $e_0$ and smooth $b$ make $q$ smooth of relative dimension $d$ along the graph $e$, hence $e$ regular. Off $D$, smooth $(b,F)$ along special zeros gives smooth $P\to\overline Z$, so ULA permits $L=q_s^{-1}D$. Pushing by $q_s$ gives $M(-d)[-2d]\to R\Gamma_DM$ through $Rq_{s*}\operatorname{van}(A)$, zero near $z$ by proper base change for $q,h$.

For $Q_0\subset Q$ (Definition~\ref{def:isolated_modification_correspondence}) the cofiber vanishes off the section by smoothness over $Z$ where some $y_i$ or $r_i$ is nonzero. Along it $F$ is smooth. Linearization in $(y,F)$ surjects by $(r_1,\ldots,r_d,w^2):\mathcal O(1)^d\oplus\mathcal O\to\mathcal O(2)$, giving regular codimension $d$ with kernel the normal bundle $N$. Here $M_e=\pi_s^*M$ by smooth pullback. Purity $v_s^!\pi_s^*M=M(-d)[-2d]$ identifies the supported class with an endomorphism times the point class $[0]$ at $r=0$. Coordinate hyperplanes and the bundle formula \cite[1.2, 2.3.3]{rio14} recover it as the $H^d$ coefficient after forgetting support, $H:=c_1(\mathcal O(1))$. For $c_d(N)$ this is $[H^d](1+H)^d/(1+2H)=(-1)^d$ by binomial expansion and \cite[1.3]{rio14}.

By \'etale excision replace $P$ near the graph by $Z_f\times_{Y_1}Z$ near the diagonal, open and closed among lifts by separated \'etaleness. Locally $y_i:=u_i(w_1)-u_i(w_2)$ generate the diagonal ideal on $Z\times_{Y_1}Z$. Write $F(w_1)-F(w_2)=\sum y_ir_i$, giving the gradient modulo its square. On $F(w_1)=0$ the map $(w_2,[y:r:1])$ to $Q$ pulls $A_Q$ from $w_2$ and $Q_0$ back to the regular codimension-$d$ diagonal. The section pulls point support back to $D$. Smooth base change for $\pi$ gives specialization exchange on both outer terms. The middle pullback has diagonal support over $D$, hence naturality by adjunction. Thus the graph map cups with $(-1)^dr^*[0]$.

Shrink the smooth $d$-dimensional fiber to $V$ meeting $D$ only at $z$. Smooth base change gives constant $M|_V$ of stalk $\operatorname{van}(B|_{f=0})_{a(z)}$. Thus $(r|_V)^*[0]$ acts trivially with support at $z$. Parameters form a regular sequence, so derived and ordinary zeros agree. Hence this class is positive length times the point class \cite[Theorem~2.3.8(i)--(ii)]{gd77}, acting invertibly into shifted twisted supported cohomology by purity in characteristic zero. Thus the stalk vanishes. Smooth base change removes the extra affine factors, giving $\mathcal V_Y(K)_{p_0}=0$ (Definition~\ref{def:cofiber_test}).

Otherwise rational flags (Lemma~\ref{lem:generic_flag_lift}) force $\phi\in\beta(U_+)$. Horizontally rationality is automatic since lifts give rational flags. Indeed smoothness \cite[\S2.6 and Prop.~2.9(d)]{h13} forces trivial stabilizer. Thus $1$ generates $D$ over $A$ in Lemma~\ref{lem:split_finite_orbit}. Twist this closed immersion by $L$ on the cover using height factors $L^{1-j}$. Its ideal vanishes generically by Lemma~\ref{lem:generic_flag_lift}, hence everywhere by reducedness. Uniqueness gives equivariant descent. Vertically assume rationality. Frame $L$ at closed $x$ with special local ring $R_x$, field $K$, generic diagram algebra $\widetilde K$ and integral closure $\widetilde R_x$. Use special stalks $O_\gamma,I_\gamma$ (Lemma~\ref{lem:smooth_group_scheme_and_open_cell}) and lift coordinates $v_\gamma$ (Lemmas~\ref{lem:split_finite_orbit} and~\ref{lem:generic_flag_lift}). Rationality gives $v_{\sigma\gamma}=\sigma(v_\gamma)$. By trace and local freeness $O_i,I_i$ have $\omega$-duals $I_iL,O_iL$. Thus $\phi$ sends torus vectors dual to simples and tips to $I_i,O_i$ respectively and $e_{-\gamma}$ to $O_\gamma$ by Lemma~\ref{lem:smooth_group_scheme_and_open_cell}. Integrality (Lemma~\ref{lem:smooth_group_scheme_and_open_cell}) and finiteness of $b$ (Lemma~\ref{lem:split_finite_orbit}) give $v_\gamma\in\widetilde R_x$, in $R_x$ for fixed roots by normality. For $h_\alpha$ dual to $\alpha$ by Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}, $\operatorname{Ad}(v^{-1})h_\alpha\equiv h_\alpha+v_\alpha e_\alpha$ modulo higher roots, so $v_\alpha=\phi(h_\alpha)\in I_\alpha$. Mark $\gamma$ if $v_\gamma\in O_\gamma$, thus marking fixed and simple roots. At each height $j\ge2$ remove lower factors by Lemma~\ref{lem:smooth_group_scheme_and_open_cell} and simple ideal membership. At height $1-j$ we get $-\sum_{\operatorname{ht}\gamma=j}\xi_0([e_\gamma,e_{-\delta}])v_\gamma\in O_\delta$ since only one bracket reaches height one. Only simple increments of $\delta$ contribute, with signs $\pm1$ by simple lacing.

In $E_6$ mark a sole unmarked successor since its stabilizer is trivial and its ring contains $O_\delta$. On $1,3,4,5,6$ with $2$ at $4$, start at unit vectors and increment $a_i$ for $2a_i-\sum_{k\sim i}a_k=-1$. Root strings and positive simple pairings exhaust positive roots. Heights $2$--$11$ give $(5,5,5,4,3,3,2,1,1,1)$, then zero. Deleting $(1\,6)(3\,5)$-fixed vectors leaves $(4,4,4,2,2,2,2,0,0,0)$. One simultaneous pass per height leaves two each at $2,3,4$ only, the second none. In $D_4$ each end $i$ has sole successor $\gamma_i:=\alpha_0+\alpha_i$ with unchanged stabilizer, $0$ central. For other ends $k,l$ put $\gamma_{ik}:=\gamma_i+\alpha_k$. Swapping $k,l$ preserves signs (Lemma~\ref{lem:orbit_pinning}), so $v_{\gamma_{ik}}+v_{\gamma_{il}}\in O_{\gamma_i}$. Subtract from the invariant integral pair sum in $R_x$ for $v_{\gamma_{kl}}\in O_{\gamma_i}=O_{\gamma_{kl}}$ by complementary stabilizers. Higher roots are fixed (Definition~\ref{def:trace_enlargement}). Glue by separatedness. Off the orbit the vertical flag is nonrational. Apply Lemma~\ref{lem:vanishing_for_nonrational_flags}.
\end{proof}

\begin{lemma}\label{lem:trace_invariance_under_specialization}
Specialization of a family in Lemma~\ref{lem:specialization_of_hecke_eigenfamilies} preserves its trace.
\end{lemma}
\begin{proof}
On either trait compare $\mathscr W(a_s^*K_s)$ and $\mathscr W(a_\eta^*K_\eta)$ $u$-equivariantly, $K$ as in Lemma~\ref{lem:support_on_the_unipotent_orbit}. Take relative perverse cohomologies $B_i$ on $Y$ (Lemma~\ref{lem:support_of_the_cofiber_test}). For relatively perverse $B$ of Definition~\ref{def:specialization_cofiber_and_attracting_locus} smoothness gives $P$ perverse and Lemma~\ref{lem:generic_restriction_of_ula_complexes} gives $\Psi$ perverse exact and self-dual. Apply $i_s^*\Psi$ to localization. Proper base change and $\Psi P=(p^*B)_s[l]$ give $Q=i_s^*\Psi(j_{\eta!}j_\eta^*P)\in{}^pD^{\le0}$ by affine extension and closed restriction. For $N:=\mathbb D(j_\eta^*P)$ dual localization gives $i_{s*}\mathbb DQ=\operatorname{fib}(\Psi Rj_{\eta*}N\to Rj_{s*}\Psi N)=d^*Rj_*g_!N$ by applying $d^*Rj_*$ to $g_!N\to Rg_*N\to d_*\Psi N$. Since $g_!N$ is fiberwise perverse and $j$ affine, \cite[6.5]{hs23} gives $\mathbb DQ\in{}^pD^{\le0}$. Thus by boundedness $\mathcal V_Y(B_i)[l-1]={}^pH^i(\mathcal V_Y(K)[l-1])$. On the closed supporting orbit (Lemma~\ref{lem:support_on_the_unipotent_orbit}) pullback to $U_+$ is an equivalence preserving stalks, costalks and closure dimensions (Lemma~\ref{lem:split_finite_orbit}), hence perversity as for closed pushforward.

Parametrize automorphisms of $P_t$ by $(t,v)\in\mathbb A^n\times\mathbf U$, using $v$ at zero. Height one gives free sections. Higher lifts are torsors under free sections over affine spaces (Lemmas~\ref{lem:equivariant_unipotent_torsor_twists} and~\ref{lem:extension_classes}), hence trivial with prescribed coordinates at zero. Over $W:=V(z)\subset T:=Y\times\mathbf U$ these give a section with equal projections of $(Y\times_{\mathcal B_C}Y)\times\mathbf U\to T$, smooth affine (Lemmas~\ref{lem:tangent_map_of_the_bundle_chart} and~\ref{lem:equivariant_etale_bundle_chart}). Extend to an affine \'etale neighborhood $(h_1,v):Z\to T$ unchanged over $W$ by smooth affine lifting to the henselization \cite[Theorems~1.1, 1.8]{gr72} and finite presentation. For the second projection $h_2$, conjugating transition variations modulo coboundaries gives $dh_2(w,0)=\operatorname{Ad}(v)w$ at $(o_s,v)$ (Lemma~\ref{lem:tangent_map_of_the_bundle_chart}). Hence $(h_2,v)$ is \'etale there. Put $z_a:=zh_a$, $s_a:=\sum_i t_i h_a$. Equality on $W$ gives $z_2=Mz_1$, $s_2=s_1+bz_1$, with $M$ locally invertible by the normal differential. Smooth pullback along $(h_1,y)$ and $(h_2,(y-b)M^{-1})$ gives identical functions $s_1+yz_1$ and isomorphic coefficients. At $(o_s,v,0)$ the first is constant. Differentiation at $z_2=0$ identifies the second with $\phi$ satisfying $\phi(\operatorname{Ad}(v)w)=\xi(w)$, hence with $\beta(v)$ (Lemma~\ref{lem:support_of_the_cofiber_test}). Thus $\beta^*\mathcal V_Y(K)$ is constant. Its perverse cohomologies are therefore shifted constants on affine space, so $R\Gamma_c(\mathcal V_Y(B_i))$ has at most one degree (Lemma~\ref{lem:equivariant_contraction}). We claim $R\Gamma_c(\mathcal E,\mathcal V_Y(B))(-1)[-1]\simeq (W_B\otimes\Lambda_{0,s})(-l)[-n-2l]$ for these $B=B_i$.

In Definition~\ref{def:specialization_cofiber_and_attracting_locus} limits kill positive coordinates and require negative ones zero (Lemma~\ref{lem:tangent_map_of_the_bundle_chart}), so $F=V(t,y,z_k\ (m_k>0))$, $A^+=F\times\mathbb A^n_t\times\mathbb A^l_y$ by pulling the linear model through Lemma~\ref{lem:equivariant_etale_bundle_chart} via \cite[1.10, 1.11]{ric19} and uniqueness over $z=0$. For $B'$ of Definition~\ref{def:specialization_cofiber_and_attracting_locus} we show $\operatorname{van}(\Phi(B'))\simeq\Phi_s(\operatorname{van}(B'))$. Equivariance of $B$ (proof of Lemma~\ref{lem:support_of_the_cofiber_test}) passes to $B'$ by weight one of $f_Y$ and smooth base change for $\Lambda$. Compact pushforward respects restriction. For $Rg_*$ use \cite[2.6, 3.1(i),(iv), 3.2]{ric19} with finite coefficients. Affineness and finite presentation give linearizability, equivariance implies monodromicity and adjunction matches specialization. For rational coefficients truncate and localize on successive invariant open lisse loci in the supports. Lisse lattices over finite extensions are equivariant since pullbacks agree at identity and each component meets it. Extend by zero. Both generic integral direct images are constructible (Lemma~\ref{lem:generic_restriction_of_ula_complexes}), $q$ separated finitely presented. Uniformizer reductions are cofibers compatible with operations and adjunction, killing the exchange cone by \cite[\S2, setting~(C), before 2.2]{hs23}. There $Rq_!$ respects rationalization. Rationalizing duality data in \cite[3.2]{hs23} preserves ULA, hence $Rg_*$ (Lemma~\ref{lem:generic_restriction_of_ula_complexes}).

Purity gives $0_*E(-1)[-2]\to E\to\Lambda$ universally, split at zero by strict henselianity, hence $\Lambda_0\simeq E\oplus E(-1)[-1]$. Fiberwise $R\Gamma_c(\mathbb A^1,\Lambda)=0$ by dualizing $R\Gamma(\mathbb A^1,j_{0!}E)=0$ from localization and homotopy invariance. Pull back by $f_Y$, tensor with ULA $p^*B$ and use proper base change. Thus $\operatorname{van}(B')=i_{s*}\mathcal V_Y(B)(-1)[-1]$ supported on $\mathcal E$ in the attracting fiber over zero (Lemma~\ref{lem:support_of_the_cofiber_test}). Exchange identifies the left side with $\operatorname{van}(\Phi(B'))|_{o_{F,s}}$. For $z_k\ne0$, $y$-independence of $p^*B$ and the above vanishing kill the $y_k$ integral in coordinate $f_Y$. Over $o_F$ integrating $y$ gives $E(-l)[-2l]$ by trace (Lemma~\ref{lem:equivariant_contraction}). Compact integration against $\sigma^*\Lambda$, $\sigma:=\sum_i t_i$, and $\mathscr W$ kill pullbacks along projections $r_i$ forgetting $t_i$, respectively by substituting $\sigma$ for $t_i$ and by Lemmas~\ref{lem:equivariant_contraction} and~\ref{lem:cofiber_cube}. By Lemma~\ref{lem:cofiber_cube} reduce $a_Y^*B$ to $0_*M[-n]$, giving $M\otimes\Lambda_0[-n]$. Specialize along the proper zero section by strict henselianity, algebraically closed generic field and constant $\Lambda_0$.

For $W_{B_i}\ne0$ with extreme degrees $a\le b$, tensoring by $\Lambda_{0,s}$ yields degrees $a,b+1$, impossible. Apply the finite perverse filtration and cofiber exactness. Naturality for coefficient maps and permutations (Lemma~\ref{lem:equivariant_unipotent_torsor_twists}) gives equivariance, intertwining $c_0$, pullback and inverses for the extension of $F_{W_0}$. Take supertraces (Definition~\ref{def:family_transport}).
\end{proof}

\begin{definition}[Frames and torus gluing on nodal curves]\label{def:framed_gluing_on_nodal_curves}
Over algebraically closed $k$ of characteristic zero take projective nodal $Y=Y'\cup_dY''$, $Y'$ smooth, $d\ne\varnothing$ the joining nodes, $\omega_Y$ componentwise positive. Let $\Gamma:=\Delta_g$ and semilinear $u$ preserve both sides, connected modulo each simple root stabilizer. Let $u$ normalize $\Gamma$ and act on the pinning via $\Delta$. Frame $P:=\kappa(\omega_Y)$ by first residues at $d$. For equivariant $J$-bundles set $S_\partial:=\operatorname{Maps}_\Gamma(d,S)$, $N_\partial:=\operatorname{Maps}_\Gamma(d,N_{\ge2})$, $d_0:=\dim N_\partial$. On $Y'$ require a $P_+$-reduction at $d$ admitting equivariant frames \'etale locally. Let $\mathrm{fr}$ forget identification with the reduction of $P$, $\mathrm{gl}$ glue by it to $P|_{Y''}$. For constructible $K$ on $\operatorname{Bun}_J([Y/\Gamma])$ bounded on finite type opens put $K':=\mathrm{fr}_!\mathrm{gl}^*K$.

For $s\in S_\partial$ reglue the torus of $P$ by $s$ from first to second side to get $T_s$. Write $\mathcal B_j(s)$ for $B_J/N_{\ge j}$-bundles on $[Y/\Gamma]$ with torus identified with $T_s$, $\mathcal B(s)$ for full Borel bundles and $s_O$ for simple-root values on $d\times O$ for each simple orbit $O$. On $Y'$ take positive twists $a'(t)$ of $P|_{Y'}$ with simple entries vanishing on $d$, trace classes $(t_O)$ and induced boundary reduction. Glue in positive frames by $sv$, $v\in N_\partial$, to get $g(t,s,v)$. Put $a_0(t):=g(t,1,1)$, $M_K:=(\operatorname{pr}_{t,s})_!g^*K$. On $Y$ for $u^*K\simeq K$ use Definition~\ref{def:family_transport} and cofiber supertrace with $q$ on $E(-1)$ and Frobenius cycles $c$ on $\Delta_g$-orbits of simple roots.
\end{definition}

\begin{lemma}\label{lem:nonzero_trace_on_the_special_fiber}
Lemma~\ref{lem:geometric_quotients} admits a geometric eigenfamily $F^s$ on $\overline X$ of nonzero trace.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:nonzero_trace_for_varying_forms} on $C_*$ if $\Delta_g\ne1$, Lemmas~\ref{lem:split_basepoint} and~\ref{lem:split_hecke_eigenfamily} otherwise. Put $\varphi:=u_Z^*$ on $\Lambda:=H^*(Y_\rho,\mathcal O)$, $g_x:=u^r$ on based fibers at $x\in P_*$. Pullback by $u^{-1}$ transposes $x\to u(x)$ on differentials by Lemma~\ref{lem:puncture_tangent}. After $r$ steps the class in $H_x^2(C_*,E(1))$ is fixed with twist $q^{-r}$, giving $q^r$ untwisted (Lemma~\ref{lem:reverse_monodromy}). Thus $\varphi$ sends the $u(x)$-summand of $w$ to that at $x$ with $\varphi^r=q^r\operatorname{Ad}(g_x^{-1})^{\mathsf t}$ there. As $g_x$ is conjugate to inverse lifted Frobenius at $y_0$ (Lemma~\ref{lem:orbit_curves}), purity (Lemma~\ref{lem:geometric_quotients}) gives modulus $q^r>1$. Thus $\det(1-\varphi^{\pm1}|w)\ne0$, with factor $1-q^{\pm r}$ from $r$ cyclic central lines in $B_n,C_n$ (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}).

On perfect $K$, cofiber transport agrees up to scalar with pullback $H^i(Y_Z,K)\to H^i(Y_Z,u_Z^*K)$ by shifts and Yoneda, since $\mathcal O$ is perfect with $\operatorname{End}^0=E$ (Lemmas~\ref{lem:cofiber_formula_for_split_eigenfamilies} and~\ref{lem:puncture_tangent}). Thus on $K_{W_0}$, $c_0u^*$ acts up to scalar and shift by $\tau_0\otimes\varphi$ on $(W_0\otimes\bigwedge^\bullet w)^{Z'}$, with $\varphi(zv)=\alpha'(z)\varphi(v)$ (Lemma~\ref{lem:split_hecke_eigenfamily}). Since $A$ acts trivially on both factors (Lemma~\ref{lem:frobenius_on_monodromy_centralizers}), projection to $e_1$ identifies this action with $\varphi$ on $(\bigwedge^\bullet w)^{Z^\circ}$, inverse $v\mapsto\sum_{x\in\Pi}e_x\otimes\widetilde x v$ for any lifts (Definition~\ref{def:hecke_family}). No nonzero weight is fixed by $\alpha^{\pm1}$ since $\alpha-1$ is onto. Thus the supertraces are nonzero multiples of the two determinants above (Definition~\ref{def:family_transport}).

Specialize by Lemmas~\ref{lem:specialization_of_hecke_eigenfamilies} and~\ref{lem:trace_invariance_under_specialization} over $S_1$ to $F^0$ (Definition~\ref{def:family_transport}) on $C_0=C'\cup_{B_\eta}C''$. On $C'$ a $\mathcal J$-bundle is an equivariant $J$-bundle upstairs with $P_+$-reduction over $B_\eta$ and inertia-fixed local \'etale frames. Indeed order one (Lemma~\ref{lem:smooth_group_scheme_and_open_cell}) identifies $\mathcal J$ with frames of the trivial pair. Dilate upstairs along the reduction on the reduced divisor, smooth and regularly immersed in the Cartier pullback. By \cite[2.6, 2.9(1), 2.16(1),(4)]{mrr23} this represents flat tests respecting the center, affine finitely presented over the original scheme, smooth over the base with exceptional vector bundle torsor. Smooth affineness survives finite flat restriction by lifting and fixed points by \cite[3.1, 3.4]{e92} since order is invertible and separatedness makes fixed loci closed. Descend elsewhere. Average lifts in exceptional affine torsors and infinitesimal lift spaces, translate along orbits, then lift frames \'etale locally by smoothness. Conversely use the unit.

Glue on $Y:=\widetilde C_0$ with $Y'$ over $C'$. Residue frames (Definition~\ref{def:framed_gluing_on_nodal_curves}) differ by maps to $P_+=S\ltimes N_{\ge2}$, so $\mathrm{fr}$ is an $S_\partial\ltimes N_\partial$-torsor. Branch products over residue fields survive base change. Apply \cite[3.4.1, arXiv]{tt16} on node charts to glue flat affine torsors preserving surjectivity and flat finite presentation. Full faithfulness on flat products glues actions, identities and equivariance respecting $u$ (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}). Equal indices (Lemma~\ref{lem:balanced_torsor_gluing}) scale opposite residues equally, giving dualizing pullback (Lemma~\ref{lem:canonical_residues}). Use Lemmas~\ref{lem:horizontal_curve_smoothing} and~\ref{lem:orbit_curves} for positivity and connectedness.

Hence $F'_W:=\mathrm{fr}_!\mathrm{gl}^*F^0_W$ form a family on $C'$ off $B_\eta$, locally bounded constructible since $\mathrm{fr}$ has finite type and $\mathrm{gl}$ sends quasi-compact pieces to quasi-compact images. Legs (Lemma~\ref{lem:orbit_curves}) fix $d,Y''$, transporting frames uniquely both ways. Both squares are Cartesian with unchanged kernels upstairs. Proper target base change on bounds for $\mathrm{gl}^*$, source base change and composition for $\mathrm{fr}_!$ and projection formula for kernels and lisse factors (Lemma~\ref{lem:balanced_torsor_gluing}) preserve convolution, permutations, diagonals, kernel maps and transport.

We compute both trace multipliers of $K\mapsto K'$ in Definition~\ref{def:framed_gluing_on_nodal_curves}. For $j\ge2$ the height lines are $\omega_Y^j$ reglued by root values, or $\omega_{Y'}(d)^j$ (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}). Negative Serre dual degrees kill $H^1$ (Lemma~\ref{lem:canonical_residues}). As $H^2=0$ and invariants are exact, two-term differentials surject with bundle kernels commuting with base change. Central lifts are vector bundle gerbes (Lemma~\ref{lem:equivariant_unipotent_torsor_twists}). Their pullbacks are equivalences since zero sections determine descent data and maps on vector bundle powers in a local section nerve (Lemma~\ref{lem:equivariant_contraction}). Simple lines are $\omega_{Y'}$ by boundary vanishing, or $\omega_Y$ reglued by $s_O$. On proper reduced connected stabilizer quotients invariant dual sections are constants with $b'=s_O(y,i)b''$ on $d\times O$, giving dimension $\mathbf1_{\{s_O\text{ constant}\}}$ for the latter simple factor. Over $C_0$, finite pushforward and invariants (Lemma~\ref{lem:orbit_curves}) give $H^1(C_O,\omega_{C_O}\otimes M_{s,O})$ with $M_{s,O}$ glued by $s_O$ at $(d\times O)/\Gamma$. On reduced constant-dimension strata constant rank again gives vector bundle gerbes over classes. Thus pullbacks along $\mathcal B(s)\to\mathcal B_2(s)$ over $S_\partial$ and from classes at fixed $s$ are equivalences.

Cover $Y'$ by complements of $d$ and of a disjoint finite invariant set meeting every component, affine by simple stabilizer transitivity. Form $a'$ by lifting trace-one invariant cocycles times $t_O$ by ordered simple factors commuting within orbits (Lemma~\ref{lem:orbit_pinning}), framed near $d$. The simple quotient forgets $v$, extending $\omega_{Y'}$ by zero on $Y''$ by opposite residues. At $s=1$ dual restriction of constants gives class $t$ as in Lemmas~\ref{lem:equivariant_unipotent_torsor_twists} and~\ref{lem:extension_classes}. By base change and Lemma~\ref{lem:cofiber_cube} integrate $\mathscr W(M_K)$ compactly over $S_\partial$. Conjugation by $h\in S^\Gamma$ sends $(t,s,v)$ to $(ht,s,hvh^{-1})$, giving independent dilations (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}). Nonconstant $s_O$ removes $t_O$ by the class calculation, killing the cube. On the remaining $S^\Gamma$ remove $s$ by $s^{-1}$ on $Y''$. As $a_0$ splits the class map, $g(t,1,v)$ gives $a_0^*K$ canonically. Integrating over $N_\partial$ by logarithm (Lemma~\ref{lem:equivariant_contraction}) gives $\mathscr W(a'^*K')\simeq\mathscr W(a_0^*K)\otimes R\Gamma_c(S^\Gamma,E)(-d_0)[-2d_0]$ naturally.

Transport permutes classes by $\sigma$, changing frames from $a'(\sigma t)$ by $v_t\in N_\partial$ by boundary vanishing (Lemma~\ref{lem:equivariant_unipotent_torsor_twists}). Thus $(t,s,v)\mapsto(\sigma t,u(s),u(v)v_t^{-1})$ respects removal of $s$, class comparison and twisted top compact trace by fiber invariance. Apply to $W_0$ with $(c_0\circ u^*)^{-1}$ or given transport. The twist gives $q^{d_0}$. On $S^\Gamma$ factors permute without inversion (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}), with odd and even traces $1,q$ before permutation by localization and Lemma~\ref{lem:equivariant_contraction}. K\"unneth traces multiply over cycles (\cite[Props.~5.6--5.7]{ps14}). In a homogeneous basis an $m$-cycle contracts $b^{\otimes m}$ for finite graded endomorphism $b$ to the diagonal of $b^m$ with sign $(-1)^{(m-1)r+mr}=(-1)^r$ at parity $r$. Hence multiplier $q^{d_0}\prod_c(q^{|c|}-1)\ne0$ over cycles $c$. Specialize over $S_2$, preserving trace.
\end{proof}

\begin{lemma}\label{lem:descent_of_the_pinned_group_scheme}
Let $J^\circ$ be the enlarged pinned form on $U^\circ$ (Definition~\ref{def:trace_enlargement}). For $m\ge1$ put $N:=m\Sigma_0$, $D_m:=D^{(N)}$ (Lemma~\ref{lem:level_dilatation}). For $\zeta\ne0$ in Lemma~\ref{lem:fundamental_weights_and_central_cocharacters} take a square root $\vartheta$ of $L_s$ framed on $B_s$ (Lemma~\ref{lem:vertical_patch}). Let $\mathcal Z_\vartheta$ be the central twist via $\zeta$, trivial for $\zeta=0$. Under $u$, $\mathcal J$ with its filtered twisted positive subgroup descends to smooth affine $J_s/X$ extending $J^\circ$.
\end{lemma}
\begin{proof}
Frobenius (Definition~\ref{def:semilinear_functor}) preserves Lemma~\ref{lem:smooth_group_scheme_and_open_cell}, acting by pinned descent on $U^\circ$ (Lemmas~\ref{lem:vertical_patch} and~\ref{lem:split_basepoint}). Over affine $V\subset X$ flatness realizes coordinates inside $\mathcal O(J^\circ|_{V\cap U^\circ})\otimes\overline{\mathbb F}_q$. Use finite Galois descent on stable orbit spans, faithful flatness for gluing algebras and maps, smoothness, heights and twist since $\kappa$ is fixed (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}).
\end{proof}

\begin{definition}[Coefficient at a vertex]\label{def:special_stalk}
For $F^s$ in Lemma~\ref{lem:nonzero_trace_on_the_special_fiber} put $M:=a_s^*F^s_{W_0}$. At a vertex $\epsilon$ fixed by $u$, let $T_\epsilon$ be the inverse of the stalk automorphism defined by $c_0$ and $u$ in Definition~\ref{def:family_transport}. Let $J_1/X$ be smooth affine of finite type, reductive on $V\subseteq U$ with derived inclusion $i:D\to J_1$. Take $N$ supported exactly on $X\setminus V\ne\varnothing$. At fixed multiplicities $b$ require $i^*\mathcal O_x[J_1]\subset R_x[\varpi_x^{-b}I_x]$ (Lemma~\ref{lem:level_dilatation}). For a $Z(J_1)$-torsor $Q$ let $e_N$ extend to $J_1$ and twist by $Q$.
\end{definition}

\begin{lemma}\label{lem:extension_from_congruence_level}
In Definition~\ref{def:special_stalk}, $i$ extends uniquely to $D^{(N)}\to J_1$ for large variable multiplicities. For $J_s$ this gives $D_m\to J_s$ for $m\gg0$ and for every $m\ge1$ if $U=X$. Extension along this map and twist by $\mathcal Z_\vartheta$ give an $\mathbb F_q$-morphism $\mathrm{ext}:\mathcal Y\to\operatorname{Bun}_{J_s}$.
\end{lemma}
\begin{proof}
Subtract identity values from local generators and clear denominators into $\varpi_x^{-b}I_x$ for large $b$, using the given inclusion at fixed $b$. Flatness (Lemma~\ref{lem:level_dilatation}) extends relations and multiplicativity from the generic fiber. Descend by faithful flatness of completion, spread out by finite presentation and glue by separatedness. Apply Lemma~\ref{lem:descent_of_the_pinned_group_scheme}. If $U=X$ then $B_s=[v]$ (Lemma~\ref{lem:vertical_patch}). Both covers of Lemma~\ref{lem:orbit_curves} are \'etale. Since inertia at $v$ lies in $A$ (Definition~\ref{def:trace_boundary}), the diagram cover lifts from disc constants (Lemmas~\ref{lem:lifting_galois_quotients_on_discs} and~\ref{lem:vertical_patch}). Excellence identifies the completed normalization, giving vertical \'etaleness and trivial joining inertia. Apply Lemma~\ref{lem:balanced_torsor_gluing}. Perfect trace gives $\mathcal I_\beta=\mathcal O_\beta(-B_s)$, hence dilatation along $P_+$ (Lemma~\ref{lem:smooth_group_scheme_and_open_cell}). Lift $D_1$ uniquely by flatness and reduction to one (\cite[2.6]{mrr23}) and precompose by $D_m\to D_1$ from ring inclusion. Lift frames over finite $B_s$ (Lemma~\ref{lem:descent_of_the_pinned_group_scheme}). For $\zeta\ne0$ transitions trivial there split the central coordinate (Lemmas~\ref{lem:fundamental_weights_and_central_cocharacters} and~\ref{lem:smooth_group_scheme_and_open_cell}). Extension (Lemma~\ref{lem:level_dilatation}) and twist are functorial.
\end{proof}

\begin{definition}\label{def:satake_kernels_on_framed_grassmannians}
For $R=D,J^\circ,T$ (Definition~\ref{def:trace_enlargement} and Lemma~\ref{lem:descent_of_the_pinned_group_scheme}) take target-framed $\operatorname{Gr}_{R,I}$ at $I$ in $U^\circ$. Inflate $\mathcal D^I$-modules along $\widehat J\to\widehat D$ with diagrams $\Gamma^I$. Compare $\operatorname{Sat}_{I,V}$ (Definition~\ref{def:semilinear_functor}) with $\mathcal S_{I,V}$ (Definition~\ref{def:hecke_kernels_and_shtuka_cohomology}) extended by zero along $\operatorname{Gr}_{D,I}\to\operatorname{Gr}_{J^\circ,I}$. In $V\circ\delta$ precompose split dual factors by pinned $\delta\in\Delta$.
\end{definition}

\begin{lemma}\label{lem:frobenius_compatibility_of_satake_kernels}
The unique tensor identification of the kernels respects permutations, fusion and convolution, fixes diagram modules and sends Frobenius to $u^{-1}$-transport followed by $V(\delta_u^{-1})$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:satake_kernels_on_framed_grassmannians} the one-leg comparison is unique for $\widehat D\rtimes\Delta_0$-modules, $\Delta_0\subseteq\Delta$, on connected splitting charts and their leg pullbacks. Indeed total cohomology detects maps by Lemmas~\ref{lem:split_satake_normalization} and~\ref{lem:ula_extension_of_satake_kernels} and \cite[12.16]{vl18}. By Lemma~\ref{lem:tensor_reconstruction} a tensor automorphism gives fiberwise an element of $\widehat D\rtimes\Delta_0$ centralizing $\widehat D$ by linearity on a faithful module. Inner automorphisms fix the based datum, leaving $Z(\widehat D)=1$ by diagram faithfulness. In \'etale coordinates multiplicities of simple intersection complexes are locally constant by the open normalizations. Even after projection these determine maps by simplicity and absence of negative extensions.

On the diagram cover both one-leg kernels use target-framed $t^{-\lambda}$ for inflated $\lambda\in X_*(T_D)$ (Definition~\ref{def:hecke_kernels_and_shtuka_cohomology}, \cite[1.2(b), 1.6, 12.16]{vl18}). The unit fiber over $\operatorname{Gr}_{T,I}$ is $\operatorname{Gr}_{D,I}$ since the trivial quotient modification transports the target frame to a source reduction even at collisions by the universally Cartier graph sum. On split discs the torus quotient splits, so $J(\mathcal O)=D(\mathcal O)T_J(\mathcal O)$. The torus fixes $t^{-\lambda}$, giving equal orbits and closures in this closed fiber. Thus simple labels and supports agree (Lemma~\ref{lem:ula_extension_of_satake_kernels}). Trivial quotient modifications also match convolution. Trivialize the fiber functor torsor (Lemma~\ref{lem:split_satake_normalization}). The split symmetric equivalences differ by an automorphism of $\widehat D$, pinned up to conjugacy, thus trivial as labels fix dominant weights spanning the lattice. Uniqueness with $\Delta_0=\Gamma$ gives descent, using Lemma~\ref{lem:split_basepoint} if geometrically split. Diagram modules give sums of units. As $\mathrm{Fr}\circ u$ is absolute $q$-Frobenius, $\mathrm{Fr}^*=(u^{-1})^*$ on \'etale sheaves. Transport gives $V\circ\delta_u$ (Definition~\ref{def:semilinear_functor}). Correct by $V(\delta_u^{-1})$, trivial in the varying case, obtaining Frobenius by uniqueness with $\Delta_0=\Delta$. Off diagonals use exterior products by semisimplicity. Relative perversity and ULA (Lemma~\ref{lem:ula_extension_of_satake_kernels}, \cite[12.16]{vl18}) give middle extension after shifting by $|I|$ \cite[5.4.2(2)]{zhu17}, extending naturality, convolution, permutations and Frobenius uniquely. Fusion (Lemma~\ref{lem:ula_extension_of_satake_kernels}, \cite[1.17(d), 12.16]{vl18}) agrees on single-index modules by projection and uniqueness. With the unit these generate by sums and tensors.
\end{proof}

\section{Hecke relations and cuspidal occurrence}\label{sec:hecke_occurrence}

Theorem~\ref{thm:transfer_criterion} gives a criterion for transfer in terms of Hecke relations at a fixed level. For simple groups, Theorem~\ref{thm:fixed_level_multiplicity} expresses cuspidal occurrence as a divisibility condition used in Sections~\ref{sec:classical_descent} and~\ref{sec:global_realization}.

\subsection{Finite Hecke relations and transfer}\label{subsec:finite_hecke_relations}

\begin{theorem}[Realization at a fixed level]\label{thm:fixed_level_realization}
In Definition~\ref{def:parabolic_quotients} take $J:=H$, $K_v^0:=H(\mathcal O_v)$ on $U$ and one uniformizer at fixed $u\in U$ for all $A_P$. For $K\subseteq K^0$ put $V:=C_c(Y_H/K,\mathbb C)$, $B_P:=\mathcal T_P^K$. Relations are elements of $I(K):=\operatorname{Ann}_{\mathcal H}V$, integral for integral double coset coefficients.
Then the $T_a$ on $Y_P/K$ are integral over $\mathcal H_u$, $B_P$ is finite over $\mathbb C[A_P]$ and $B_P,V$ over $\mathcal H_u$. Every $\mathcal H_u$-eigenfunction on $Y_H/K$ is automorphic. A character $\lambda:\mathcal H\to\mathbb C$ is realizable at $K$ iff $\lambda(I(K))=0$.
\end{theorem}
\begin{proof}
For $x$ representing $P(\mathbb A)\backslash H(\mathbb A)/K$ in $K^0$, trivial on $U$, record $\delta_P(m)^{-1/2}b(mx)$ on $Y_M$ at a common level in the Levi images of $P(\mathbb A)\cap xKx^{-1}$, full on $U$. Integration in $mnk$ coordinates gives entrywise $c_P$. At $u$ the central coset for $T_a$ satisfies its $W_H$-orbit polynomial (Lemma~\ref{lem:local_decompositions}). Heights shift by constants on the finitely many slices. Thus $B_P$ embeds in a finite free $\mathbb C[A_P]$-module by Lemma~\ref{lem:height_lattice}. Adjoin integral translations for symmetric generators and use Noetherianity, then sum via $\theta_P$ for $V$ (Lemma~\ref{lem:constant_term_adjointness}). On eigenfunction constant terms specialize the same polynomials and triangularize the finite translation spans. Thus Lemma~\ref{lem:constant_term_adjointness} gives automorphy.

Transpose $h^\vee(g):=h(g^{-1})$ preserves $I(K)$ by the quotient pairing. Thus relations kill all functions by duality and all subquotient invariants by averaging. Conversely for $\chi(h):=\lambda(h^\vee)$ killing $I(K)$, Lemma~\ref{lem:finite_module_annihilator} gives $V/\ker(\chi)V\ne0$. A nonzero functional gives a $\lambda$-eigenfunction by the same pairing. Take a simple quotient of its cyclic span.
\end{proof}

\begin{definition}\label{def:parameters_with_bounded_swan_conductor}
Fix closed $\tau:D_H\hookrightarrow\mathrm{GL}_{b,E}$ and effective $D$ off $U$. Set $\mathcal R_D:=\{\rho\text{ unramified on }U:\operatorname{Sw}(\tau\rho)\le D\}$, $N:=\ker\deg$, $w_0\in W(U)$, $\deg w_0=1$, $Z:=(Z(\widehat H)^{\Delta_H})^\circ$. Normalize by $\chi(\rho(w_0))=1$ for trivially extended $\chi\in X^*(\widehat H)^{\Delta_H}$. Let $\Lambda(H,U,\tau,D)$ consist of $\lambda_\rho$ for normalized elliptic $\rho\in\mathcal R_D$. Height twists on $J(\mathbb A)$ are products of $c^{\deg\nu}$, $c\in\mathbb C^\times$, $\nu\in X_F^*(J)$, dual $\widehat\nu$.
\end{definition}

\begin{theorem}[Finite Hecke relations and central twists]\label{thm:finite_hecke_relations_and_twists}
In Definition~\ref{def:parameters_with_bounded_swan_conductor} geometric restrictions give finitely many $\widehat H$-classes. Height twists scale spherical classes by $\widehat\nu(c^{d_v})$ and allow finite cuspidal central character. Twists $z^{\deg}$ with $z\in Z$ allow normalization preserving bound, ellipticity and realizing levels. Normalized elliptic classes are finite in number with equal semisimple geometric and arithmetic identity components and finite constituent determinants in $\tau\rho$.
For $K\subseteq K^0$ there is a finite set $L(K,D)\subseteq I(K)$ of integral relations such that $\rho\in\mathcal R_D$ is realizable at $K$ iff $\lambda_\rho(L(K,D))=0$. Realizability of all elliptic parameters on each common unramified open is equivalent to $\mathscr R(H)$, i.e., a common $K$ on each $\Lambda(H,U,\tau,D)$. Spherical eigenfunctions for normalized parameters suffice.
\end{theorem}
\begin{proof}
Since degree twists are trivial on $N$, only finitely many linear classes of $\tau\rho|_N$ occur (Lemmas~\ref{lem:reductive_action} and~\ref{lem:inertia_comparison}). Extend conjugacy of spanning tuples linearly using Lemma~\ref{lem:reductive_action} and $[D_H:\widehat H]<\infty$. The twist scales $\mu(\varpi_v)$ by $c^{d_v\langle\nu,\mu\rangle}$ (Lemma~\ref{lem:local_decompositions}). Extend the inverse character on $A_J$ to heights by taking roots in a rational character basis. The twisted $A_J$-invariant cusp vector has finite range (Lemma~\ref{lem:height_lattice}), so central translates of a nonzero value give finite image. By central isogeny to the abelianization and averaging over $\mathbb Q$, invariant basis characters give an isogeny $Z\to\mathbb G_m^{\dim Z}$. Lift inverse values to $z$. Inertia, centralizer and closure modulo $Z$ persist, hence reductivity. Pinning identifies $X_*(Z)$ with rational characters, so twists kill compacts. For $r:=\rho|_N$ fixed, normalized $w_0$-values act identically on $r(N)$, hence lie in a coset of $C:=Z_{\widehat H}(r)\cap\bigcap_\chi\ker\chi$. At elliptic values $C^\circ$-stabilizers are finite by the isogeny, giving open orbits, at most one per component. For the geometric closure $R$, some $Rg^m$, $g:=\rho(w_0)$, contains an element centralizing the image by Lemma~\ref{lem:inertia_comparison} in $\tau$. A power belongs to $Z$ by ellipticity and has finite order by normalization, finite geometric character images and the isogeny. Thus $R$ has finite index in the full closure and semisimple identity component, giving finite determinants. Unit coset volumes give integral point-mass equations per finite support, hence integral generators over $\mathbb C$ by finite row rank. For $r$ substitute $r(n)g^d$ at Frobenius $nw_0^d$. Evaluations via $\iota^{-1}$ are regular on $\widehat H\bar w_{0,H}$ by Lemma~\ref{lem:local_decompositions}. On this finite union Noetherianity selects finitely many generating relations. Apply Theorem~\ref{thm:fixed_level_realization}. Use the Swan divisor, intersect realizing levels for finite $\Lambda$ with $K^0$ and undo normalization.
\end{proof}

\begin{lemma}\label{lem:automorphic_parameters}
Every automorphic $\pi$ on connected reductive $G/F$ has a parameter $\rho_\pi$ unramified with matching class wherever $G$ is unramified and $\pi_v$ spherical.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:parabolic_induction_of_automorphic_forms} with central character made finite by Theorem~\ref{thm:finite_hecke_relations_and_twists}. On $W_F$ untwist (Lemma~\ref{lem:cuspidal_parameters}) by $\widehat\nu(\iota^{-1}(c)^{-\deg})$, preserving reductivity and inertia. Use the closed Levi inclusion (Lemma~\ref{lem:dual_levi}). Compact averaging lifts sphericity to induction. Apply Lemma~\ref{lem:local_decompositions}.
\end{proof}

\begin{theorem}[Transfer criterion]\label{thm:transfer_criterion}
For $G,\pi$ of Lemma~\ref{lem:automorphic_parameters} use $^LJ:=\widehat J(\mathbb C)\rtimes W_F$. Fix a continuous homomorphism $r:{}^LG\to{}^LH$, $(g,w)\mapsto(f(g)a(w),w)$ with $f$ algebraic and each $\alpha(w):=(a(w),\bar w_H)$ semisimple. Take all $v$ with $G,H$ unramified, $\pi_v$ spherical and $a|_{I_v}=1$ as $U$, with induced Frobenius class maps $r_v$.
For $\rho_\pi(w)=(g_w,\bar w_G)$ put $\iota\rho_r(w):=(f(\iota g_w)a(w),\bar w_H)$. Then $\rho_r$ is a parameter unramified on $U$ with $s_v(\rho_r)=r_v(s_v(\pi_v))$. Given any bound $D$ on $\rho_r$ (Definition~\ref{def:parameters_with_bounded_swan_conductor}), transfer on $U$ with these classes exists iff $\lambda_{\rho_r}(L(K,D))=0$ for some $K\subseteq K^0$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:small_subgroups}, $\alpha$ kills an open geometric subgroup, hence almost all inertia by intersecting with an open normal subgroup of $G_F$. The finite geometric image and degree-one value give continuous $\iota^{-1}\alpha$ over a finite extension defining $f,\rho_\pi$. This value generates a diagonalizable closure of finite index. Thus the joint closure of $(\iota\rho_\pi,\alpha)$ is reductive since its unipotent radical projects trivially. There $((g,d),(b,e))\mapsto(f(g)b,e)$ is multiplicative by density and the law for $r$, preserving Jordan parts with reductive image. Both kill inertia on $U$. Refine in $K^0$ and use Theorem~\ref{thm:finite_hecke_relations_and_twists}.
\end{proof}

\subsection{Cuspidal multiplicities and auxiliary levels}\label{subsec:multiplicities_and_levels}

\begin{theorem}[Multiplicity at a fixed level]\label{thm:fixed_level_multiplicity}
Let $\mathcal V_M(\mu)$ denote the summand of Lemma~\ref{lem:cuspidal_parameters}, with trivial lattice for semisimple $M$. Use Definition~\ref{def:simple_parameter} also over finite separable extensions with full constants. Fix $j:\mathcal D\hookrightarrow\mathrm{GL}_r$ and $\mathbf t\in W_F^m$ with $j\nu(t_i)$ a basis of the span of $j\nu(W_F)$, so $m\le r^2$. At level $K$ on $U$ set $V_K:=\mathcal C_D^K$, $d_K:=\dim_E V_K$. Let $B_K$ be the span of the shifts $R(h)-\iota^{-1}\lambda_\nu(h)I$, $S_{\mathbf t}(a)-a(\nu(\mathbf t))I$ for double cosets and simultaneous invariants. Lift a basis modulo nilpotents $N_K$ to $T_1,\ldots,T_b$. For independent variables set $P_{\nu,K}:=\det(YI+\sum_i Z_iT_i)$, one in dimension zero. Then $b\le d_K$ and $\operatorname{ord}_Y P_{\nu,K}=\dim_E\mathcal V_D(\nu)^K$ for every such choice. Thus $\mathscr P(D,U,\nu)$, divisibility by $Y$ at some $K$, means $\mathcal V_D(\nu)^{K_U}\ne0$ for $K_U:=\prod_{v\in U}D(\mathcal O_v)$.
\end{theorem}
\begin{proof}
Using the pinned splitting field apply Lemma~\ref{lem:cuspidal_parameters} to triangularize each $\mu$-summand with Hecke character $\iota^{-1}\lambda_\mu$. Vanishing Hecke shifts identify Frobenius polynomials for $j\mu,j\nu$, hence the modules on $G_F$ by reductivity, density and Lemma~\ref{lem:inertia_comparison}. Both tuples span their image algebras, hence generate reductive closures (Lemma~\ref{lem:reductive_action}). By Lemma~\ref{lem:cuspidal_parameters} vanishing excursion shifts give a $\widehat D$-conjugator, extending by linearity and faithfulness. Thus $N_K$ is the diagonal kernel, $b\le d_K$, and only $\nu$ contributes $Y$.
\end{proof}

\begin{definition}\label{def:auxiliary_congruence_levels}
In Definition~\ref{def:simple_parameter} use $V_\rho:=V\circ\rho$ for Weil $\rho$ on $U$ with finite centralizer and algebraic $\mathcal D$-modules $V$. Set $\mathcal E_B:=\{[\nu]:\operatorname{Sw}(j\nu)\le B\}$ for $j:\mathcal D\hookrightarrow\mathrm{GL}_r$, $B$ as in Definition~\ref{def:parameters_with_bounded_swan_conductor}. Call $v\in U$ auxiliary if $q_v>5$, $\overline{\mathrm{Frob}}_{v,D}=1$ and $\operatorname{Ad}\nu(\mathrm{Frob}_v)$ has torsion-free eigenvalue group. For $K$ on $U$, finite auxiliary $P$, form $K[P]$ on $U-P$ replacing $K_v$ by $K_D^1$ on $P$. For pinned Borel (Lemma~\ref{lem:depth_zero_principal_series}) put $c_v:=[D(\kappa(v)):B_v(\kappa(v))]$, $\Sigma:=\sum_{x\notin U}[x]$, $N_m:=m\Sigma+[v]$ for $m\ge1$, $v$ auxiliary for all $\mathcal E_B$. Take $K_0:=\prod_x D(\mathcal O_x)$ in Lemma~\ref{lem:level_dilatation}.
\end{definition}

\begin{lemma}\label{lem:common_auxiliary_places}
In Definition~\ref{def:auxiliary_congruence_levels}, $V_\rho$ is semisimple with finite constituent determinants. Frobenius eigenvalues are algebraic of weight zero and units away from $p$. Each parameter extends to $\pi_1(U)$. The set $\mathcal E_B$ is finite and admits infinitely many common auxiliary places, admissible as in Definition~\ref{def:trace_boundary} if $U=X$.
\end{lemma}
\begin{proof}
The adjoint dual makes $\rho$ elliptic and normalized. Adjoin a faithful summand, bound the resulting Swan divisor and apply Theorem~\ref{thm:finite_hecke_relations_and_twists} with Lemmas~\ref{lem:reductive_action} and~\ref{lem:inertia_comparison}. Extend a faithful module constituentwise. Density preserves $\mathcal D$ and diagram action. Adjointness gives finiteness by Theorem~\ref{thm:finite_hecke_relations_and_twists}. Restrict the joint adjoint module to $\mathbb Q_\ell$. Apply Lemma~\ref{lem:small_subgroups} to the compact image. Take an open normal subgroup killing diagrams, trivial modulo $\ell^2$ on stable lattices and mapping into the indicated neighborhood. Apply Lemma~\ref{lem:auxiliary_split_places} to the quotient, keeping $q_v>5$, $d_v>2$.
\end{proof}

\begin{theorem}[Auxiliary levels]\label{thm:removal_of_auxiliary_level}
In Definition~\ref{def:auxiliary_congruence_levels} we have $\operatorname{ord}_Y P_{\nu,K[P]}=(\prod_{v\in P}c_v)\operatorname{ord}_Y P_{\nu,K}$. Uniformly on $\mathcal E_B$ for all sufficiently large $m$ (all $m\ge1$ if $U=X$), $\mathscr P(D,U,\nu)$ is equivalent to divisibility by $Y$ at either level $m\Sigma,N_m$.
\end{theorem}
\begin{proof}
At $K[P]$ the $\nu$-space splits orthogonally into finitely many irreducible products by integration via $\iota$ (Lemmas~\ref{lem:cuspidal_parameters}, \ref{lem:unitary_decomposition}, and~\ref{lem:parabolic_induction_of_automorphic_forms}). At $v\in P$, $K_D^1$-invariance gives depth zero. The auxiliary choice, Lemmas~\ref{lem:common_auxiliary_places} and~\ref{lem:depth_zero_principal_series} give full principal series since the unramified pure parameters have torsion-free root values. By Iwasawa and smooth reduction (Lemma~\ref{lem:local_decompositions}) its $K_D^1$-invariants are functions on $B(k)\backslash D(k)$ and its $K_D$-invariants constants. Factor averaging to multiply the ratios, then sum dimensions (Theorem~\ref{thm:fixed_level_multiplicity}). Set $P:=\{v\}$ and use smoothness for $K_{m\Sigma}$-invariance, uniformly by finiteness, with $K_{m\Sigma}=K_0$ if $U=X$.
\end{proof}

\subsection{Adjoint traces and cuspidal occurrence}\label{subsec:adjoint_traces}

\begin{theorem}[Projection by adjoint traces]\label{thm:adjoint_trace_projector}
In Definition~\ref{def:simple_parameter} generate $A\subset\mathcal H$ by Satake traces $\tr[\bigwedge^j\operatorname{Ad}]$ for $v\in U$, $1\le j\le\dim\widehat D$, and $A_u$ by those at one split $u\in U$ (Lemma~\ref{lem:common_auxiliary_places}). Put $\eta:=\lambda_\nu|_A$, $\mathfrak m:=\ker\eta$. At level $K$ on $U$ transport $V_K$ by $\iota$ and set $C_K:=C_c(Y_D/K,\mathbb C)$, $W_{\nu,K}:=C_K[\eta]$, $E_K:=\sum_{P\ne D}\theta_P\mathcal T_P^K$. Some $a\in1+\mathfrak m$ projects $C_K$ onto $W_{\nu,K}\subseteq V_K$ with kernel $\mathfrak m C_K$. Restriction gives $(C_K/\mathfrak m C_K)^*\simeq W_{\nu,K}^*$.
\end{theorem}
\begin{proof}
By adjunction at height zero, $C_K=V_K\oplus E_K$ equivariantly (Lemmas~\ref{lem:cuspidal_parameters} and~\ref{lem:constant_term_adjointness}). For each proper $P=MN$ refine to $K\cap K^0$ and embed its tests in copies of $B:=C_c(Y_M/L,\mathbb C)$ via $c_P$ as in Theorem~\ref{thm:fixed_level_realization}. At $u$ the roots generate the Laurent ring and satisfy the adjoint polynomial, so $\mathcal H_{M,u}$ and $B$ are finite over Noetherian $A_u$. If $B/\mathfrak m B\ne0$, triangularization gives a Levi character over $\eta$, realizable by that theorem. Its parameter $\rho_M$ from Lemma~\ref{lem:automorphic_parameters} satisfies $\operatorname{Ad}j_M\rho_M\simeq\operatorname{Ad}\nu$ by exterior traces and Lemma~\ref{lem:inertia_comparison}. Only the former has invariants by Lemma~\ref{lem:dual_levi} and ellipticity.

Thus $\mathfrak m B=B$. Multiply annihilators in $1+\mathfrak m$ for these $B$ (Lemma~\ref{lem:finite_module_annihilator}) and other eigenspaces of $V_K$ to project by semisimplicity. It kills $\mathfrak m C_K$, and $ax=0$ gives $x=(1-a)x\in\mathfrak m C_K$. The image persists on all functions by pointwise continuity of finite convolution, density of compact tests and closedness in finite dimension. Satake duality and the Killing form give $a^\vee=a$.
\end{proof}

\begin{theorem}[Cuspidal occurrence]\label{thm:trace_occurrence}
In Definition~\ref{def:hecke_family}, $f$ is cuspidal of compact support. If $f\ne0$, $Y\mid P_{\nu,K_N}$ on $U_N$ and $\mathcal V_D(\nu)^{K_N}$ has a common excursion eigenvector with values of $\nu$.
\end{theorem}
\begin{proof}
In Lemma~\ref{lem:trace_pairing_and_partial_frobenius} set $a_0:=a_{b_0}$, $L_f:=P_{\varnothing,1}(a_0,-)$ and $\nu_z:=\nu$ with $zd$ replacing $d$. Under the pairing $\gamma\in W(U_N)^I$ precomposes $a(z)$ with $V((\nu_z(\gamma_i))_i)$. Indeed Lemmas~\ref{lem:shtuka_truncations_and_frobenius} and~\ref{lem:trace_pairing_and_partial_frobenius} give this on geometric transport and partial Frobenius, which generate legwise. Precomposition reverses order. By Lemma~\ref{lem:excursion_and_hecke_operators} move annihilation and creation, both local $L$-invariants, to $a_0$ by Lemma~\ref{lem:trace_pairing}. Coalesced diagonal (co)invariants are diagram modules inserting $\xi$ and evaluating at $x$, specializing by lissity. Thus by Lemma~\ref{lem:excursion_and_hecke_operators} the $d_v$ first-leg Frobenius steps give $a_0(z)\tr[V(\nu_z(\mathrm{Frob}_v))]$ for $V:=\bigwedge^j\operatorname{Ad}$, excursions at $(1,\mathbf t)$ give $a_0(z)a(\nu_z(\mathbf t))$. On $\operatorname{supp}a_0$, $\bar z\alpha^{-1}$ fixes a point of $\Pi$. Lift modulo $Z^\circ$ using surjectivity of $\alpha-1$ there to get $z=\alpha(y)y^{-1}$. Since $d\alpha(y)=yd$, $\nu_z=\alpha(y)\nu\alpha(y)^{-1}$. Thus $L_f$ has character $\eta$ on $C_{K_N}$ and excursions of $\nu$ on $V_{K_N}$. By Theorem~\ref{thm:adjoint_trace_projector} the transposed projector fixes $L_f$. Testing point masses gives cuspidality and compact support of $f$. If $f\ne0$, shifted excursions pair to zero with $L_f$, hence are noninvertible on each detected summand, of index $\nu$ by density and Lemma~\ref{lem:cuspidal_parameters}. Apply Theorem~\ref{thm:fixed_level_multiplicity} and triangularize for a common eigenvector.
\end{proof}

\section{Descent for even spin and special unitary groups}\label{sec:classical_descent}

Lemma~\ref{lem:derived_group_cuspidal_occurrence} gives a common criterion for cuspidal occurrence on the derived group. We apply it to split and nonsplit even spin groups in Theorems~\ref{thm:split_even_spin_occurrence} and~\ref{thm:quadratic_twists_of_even_spin_groups}, and to special unitary groups in Theorem~\ref{thm:special_unitary_occurrence}.

\subsection{Even spin parameters and local descent}\label{subsec:even_spin_descent}

\begin{definition}[Even spin data]\label{def:even_spin}
In Definition~\ref{def:simple_parameter} take $m:=2n$, $n\ge3$, $D:=\mathrm{Spin}_m$, $H:=\mathrm{GSpin}_m$, both split, with duals $\mathrm{PGSO}_m,\mathrm{GSO}_m$. Use $G:=\mathrm{GSpin}_{2m+1}$ on pairs $e_i,f_i$ and perpendicular $u$ with $Q(\sum_i x_ie_i+y_if_i+zu):=\sum_i x_iy_i+az^2$, $a:=1/2$ for odd $p$, $a:=1$ otherwise. Allow the pinned end twist by quadratic $\xi$ ($\xi:=1$ for split groups).
\end{definition}

\begin{lemma}\label{lem:even_spin_parameter_lift}
In Definition~\ref{def:even_spin} $\nu$ lifts to $\sigma$ for $H$ with finite multiplier $\chi$, determinant $\xi\chi^n$ and finite scalar inertia on $U$. Its standard module is $\perp_i V_i$ for distinct simples with $(\det V_i)^2=\chi^{\dim V_i}$.
\end{lemma}
\begin{proof}
For the twist adjoin last-pair reflection (Lemma~\ref{lem:gspin_root_data_and_lifts}). Lift through scalars by Lemma~\ref{lem:central_torus_lift}. Read multiplier and determinant from Lemma~\ref{lem:gspin_root_data_and_lifts}. On pairs $(g,t)$ with $t^2=\chi(g)$, $t^{-1}\sigma(g)$ has reductive closure by finite kernel over the projective closure. The isometry centralizer is finite since its special subgroup has finite projective image and kernel $\{\pm1\}$. Untwist the distinct orthogonal simples (Lemmas~\ref{lem:reductive_action} and~\ref{lem:form_centralizers}) and take determinants.
\end{proof}

\begin{lemma}\label{lem:paired_satake_entries}
In Lemma~\ref{lem:even_spin_parameter_lift} set $V:=\bigoplus V_i$, $d_i:=\dim V_i$, with $\det V=\xi\chi^n$. Via $\iota$ use the idele character $\chi$ and cusp representations $\tau_i$ of $V_i$ (Lemmas~\ref{lem:torus_class_field_theory} and~\ref{lem:general_linear_correspondence}). At each $v\in U$ consider finite idele class characters $\zeta$ canceling scalar inertia, with $\zeta:=1$ if possible. Put $c_v:=\iota((\chi\zeta^2)(\mathrm{Frob}_v))$. Call $v$ paired if $\xi(\mathrm{Frob}_v)=1$. Such a $\zeta$ exists. The $\tau_{i,v}\otimes(\zeta_v\circ\det)$ are spherical with combined unitary entries $z_j,c_v/z_j$ for $1\le j\le n$, replacing one pair by $\pm b$, $b^2=c_v$, if $\xi(\mathrm{Frob}_v)=-1$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:central_torus_lift} to the scalar kernel, then Lemmas~\ref{lem:torus_class_field_theory} and~\ref{lem:general_linear_correspondence} for unramified unitary entries. Pair $z$ with $c_v/z$. Even dimension gives equal parities at $\pm b$. Thus multiplicity $r$ at $-b$ gives determinant $(-1)^r c_v^n=\xi(\mathrm{Frob}_v)c_v^n$.
\end{proof}

\begin{definition}\label{def:spin_induction}
Use Definition~\ref{def:siegel_residue_data} for $\langle e_i\rangle$ in $G$ with the data of Lemma~\ref{lem:paired_satake_entries}. Set $\mathscr R:=\operatorname{im}R$ as in Lemma~\ref{lem:siegel_residue}, using $\omega,\psi,[A]$ of Definitions~\ref{def:local_cyclic_modules} and~\ref{def:fourier_characters_and_measures}. At paired $v$ let $J_+$ be normalized plane induction of Lemma~\ref{lem:plane_induction} from $(P',\eta)$ with $c=c_v$.

Let $M_dN_d$ stabilize the flag through $e_n$ with radical $N_d$, $W:=\langle e_j,f_j:j>n\rangle\perp Fu$, $T_0:=\langle e_m,f_m,u\rangle$. Set $B_Q(v,w):=Q(v+w)-Q(v)-Q(w)$. For $\lambda$ on $W$ supported on $T_0$ require $\lambda=B_Q(v_0,\cdot)$, $Q(v_0)\ne0$ for odd $p$, $\lambda(u)=1$ otherwise. Put $W_\lambda:=\ker\lambda$, $T_\lambda:=T_0\cap W_\lambda$. On $N_d$ set $\theta(g):=\psi(\sum_{i<n}g_{i,i+1}+\lambda(\operatorname{pr}_W gf_n))$. In $\mathrm{GSpin}(W)$ let $H_\lambda$ cover $\mathrm{SO}(W_\lambda)$ fixing the normal line. On $H_\lambda(\mathbb A)$ put $\mathcal D_\lambda:=\{h\mapsto\int_{[N_d]}f(gh)\theta(g)^{-1}\d g:f\in\mathscr R\}$.
\end{definition}

\begin{lemma}\label{lem:spin_descent_character}
In Definition~\ref{def:spin_induction} $W_\lambda$ is nonsingular and $H_\lambda$ fixes the character $\theta$. The descent is smooth, left rationally invariant and stable under right translation.
\end{lemma}
\begin{proof}
The perpendicular $Fv_0$ or polar radical $Fu$ complements $W_\lambda$, giving nonsingularity and invariance of $\lambda$. Even Clifford inclusion identifies $\mathrm{GSpin}(W_\lambda)$ with $H_\lambda$ by identity on kernel and quotient in Lemma~\ref{lem:gspin_root_data_and_lifts}. Adjacencies add, as does the last entry since $gf_n-f_n$ lies in $W$ modulo initial lines with trivial $N_d$-action. Now $[N_d]$ is compact, $\theta$ kills rational points and $H_\lambda(F)$ preserves character and measure. Smoothness and right stability follow from $\mathscr R$.
\end{proof}

\begin{lemma}\label{lem:spin_descent_principal_series}
Label $e_i,f_i$ and their weights by $i,-i$. For $i<j$ set $X_{i-j}:=E_{i,j}-E_{-j,-i}$, $X_{i+j}:=E_{i,-j}-E_{j,-i}$ and label the unipotent lift $x_\alpha(t)$ of $1+tX_\alpha$ by $\alpha$. At paired $v$ for $w\in W_{P'}\backslash W_G/W_{M_d}$ put $M_w:=M_d\cap w^{-1}P'w$, $N_w:=N_d\cap w^{-1}P'w$. Let $w_0$ send $(e_i,e_{n+i})$ to $(f_{2i-1},e_{2i})$ for $i\le n$, with dual partners and sign on $u$ for a special isometry. Only $w_0$ can contribute to $(J_+)_{N_d,\theta_v}$. The roots of $N_{w_0}$ are $i+(n+k)$, $1\le k\le i\le n$. At a paired place $(J_+)_{N_d,\theta_v}$ vanishes unless $W_\lambda$ splits. Then it is the sum of the normalized principal series for $(z_1,\ldots,z_n;c_v)$ and $(z_1,\ldots,z_{n-1},c_v/z_n;c_v)$.
\end{lemma}
\begin{proof}
Lift representatives (Lemma~\ref{lem:gspin_root_data_and_lifts}). Apply Lemma~\ref{lem:bruhat_coinvariants} with $S$ trivial. A line survives at $M_wg$ iff $\theta_v(g^{-1}N_wg)=1$, so tests vanish on roots mapping to positive or plane roots. Under $M_d$ adjacencies stay nonzero and $\lambda$ changes by scaling and isometry. Positive image of $n$ makes the short root $n$ and one of $n\pm j$ per $j>n$ positive. The form would kill $u$ and one vector per pair, contradicting the norm for odd $p$ or $\lambda(u)=1$ for $p=2$. Each $i-(i+1)$ maps to a negative outside the planes. Working back from $n$ forces negatives in increasing plane order, giving $w_0$ modulo plane swaps and the Weyl group of $W$. Now $i+(n+k)$ maps to $\epsilon_{2k}-\epsilon_{2i-1}$, positive for $k<i$, internal for $k=i$. All other radical roots map to negatives outside the planes. Pull back at $w_0$, removing torus-scaled $f_i$ from pairs $f_i,e_{n+i}$. This gives all full isotropic flags of $W$ by Lemma~\ref{lem:witt_extension} since the polar radical is zero or anisotropic. Correct by odd-dimensional scalars and lift by Lemma~\ref{lem:gspin_root_data_and_lifts}. Only the last row tests $\theta$, requiring exactly that the moving $n$-plane lie in $W_\lambda$. By dimension this occurs iff $W_\lambda$ splits. Witt extension gives orthogonal transitivity with triangular and inverse transpose stabilizer blocks and alternating kernel, hence a special orthogonal Borel. A pair swap exchanges the two $H_\lambda$-orbits. Compactness gives homeomorphisms. Move the split final pair to $e_m,f_m$ by $\mathrm{SO}(W)$. Its perpendicular in $T_0$ represents $a$ by determinants for odd $p$, by $u$ for $p=2$. Lift by Lemma~\ref{lem:gspin_root_data_and_lifts}. Use Lemma~\ref{lem:bruhat_coinvariants} on the first flag with Lemma~\ref{lem:spin_descent_character}. Negated positions equal one, leaving plane determinants and scalar. Removing internal half roots from $m-j+1/2$ gives $m-2k+1$ on plane $k$. Moving weights cancel on $N_d$. Subtract the intersection exponent $n-k+1$ for Borel half exponent $n-k$. Swap the last pair and negate the remaining vector in $T_0$ for the orbit ending in $c_v/z_n$.
\end{proof}

\begin{lemma}\label{lem:principal_series_in_spin_descent}
If $\mathcal D_\lambda\ne0$, $W_\lambda$ splits at paired places and globally for $\xi=1$. At paired places twisted cyclic descent modules are quotients of finite sums of the series in Lemma~\ref{lem:spin_descent_principal_series}.
\end{lemma}
\begin{proof}
At paired $v$ similitude in Lemma~\ref{lem:paired_satake_entries} is Levi determinant times scalar squared (Lemma~\ref{lem:gspin_root_data_and_lifts}), so twisting by $\zeta_v\circ\operatorname{sim}$ gives Lemma~\ref{lem:paired_satake_entries} and scalar $[c_v]$. Twisted cyclic modules of $\mathscr R$ are thus subquotients of finite sums of $J_+$ (Lemma~\ref{lem:plane_induction}). Lift a descent generator to $\mathscr R$. Changing variables gives twisted coinvariants since similitude kills $N_d$. Apply Lemmas~\ref{lem:twisted_fibres} and~\ref{lem:spin_descent_principal_series} for splitting and subquotients, then Lemma~\ref{lem:unitary_decomposition} for quotients by compact flags and unitarity. For $\xi=1$ both isotropic lines of $T_\lambda$ are fixed throughout $U$, hence globally (Lemma~\ref{lem:inertia_comparison}).
\end{proof}

\subsection{Nonvanishing of Whittaker coefficients}\label{subsec:whittaker_nonvanishing}

\begin{definition}\label{def:spin_root_subgroups_and_coefficients}
For $v,w$ perpendicular to pair $i$ let $r_i(v)$ fix $e_i$ and send $f_i$ to $f_i+v-Q(v)e_i$, $w$ to $w-B_Q(w,v)e_i$. Lift on unipotents, writing $i$ for the root $v\in Fu$, $-i$ for its opposite exchanging $e_i,f_i$. For $n\le h<m$ denote roots $h,h+m,-m$ by $Z_h,X_h,Y$, the opposite of $r_m(du)$ by $y(d)$. Generate $A_h$ by positives except $m,h,h+m$ and $h-j$ for $h<j<m$. Delete root $m$ from the upper maximal unipotent to get $U^0$. On $\mathscr R$ take $C_h(b;\gamma)$ of Lemma~\ref{lem:root_exchange_along_chains} on $U^0$ for $n-1\le h<m$, $b,\gamma\in F$, lengths $h,m-1-h$, rows $r_i(v_i)$ for $v_i\in T_0$, forms $-y-bx,-x$ and extra term $\gamma g_{u,-(m-1)}$.

On $U^0$ ($p$ odd) put $a_j:=g_{2j-1,2j}$, $b_j:=g_{2j,2j+1}$, $U_a:=\{b_j=0\}$, $U_b:=\{a_j=a_n\}$, $A:=\sum_{i\le m-2}g_{i,i+2}$, $\alpha_c:=A+g_{m-1,-m}+ca_n/2$, $\beta_c:=\alpha_c-a_n\sum_{j<n}b_j$, $c\in F$. On $v=zu+xe_m+yf_m$ put $(\lambda,\kappa_0)(v):=(-y-cx/2,-x)$ for odd $p$, $c\in F^\times$, and $(z+x+cy,y)$ for $p=2$, $c\in F$. Extend by zero on earlier pairs. On the radical $N_\lambda$ of the $e_{n+1},\ldots,e_{m-1}$ flag in $H_\lambda$ take $\theta_\lambda$ given by $\psi$ of the adjacency sum plus $\kappa_0$ on $r_{m-1}(T_\lambda)$.
\end{definition}

\begin{lemma}\label{lem:whittaker_nonvanishing_for_even_spin}
Some $c$ gives a nonzero $\theta_\lambda$ coefficient on $\mathcal D_\lambda$. For $\xi=1$ one can identify $H_\lambda$ with $H$ so that this is the pinned Whittaker coefficient.
\end{lemma}
\begin{proof}
Order $r_i(v_i)$ first, $v_i:=z_i u+x_i e_m+y_i f_m$. They commute modulo $i+j$ ($i<j<m$) under upper unitriangular action. Pair with $e_m,f_m$ to get $(g_{i,m},g_{i,-m})=(-y_i,-x_i)$. The opposite unitriangular block fixes the last column, so $g_{u,-(m-1)}=z_{m-1}$. In Definition~\ref{def:spin_root_subgroups_and_coefficients} impose $L_i:=g_{i,m}+b g_{i,-m}=0$ for $h<i<m$, testing $L_h$ and, if $h<m-1$, $g_{m-1,-m}$ besides adjacencies and the extra term. For either determinant in Definition~\ref{def:spin_induction}, Lemma~\ref{lem:residue_criterion} applied to Lemma~\ref{lem:even_spin_parameter_lift} gives Definition~\ref{def:siegel_residue_data}. By Lemma~\ref{lem:siegel_residue} the Siegel--Whittaker coefficient on $\mathscr R$ is nonzero. Omit its last short root average and right translate for $C_{m-1}(0;0)\ne0$.

For $n\le h<m$, Lemma~\ref{lem:root_exchange_along_chains} exchanges $L_i=0$ for $g_{h,i}=0$ in $C_h(0;0)$, giving $A_h Z_h X_h$. $A_h$ is closed since no sum gives an omitted difference and $h+m$ needs one or $m$. Conjugating by $Y$ adds only $i,i-m$ to $i+m$ and $i-m$ to $i$, by $Z_h$ only $i,i+h$ to $i-h$ and $i+h$ to $i$, preserving $A_h$ and its character. For odd $p$ omit the $X_h$ average. As $2a=1$, $[r_h(tu),y(d)]$ has $h-m$ entry $\pm td$. This perfect pairing gives nonvanishing on $A_hY$ with trivial $Y$-character (Lemma~\ref{lem:root_exchange_for_fourier_coefficients}). For $p=2$, $Y,Z_h$ commute since $B_Q(u,u)=0$. Conjugating by $X_h$ adds only $i+m,i+h$ to $i-h,i-m$ respectively, preserving $A_h Z_h$ and its character. Substitution on $e_m,f_h$ gives $[x_{h+m}(s),y(d)]=r_h(sd u)x_{h-m}(sd^2)$ fixing other columns, with character $\psi(sd^2)$. Choose $s\in F$ by density with $\psi_v(s)\ne1$. Testing $1$ at $v$ alone shows this character on $[Y]$ is $\psi(\gamma_0 d)$ for some $\gamma_0\ne0$ (Lemma~\ref{lem:adelic_fourier}). Scaling $s$ by $t^2$ realizes all $t\gamma_0$. Exchange over $A_h Z_h$ by Lemma~\ref{lem:root_exchange_for_fourier_coefficients} and drop the $Z_h$ average, allowing all $\gamma$ on $Y$ for $p=2$, zero otherwise.

Lift the rational special isometry $e_i\mapsto-e_{i+1}$ for $h\le i<m-1$, $e_{m-1}\mapsto-f_m$, $e_m\mapsto e_h$, $u\mapsto-u$, acting dually on partners and fixing earlier pairs (Lemma~\ref{lem:gspin_root_data_and_lifts}). This sends $C_{h-1}(0;\gamma)$ to the $A_hY$ pattern. The first $m-2$ indices skip $h,m$, the next supplies both signs with $m$ outside row $h$ and $-m$, the last supplies sums with $h$ excluding $m$, differences $i-h$ for $i<h$, and $h-m$ from $(m-1)+m$. Then $(h-1)-m$ becomes $(h-1)-h$. The second chain shifts, its last difference if present becoming $(m-1)+m$ since reversing the sum cancels the sign on $e_{m-1}$. Now $g_{u,-(m-1)}$ parametrizes $Y$, so $C_{h-1}(0;\gamma)\ne0$. Descend to $n$ with $\gamma=0$, then once more with $\gamma=1$ if $p=2$.

For the terminal forms (Lemma~\ref{lem:spin_descent_character} and Definition~\ref{def:spin_root_subgroups_and_coefficients}) at odd $p$, $-v_c$ with $v_c:=e_m+(c/2)f_m$ of norm $c/2$ represents $\lambda$. Project $-f_m$ orthogonally onto $T_\lambda$ to get $-f_m+c^{-1}v_c$ of norm $-1/(2c)$. For $p=2$ we have $\lambda(u)=1$. On $T_\lambda$ the form $x^2+xy+c^2y^2$ has nonsingular polarization and $e_m+u$ represents $y$ with norm one. Integrate first on $N_d$, then on $N_\lambda$. The latter fixes the first character. Their product gives the initial pattern of Lemma~\ref{lem:root_exchange_along_chains} with lengths $n,n-1$, imposing $\lambda(v_i)=0$ for $n<i<m$. For odd $p$ this gives $C_n(c/2;0)$. Use Definition~\ref{def:spin_root_subgroups_and_coefficients}. Compare it for all $c$, including zero, with the $\psi\circ\beta_c$ coefficient on $U_b$. In Lemma~\ref{lem:root_exchange_along_chains} interleave the chains in odd and even positions, swap $e_m,f_m$ and negate $u$, lifting by Lemma~\ref{lem:gspin_root_data_and_lifts}. Cross entries give the upper pattern with $b_j=0$ since even to next odd is forbidden. Adjacencies give second differences through row $m-3$. The terminals become $g_{m-1,-m}+(c/2)a_n,g_{m-2,m}$. This gives $U_a$ with character $\psi\circ\alpha_c$. In multiplying $g,g'$ the correction to $\alpha_c$ is $\sum_{j<n}(a_j b'_j+b_j a'_{j+1})$, canceled on $U_b$ by the correction to $a_n\sum_{j<n}b_j$. Modulo $U_a\cap U_b$ the entries $t_j:=a_j-a_n$ pair with $b_j$ by $\sum_{j<n}(t_j-t_{j+1})b_j$. As $t_n=0$, perfect pairing gives simultaneous vanishing. To find $c\ne0$ in odd characteristic set $i:=m-1$, $X(x):=r_m(2x u)$, $Y(y):=r_i(-yu)$ and $Z(z):=x_{i+m}(-2z)$. Embed $\mathrm{SL}_2$ on all successive planes simultaneously, scaling its off-diagonals by $1/2,2$ respectively. Multiplication gives $[X(x),Y(y)]=Z(xy)$. Conjugation on $X(x)Y(y)Z(z-xy/2)$ acts on $(y,-x)^{\mathsf t}$ by the standard action and fixes $z$. This gives Lemma~\ref{lem:fourier_jacobi_nonvanishing} with $n(b)$ fixing $Y$.

Take the $\psi\circ A$ coefficient along the radical $R_0$ for the flag of the first $n-1$ planes. Its character is invariant under the Jacobi group since $A$ sums traces on adjacent two by two blocks and $X,Y,Z$ fix the final isotropic columns. Restrict to this group and project to central character $\psi(-2z)$. The resulting smooth functions on the rational quotient form a right-stable space. On $U_b=R_0Y Z n$, for $r\in R_0$ we have $\beta_c(rY(y)Z(z)n(b))=A(r)-2z+cb/4$, since $a_j=b/2$ and multiplication adds $(b/2)\sum_{j<n} b_j$ to $A$, canceled in $\beta_c$. The last two terms come from $g_{m-1,-m}$ and $(c/2)a_n$. At $c=0$ the exchange with $C_n(0;0)$ proves the projection nonzero. Apply Lemma~\ref{lem:fourier_jacobi_nonvanishing} for $z\mapsto\psi(-2z)$. As $c/4$ covers $F^\times$ for $c\ne0$, reversing the exchange gives $C_n(c/2;0)\ne0$ for some such $c$.

For $p=2$ use Lemma~\ref{lem:root_exchange_along_chains} on nonzero $C_{n-1}(0;1)$ with forms $y,x+z$, chains $A_i,B_j$ of lengths $n-1,n$. Weight $B_1,A_i,B_{i+1},T_0$ by $2n,2(n-i),2(n-i),0$, partners oppositely. Only $\delta$ at $(B_1,A_1)$ is missing in positive degrees. Tests and $\delta$ add since degrees start at two. Some extension by $\psi(c\delta)$ stays nonzero. Change $(A_i,B_{i+1})$ by $P:=(\begin{smallmatrix}c&1\\1&0\end{smallmatrix})$ and partners contragrediently, preserving interblock traces. The initial coefficient is $P^{-1}(c,1)^{\mathsf t}=(1,0)^{\mathsf t}$ and final forms $P^{\mathsf t}(y,x+z)^{\mathsf t}=(\lambda,\kappa_0)^{\mathsf t}$. Now $B_1$ starts the long chain. Reverse Lemma~\ref{lem:root_exchange_along_chains} for lengths $n,n-1$.

If $\xi=1$, Lemma~\ref{lem:principal_series_in_spin_descent} splits $T_\lambda$. Use paired coordinates preserving similitude. Nonzero polar norm gives both end coefficients nonzero. Normalize by rational adjoint torus conjugation since simple roots form a character basis. Substitution preserves the principal series.
\end{proof}

\subsection{Cuspidal occurrence for split and nonsplit even spin groups}\label{subsec:even_spin_occurrence}

\begin{lemma}\label{lem:derived_group_cuspidal_occurrence}
In Definition~\ref{def:local_cyclic_modules} let $D:=H_{\rm der}$ and $\nu$ be as in Definition~\ref{def:simple_parameter}. Suppose $\Pi$ has a nonzero pinned Whittaker coefficient and finite scalar character for linear or spin $H$. Let $\sigma$ lift $\nu$ to a Galois parameter for $H$. Assume almost everywhere that $\eta_v=1$ and the inducing classes match $s_v(\sigma)$, allowing pinned end exchange for spin. Then $\mathscr P(D,U,\nu)$ holds.
\end{lemma}
\begin{proof}
In Definition~\ref{def:local_cyclic_modules} the $k_v$ are even, almost all zero (Lemma~\ref{lem:canonical_residues}). Since $2\rho^\vee$ pairs to two, $t$ scales by $\varpi_v^{-k_v}$ for integral conductor by trace duality even for multipliable roots. Twist as in Definition~\ref{def:local_cyclic_modules}, apply Lemma~\ref{lem:principal_series_whittaker_functionals} on a summand detected by the functional, then untwist. Smoothness leaves finitely many places. This gives $f\in\Pi$ of type $\bigotimes_{v\in U}\eta_v^{-1}|_{H(\mathcal O_v)}$ with nonzero coefficient at $t$. As $t$ and the unipotents lie in $D$, restriction is nonzero and spherical on $U$. Where $f$ is spherical on $H$ (almost everywhere), average lifts to spherical lines. One place gives automorphy by Theorem~\ref{thm:fixed_level_realization}. All give the adjoint polynomial on $D$ by Lemma~\ref{lem:local_decompositions}, since exchange preserves $\bigwedge^2 V\otimes\chi^{-1}$ for standard $V$ and multiplier $\chi$. In the spin case it suffices to match standard polynomial and multiplier. After scalar normalization pair inverse eigenspaces. An isometry of paired bases becomes special after at most one last-pair reflection (Lemma~\ref{lem:gspin_root_data_and_lifts}).

Restrict $f(\cdot\,x)$ to $D$, omitting places with nonintegral $x_v$ from $U$. Borel conjugacy in $D$ and self-normalization give for rational $B$ $H(F_v)=B(F_v)D(F_v)$. Common radicals give equal moduli and thus adjoint character $\eta$ on restriction. Apply Theorem~\ref{thm:adjoint_trace_projector} at a fixing level there. Vary $x$ for cuspidality by common radicals. Use the trivial lattice for anisotropic unitary center, else powers of a scalar uniformizer fixing $f$ (Lemma~\ref{lem:torus_class_field_theory}) since the spin root equations force common signs in central pairs. Now Lemma~\ref{lem:height_lattice} gives compact support modulo this lattice.

Transport by $\iota^{-1}$, extend by zero on other torsors, decompose by Lemma~\ref{lem:cuspidal_parameters}, restrict to $D$ and average over $\prod_{v\in U}D(\mathcal O_v)$. The nonzero sum gives a parameter projecting to one at this level and matching almost everywhere up to exchange. By reductivity and Lemma~\ref{lem:inertia_comparison} the standard modules for linear and spin groups and the spin multipliers agree globally. For unitary groups compare over the quadratic extension and use Lemma~\ref{lem:form_centralizers}. For spin normalize by Lemma~\ref{lem:even_spin_parameter_lift}. The isometry of Lemma~\ref{lem:form_centralizers} survives untwisting, giving $\sigma$ up to exchange. Correct by integral pinned exchange commuting with the twist. Apply Lemma~\ref{lem:cuspidal_parameters} and Theorem~\ref{thm:fixed_level_multiplicity}.
\end{proof}

\begin{theorem}\label{thm:split_even_spin_occurrence}
In Definition~\ref{def:even_spin}, $\mathscr P(D,U,\nu)$ holds for every $p$, even when $U=X$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:derived_group_cuspidal_occurrence} to $\mathcal D_\lambda$ of Lemma~\ref{lem:whittaker_nonvanishing_for_even_spin}, scalar character $\chi$ by Lemma~\ref{lem:spin_descent_character}. With $\eta_v:=\zeta_v\circ\operatorname{sim}$ the quotients of Lemma~\ref{lem:principal_series_in_spin_descent} match entries and multiplier by Lemmas~\ref{lem:paired_satake_entries} and~\ref{lem:spin_descent_principal_series}.
\end{proof}

\begin{theorem}[Quadratic forms of type $D$]\label{thm:quadratic_twists_of_even_spin_groups}
In Definition~\ref{def:even_spin} twist $D,H$ by pinned end exchange for quadratic $L/F$ with character $\xi$, retaining split $G$. Then $\mathscr P(D,U,\nu)$ holds, including for $D_3=A_3$.
\end{theorem}
\begin{proof}
Use the lift of Lemma~\ref{lem:even_spin_parameter_lift} and the twists of Theorem~\ref{thm:split_even_spin_occurrence}. Lemmas~\ref{lem:whittaker_nonvanishing_for_even_spin} and~\ref{lem:principal_series_in_spin_descent} give nonzero descent, splitting of $T_\lambda$ at split places in $U$ and the local quotients there. At inert $v$ use Lemma~\ref{lem:plane_induction} with $c=c_v$ and either square root $b$, replacing the last plane by a singleton and $\mathrm{GSpin}_3$. In Lemma~\ref{lem:spin_descent_principal_series} the terminal test and successive differences again force $n$ negative images in increasing blocks. Levi sign reversal excludes $m$, leaving one per plane and $m-1$. For $w_0$ of Lemma~\ref{lem:spin_descent_principal_series} only $\epsilon_n+\epsilon_m$ drops from the intersection since $\epsilon_m-\epsilon_{m-1}$ is negative and no longer internal. The new Levi short roots pull back outside $N_d$. Flags stop at dimension $n-1$ in $W_\lambda$, one orbit with Borel stabilizer by Lemma~\ref{lem:witt_extension}, correcting components by a terminal reflection $x\mapsto x-B_Q(x,w)w/Q(w)$, $Q(w)\ne0$, and lifting by Lemma~\ref{lem:gspin_root_data_and_lifts}. As in Lemma~\ref{lem:spin_descent_principal_series} plane $k<n$ gives exponent $(m-2k+1)-(n-k+1)=n-k$. Negated and singleton coordinates restrict trivially, the terminal torus contributing neither modulus nor intersection. Thus induce from $[z_k]$ and terminal $[b]\circ\operatorname{sim}$. If $T_\lambda$ split, the two last pairs would be $(b,b)$ and $(-b,-b)$. By exactness as in Lemma~\ref{lem:principal_series_in_spin_descent} any nonzero cyclic descent module is a subquotient of finite sums of either series. A common constituent forces Weyl conjugacy (Lemma~\ref{lem:unitary_decomposition}), yet traces differ by $4b\ne0$.

Thus $\xi$ swaps the terminal lines (Lemma~\ref{lem:inertia_comparison}). Rational differences and conjugate end vectors pin $H_\lambda$ as $H$ (Lemmas~\ref{lem:gspin_root_data_and_lifts} and~\ref{lem:dual_levi}). Normalize $\operatorname{Tr}_{L/F}(\alpha x)$, $\alpha\ne0$, by the permuted simple root basis as in Lemma~\ref{lem:whittaker_nonvanishing_for_even_spin}. By Lemmas~\ref{lem:gspin_root_data_and_lifts} and~\ref{lem:local_decompositions}, invariant $z_k,c_v$ allow last coordinate $b$ with eigenvalues $\pm b$. Unitarity gives quotients as in Lemma~\ref{lem:principal_series_in_spin_descent}. The scalar action remains $\chi$ by Lemma~\ref{lem:spin_descent_character}. Apply Lemma~\ref{lem:derived_group_cuspidal_occurrence}, using integral trace duality on conjugate ends.
\end{proof}

\subsection{Unitary parameters and Fourier coefficients}\label{subsec:unitary_fourier_coefficients}

\begin{definition}\label{def:special_unitary_parameters}
For separable quadratic $L/F$ take character $\xi$, conjugation $\bar x$, product norm on $L_v:=L\otimes_F F_v$. Fix $n\ge3$, $r:=\lfloor n/2\rfloor$, $l:=n-r$, $\varepsilon:=(-1)^{n-1}$, $e:=(-1)^r$, $A^*:=\bar A^{\mathsf t}$. For $w_{ij}:=(-1)^{i-1}\delta_{i+j,n+1}$, conjugate linear first, set $H:=\mathrm U(w)$, $D:=\mathrm{SU}(w)$ in Definition~\ref{def:simple_parameter}. Consider a lift of $\nu$ for pinned reversal to $\sigma$ via $\mathrm{GL}_n(E)\rtimes C_2\to\mathrm{PGL}_n(E)\rtimes C_2$ with finite scalar inertia on $U$. Let $\alpha_i$ be the distinct simple constituents of $\alpha:=\sigma|_{G_L}$. Fix $s\in G_F\setminus G_L$. For a $G_L$-representation $\beta$ put $\bar\beta(h):=\beta(shs^{-1})$.
\end{definition}

\begin{lemma}\label{lem:unitary_parameter_lift}
A lift of Definition~\ref{def:special_unitary_parameters} exists. Its restriction $\alpha$ is semisimple and determines $\sigma$ up to conjugacy. Each $\alpha_i$ has multiplicity one, finite determinant and conjugate self-duality of sign $\varepsilon$. There is a finite idele class character $\Upsilon$ of $L$, trivial for odd $n$, extending $\xi$ for even $n$. On Galois groups $\bar\Upsilon=\Upsilon^{-1}$ and $\Upsilon(s^2)=\varepsilon$.
\end{lemma}
\begin{proof}
Lift by scalar inversion using Lemma~\ref{lem:central_torus_lift}. Index two preserves connected closure, hence semisimplicity (Lemma~\ref{lem:reductive_action}). Apply Lemma~\ref{lem:form_centralizers} for uniqueness and sign. Inversion gives kernel $\{\pm1\}$ over the finite centralizer of $\nu$, forcing multiplicity one. For $\chi_i:=\det\alpha_i$, $\chi_i(h)^2=\chi_i([h,s])$ by duality, of finite range by degree zero and Lemma~\ref{lem:inertia_comparison}. Inflate the normalized $C_2$-cocycle valued $\varepsilon$ on the nonidentity pair since inversion fixes signs. It equals $\partial b$ for continuous finite-image $b$ (Lemma~\ref{lem:torus_cohomology_vanishing}), $b=1$ for odd $n$. Thus $\Upsilon:=b|_{G_L}$ is a character. Compare $(s,h),(shs^{-1},s)$ for inversion and use $(s,s)$ for $\Upsilon(s^2)=\varepsilon$. Transfer sends $h\in G_L$ to $hshs^{-1}$ and $s$ to $s^2$, giving $\xi$ for even $n$ (Lemma~\ref{lem:torus_class_field_theory}).
\end{proof}

\begin{lemma}\label{lem:unitary_graded_unipotent_subgroups}
For $\alpha_i^\flat:=\alpha_i\otimes\Upsilon^{-1}$ (Lemma~\ref{lem:unitary_parameter_lift}) take $\tau_i$ by Lemma~\ref{lem:general_linear_correspondence} over $L$. On $\varepsilon$-Hermitian $Y$ fix hyperbolic basis $\langle x_i,y_{n+1-j}\rangle=\delta_{ij}$. For the $x$ flag of $G:=\mathrm U(Y)$ take $m=n,\tau_i$ in Definition~\ref{def:siegel_residue_data}, $\mathscr R_U:=\operatorname{im}R$ (Lemma~\ref{lem:siegel_residue}), $\psi_L:=\psi\circ\operatorname{Tr}_{L/F}$ (Definition~\ref{def:local_cyclic_modules}). For $0\le k\le n$ in $\tfrac12\mathbb Z$ give $x_i,y_i$ weights $-i+k/2,-i-k/2$. The degree of an entry is row minus column weight. Write $N(k)$ for $u\in G$ with $u-1$ of positive degrees. For integral $k$ use $\psi^{(k)}(u):=\psi(\sum_{i<n}(u_{x_i,x_{i+1}}-u_{y_i,y_{i+1}}))$ on $N(k)$. Each $N(k)$ is split unipotent with character $\psi^{(k)}$ for integral $k$. The $(N(n),\psi^{(n)})$ coefficient on $\mathscr R_U$ is nonzero.
\end{lemma}
\begin{proof}
Paired weights sum to $-n-1$, so adjunction preserves degree and lowest terms add and are skew adjoint. A position with partner, or a fixed one satisfying its scalar condition, gives skew adjoint $A$ with $A^2=0$ by positivity and absence of self-paired basis vectors. Thus $1+A$ is isometric. Products lift each vector quotient rationally and adelically, giving split unipotence. At integral $k$ degree-one entries add with $u_{y_{n-i},y_{n+1-i}}=-\overline{u_{x_i,x_{i+1}}}$, giving ground-field sums. For $k=n$ all $x$ rows precede all $y$ rows, so the coefficient is the full $x$ flag coefficient with character $\psi_L(\sum_{i<n}u_{x_i,x_{i+1}})$. The common finite twist preserves distinctness and makes each sign $\varepsilon\Upsilon(s^2)^{-1}=1$ (Lemmas~\ref{lem:unitary_parameter_lift} and~\ref{lem:form_centralizers}). Thus the coefficient is nonzero by Lemmas~\ref{lem:residue_criterion} and~\ref{lem:siegel_residue}.
\end{proof}

\begin{lemma}\label{lem:unitary_chain_basis}
On $Y_i:=\langle x_i,y_i\rangle_L$ of Lemma~\ref{lem:unitary_graded_unipotent_subgroups} put $T_i:=\operatorname{diag}(1,-1):Y_i\to Y_{i+1}$ for $i<n$. Take $z\in L$ with $z+\bar z=-e$, $c_l:=x_l+zy_l$, $d_l:=x_l-\bar z y_l$. Transport both backwards by $T_i^{-1}$. For $i\le r$ take ordered duals $c_i',d_i'\in Y_{n+1-i}$. Write $Y_c,Y_d$ for chain spans including partners, $H':=\mathrm U(Y_d)$ fixing $Y_c$, $Y_d^\pm$ for the respective spans of $d_i,d_i'$ with $i\le r$. $Y=Y_c\perp Y_d$. In the basis with entries $d_i$ through $i=l$ and $(-1)^{i-1}d_i'$ at position $n+1-i$ for $i\le r$, the group $H'$ identifies with $H$.
\end{lemma}
\begin{proof}
Separability makes trace surjective and $-z-\bar z=e$ gives a basis. Only opposite spaces $Y_i,Y_{n+1-i}$ pair. For odd $n$ the middle vectors are orthogonal of lengths $-e,e$. For even $n$ the form $\langle u,T_r v\rangle$ has zero diagonal and off-diagonals $-1$ in $x_r,y_r$, hence matrix $\operatorname{diag}(e,-e)$ in $c_r,d_r$. Thus $T_r c_r=e c_r'$, $T_r d_r=-e d_r'$. The signed basis gives $w$ since $\varepsilon(-1)^{i-1}=(-1)^{n-i}$.
\end{proof}

\begin{lemma}\label{lem:unitary_unipotent_characters}
Let $R,N'$ be the unipotent radicals in $G,H'$ for initial flags through $c_r,d_r$ respectively. In Lemma~\ref{lem:unitary_chain_basis} before dual signs set $\theta_b(u):=\psi_L(\sum_{i<l}u_{b_i,b_{i+1}})$ for $b=c,d$. For odd $n$ put $(R^+,\gamma_c,\gamma_d):=(R,\theta_c,\theta_d)$. Otherwise set $R^+:=\{u\in R:u_{c_r,d_i}=0,\ i\le r\}$, $\gamma_c(u):=\theta_c(u)\psi(eu_{c_r,c_r'})$ on $R^+$ and $\gamma_d(v):=\theta_d(v)\psi(-e v_{d_r,d_r'})$ on $N'$. Put $X_j:=\sum_{i\le j}Y_i$ for $j\le l$. For integral $0\le t<l$ weight $c_i,d_i$ by $-i,-i-t$ on $X_l$. Let $U_t$ consist of $u\in G$ with $(u-1)X_l\subset X_{l-1}$ and $u-1$ of positive degrees on $X_l$. Use $\chi_t$ as defined above via $\gamma_c\gamma_d$ on these and terminal entries. $U_t$ is split unipotent, $\chi_t$ a character and $(U_0,\chi_0)=(N(0),\psi^{(0)})$.
\end{lemma}
\begin{proof}
Put $X:=X_r$. Restriction to $X_l$ has additive kernel of $-\varepsilon$-Hermitian maps $X^*\to X$ on dual partners. Lift allowed matrices on $X$ by inverse adjoint on $X^*$ and for odd $n$ shifts $U:Y_l\to X$ by upper unitriangular blocks on $X,Y_l,X^*$, with $U,C:=-Q^{-1}U^*$ on the first off-diagonal and $-\lambda C^*QC$ in the corner, $Q$ the middle form and $\lambda+\bar\lambda=1$. Then $U^*+QC=0$ and the corner and its adjoint cancel $C^*QC$. The degree filtration gives split unipotence and restriction is onto. Chain adjacencies have degree one. For even $n$ fixed terminal rows on $X$ and dual columns modulo $X$ make terminal entries additive, ground-field valued by skew-Hermitian isometry. At $t=0$ block unitriangularity through $Y_l$ forces the rest by orthogonality, giving $U_0=N(0)$. Each block contributes $\tr[u_{i,i+1}T_i]$, its opposite the conjugate (Lemma~\ref{lem:unitary_graded_unipotent_subgroups}). Traces sum chain adjacencies for $i<l$ with even middle trace $e(u_{c_r,c_r'}-u_{d_r,d_r'})$.
\end{proof}

\begin{lemma}\label{lem:nonzero_unitary_descent_coefficient}
Under $H'=H$ the character $\gamma_d$ is pinned, and $(R^+\rtimes N',\gamma_c\gamma_d)$ is nonzero on $\mathscr R_U$.
\end{lemma}
\begin{proof}
Descend from $k=n$ (Lemma~\ref{lem:unitary_graded_unipotent_subgroups}) to $0$ preserving nonzero $(N(k),\psi^{(k)})$ coefficient. At $t:=k-1/2$ both characters agree in degrees $\ge1$. Cross degrees $j-i\pm t$ in position $(i,j)$ give for $d:=n-k+1$ the degree-$1/2$ lists $a_j:=u_{x_{j+k-1},y_j}$ for $1\le j\le d$ and $b_j:=u_{y_j,x_{j+k}}$ for $1\le j<d$. By Lemma~\ref{lem:unitary_graded_unipotent_subgroups} these give vector quotients with $a_{d+1-j}=-\varepsilon\bar a_j$, $b_{d-j}=-\varepsilon\bar b_j$. Degree-one commutators contribute $a_jb_j$ on $x$ adjacencies and $-b_j a_{j+1}$ on $y$ adjacencies. The pairing is $\sum_{j<d}(a_j+a_{j+1})b_j$, the sums having the symmetry of $b$. Over $L$ first projection gives free lists of lengths $d,d-1$. Consecutive sums are onto by recursion and dot product perfect. Ranks descend, giving all frequencies (Lemma~\ref{lem:adelic_fourier}). Apply Lemma~\ref{lem:root_exchange_for_fourier_coefficients} even for $d=1$.

From $U_0$ (Lemma~\ref{lem:unitary_unipotent_characters}) pass to $U_t$ for $t=1,\ldots,l-1$. At $t-1/2$ modulo degrees $\ge1$ on $X_l$ the old and new entries are $a_j:=u_{d_j,c_{j+t}}$ and $b_j:=u_{c_{j+t-1},d_j}$ for $1\le j\le l-t$. Lemma~\ref{lem:unitary_unipotent_characters} lifts them and makes the terminal character trivial on commutators. As in Lemma~\ref{lem:root_exchange_along_chains} degree-one commutators give $a_jb_{j+1}$ on $d$ adjacencies and $-b_j a_j$ on $c$ adjacencies, $b_{l-t+1}=0$. The pairing is the trace of $\sum_j a_j(b_{j+1}-b_j)$, perfect by triangularity and separable trace duality. Apply Lemma~\ref{lem:root_exchange_for_fourier_coefficients} at each step. Lemma~\ref{lem:unitary_chain_basis} gives the traces and for even $n$ the last coordinate $(-1)^{r-1}v_{d_r,d_r'}=-e v_{d_r,d_r'}$. At $t=l-1$, $(u-1)c_j$ uses earlier $c_i$ and $(u-1)d_j$ uses earlier $d_i$ and arbitrary $c_i$ for $i<l$. The perpendicular quotient for the $c$ flag thus gives $N'$ by isometry on partners, fixing $c_l$ for odd $n$. Inclusion splits this projection. The kernel is $R$ with $u_{c_r,d_i}=0$ imposed for even $n$, hence $R^+$. Restriction gives $\gamma_c,\gamma_d$, so nonvanishing follows from that for $(U_{l-1},\chi_{l-1})$.
\end{proof}

\subsection{Local models and cuspidal occurrence for special unitary groups}\label{subsec:unitary_local_models}

\begin{lemma}\label{lem:unitary_heisenberg_coordinates}
For even $n$ work in $W^\perp/W$, $W:=\langle c_1,\ldots,c_{r-1}\rangle$. For $u\in R$ (Lemma~\ref{lem:unitary_unipotent_characters}) write $uc_r'=c_r'+x+zc_r$, $x=(a,c)\in Y_d^+\oplus Y_d^-$ in bases $d_i,d_i^\prime$. Put $\Psi(t):=\psi(-et)$, $\Psi_L:=\Psi\circ\operatorname{Tr}_{L/F}$. The image of $R$ in these coordinates consists of $(x,z)$ with $z-\bar z=\langle x,x\rangle$. The product adds $\langle x,x'\rangle$ to $z+z'$, and $R^+$ is the locus $c=0$.
\end{lemma}
\begin{proof}
By isometry, $uc_r'$ is isotropic and $uy=y+\langle x,y\rangle c_r$ for $y\in Y_d$, giving the relation and product. Conversely these formulas preserve pairings and lift by fixing earlier pairs. The $c_r$ row on $Y_d^+$ is $-c^*$, giving $R^+$ by Lemma~\ref{lem:unitary_unipotent_characters}. The relation gives $z-a^*c\in F_v$.
\end{proof}

\begin{lemma}\label{lem:unitary_oscillator_action}
Take $S_v:=\mathbb C$ for odd $n$. For even $n$ put $S_v:=C_c^\infty(Y_d^-(F_v),\mathbb C)$, $(\rho_v(u)\phi)(\zeta):=\Psi_v(z-a^*c)\Psi_{L,v}(-\zeta^*a)\phi(\zeta+c)$ in Lemma~\ref{lem:unitary_heisenberg_coordinates}. Use $P_d:=\operatorname{Stab}_H(Y_d^+)$, $m(A):=\operatorname{diag}(A,A^{-*})$ for $A\in\mathrm{GL}_r(L_v)$, $n(C)(a,c):=(a+Cc,c)$ for $C=C^*$, $j(a,c):=(-c,a)$. For even $n$ set $Q_C(y):=y^*Cy$, $N(y):=y\bar y$ for scalars and $g_v:=\gamma_{\Psi_v}(N)$. On $S_v$ put $\Omega_v(m(A))\phi(\zeta):=\Upsilon_v(\det A)|\det A|_{L_v}^{1/2}\phi(A^*\zeta)$, $\Omega_v(n(C))\phi(\zeta):=\Psi_v(Q_C(\zeta))\phi(\zeta)$. Use $\Omega_v(j)$ equal to $g_v^{-r}$ times self-dual Fourier transform with kernel $\Psi_{L,v}(-\zeta^*y)$. For even $n$ the operators extend uniquely to a smooth action of $R\rtimes H$ on $S_v$. Almost everywhere the integral group fixes the standard lattice indicator.
\end{lemma}
\begin{proof}
For $t\in F_v^\times$, $N\perp(-tN)$ is hyperbolic for norms (including split $L_v$), otherwise the anisotropic norm of the quaternion division algebra $L_v\oplus L_v j'$ with $(j')^2=t$, $j'y=\bar yj'$. Hence $g_v/\gamma_{\Psi_v}(tN)=\xi_v(t)$ by Lemmas~\ref{lem:torus_class_field_theory} and~\ref{lem:adelic_fourier}. Trace duality and polarization with scalars detect nonzero Hermitian pairings on the diagonal. Hence orthogonalization diagonalizes $C$, changing its determinant by a norm. Thus $\gamma_{\Psi_v}(Q_C)=g_v^r\Upsilon_v(\det C)^{-1}$ by Lemma~\ref{lem:unitary_parameter_lift}.

For $C=C^*$ invertible, $jn(C)j=n(-C^{-1})m(C^{-1})jn(-C^{-1})$ by block multiplication. Verify this on $S_v$. The left kernel is $g_v^{-2r}$ times the transform of $\Psi_v(Q_C)$ at $x+y$. The trace polar operator $C$ has absolute ground-field determinant $|\det C|_{L_v}$. By Lemma~\ref{lem:adelic_fourier} the phase is $-Q_{C^{-1}}(x+y)$ and the scalar $g_v^{-r}\Upsilon_v(\det C)^{-1}|\det C|_{L_v}^{-1/2}$. On the right, quadratic terms and Fourier kernel at $C^{-1}x,y$ yield this phase, Levi and Fourier factors this scalar.

On $R\rtimes P_d$ in Lemma~\ref{lem:unitary_heisenberg_coordinates}, $z-a^*c$ gains $-\operatorname{Tr}_{L_v/F_v}(c^*a')$ as does the phase under translation of $\zeta$ in $\rho_v$. Conjugation sends $(x,z)$ to $(hx,z)$. Substitution by $A^*$ gives covariance for $m(A)$ and sends $Q_C$ to $Q_{ACA^*}$, giving the $P_d$ law. For $n(C)$, $Q_C(\zeta)-Q_C(\zeta+c)=-Q_C(c)-\operatorname{Tr}_{L_v/F_v}(\zeta^*Cc)$ gives $a\mapsto a+Cc$. Compact support and local constancy give smoothness. Fourier transform sends $c$-translation to multiplication by $\Psi_{L,v}(\zeta^*c)$ and multiplication by $\Psi_{L,v}(-\zeta^*a)$ to $a$-translation, giving covariance for $j$ since the center acts by scalars. Substitution gives $\Omega_v(j)\Omega_v(m(A))=\Omega_v(m(A^{-*}))\Omega_v(j)$ since $\bar\Upsilon=\Upsilon^{-1}$ by Lemma~\ref{lem:unitary_parameter_lift}. On $B:=\bigcup_C P_d j n(C)$ use the three operators in order. Lower left block invertibility characterizes $B$, giving unique coordinates and inverse stability. Move the middle Levi past $j$ as above. This leaves $jn(C')j$ with $C'$ invertible exactly for products in $B$ by the block test. Apply the operator formulas. Splitting to $\mathrm{GL}$ gives geometric irreducibility. Four right translates meet in a nonempty open with a rational point since $F_v$ is infinite and $B$ rational (two Hermitian matrices and an invertible matrix over $L_v$). Lemma~\ref{lem:adelic_fourier} gives unique extension, agreeing on $P_d$ by right multiplication by $j$. Quotients of translates extend smoothness and covariance. Almost everywhere bases are integrally invertible, characters unramified or of integral conductor and lattices self-dual. Both phases are trivial on the lattice, so Fourier invariance of its indicator gives $g_v=1$ by Lemma~\ref{lem:adelic_fourier} for $N$. Thus integral $R,P_d,j$ fix it (Lemma~\ref{lem:skew_hermitian_group_generators}).
\end{proof}

\begin{lemma}\label{lem:unitary_spherical_twists}
At $v\in U$ take $\sigma^\circ$ unramified matching $\sigma$ of Lemma~\ref{lem:unitary_parameter_lift} on a Frobenius lift. Use $a(x):=x/\bar x$ from $L_v^\times$ to the norm-one torus and its character $\eta$ attached to $\sigma^\circ\sigma^{-1}$ (Lemma~\ref{lem:torus_class_field_theory}). The local $\eta$ are finite and trivial almost everywhere. Twisting by $\eta\circ\det$ and removing $\Upsilon_v^{-1}$ on the linear blocks gives spherical data with entries of $\sigma^\circ|_{L_v}$.
\end{lemma}
\begin{proof}
With scalar inversion Lemma~\ref{lem:central_torus_lift} gives $\sigma^\circ$, finiteness and $\eta=1$ where $\sigma$ is unramified. On the Siegel Levi determinant is $a\circ\det$. Dually $a$ gives $z\mapsto(z,z^{-1})$, hence $\eta\circ a$ corresponds to restriction (Lemmas~\ref{lem:parameters_under_restriction_of_scalars} and~\ref{lem:torus_class_field_theory}). Apply Lemma~\ref{lem:general_linear_correspondence} to Lemma~\ref{lem:unitary_graded_unipotent_subgroups} factorwise.
\end{proof}

\begin{theorem}[Special unitary groups]\label{thm:special_unitary_occurrence}
For both parities in Definition~\ref{def:special_unitary_parameters} we have $\mathscr P(D,U,\nu)$.
\end{theorem}
\begin{proof}
For even $n$ take $(S,\rho,\Omega):=\bigotimes'_v(S_v,\rho_v,\Omega_v)$ with lattice indicators (Lemma~\ref{lem:unitary_oscillator_action}), $\mathcal T(\phi):=\sum_{\zeta\in L^r}\phi(\zeta)$. For odd $n$ take $S:=\mathbb C$, $\rho:=1$, $\Omega:=1$, $\mathcal T:=\mathrm{id}$. For $f\in\mathscr R_U$ of Lemma~\ref{lem:unitary_graded_unipotent_subgroups}, $\phi\in S$, $g\in H(\mathbb A)$ put $D_{f,\phi}(g):=\int_{[R]} f(ug)\theta_c(u)^{-1}\mathcal T(\rho(u)\Omega(g)\phi)\d u$ with unipotent mass one. Let $f_*(g)$ be the coefficient of Lemma~\ref{lem:nonzero_unitary_descent_coefficient} on right translation by $g$. This descent gives an $H(\mathbb A)$-map $(\mathscr R_U\otimes S)_{R(\mathbb A),\theta_c}\to C^\infty([H])$ for diagonal action. Indeed $\mathcal T$ is $(R\rtimes H)(F)$-invariant, trivially for odd $n$. For even $n$ rational $R,P_d$ preserve the sum by reindexing, rational triviality of characters and the product formula. Poisson summation over $L$ (Lemma~\ref{lem:adelic_fourier}) gives a factor $b\ne0$ for $j$. At $C=I$, Lemma~\ref{lem:unitary_oscillator_action} gives $b^2=b$, so $b=1$. Every rational point is a quotient of rational cell points. Thus the integrand descends. On compacts a test vector has finitely many translates, giving uniform finiteness. Since $H$ fixes the $c$ chain and partners, rational conjugation preserves $\theta_c$ and normalized measure on $[R]$, giving left invariance. Diagonal $H(\mathbb A)$ acts by smooth right translation. By covariance diagonal $u_0\in R(\mathbb A)$ replaces $u$ by $ugu_0g^{-1}$, giving multiplier $\theta_c(u_0)$ by substitution. 

At $v\in U$ take $z_j$ of Lemma~\ref{lem:unitary_spherical_twists} on one split factor, or from inert pairs $z_j,z_j^{-1}$ omitting the middle $1$ for odd $n$. Let $J$ be normalized Borel induction on $H$ from $[z_j]$, trivial elsewhere, and $I$ the plane induction of Lemma~\ref{lem:plane_induction} with $\beta:=\Upsilon_v^{-1}$. Take $P'$ inducing $I$, standard Levi $M$ for $R$ of Lemma~\ref{lem:unitary_unipotent_characters} and $S_v$ of Lemma~\ref{lem:unitary_oscillator_action}. For $w_0\in P'\backslash G/MR$, $m\in M$ set $R_m:=R\cap(w_0m)^{-1}P'w_0m$. In the split flag at $w_0m$ let $p_i,q_j$ index planes of $c_1,\ldots,c_r$ and $c_r',\ldots,c_1'$ respectively. Denote the middle part of the first $k$ planes in the $c$ flag quotient by $A_k$, and $c_l$ by $t$ for odd $n$. The entries exist and are unitary by finite twists, Lemmas~\ref{lem:unitary_spherical_twists} and~\ref{lem:general_linear_correspondence}, with $J$ of class $s_v(\sigma^\circ)$. Indeed the split lists are inverse by conjugate duality. At inert places, Lemma~\ref{lem:form_centralizers} gives the semisimple Frobenius square conjugate sign $\varepsilon$. Distinct inverse eigenspaces pair perfectly and the sign at $b=\pm1$ is $b\varepsilon$. The $-\varepsilon$ eigenspace is alternating of even dimension, giving the list by parity. Opposite cocharacter differences form the inert invariant basis. Hence the torus parameter gives these entries on the square, determining the class. Use the first factor at split places. Apply Lemmas~\ref{lem:local_decompositions} and~\ref{lem:plane_induction} with $\bar\Upsilon=\Upsilon^{-1}$ and $\Upsilon=1$ for odd $n$ (Lemma~\ref{lem:unitary_parameter_lift}). Thus cyclic modules in $\mathscr R_U$ twisted by $\eta\circ\det$ are subquotients of finite sums of $I$.

Compute $(I\otimes S_v)_{R,\theta_c}$ by Lemma~\ref{lem:bruhat_coinvariants} with stalk $(S_v)_{R_m,\theta_c}$, putting parabolics in standard form by basis completion or Lemma~\ref{lem:witt_extension}. In adapted split coordinates $R_m$ retains entries with row plane at most column plane. Adjacent roots within each outer list act trivially on $S_v$ but $\theta_c$ detects them, using negative adjoint entries for the final list. At inert places conjugation pairs entries and trace duality applies. Hence both plane lists strictly decrease. For even $n$, $p_r\le q_1$ would admit the central coordinate of Lemma~\ref{lem:unitary_heisenberg_coordinates}, acting nontrivially on $S_v$ but trivially by $\theta_c$. For odd $n$ the last initial row ranges over functionals killing $A_{p_r-1}$, the first final column over $A_{q_1}$. The row must kill $t$ and the column have zero $t$-component by the two split terminal trace coordinates or inert trace duality on adjoint partners. Use the corner correction of Lemma~\ref{lem:unitary_unipotent_characters} when allowed. Otherwise the column is isotropic by flag self-duality and requires no correction. Thus $t\in A_{p_r-1}$ and $A_{q_1}\subset Y_d$, forcing $p_r-1>q_1$. In both parities the two decreasing lists of length $r$ force $p_i=n+1-i$, $q_j=r+1-j$. This gives one double coset. Outer lines specify distinct planes, with the middle Weyl group and plane swaps ordering the rest. At inert places signed permutations order partners simultaneously, fixing the odd middle plane as a pair.

For odd $n$ thus $A_l=(A_l\cap Y_d)\oplus L_v t$ with $A_r$ of codimension one in $A_l\cap Y_d$. Removing $t$ from step $l$ onwards leaves in either parity full flags on $Y_d$, self-dual at inert places. These form $B_H\backslash H$ for standard Borel $B_H$ by basis completion or Lemma~\ref{lem:witt_extension}, scaling skew forms by a nonzero trace-zero scalar. At the standard flag $\theta_c$ kills $R_m$. The odd stalk is the trivial line. In even dimension plane order allows precisely $a\in Y_d^+$ in the first final column, its dual in the last initial row and zero central entry. These act by characters separating every nonzero point from zero by trace duality. Thus evaluation at zero gives the stalk line. Use the stabilizer formula of Lemma~\ref{lem:bruhat_coinvariants}. On geometric flag line $k$ the inducing half modulus exponent is $n+1-2k$, half the difference of dimensions after and before plane $k$, each plane of dimension two including $t$ at the odd middle. Initial rows cancel final columns on $R$. Thus subtract the $R_m$ exponent, the count of permitted middle rows minus columns $\#\{j:q_j\ge k\}-\#\{i:p_i\le k\}$, namely $r+1-k$ for $k\le r$, $l-k$ for $k>l$, zero at the odd middle. In even dimension evaluation adds $1/2$ on initial lines and $-1/2$ on partners by Lemma~\ref{lem:unitary_oscillator_action}. Subtraction with this correction leaves $(n+1)/2-k$ throughout, the Borel half modulus. The determinant factor $\Upsilon_v$ cancels the common twist, leaving $[z_j]$. Inert conjugate absolute values combine to $|\cdot|_{L_v}$, giving $J$.

Lift a cyclic descent generator to a finite sum in $\mathscr R_U\otimes S$. As $\det R=1$, twisting by $\eta\circ\det$ gives a subquotient of finite sums of $(I\otimes S_v)_{R,\theta_c}$ by Lemma~\ref{lem:twisted_fibres}, hence a quotient of sums of $J$ by unitarity, compact flags and Lemma~\ref{lem:unitary_decomposition}. Take $f_*(1)\ne0$. For odd $n$, taking $\phi:=1$ gives $f_*(1)$ by stages. Otherwise lift $((0,c),0)$ to $u(c)$ fixing earlier pairs. Then $\theta_c(u(c))=1$. Projection to $c$ is additive with kernel $R^+$. As $\rho(u(c))$ translates by $c$, rational summation unfolds $[R]$ to $R^+(F)\backslash R(\mathbb A)$ with evaluation at zero.

For $v\in N'(\mathbb A)$ write $u=u^+vu(c)v^{-1}$ with modulus one by unipotence on $R/R^+$. Covariance gives $\rho(u)\Omega(v)=\rho(u^+)\Omega(v)\rho(u(c))$. As $v\in P_d$ projects to a Levi unipotent, $\Omega(v)$ fixes evaluation at zero. The factor $\Psi(u^+_{c_r,c_r'})$ in Lemma~\ref{lem:unitary_oscillator_action} changes $\theta_c^{-1}$ to $\gamma_c^{-1}$.
We have
\[
 \int_{[N']}D_{f,\phi}(v)\gamma_d(v)^{-1}\d v
 =\int_{Y_d^-(\mathbb A)} f_*(u(c))\phi(c)\d c.
\]
Uniform finiteness allows unfolding. Compact support gives absolute convergence. With compatible measures the $[R^+],[N']$ integrals give $f_*(u(c))$. Take $\phi$ of mass one near zero where this equals $f_*(1)$.

This gives the pinned coefficient with ground-field terminal coordinate for even $n$. Apply Lemma~\ref{lem:derived_group_cuspidal_occurrence} since the classes of $J$ agree with $s_v(\sigma)$ almost everywhere by Lemma~\ref{lem:unitary_spherical_twists}.
\end{proof}

\section{Reciprocity and transfer}\label{sec:global_realization}

Theorem~\ref{thm:simple_group_occurrence} combines the descents of Section~\ref{sec:classical_descent} with the trace argument of Theorem~\ref{thm:occurrence_via_trace_enlargement} and the special linear case. We then pass from simple groups to reductive groups and apply the transfer criterion of Theorem~\ref{thm:transfer_criterion}.

\subsection{Cuspidal occurrence for simple groups}\label{subsec:simple_groups}

\begin{theorem}[Types $B,C$, exceptional types and triality]\label{thm:occurrence_via_trace_enlargement}
All triples of Definition~\ref{def:trace_enlargement} satisfy $\mathscr P(D,U,\nu)$ for all $p$, even for $U=X$, including split $\mathrm{Spin}_{2n+1}$ ($n\ge2$) and $\mathrm{Sp}_{2n}$ ($n\ge3$).
\end{theorem}
\begin{proof}
Take admissible $\Sigma_0$ (Definition~\ref{def:trace_boundary}), using Lemma~\ref{lem:common_auxiliary_places} at a Swan bound for $\nu$ if $U=X$. Apply Lemma~\ref{lem:central_torus_lift} to $\widehat J\to\widehat D$ with kernel $\widehat T$ (Lemma~\ref{lem:fundamental_weights_and_central_cocharacters}). Take a lift finite modulo $\widehat J_{\rm der}$, thus finite on inertia in $\ker\nu$, and use its local corrections on $L_x$ via Lemma~\ref{lem:torus_class_field_theory}. Now $T(F)\cap\prod_{x\in U}L_x=1$ by the omitted place or, for $U=X$, since characters upstairs give global units reducing to one above $v$. Extend by Lemma~\ref{lem:extension_of_torus_characters}. The finite twist preserves finiteness modulo $\widehat J_{\rm der}$ and cancels inertia on full factors by Lemma~\ref{lem:torus_class_field_theory} since coboundaries vanish there. At split $v$ the unit character factors through $T(\kappa(v))$, so the inertia exponent divides $q_v-1$ (Lemma~\ref{lem:torus_class_field_theory}, Definition~\ref{def:trace_boundary}). For the adjoint dual $\nu$ is elliptic and normalized, so its connected closure is semisimple (Theorem~\ref{thm:finite_hecke_relations_and_twists}). Shrinking preserves images by surjectivity on $\pi_1$. Thus $M_a^\circ\subset\widehat J_{\rm der}$ maps isogenously onto it. By Lemma~\ref{lem:geometric_monodromy_index}, $M_a^\circ=M_g^\circ$ and finite cyclic $Q/Q_g,M_a/M_g$. Constituent determinants kill $M_a^\circ$, so Lemma~\ref{lem:inertia_comparison} gives purity.

For closed $y_0\in U^\circ$ (Lemma~\ref{lem:geometric_quotients}) apply Lemma~\ref{lem:nonzero_trace_on_the_special_fiber} at the level of Lemma~\ref{lem:extension_from_congruence_level} ($m=1$ if $U=X$). Inflate $W$ from $Z$ to $Z'$ and take $\mathcal F(W):=\mathrm{ext}^*F^s_W$ in Definition~\ref{def:hecke_family} with $c_W:=\mathrm{ext}^*(u^{-1})^*(\gamma_{\alpha^*W}^{-1})$. By Lemma~\ref{lem:frobenius_on_monodromy_centralizers}, $Z$ qualifies, $\pi_0 Z'=\pi_0 Z$ and $V_{\sim}=V_\nu$ equivariantly. For $\Delta_g=1$ the based fiber is $Q_g$ with $A$ trivial on inflations and $V$. Otherwise $Z=Z'=1$.

For $\mathcal D^I$-modules $A$ the transforms of Definitions~\ref{def:semilinear_functor} and~\ref{def:hecke_kernels_and_shtuka_cohomology} satisfy $(\mathrm{ext}\times\mathrm{id})^* H^J_{I,A} F^s_W\simeq H_{I,A}\mathcal F(W)$ on $(U^\circ)^I$. Indeed cancel $\mathcal Z_\vartheta$ and recover the source reduction by the unit torus modification of Lemma~\ref{lem:frobenius_compatibility_of_satake_kernels}. Off the graphs the target supplies the level. This inverts extension, giving a Cartesian target square on kernel supports. Integral loops conjugate through $D_{\rm ad}$. The kernel identification respects $D$-jets. Central jets are connected smooth by reduction with successive vector kernels. Identity thus determines equivariance on disjoint legs (Lemma~\ref{lem:cofiber_formula_for_split_eigenfamilies}), then use middle extension. Thus target base change respects composition, permutations, diagonals and rational Frobenius (Lemma~\ref{lem:satake_kernel_fusion}). Pullback preserves local bounded constructibility, finite multiplicities and diagram identifications. This gives the Hecke maps of Definition~\ref{def:hecke_family} since $\pi_1(U^\circ)\to\pi_1(U)$ surjects by normality.

As $\alpha'$ lifts $\alpha$, $\gamma_{\alpha^*W}:u^*F^s_{\alpha^*W}\simeq F^s_W$ gives $c_W:\mathrm{Fr}^*\mathcal F(W)\simeq\mathcal F(\alpha^*W)$. Pull its inverted tensor square back by $u^{-1}$ in Definition~\ref{def:family_transport}. Naturality for $V(\delta_u^{-1})$ gives $\phi_I$ by Lemma~\ref{lem:frobenius_compatibility_of_satake_kernels} since $u$ acts on the torsor by arithmetic Frobenius (Lemma~\ref{lem:vertical_patch}) and $d\alpha(z)=zd$.

On $W_0$ the inverse of $\tau_0$ in Definition~\ref{def:family_transport} sends $e_x$ to $e_{\alpha^{-1}(x)}$, precisely $b_0$ of Definition~\ref{def:hecke_family} after transport. Naturality of $\gamma$ thus identifies $\mathcal F(b_0)c_{W_0}$ with $\mathrm{ext}^*(u^{-1})^*c_0^{-1}$.

By Lemma~\ref{lem:cofiber_cube} and additivity, inverse transport on $\mathscr W(M)$ in Definition~\ref{def:special_stalk} has supertrace $\sum_{u\epsilon=\epsilon}(-1)^{r_\epsilon}s_\epsilon\operatorname{Str}(T_\epsilon)$ since other cycles have zero diagonal. This is nonzero by Lemma~\ref{lem:nonzero_trace_on_the_special_fiber} with independent dilations permuted dually to constants (Lemma~\ref{lem:equivariant_unipotent_torsor_twists}). Choose a fixed $\epsilon$ with nonzero term. Its class descends in $H^1$ (Lemmas~\ref{lem:descent_of_the_pinned_group_scheme} and~\ref{lem:extension_classes}). Dimension and higher-height $H^1$ vanishing after scalar extension give central lifts unique up to isomorphism. Descent differs by a positive automorphism acting trivially, yielding a positive torsor $R_\epsilon/\mathbb F_q$ inducing $T_\epsilon$.

Untwist $\kappa(L_s)$ by $\mathcal Z_\vartheta$ on $U^\circ$, giving $(2\rho^\vee)(\vartheta)$ for $\zeta\ne0$, $\rho^\vee(L_s)$ otherwise. Both reduce to $T_D$ since $2\rho^\vee$ is a coroot sum and $X_*(T_J)/X_*(T_D)$ torsion free. Positive roots preserve this $D$-reduction, so twist it by $R_\epsilon$. Near $B_s$ frame $L_s$ freely for $\zeta=0$, else lift the frame of $\vartheta$ on a smaller affine by semilocal Nakayama. Its square frames $L_s$, giving a section of the untwisted bundle near $B_s$ in the $D$-reduction off $B_s$ since $2\kappa-\zeta=2\rho^\vee$ even in characteristic two. On this affine $R_\epsilon$ is trivial by affine vanishing on successive vector quotients. Glue the twisted reduction by the resulting section to the trivial level torsor. Central twisting commutes with the positive action, so $P_\epsilon\in\mathcal Y(\mathbb F_q)$ thus obtained lifts $a_s(\epsilon)$ via $\mathrm{ext}$ with this descent, giving $f(P_\epsilon)=\operatorname{Str}(T_\epsilon)\ne0$. Apply Theorems~\ref{thm:trace_occurrence} and~\ref{thm:fixed_level_multiplicity} for positive multiplicity, dividing by $c_v$ at $m=1$ for $U=X$ (Theorem~\ref{thm:removal_of_auxiliary_level}).
\end{proof}

\begin{theorem}[Simple groups]\label{thm:simple_group_occurrence}
In Definition~\ref{def:simple_parameter}, $\mathscr P$ holds even over finite separable extensions with full constants. Equivalently $\mathcal Z_B:=\{\nu\in\mathcal E_B:Y\nmid P_{\nu,K_{N_m}}\text{ for all }m\ge1\}=\varnothing$ for all $B$.
\end{theorem}
\begin{proof}
Equivalence follows by Swan bounds, Theorems~\ref{thm:fixed_level_multiplicity} and~\ref{thm:removal_of_auxiliary_level}. For $D=\mathrm{SL}_n$, $n\ge2$, take a lift $\gamma$ to $\mathrm{GL}_n$ of finite determinant (Lemma~\ref{lem:central_torus_lift}). A proper summand would give projective block scalings centralizing $\nu$. The same lemma supplies determinant corrections trivial almost everywhere. By Lemma~\ref{lem:general_linear_correspondence} the generic cusp representation of $\gamma$ then has full unitary spherical principal series on $U$ (Definition~\ref{def:local_cyclic_modules}). Apply Lemma~\ref{lem:derived_group_cuspidal_occurrence}.

Apply Theorems~\ref{thm:split_even_spin_occurrence}, \ref{thm:quadratic_twists_of_even_spin_groups}, and~\ref{thm:special_unitary_occurrence} to split and quadratic even spin and unitary groups. Since $C_1=A_1$, $C_2=B_2$ and the $D_4$ transpositions are conjugate, Lemmas~\ref{lem:finite_dynkin} and~\ref{lem:dual_levi} leave precisely the cases of Theorem~\ref{thm:occurrence_via_trace_enlargement}. Use full constants throughout.
\end{proof}

\subsection{Reciprocity and transfer for reductive groups}\label{subsec:reductive_groups}

\begin{theorem}[Reciprocity and transfer]\label{thm:full_reciprocity}
Every parameter for $H$ of Definition~\ref{def:hecke_characters_at_fixed_level} admits realization throughout the common unramified open, cuspidal if elliptic. Every transfer of Theorem~\ref{thm:transfer_criterion} exists on its prescribed open. For fixed data of Definition~\ref{def:parameters_with_bounded_swan_conductor}, one $K\subseteq K^0$ gives cuspidal realizations and $\lambda_\rho(I(K))=0$ for all elliptic $\rho\in\mathcal R_D$.
\end{theorem}
\begin{proof}
Take the pinned torus $C$, simply connected cover $a:S\to H_{\rm der}$, $R:=a^{-1}(C)$ and $J:=S\rtimes C$ by adjoint action. Put $p(s,c):=a(s)c$, $a_J(s,c):=c$, $j_C:=\widehat{a_J}$. Then $C$ detects pinned inertia so $J,H$ share unramified places. By Lemma~\ref{lem:dual_levi}, $H=H_{\rm der}C$ even integrally on $U$. Thus $p$ has kernel $r\mapsto(r,a(r)^{-1})$, central by cancellation of conjugations. Fundamental weights permute and form a basis of $X^*(R)$, so $R$ is induced. Semilocal freeness splits torsors, giving surjectivity over $F,F_v$, integrally on $U$, hence over $\mathbb A$. Dually $\widehat J/\widehat H=\widehat R$ by free cocharacter quotient and coroot bijection. Perfection gives $J_{\rm der}=S$ and simple connectivity makes coroots span $X_*(R)$, giving adjoint quotient $\widehat S$ with central kernel $j_C(\widehat C)$.

For elliptic $\rho$, $\sigma:={}^Lp\circ\rho$ stays elliptic and unramified on $U$ by equality of derived Lie algebras and pinned inertia. Project to $\delta$ for $S$. Pinned descent gives $S=\prod_i\operatorname{Res}_{F_i/F}S_i$ over the orbit stabilizer fields, with normalizations $U_i/U$ \'etale and $S_i,\delta_i:=\operatorname{pr}_i(\delta|_{W_{F_i}})$ unramified there (Lemmas~\ref{lem:dual_levi} and~\ref{lem:parameters_under_restriction_of_scalars}). Orbit transport and zero extension embed each Lie centralizer in the zero derived centralizer of $\sigma$, giving finiteness and extension by Lemma~\ref{lem:common_auxiliary_places}. For $(L,D):=(F_i,S_i)$ put $M_i:=M:=D\rtimes T$, $T$ the pinned adjoint torus. Fix a common splitting field and take $0\ne f\in\mathcal V_D(\delta_i)^K$, $K$ full on $U_i$ (Definition~\ref{def:simple_parameter}, Theorem~\ref{thm:simple_group_occurrence} and Theorem~\ref{thm:fixed_level_multiplicity}).

Adjointness gives $Z(M)=\{(t,\bar t^{-1}):t\in T_D\}$, $T_D$ the pinned torus isogenous to $T$. By Lemma~\ref{lem:height_lattice} on constants, $\Xi:=A_M$ (Definition~\ref{def:parabolic_quotients}) is a full height lattice cocompact in central classes. Compact $K$ and discrete $T(L)$ give compact open $P\subset T(\mathbb A_L)$ normalizing $K$ with $P\cap T(L)=1$. Put $\phi(ysp\xi):=f(s)$ on $M(L)D(\mathbb A_L)P\Xi$, zero on the complement and other torsors. Heights fix $\xi$, projection fixes $p$ and $y\bmod D(L)$. Thus $\phi$ is $KP$-fixed, compact modulo $M(L)\Xi$ and cuspidal since radicals lie in $D$, preserve the domain and conjugate by $y^{-1}$. Restrict its $K$-fixed components to the normal $D$ with trivial lattice (Lemma~\ref{lem:cuspidal_parameters}). Their sum $f\ne0$ forces one over $\delta_i$, giving $\gamma_i$ after lifting conjugacy.

Induce $\gamma$ for $B:=\prod_i\operatorname{Res}_{F_i/F} M_i$. Via $\iota$ the product $b$ on trivial torsors is integrally $S$-fixed on $U$, nonzero on $S$ by independence ($b=1$ if $S=1$). On a common spherical unramified $\varnothing\ne V\subseteq U$ one entry determines invariant cocharacters per cycle $w\mid v$. Cycle products at a common uniformizer give $s_w=\operatorname{pr}_w(s_v^{[L_w:F_v]})$ (Lemma~\ref{lem:local_decompositions}). Conjugate the rest to one for eigenvalues.

For $e:J\to B$ acting identically on $S$ and adjointly on $C$, $\beta:={}^Le\circ\gamma$ and $\sigma$ lift $\delta$ with the same diagrams. Centrality gives a continuous cocycle $z_0:=j_C^{-1}(\sigma\beta^{-1})$. For its character $\chi_0$ (Lemma~\ref{lem:torus_class_field_theory}), $(b\circ e)(\chi_0\circ a_J)$ retains both properties. Shrink $V$ for integral models and unramified $\chi_0,z_0$. At $v\in V$, pinned torus elements $t,e(t)$ centralize integral torus complements and conjugate $S$ identically. Both have right cosets indexed by $K_S/(K_S\cap tK_St^{-1})$, $K_S:=S(\mathcal O_v)$, so convolution pulls back. Equal moduli on common radicals and torus pullback give $\beta$ on normalized spherical sections at one. Twisting by $\chi_0(a_J(t))$ adds $j_C(z_0)$ by Lemma~\ref{lem:torus_class_field_theory}, giving $\sigma$.

At further spherical places finite convolution, Theorem~\ref{thm:fixed_level_realization}, Lemma~\ref{lem:automorphic_parameters} and Lemma~\ref{lem:inertia_comparison} force unramifiedness and matching. Take a nonzero $L_0:=\prod_{v\in U-V}C(\mathcal O_v)$-eigencomponent, preserving integral $S$-invariance by normality and spectrum on $V$. Since $L_0\cap C(F)=1$, extend its inverse character to $\chi$ with finite cocycle $z$ by Lemma~\ref{lem:extension_of_torus_characters}. Twisting by $\chi\circ a_J$ gives sphericity on $U-V$ with parameter $j_C(z)\sigma$ on a smaller open, preserving connected closure by finite index. Thus $j_C(z)\sigma$, hence $z$ by injectivity, is unramified on $U-V$. By Lemma~\ref{lem:torus_class_field_theory}, $\chi|_{L_0}=1$, so no twist is needed.

By Lemmas~\ref{lem:automorphic_parameters} and~\ref{lem:inertia_comparison} cuspidal support has the same derived adjoint module, excluding proper Levis by ellipticity (Lemma~\ref{lem:dual_levi}). On $U$ common radicals and uniformizer cocharacters pull back normalized principal series. Integral surjectivity matches spherical constituents. The central character kills $R(F_v)$ on $U$ and $R(F)$, dense elsewhere by Lemma~\ref{lem:torus_class_field_theory} for induced $R$. By Lemma~\ref{lem:smooth_local_sections} and integral surjectivity a spherical cusp vector descends smoothly, cuspidally by common radicals.

For nonelliptic $\rho$ make a noncentral cocharacter of its centralizer dominant (Lemma~\ref{lem:reductive_action}). Uniqueness in the orbit fixes it under diagrams, giving a proper standard Levi without changing inertia or closure. Iterate to ellipticity. Induce with a nonzero flat section at fixed $K\subseteq K^0$ full on $U$ by averaging (Lemmas~\ref{lem:parabolic_induction_of_automorphic_forms} and~\ref{lem:local_decompositions}). Deep positive twists give convergent nonzero Eisenstein series (Lemma~\ref{lem:eisenstein_series_and_constant_terms}). Thus $I(K)$ vanishes there, hence at identity by Laurent polynomiality and Zariski density. Apply Theorems~\ref{thm:fixed_level_realization} and~\ref{thm:transfer_criterion}. Intersect levels in $K^0$ over the finite normalized elliptic set, then undo height twists (Theorem~\ref{thm:finite_hecke_relations_and_twists}).
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

@article{bl24,
  title={On the meromorphic continuation of {Eisenstein} series},
  author={Joseph Bernstein and Erez Lapid},
  journal={J. AMS},
  volume={37},
  pages={187--234},
  fulljournal={Journal of the American Mathematical Society},
  year={2024}
}

@article{ek12,
  title={A finiteness theorem for {Galois} representations of function fields over finite fields (after {Deligne})},
  author={H{\'e}l{\`e}ne Esnault and Moritz Kerz},
  journal={Acta Math. Vietnam.},
  volume={37},
  pages={531--562},
  fulljournal={Acta Mathematica Vietnamica},
  year={2012}
}

@article{ghs24,
  title={Local parameters of supercuspidal representations},
  author={Wee Teck Gan and Michael Harris and Will Sawin},
  journal={Forum Math. Pi},
  volume={12},
  pages={e13},
  fulljournal={Forum of Mathematics, Pi},
  year={2024}
}

@article{hai15,
  title={On {Satake} parameters for representations with parahoric fixed vectors},
  author={Thomas Haines},
  journal={IMRN},
  volume={2015},
  issue={20},
  pages={10367--10398},
  fulljournal={International Mathematics Research Notices},
  year={2015}
}

@article{ll02,
  title={Chtoucas de {Drinfeld} et correspondance de {Langlands}},
  author={Laurent Lafforgue},
  journal={Invent. Math.},
  volume={147},
  pages={1--241},
  fulljournal={Inventiones Mathematicae},
  year={2002}
}

@article{vl18,
  title={Chtoucas pour les groupes r{\'e}ductifs et param{\'e}trisation de {Langlands} globale},
  author={Vincent Lafforgue},
  journal={J. AMS},
  volume={31},
  pages={719--891},
  fulljournal={Journal of the American Mathematical Society},
  year={2018}
}

@incollection{lan79,
  title={On the notion of an automorphic representation},
  author={Robert Paul Langlands},
  booktitle={Proc. Sympos. Pure Math. 33, Part 1},
  publisher={AMS},
  pages={203--207},
  fullpublisher={American Mathematical Society},
  fullseries={Proceedings of Symposia in Pure Mathematics},
  originalbooktitle={Automorphic Forms, Representations and {L}-Functions},
  originalseries={Proc. Sympos. Pure Math.},
  originalvolume={33, Part 1},
  year={1979}
}

@article{lan97,
  title={Representations of abelian algebraic groups},
  author={Robert Paul Langlands},
  journal={Pacific J. Math.},
  volume={181},
  issue={3},
  pages={231--250},
  fulljournal={Pacific Journal of Mathematics},
  year={1997}
}

@incollection{bor79,
  title={Automorphic {L}-functions},
  author={Armand Borel},
  booktitle={Proc. Sympos. Pure Math. 33, Part 2},
  publisher={AMS},
  pages={27--61},
  fullpublisher={American Mathematical Society},
  fullseries={Proceedings of Symposia in Pure Mathematics},
  originalbooktitle={Automorphic Forms, Representations and {L}-Functions},
  originalseries={Proc. Sympos. Pure Math.},
  originalvolume={33, Part 2},
  year={1979}
}

@incollection{tat79,
  title={Number theoretic background},
  author={John Tate},
  booktitle={Proc. Sympos. Pure Math. 33, Part 2},
  publisher={AMS},
  pages={3--26},
  fullpublisher={American Mathematical Society},
  fullseries={Proceedings of Symposia in Pure Mathematics},
  originalbooktitle={Automorphic Forms, Representations and {L}-Functions},
  originalseries={Proc. Sympos. Pure Math.},
  originalvolume={33, Part 2},
  year={1979}
}

@article{fr08,
  title={On cocharacters associated to nilpotent elements of reductive groups},
  author={Russell Fowler and Gerhard R{\"o}hrle},
  journal={Nagoya Math. J.},
  volume={190},
  pages={105--128},
  fulljournal={Nagoya Mathematical Journal},
  year={2008}
}

@article{hr10,
  title={The {Satake} isomorphism for special maximal parahoric {Hecke} algebras},
  author={Thomas Haines and Sean Rostami},
  journal={Represent. Theory},
  volume={14},
  pages={264--284},
  fulljournal={Representation Theory},
  year={2010}
}

@article{ati71,
  title={Riemann surfaces and spin structures},
  author={Michael Francis Atiyah},
  journal={Ann. Sci. ENS},
  series={4},
  volume={4},
  pages={47--62},
  fulljournal={Annales Scientifiques de l'{\'E}cole Normale Sup{\'e}rieure},
  year={1971}
}

@article{raj04,
  title={On the vanishing of the measurable {Schur} cohomology groups of {Weil} groups},
  author={Conjeeveram Srirangachari Rajan},
  journal={Compos. Math.},
  volume={140},
  pages={84--98},
  fulljournal={Compositio Mathematica},
  year={2004}
}

@incollection{con14,
  title={Reductive group schemes},
  author={Brian Conrad},
  booktitle={Panoramas et Synth{\`e}ses 42/43},
  publisher={Soc. Math. France},
  pages={93--444},
  fullpublisher={Soci{\'e}t{\'e} Math{\'e}matique de France},
  originalbooktitle={Autour des sch{\'e}mas en groupes. Vol. I},
  originalseries={Panoramas et Synth{\`e}ses},
  originalvolume={42/43},
  year={2014}
}

@article{tat68,
  title={Residues of differentials on curves},
  author={John Tate},
  journal={Ann. Sci. ENS},
  volume={1},
  pages={149--159},
  url={https://www.numdam.org/item/10.24033/asens.1162.pdf},
  note={\newline{\color{black}\nolinkurl{HTTPS://WWW.numdam.org/item/10.24033/asens.1162.pdf}}},
  fulljournal={Annales Scientifiques de l'{\'E}cole Normale Sup{\'e}rieure},
  year={1968}
}

@article{bhkt19,
  title={{$\widehat{G}$}-local systems on smooth projective curves are potentially automorphic},
  author={Gebhard B{\"o}ckle and Michael Harris and Chandrashekhar Khare and Jack Thorne},
  journal={Acta Math.},
  volume={223},
  issue={1},
  pages={1--111},
  note={With two appendices by Dennis Gaitsgory},
  fulljournal={Acta Mathematica},
  year={2019}
}

@article{bz77,
  title={Induced representations of reductive {$p$}-adic groups. {I}},
  author={Joseph Bernstein and Andrei Zelevinsky},
  journal={Ann. Sci. ENS},
  volume={10},
  issue={4},
  pages={441--472},
  url={https://www.numdam.org/item/10.24033/asens.1333.pdf},
  note={\newline{\color{black}\nolinkurl{HTTPS://WWW.numdam.org/item/10.24033/asens.1333.pdf}}},
  fulljournal={Annales Scientifiques de l'{\'E}cole Normale Sup{\'e}rieure},
  year={1977}
}

@misc{gl18,
  title={Chtoucas restreints pour les groupes r{\'e}ductifs et param{\'e}trisation de {Langlands} locale},
  author={Alain Genestier and Vincent Lafforgue},
  howpublished={arXiv:1709.00978v2},
  year={2018}
}

@article{mor99,
  title={Level zero {$G$}-types},
  author={Lawrence Morris},
  journal={Compos. Math.},
  volume={118},
  issue={2},
  pages={135--157},
  doi={10.1023/A:1001019027614},
  fulljournal={Compositio Mathematica},
  year={1999}
}

@article{heb23,
  title={Kato's irreducibility criterion for {Kac--Moody} groups over local fields},
  author={Auguste Hébert},
  journal={Represent. Theory},
  volume={27},
  pages={1208--1227},
  fulljournal={Representation Theory},
  year={2023}
}

@misc{gv24,
  title={Local terms for the categorical trace},
  author={Dennis Gaitsgory and Yakov Varshavsky},
  howpublished={Preprint, arXiv:2012.14257v2},
  year={2024}
}

@article{lz22,
  title={Categorical traces and a relative {Lefschetz}--{Verdier} formula},
  author={Qing Lu and Weizhe Zheng},
  journal={Forum Math. Sigma},
  volume={10},
  pages={e10},
  fulljournal={Forum of Mathematics, Sigma},
  year={2022}
}

@misc{xue20,
  title={Smoothness of cohomology sheaves of stacks of shtukas},
  author={Cong Xue},
  howpublished={arXiv:2012.12833},
  year={2020}
}

@article{del80,
  title={La conjecture de {Weil}. {II}},
  author={Pierre Deligne},
  journal={Publ. Math. IHES},
  volume={52},
  pages={137--252},
  fulljournal={Publications Math{\'e}matiques de l'IH{\'E}S},
  year={1980}
}

@article{mrr23,
  title={{N\'eron} blowups and low-degree cohomological applications},
  author={Arnaud Mayeux and Timo Richarz and Matthieu Romagny},
  journal={Algebr. Geom.},
  volume={10},
  issue={6},
  pages={729--753},
  fulljournal={Algebraic Geometry},
  year={2023}
}

@article{ric19,
  title={Spaces with {$\mathbb G_m$}-action, hyperbolic localization and nearby cycles},
  author={Timo Richarz},
  journal={J. Algebraic Geom.},
  volume={28},
  issue={2},
  pages={251--289},
  fulljournal={Journal of Algebraic Geometry},
  year={2019}
}

@article{cs80,
  title={The unramified principal series of {$p$}-adic groups. {II}. {The} {Whittaker} function},
  author={William Casselman and Joseph Shalika},
  journal={Compos. Math.},
  volume={41},
  issue={2},
  pages={207--231},
  fulljournal={Compositio Mathematica},
  year={1980}
}

@article{wal03,
  title={La formule de {Plancherel} pour les groupes {$p$}-adiques (d'apr{\`e}s {Harish-Chandra})},
  author={Jean-Loup Waldspurger},
  journal={JIMJ},
  volume={2},
  issue={2},
  pages={235--333},
  fulljournal={Journal of the Institute of Mathematics of Jussieu},
  year={2003}
}

@article{mor82,
  title={Eisenstein series for reductive groups over global function fields. {I}. {The} cusp form case},
  author={Lawrence Morris},
  journal={Canad. J. Math.},
  volume={34},
  issue={1},
  pages={91--168},
  fulljournal={Canadian Journal of Mathematics},
  year={1982}
}

@article{bmrt10,
  title={Complete reducibility and separability},
  author={Michael Bate and Benjamin Martin and Gerhard R{\"o}hrle and Rudolf Tange},
  journal={Trans. AMS},
  volume={362},
  issue={8},
  pages={4283--4311},
  url={https://arxiv.org/abs/0709.3803v6},
  note={\newline{\color{black}\nolinkurl{HTTPS://arxiv.org/abs/0709.3803v6}}},
  fulljournal={Transactions of the American Mathematical Society},
  year={2010}
}

@article{bb22,
  title={Twisted conjugacy in linear algebraic groups {II}},
  author={Sushil Bhunia and Anirban Bose},
  journal={J. Algebra},
  volume={603},
  pages={235--259},
  url={https://arxiv.org/abs/2106.04242v2},
  note={\newline{\color{black}\nolinkurl{HTTPS://arxiv.org/abs/2106.04242v2}}},
  fulljournal={Journal of Algebra},
  year={2022}
}

@incollection{fr07,
  title={Root systems and generalized associahedra},
  author={Sergey Fomin and Nathan Reading},
  booktitle={IAS/Park City Math. Ser. 13},
  publisher={AMS},
  pages={63--131},
  url={https://arxiv.org/abs/math/0505518},
  note={\newline{\color{black}\nolinkurl{HTTPS://arxiv.org/abs/math/0505518}}},
  fullpublisher={American Mathematical Society},
  fullseries={IAS/Park City Mathematics Series},
  originalbooktitle={Geometric Combinatorics},
  originalseries={IAS/Park City Math. Ser.},
  originalvolume={13},
  year={2007}
}

@article{leh04,
  title={A new proof of {Steinberg}'s fixed-point theorem},
  author={Gustav Lehrer},
  journal={IMRN},
  volume={2004},
  issue={28},
  pages={1407--1411},
  url={https://doi.org/10.1155/S107379280413376X},
  note={\newline{\color{black}\nolinkurl{HTTPS://doi.org/10.1155/S107379280413376X}}},
  fulljournal={International Mathematics Research Notices},
  year={2004}
}

@article{cas80,
  title={The unramified principal series of {$p$}-adic groups. {I}. {The} spherical function},
  author={William Casselman},
  journal={Compos. Math.},
  volume={40},
  issue={3},
  pages={387--406},
  url={https://numdam.org/item/CM_1980__40_3_387_0.pdf},
  note={\newline{\color{black}\nolinkurl{HTTPS://numdam.org/item/CM_1980__40_3_387_0.pdf}}},
  fulljournal={Compositio Mathematica},
  year={1980}
}

@article{ct15,
  title={Weil representation and metaplectic groups over an integral domain},
  author={Gianmarco Chinello and Daniele Turchetti},
  journal={Comm. Algebra},
  volume={43},
  issue={6},
  pages={2388--2419},
  doi={10.1080/00927872.2014.893729},
  fulljournal={Communications in Algebra},
  year={2015}
}

@article{wz17,
  title={Inverses of {Cartan} matrices of {Lie} algebras and {Lie} superalgebras},
  author={Yangjiang Wei and Yi Ming Zou},
  journal={Linear Algebra Appl.},
  volume={521},
  pages={283--298},
  doi={10.1016/j.laa.2017.01.036},
  fulljournal={Linear Algebra and its Applications},
  year={2017}
}

@article{mat13,
  title={Essential {Whittaker} functions for {$\mathrm{GL}(n)$}},
  author={Nadir Matringe},
  journal={Doc. Math.},
  volume={18},
  pages={1191--1214},
  doi={10.4171/DM/425},
  fulljournal={Documenta Mathematica},
  year={2013}
}

@article{ggm14,
  title={Fibr{\'e}s principaux sur les corps valu{\'e}s hens{\'e}liens},
  author={Ofer Gabber and Philippe Gille and Laurent Moret-Bailly},
  journal={Algebr. Geom.},
  volume={1},
  issue={5},
  pages={573--612},
  doi={10.14231/ag-2014-025},
  fulljournal={Algebraic Geometry},
  year={2014}
}

@article{d20,
  title={The monodromy groups of lisse sheaves and overconvergent {$F$}-isocrystals},
  author={Marco D'Addezio},
  journal={Selecta Math. (N.S.)},
  volume={26},
  doi={10.1007/s00029-020-00569-3},
  note={Art. 45},
  fulljournal={Selecta Mathematica (N.S.)},
  year={2020}
}

@article{bmrt11,
  title={Complete reducibility and conjugacy classes of tuples in algebraic groups and {Lie} algebras},
  author={Michael Bate and Benjamin Martin and Gerhard R{\"o}hrle and Rudolf Tange},
  journal={Math. Z.},
  volume={269},
  pages={809--832},
  doi={10.1007/s00209-010-0763-9},
  fulljournal={Mathematische Zeitschrift},
  year={2011}
}

@article{dal17,
  title={Lectures on {Higgs} moduli and abelianisation},
  author={Peter Dalakov},
  journal={J. Geom. Phys.},
  volume={118},
  pages={94--125},
  doi={10.1016/j.geomphys.2017.01.001},
  fulljournal={Journal of Geometry and Physics},
  year={2017}
}

@article{sw20,
  title={Forms over fields and {Witt}'s lemma},
  author={David Sprehn and Nathalie Wahl},
  journal={Math. Scand.},
  volume={126},
  issue={3},
  pages={401--423},
  doi={10.7146/math.scand.a-120488},
  year={2020}
}

@article{w64,
  title={Sur certains groupes d'op{\'e}rateurs unitaires},
  author={Andr{\'e} Weil},
  journal={Acta Math.},
  volume={111},
  pages={143--211},
  doi={10.1007/BF02391012},
  fulljournal={Acta Mathematica},
  year={1964}
}

@article{pr11,
  title={Self cup products and the theta characteristic torsor},
  author={Bjorn Poonen and Eric Rains},
  journal={Math. Res. Lett.},
  volume={18},
  issue={6},
  pages={1305--1318},
  doi={10.4310/MRL.2011.v18.n6.a18},
  fulljournal={Mathematical Research Letters},
  year={2011}
}

@article{mp96,
  title={{Jacquet} functors and unrefined minimal {$K$}-types},
  author={Allen Moy and Gopal Prasad},
  journal={Comment. Math. Helv.},
  volume={71},
  pages={98--121},
  doi={10.1007/BF02566411},
  fulljournal={Commentarii Mathematici Helvetici},
  year={1996}
}

@incollection{tad11,
  title={Reducibility and discrete series in the case of classical {$p$}-adic groups: An approach based on examples},
  author={Marko Tadi{\'c}},
  booktitle={Geometry and Analysis of Automorphic Forms of Several Variables},
  publisher={World Scientific},
  pages={254--333},
  originaleditor={Yoshinori Hamahata and Takashi Ichikawa and Atsushi Murase and Takashi Sugano},
  year={2011}
}

@article{gol10,
  title={{Hilbert}'s fifth problem for local groups},
  author={Isaac Goldbring},
  journal={Ann. Math.},
  volume={172},
  issue={2},
  pages={1269--1314},
  doi={10.4007/annals.2010.172.1269},
  fulljournal={Annals of Mathematics},
  year={2010}
}

@article{l23,
  title={Grassmanniennes affines tordues sur les entiers},
  author={Jo{\~a}o Louren{\c c}o},
  journal={Forum Math. Sigma},
  volume={11},
  pages={e12, 1--65},
  doi={10.1017/fms.2023.4},
  fulljournal={Forum of Mathematics, Sigma},
  year={2023}
}

@article{ahv19,
  title={Modulo {$p$} representations of reductive {$p$}-adic groups: functorial properties},
  author={Noriyuki Abe and Guy Henniart and Marie-France Vign{\'e}ras},
  journal={Trans. AMS},
  volume={371},
  issue={12},
  pages={8297--8337},
  fulljournal={Transactions of the American Mathematical Society},
  year={2019}
}

@article{ps14,
  title={Traces in symmetric monoidal categories},
  author={Kate Ponto and Michael Shulman},
  journal={Expo. Math.},
  volume={32},
  issue={3},
  pages={248--273},
  doi={10.1016/j.exmath.2013.12.003},
  fulljournal={Expositiones Mathematicae},
  year={2014}
}

@article{hj23,
  title={Perfectoid {Shimura} varieties and the {Calegari--Emerton} conjectures},
  author={David Hansen and Christian Johansson},
  journal={J. Lond. Math. Soc. (2)},
  volume={108},
  issue={5},
  pages={1954--2000},
  doi={10.1112/jlms.12799},
  fulljournal={Journal of the London Mathematical Society},
  year={2023}
}

@article{py06,
  title={On quasi-reductive group schemes},
  author={Gopal Prasad and Jiu-Kang Yu},
  journal={J. Algebraic Geom.},
  volume={15},
  issue={3},
  pages={507--549},
  doi={10.1090/S1056-3911-06-00422-X},
  fulljournal={Journal of Algebraic Geometry},
  year={2006}
}

@article{as06,
  title={Generic transfer for general spin groups},
  author={Mahdi Asgari and Freydoon Shahidi},
  journal={Duke Math. J.},
  volume={132},
  issue={1},
  pages={137--190},
  doi={10.1215/S0012-7094-06-13214-3},
  year={2006}
}

@article{lom09,
  title={Functoriality for the classical groups over function fields},
  author={Luis Alberto Lomel{\'\i}},
  journal={IMRN},
  volume={2009},
  issue={22},
  pages={4271--4335},
  doi={10.1093/imrn/rnp089},
  fulljournal={International Mathematics Research Notices},
  year={2009}
}

@article{lom16,
  title={On automorphic {$L$}-functions in positive characteristic},
  author={Luis Alberto Lomel{\'\i}},
  journal={Ann. Inst. Fourier},
  volume={66},
  issue={5},
  pages={1733--1771},
  doi={10.5802/aif.3049},
  fulljournal={Annales de l'Institut Fourier},
  year={2016}
}

@article{hl13,
  title={Characterization of {$\gamma$}-factors: the {Asai} case},
  author={Guy Henniart and Luis Alberto Lomel{\'\i}},
  journal={IMRN},
  volume={2013},
  issue={17},
  pages={4085--4099},
  doi={10.1093/imrn/rns171},
  archivePrefix={arXiv},
  eprint={0910.3128},
  fulljournal={International Mathematics Research Notices},
  year={2013}
}

@article{dm69,
  title={The irreducibility of the space of curves of given genus},
  author={Pierre Deligne and David Mumford},
  journal={Publ. Math. IHES},
  volume={36},
  pages={75--109},
  doi={10.1007/BF02684599},
  fulljournal={Publications Math{\'e}matiques de l'IH{\'E}S},
  year={1969}
}

@article{ggp12,
  title={Symplectic local root numbers, central critical {$L$}-values, and restriction problems in the representation theory of classical groups},
  author={Wee Teck Gan and Benedict Gross and Dipendra Prasad},
  journal={Ast\'erisque},
  volume={346},
  pages={1--109},
  year={2012}
}

@article{glp22,
  title={{$\mathrm{SL}_*$} over local and ad{\`e}le rings: {$*$}-Euclideanity and {Bruhat} generators},
  author={Guti{\'e}rrez Frez, Luis and Luis Alberto Lomel{\'\i} and Jos{\'e} Pantoja},
  journal={J. Algebra},
  volume={589},
  pages={1--28},
  doi={10.1016/j.jalgebra.2021.09.011},
  archivePrefix={arXiv},
  eprint={2102.01634},
  year={2022}
}

@article{jls16,
  title={Raising nilpotent orbits in wave-front sets},
  author={Dihua Jiang and Baiying Liu and Gordan Savin},
  journal={Represent. Theory},
  volume={20},
  pages={419--450},
  doi={10.1090/ert/490},
  archivePrefix={arXiv},
  eprint={1412.8742},
  fulljournal={Representation Theory},
  year={2016}
}

@article{cts79,
  title={Fibr{\'e}s quadratiques et composantes connexes r{\'e}elles},
  author={Jean-Louis Colliot-Th{\'e}l{\`e}ne and Jean-Jacques Sansuc},
  journal={Math. Ann.},
  volume={244},
  issue={2},
  pages={105--134},
  doi={10.1007/BF01420486},
  year={1979}
}

@article{c22,
  title={Problems about torsors over regular rings},
  author={Kestutis {\v C}esnavi{\v c}ius},
  journal={Acta Math. Vietnam.},
  volume={47},
  pages={39--107},
  doi={10.1007/s40306-022-00477-y},
  note={Appendix by Yifei Zhao},
  year={2022}
}

@incollection{del89,
  title={Le groupe fondamental de la droite projective moins trois points},
  author={Pierre Deligne},
  booktitle={MSRI Publ. 16},
  publisher={Springer},
  pages={79--297},
  fullseries={Mathematical Sciences Research Institute Publications},
  originalbooktitle={Galois Groups over {$\mathbb Q$}},
  originalseries={MSRI Publ.},
  originalvolume={16},
  originaladdress={New York},
  year={1989}
}

@article{w17,
  title={Massey products {$\langle y,x,x,\ldots,x,x,y\rangle$} in {Galois} cohomology via rational points},
  author={Kirsten Wickelgren},
  journal={J. Pure Appl. Algebra},
  volume={221},
  issue={7},
  pages={1845--1866},
  doi={10.1016/j.jpaa.2016.12.027},
  year={2017}
}

@incollection{dm82,
  title={Tannakian categories},
  author={Pierre Deligne and James Milne},
  booktitle={LNM 900},
  publisher={Springer},
  pages={101--228},
  doi={10.1007/978-3-540-38955-2_4},
  originalbooktitle={Hodge Cycles, Motives, and Shimura Varieties},
  originalseries={Lecture Notes in Math.},
  originalvolume={900},
  originaladdress={Berlin},
  year={1982}
}

@article{h13,
  title={On the smoothness of centralizers in reductive groups},
  author={Sebastian Herpel},
  journal={Trans. AMS},
  volume={365},
  issue={7},
  pages={3753--3774},
  doi={10.1090/S0002-9947-2012-05745-X},
  year={2013}
}

@book{cts21,
  title={The {Brauer--Grothendieck} Group},
  author={Jean-Louis Colliot-Th{\'e}l{\`e}ne and Alexei Skorobogatov},
  series={Ergeb. Math. Grenzgeb. (3)},
  publisher={Springer},
  volume={71},
  fullseries={Ergebnisse der Mathematik und ihrer Grenzgebiete (3)},
  year={2021}
}

@article{bl95,
  title={Un lemme de descente},
  author={Arnaud Beauville and Yves Laszlo},
  journal={C. R. Acad. Sci. Paris S{\'e}r. I Math.},
  volume={320},
  pages={335--340},
  year={1995}
}

@article{gro61,
  title={{\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique. {III}. {\'E}tude cohomologique des faisceaux coh{\'e}rents. {I}},
  author={Alexander Grothendieck},
  journal={Publ. Math. IHES},
  volume={11},
  pages={5--167},
  fulljournal={Publications Math{\'e}matiques de l'IH{\'E}S},
  year={1961}
}

@incollection{ill05,
  title={Grothendieck's existence theorem in formal geometry},
  author={Luc Illusie},
  booktitle={Math. Surveys Monogr. 123},
  publisher={AMS},
  pages={179--233},
  fullpublisher={American Mathematical Society},
  originalbooktitle={Fundamental algebraic geometry},
  originalseries={Math. Surveys Monogr.},
  originalvolume={123},
  year={2005}
}

@article{ols05,
  title={On proper coverings of {Artin} stacks},
  author={Martin Olsson},
  journal={Adv. Math.},
  volume={198},
  pages={93--106},
  year={2005}
}

@article{os03,
  title={Quot functors for {Deligne--Mumford} stacks},
  author={Martin Olsson and Jason Starr},
  journal={Comm. Algebra},
  volume={31},
  pages={4069--4096},
  year={2003}
}

@article{hs23,
  title={Relative perversity},
  author={David Hansen and Peter Scholze},
  journal={Commun. AMS},
  volume={3},
  pages={631--668},
  year={2023}
}

@incollection{zhu17,
  title={An introduction to affine {Grassmannians} and the geometric {Satake} equivalence},
  author={Xinwen Zhu},
  booktitle={IAS/Park City Math. Ser. 24},
  publisher={AMS},
  pages={59--154},
  fullpublisher={American Mathematical Society},
  originalbooktitle={Geometry of moduli spaces and representation theory},
  originalseries={IAS/Park City Math. Ser.},
  originalvolume={24},
  year={2017}
}

@misc{agk20,
  title={The stack of local systems with restricted variation and geometric {Langlands} theory with nilpotent singular support},
  author={Dima Arinkin and Dennis Gaitsgory and David Kazhdan and Sam Raskin and Nick Rozenblyum and Yakov Varshavsky},
  howpublished={arXiv:2010.01906v2},
  year={2022}
}

@misc{kr19,
  title={Virtual {Cartier} divisors and blow-ups},
  author={Adeel Khan and David Rydh},
  howpublished={arXiv:1802.05702v2},
  year={2019}
}

@book{gr17b,
  title={A Study in Derived Algebraic Geometry. {Vol. II}. Deformations, {Lie} Theory and Formal Geometry},
  author={Dennis Gaitsgory and Nick Rozenblyum},
  series={Math. Surveys Monogr.},
  publisher={AMS},
  volume={221},
  fullpublisher={American Mathematical Society},
  year={2017}
}

@book{tv08,
  title={Homotopical algebraic geometry. {II}. Geometric stacks and applications},
  author={Bertrand To{\"e}n and Gabriele Vezzosi},
  series={Mem. Amer. Math. Soc.},
  publisher={AMS},
  volume={193},
  fullpublisher={American Mathematical Society},
  year={2008}
}

@misc{nt23,
  title={The {Whittaker} functional is a shifted microstalk},
  author={David Nadler and Jeremy Taylor},
  howpublished={arXiv:2206.09216v4},
  year={2023}
}

@article{ser56,
  title={G{\'e}om{\'e}trie alg{\'e}brique et g{\'e}om{\'e}trie analytique},
  author={Jean-Pierre Serre},
  journal={Ann. Inst. Fourier},
  volume={6},
  pages={1--42},
  fulljournal={Ann. Inst. Fourier (Grenoble)},
  year={1956}
}

@article{ric17,
  title={Kostant section, universal centralizer, and a modular derived {Satake} equivalence},
  author={Simon Riche},
  journal={Math. Z.},
  volume={286},
  pages={223--261},
  year={2017}
}

@book{ks90,
  title={Sheaves on Manifolds},
  author={Masaki Kashiwara and Pierre Schapira},
  series={Grundlehren Math. Wiss.},
  publisher={Springer},
  volume={292},
  fullseries={Grundlehren der mathematischen Wissenschaften},
  year={1990}
}

@article{hr19,
  title={Coherent {Tannaka} duality and algebraicity of {Hom}-stacks},
  author={Jack Hall and David Rydh},
  journal={Algebra Number Theory},
  volume={13},
  issue={7},
  pages={1633--1675},
  year={2019}
}

@misc{ahr19,
  title={The {\'e}tale local structure of algebraic stacks},
  author={Jarod Alper and Jack Hall and David Rydh},
  howpublished={arXiv:1912.06162v1},
  year={2019}
}

@article{bgp19,
  title={On the semisimplicity of reductions and adelic openness for {$E$}-rational compatible systems over global function fields},
  author={Gebhard B{\"o}ckle and Wojciech Gajda and Sebastian Petersen},
  journal={Trans. AMS},
  volume={372},
  issue={8},
  pages={5621--5691},
  doi={10.1090/tran/7788},
  archivePrefix={arXiv},
  eprint={1901.03654},
  year={2019}
}

@article{gl15,
  title={On twisted exterior and symmetric square {$\gamma$}-factors},
  author={Radhika Ganapathy and Luis Alberto Lomel{\'\i}},
  journal={Ann. Inst. Fourier},
  volume={65},
  issue={3},
  pages={1105--1132},
  doi={10.5802/aif.2952},
  fulljournal={Ann. Inst. Fourier (Grenoble)},
  year={2015}
}

@article{hs16,
  title={Descent construction for {GSpin} groups},
  author={Joseph Hundley and Eitan Sayag},
  journal={Mem. AMS},
  volume={243},
  number={1148},
  pages={1--138},
  doi={10.1090/memo/1148},
  archivePrefix={arXiv},
  eprint={1110.6788},
  fulljournal={Memoirs of the American Mathematical Society},
  year={2016}
}

@article{mv07,
  title={Geometric {Langlands} duality and representations of algebraic groups over commutative rings},
  author={Ivan Mirkovi{\'c} and Kari Vilonen},
  journal={Ann. Math.},
  volume={166},
  issue={1},
  pages={95--143},
  doi={10.4007/annals.2007.166.95},
  year={2007}
}

@article{ric14,
  title={A new approach to the geometric {Satake} equivalence},
  author={Timo Richarz},
  journal={Doc. Math.},
  volume={19},
  pages={209--246},
  doi={10.4171/DM/445},
  year={2014}
}

@article{zhu15,
  title={The geometric {Satake} correspondence for ramified groups},
  author={Xinwen Zhu},
  journal={Ann. Sci. ENS},
  volume={48},
  issue={2},
  pages={409--451},
  doi={10.24033/asens.2248},
  note={Appendix by Timo Richarz and Xinwen Zhu},
  fulljournal={Ann. Sci. {\'E}c. Norm. Sup{\'e}r. (4)},
  year={2015}
}

@article{lom19,
  title={Rationality and holomorphy of {Langlands--Shahidi} {$L$}-functions over function fields},
  author={Luis Alberto Lomel{\'\i}},
  journal={Math. Z.},
  volume={291},
  issue={1--2},
  pages={711--739},
  doi={10.1007/s00209-018-2100-7},
  archivePrefix={arXiv},
  eprint={1505.06043},
  fulljournal={Mathematische Zeitschrift},
  year={2019}
}

@article{as14,
  title={Image of functoriality for general spin groups},
  author={Mahdi Asgari and Freydoon Shahidi},
  journal={Manuscripta Math.},
  volume={144},
  issue={3--4},
  pages={609--638},
  doi={10.1007/s00229-014-0662-1},
  archivePrefix={arXiv},
  eprint={1101.3467},
  fulljournal={Manuscripta Mathematica},
  year={2014}
}

@incollection{h77,
  title={Morphisme de {Frobenius} et rationalit{\'e} des fonctions {$L$}},
  author={Christian Houzel},
  booktitle={{SGA} 5, Exp. XV, LNM 589},
  publisher={Springer},
  pages={442--480},
  doi={10.1007/BFb0096812},
  originalbooktitle={Cohomologie {$\ell$}-adique et fonctions {$L$} ({SGA} 5), Expos{\'e} {XV}},
  originaleditor={Luc Illusie},
  originalseries={Lecture Notes in Math.},
  originalvolume={589},
  year={1977}
}

@incollection{g72,
  title={Foncteurs fibres, supports, {\'e}tude cohomologique des morphismes finis},
  author={Alexander Grothendieck},
  booktitle={{SGA} 4, II, Exp. VIII, LNM 270},
  publisher={Springer},
  pages={366--412},
  originalbooktitle={Th{\'e}orie des topos et cohomologie {\'e}tale des sch{\'e}mas ({SGA} 4), Tome 2, Expos{\'e} {VIII}},
  originalseries={Lecture Notes in Math.},
  originalvolume={270},
  year={1972}
}

@article{gkrv22,
  title={A toy model for the {Drinfeld}--{Lafforgue} shtuka construction},
  author={Dennis Gaitsgory and David Kazhdan and Nick Rozenblyum and Yakov Varshavsky},
  journal={Indag. Math. (N.S.)},
  volume={33},
  issue={1},
  pages={39--189},
  doi={10.1016/j.indag.2021.11.002},
  archivePrefix={arXiv},
  eprint={1908.05420},
  fulljournal={Indagationes Mathematicae},
  year={2022}
}

@article{arz08,
  title={Invariant ideals and {Matsushima}'s criterion},
  author={Ivan Arzhantsev},
  journal={Comm. Algebra},
  volume={36},
  issue={12},
  pages={4368--4374},
  year={2008}
}

@article{bar24,
  title={The singular support of an {$\ell$}-adic sheaf},
  author={Owen Barrett},
  journal={Tunis. J. Math.},
  volume={6},
  issue={4},
  pages={703--734},
  note={arXiv:2309.02587},
  numbering={arXiv:2309.02587},
  year={2024}
}

@incollection{bbd82,
  title={Faisceaux pervers},
  author={Alexander Beilinson and Joseph Bernstein and Pierre Deligne},
  booktitle={Ast{\'e}risque 100},
  publisher={SMF},
  pages={5--171},
  fullpublisher={Soci{\'e}t{\'e} Math{\'e}matique de France},
  originalbooktitle={Analyse et topologie sur les espaces singuliers, {I}},
  originalseries={Ast{\'e}risque},
  originalnumber={100},
  year={1982}
}

@misc{glci24,
  title={Proof of the geometric {Langlands} conjecture {I}. Construction of the functor},
  author={Dennis Gaitsgory and Sam Raskin},
  howpublished={arXiv:2405.03599v1},
  year={2024}
}

@misc{glcv24,
  title={Proof of the geometric {Langlands} conjecture {V}. The multiplicity one theorem},
  author={Dennis Gaitsgory and Sam Raskin},
  howpublished={arXiv:2409.09856v1},
  year={2024}
}

@book{htt08,
  title={{$D$}-modules, perverse sheaves, and representation theory},
  author={Ryoshi Hotta and Kiyoshi Takeuchi and Toshiyuki Tanisaki},
  series={Progr. Math.},
  publisher={Birkh{\"a}user},
  volume={236},
  fullseries={Progress in Mathematics},
  year={2008}
}

@article{ls97,
  title={The line bundles on the moduli of parabolic {$G$}-bundles over curves and their sections},
  author={Yves Laszlo and Christoph Sorger},
  journal={Ann. Sci. ENS},
  volume={30},
  issue={4},
  pages={499--525},
  fulljournal={Ann. Sci. {\'E}cole Norm. Sup. (4)},
  year={1997}
}

@article{mas16,
  title={Natural commuting of vanishing cycles and the {Verdier} dual},
  author={David Massey},
  journal={Pacific J. Math.},
  volume={284},
  issue={2},
  pages={431--437},
  year={2016}
}

@incollection{ms22,
  title={Constructible sheaf complexes in complex geometry and applications},
  author={Lauren{\c t}iu Maxim and J{\"o}rg Sch{\"u}rmann},
  booktitle={Handbook of Geometry and Topology of Singularities {III}},
  publisher={Springer},
  pages={679--791},
  note={arXiv:2105.13069},
  numbering={arXiv:2105.13069},
  year={2022}
}

@incollection{nit05,
  title={Construction of {Hilbert} and {Quot} schemes},
  author={Nitin Nitsure},
  booktitle={Math. Surveys Monogr. 123},
  publisher={AMS},
  pages={105--137},
  fullpublisher={American Mathematical Society},
  fullseries={Mathematical Surveys and Monographs},
  originalbooktitle={Fundamental algebraic geometry. {Grothendieck}'s {FGA} explained},
  originalseries={Math. Surveys Monogr.},
  originalvolume={123},
  year={2005}
}

@misc{rai23,
  title={Comparison of the two notions of characteristic cycles},
  author={Ankit Rai},
  howpublished={arXiv:2312.09945v1},
  year={2023}
}

@article{ric88,
  title={Conjugacy classes of {$n$}-tuples in {Lie} algebras and algebraic groups},
  author={Roger Richardson},
  journal={Duke Math. J.},
  volume={57},
  issue={1},
  pages={1--35},
  year={1988}
}

@incollection{rio14,
  title={Expos{\'e} {XVI}. Classes de {Chern}, morphismes de {Gysin}, puret{\'e} absolue},
  author={Jo{\"e}l Riou},
  booktitle={Ast{\'e}risque 363--364},
  publisher={SMF},
  pages={301--349},
  fullpublisher={Soci{\'e}t{\'e} Math{\'e}matique de France},
  originalbooktitle={Travaux de {Gabber} sur l'uniformisation locale et la cohomologie {\'e}tale des sch{\'e}mas quasi-excellents},
  originalseries={Ast{\'e}risque},
  originalnumber={363--364},
  year={2014}
}

@article{rs20,
  title={The intersection motive of the moduli stack of shtukas},
  author={Timo Richarz and Jakob Scholbach},
  journal={Forum Math. Sigma},
  volume={8},
  pages={e8},
  note={arXiv:1901.04919},
  numbering={arXiv:1901.04919},
  year={2020}
}

@book{agv73,
  title={Th\'eorie des topos et cohomologie \'etale des sch\'emas. {Tome 3} ({SGA} 4)},
  editor={Michael Artin and Alexander Grothendieck and Jean-Louis Verdier},
  series={LNM},
  publisher={Springer},
  volume={305},
  fullseries={Lecture Notes in Mathematics},
  year={1973}
}

@article{ste65,
  title={Regular elements of semi-simple algebraic groups},
  author={Robert Steinberg},
  journal={Publ. Math. IHES},
  volume={25},
  pages={49--80},
  fulljournal={Publications Math{\'e}matiques de l'IH{\'E}S},
  year={1965}
}

@article{hei10,
  title={Uniformization of {$G$}-bundles},
  author={Jochen Heinloth},
  journal={Math. Ann.},
  volume={347},
  issue={3},
  pages={499--528},
  year={2010}
}

@misc{bd,
  title={Quantization of {Hitchin}'s integrable system and {Hecke} eigensheaves},
  author={Alexander Beilinson and Vladimir Drinfeld},
  howpublished={Preprint},
  url={https://math.uchicago.edu/~drinfeld/langlands/QuantizationHitchin.pdf},
  note={\newline{\color{black}\nolinkurl{HTTPS://math.uchicago.edu/~drinfeld/langlands/QuantizationHitchin.pdf}}}
}

@article{fre05,
  title={{Wakimoto} modules, opers and the center at the critical level},
  author={Edward Frenkel},
  journal={Adv. Math.},
  volume={195},
  issue={2},
  pages={297--404},
  year={2005}
}

@article{fft10,
  title={{Gaudin} models with irregular singularities},
  author={Boris Feigin and Edward Frenkel and Toledano Laredo, Valerio},
  journal={Adv. Math.},
  volume={223},
  issue={3},
  pages={873--948},
  year={2010}
}

@incollection{fg06,
  title={Local geometric {Langlands} correspondence and affine {Kac--Moody} algebras},
  author={Edward Frenkel and Dennis Gaitsgory},
  booktitle={Progr. Math. 253},
  publisher={Birkh{\"a}user},
  pages={69--260},
  originalbooktitle={Algebraic geometry and number theory},
  originalseries={Progr. Math.},
  originalvolume={253},
  year={2006}
}

@incollection{fg10,
  title={{Weyl} modules and opers without monodromy},
  author={Edward Frenkel and Dennis Gaitsgory},
  booktitle={Progr. Math. 279},
  publisher={Birkh{\"a}user},
  pages={101--121},
  originalbooktitle={Arithmetic and geometry around quantization},
  originalseries={Progr. Math.},
  originalvolume={279},
  year={2010}
}

@article{fg08,
  title={Geometric realizations of {Wakimoto} modules at the critical level},
  author={Edward Frenkel and Dennis Gaitsgory},
  journal={Duke Math. J.},
  volume={143},
  issue={1},
  pages={117--203},
  note={arXiv:math/0603524},
  numbering={arXiv:math/0603524},
  year={2008}
}

@book{gro03,
  title={Rev\^etements \'etales et groupe fondamental ({SGA} 1)},
  author={Alexander Grothendieck},
  series={Documents Math\'ematiques},
  publisher={SMF},
  volume={3},
  fullpublisher={Soci\'et\'e Math\'ematique de France},
  year={2003}
}

@article{bf08,
  title={Equivariant {Satake} category and {Kostant}--{Whittaker} reduction},
  author={Roman Bezrukavnikov and Michael Finkelberg},
  journal={Mosc. Math. J.},
  volume={8},
  issue={1},
  pages={39--72},
  note={arXiv:0707.3799v2},
  numbering={arXiv:0707.3799v2},
  fulljournal={Moscow Mathematical Journal},
  year={2008}
}

@article{ag15,
  title={Singular support of coherent sheaves and the geometric {Langlands} conjecture},
  author={Dima Arinkin and Dennis Gaitsgory},
  journal={Selecta Math. (N.S.)},
  volume={21},
  issue={1},
  pages={1--199},
  note={arXiv:1201.6343v4},
  year={2015}
}

@misc{ber21,
  title={On the geometric {Ramanujan} conjecture},
  author={Dario Beraldo},
  howpublished={arXiv:2103.17211},
  year={2021}
}

@misc{fr22,
  title={Non-vanishing of geometric {Whittaker} coefficients for reductive groups},
  author={Joakim F{\ae}rgeman and Sam Raskin},
  howpublished={arXiv:2207.02955v1},
  year={2022}
}

@article{abbgm05,
  title={Modules over the small quantum group and semi-infinite flag manifold},
  author={Sergey Arkhipov and Roman Bezrukavnikov and Alexander Braverman and Dennis Gaitsgory and Ivan Mirkovi{\'c}},
  journal={Transform. Groups},
  volume={10},
  issue={3-4},
  pages={279--362},
  note={arXiv:math/0505280},
  numbering={arXiv:math/0505280},
  year={2005}
}

@article{bbm04,
  title={Some results about the geometric {Whittaker} model},
  author={Roman Bezrukavnikov and Alexander Braverman and Ivan Mirkovi{\'c}},
  journal={Adv. Math.},
  volume={186},
  issue={1},
  pages={143--152},
  note={Corrected arXiv:math/0210250v2},
  year={2004}
}

@book{mum70,
  title={Abelian varieties},
  author={David Mumford},
  series={Tata Inst. Fund. Res. Stud. Math.},
  publisher={Oxford Univ. Press},
  volume={5},
  fullpublisher={Oxford University Press},
  year={1970}
}

@misc{gl22,
  title={Parameters and duality for the metaplectic geometric {Langlands} theory},
  author={Dennis Gaitsgory and Sergey Lysenko},
  howpublished={Corrected arXiv:1608.00284v7},
  year={2022}
}

@article{bfw16,
  title={Hilbertian fields and {Galois} representations},
  author={Lior Bary-Soroker and Arno Fehm and Gabor Wiese},
  journal={J. Reine Angew. Math.},
  volume={712},
  pages={123--139},
  doi={10.1515/crelle-2013-0116},
  archivePrefix={arXiv},
  eprint={1203.4217},
  year={2016}
}

@article{mis15,
  title={Langlands parameters associated to special maximal parahoric spherical representations},
  author={Manish Mishra},
  journal={Proc. AMS},
  volume={143},
  issue={5},
  pages={1933--1941},
  doi={10.1090/S0002-9939-2014-12392-6},
  archivePrefix={arXiv},
  eprint={1212.0273},
  year={2015}
}

@incollection{h03,
  title={Patching and {Galois} theory},
  author={David Harbater},
  booktitle={MSRI Publ. 41},
  publisher={Cambridge Univ. Press},
  pages={313--424},
  fullseries={Mathematical Sciences Research Institute Publications},
  originalbooktitle={Galois Groups and Fundamental Groups},
  originaleditor={Leila Schneps},
  originalseries={MSRI Publ.},
  originalvolume={41},
  originaladdress={Cambridge},
  year={2003}
}

@article{e92,
  title={N{\'e}ron models and tame ramification},
  author={Bas Edixhoven},
  journal={Compos. Math.},
  volume={81},
  issue={3},
  pages={291--306},
  year={1992}
}

@article{tt16,
  title={{Ferrand} pushouts for algebraic spaces},
  author={Michael Temkin and Ilya Tyomkin},
  journal={Eur. J. Math.},
  volume={2},
  issue={4},
  pages={960--983},
  doi={10.1007/s40879-016-0115-3},
  archivePrefix={arXiv},
  eprint={1305.6014},
  year={2016}
}

@article{gr72,
  title={Une propri{\'e}t{\'e} des couples hens{\'e}liens},
  author={Laurent Gruson},
  journal={Publ. S{\'e}m. Math. Inform. Rennes},
  pages={1--13},
  url={https://www.numdam.org/item/PSMIR_1972___4_A10_0.pdf},
  note={Colloque d'alg{\`e}bre commutative, no.~4, Exp.~10. \newline{\color{black}\nolinkurl{HTTPS://WWW.numdam.org/item/PSMIR_1972___4_A10_0.pdf}}},
  year={1972}
}

@article{ny19,
  title={Spectral action in {Betti} geometric {Langlands}},
  author={David Nadler and Zhiwei Yun},
  journal={Israel J. Math.},
  volume={232},
  issue={1},
  pages={299--349},
  doi={10.1007/s11856-019-1871-9},
  fulljournal={Israel Journal of Mathematics},
  year={2019}
}

@article{mt09,
  title={Nilpotent centralizers and {Springer} isomorphisms},
  author={George McNinch and Donna Testerman},
  journal={J. Pure Appl. Algebra},
  volume={213},
  issue={7},
  pages={1346--1363},
  doi={10.1016/j.jpaa.2008.12.007},
  fulljournal={Journal of Pure and Applied Algebra},
  year={2009}
}

@article{ffr10,
  title={Opers with irregular singularity and spectra of the shift of argument subalgebra},
  author={Boris Feigin and Edward Frenkel and Leonid Rybnikov},
  journal={Duke Math. J.},
  volume={155},
  issue={2},
  pages={337--363},
  doi={10.1215/00127094-2010-057},
  archivePrefix={arXiv},
  eprint={0712.1183},
  year={2010}
}

@article{del02,
  title={Cat{\'e}gories tensorielles},
  author={Pierre Deligne},
  journal={Mosc. Math. J.},
  volume={2},
  issue={2},
  pages={227--248},
  doi={10.17323/1609-4514-2002-2-2-227-248},
  fulljournal={Moscow Mathematical Journal},
  year={2002}
}

@article{gro65,
  title={{\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique. {IV}. {\'E}tude locale des sch{\'e}mas et des morphismes de sch{\'e}mas. {II}},
  author={Alexander Grothendieck},
  journal={Publ. Math. IHES},
  volume={24},
  pages={5--231},
  doi={10.1007/BF02684322},
  fulljournal={Publications Math{\'e}matiques de l'IH{\'E}S},
  year={1965}
}

@article{st10,
  title={Trading degree for dimension in the section conjecture: the non-abelian {Shapiro} lemma},
  author={Jakob Stix},
  journal={Math. J. Okayama Univ.},
  volume={52},
  pages={29--43},
  archivePrefix={arXiv},
  eprint={0902.1653},
  year={2010}
}

@article{mi20,
  title={Parity of the {Langlands} parameters of conjugate self-dual representations of {$\mathrm{GL}(n)$} and the local {Jacquet--Langlands} correspondence},
  author={Yoichi Mieda},
  journal={JIMJ},
  volume={19},
  issue={6},
  pages={2017--2043},
  doi={10.1017/S1474748019000045},
  year={2020}
}

@article{rom11,
  title={Composantes connexes et irr{\'e}ductibles en familles},
  author={Matthieu Romagny},
  journal={Manuscripta Math.},
  volume={136},
  issue={1-2},
  pages={1--32},
  doi={10.1007/s00229-010-0424-7},
  year={2011}
}

@article{ces19,
  title={Purity for the {Brauer} group},
  author={Kestutis {\v C}esnavi{\v c}ius},
  journal={Duke Math. J.},
  volume={168},
  issue={8},
  pages={1461--1486},
  doi={10.1215/00127094-2018-0057},
  year={2019}
}

@article{fg21,
  title={Residues on affine {Grassmannians}},
  author={Mathieu Florence and Philippe Gille},
  journal={J. Reine Angew. Math.},
  volume={776},
  pages={119--150},
  doi={10.1515/crelle-2021-0007},
  note={arXiv:1910.14509},
  numbering={arXiv:1910.14509},
  year={2021}
}

@incollection{gd77,
  title={La classe de cohomologie associ{\'e}e {\`a} un cycle},
  author={Alexander Grothendieck and Pierre Deligne},
  booktitle={{SGA} $4\frac{1}{2}$, Exp. IV, LNM 569},
  publisher={Springer},
  pages={129--153},
  fullseries={Lecture Notes in Mathematics},
  originalbooktitle={Cohomologie {\'e}tale ({SGA} $4\frac{1}{2}$), Expos{\'e} {IV}},
  originalseries={Lecture Notes in Math.},
  originalvolume={569},
  originaladdress={Berlin},
  year={1977}
}

@article{fre04,
  title={Recent advances in the {Langlands} program},
  author={Edward Frenkel},
  journal={Bull. AMS},
  volume={41},
  issue={2},
  pages={151--184},
  doi={10.1090/S0273-0979-04-01001-8},
  year={2004}
}

@article{hr08,
  title={Appendix: {On} parahoric subgroups},
  author={Thomas Haines and Michael Rapoport},
  journal={Adv. Math.},
  volume={219},
  issue={1},
  pages={188--198},
  doi={10.1016/j.aim.2008.04.020},
  year={2008}
}

@book{am69,
  title={Introduction to Commutative Algebra},
  author={Michael Francis Atiyah and Ian Grant Macdonald},
  publisher={Addison-Wesley},
  year={1969}
}

@article{f04,
  title={Opers on the projective line, flag manifolds and {Bethe Ansatz}},
  author={Edward Frenkel},
  journal={Mosc. Math. J.},
  volume={4},
  issue={3},
  pages={655--705},
  doi={10.17323/1609-4514-2004-4-3-655-705},
  archivePrefix={arXiv},
  eprint={math/0308269},
  year={2004}
}

@article{dg02,
  title={The gerbe of {Higgs} bundles},
  author={Ron Donagi and Dennis Gaitsgory},
  journal={Transform. Groups},
  volume={7},
  issue={2},
  pages={109--153},
  doi={10.1007/s00031-002-0008-z},
  archivePrefix={arXiv},
  eprint={math/0005132},
  year={2002}
}

@article{n10,
  title={Le lemme fondamental pour les alg{\`e}bres de {Lie}},
  author={Bao-Ch{\^a}u Ng{\^o}},
  journal={Publ. Math. IHES},
  volume={111},
  pages={1--169},
  doi={10.1007/s10240-010-0026-7},
  archivePrefix={arXiv},
  eprint={0801.0446},
  fulljournal={Publications Math{\'e}matiques de l'IH{\'E}S},
  year={2010}
}

@article{ghmp19,
  title={Root system chip-firing {I}: interval-firing},
  author={Pavel Galashin and Sam Hopkins and Thomas McConville and Alexander Postnikov},
  journal={Math. Z.},
  volume={292},
  issue={3-4},
  pages={1337--1385},
  doi={10.1007/s00209-018-2159-1},
  archivePrefix={arXiv},
  eprint={1708.04850},
  year={2019}
}

@article{bvv24,
  title={Estimates for zero loci of {Bernstein}--{Sato} ideals},
  author={Nero Budur and Robin van der Veer and Van Werde, Alexander},
  journal={Publ. RIMS},
  volume={60},
  issue={3},
  pages={607--628},
  doi={10.4171/PRIMS/60-3-7},
  archivePrefix={arXiv},
  eprint={2111.03334},
  year={2024}
}

@article{ds13,
  title={On the derived category of a graded commutative noetherian ring},
  author={Ivo Dell'Ambrogio and Greg Stevenson},
  journal={J. Algebra},
  volume={373},
  pages={356--376},
  doi={10.1016/j.jalgebra.2012.09.038},
  archivePrefix={arXiv},
  eprint={1107.4764},
  year={2013}
}

@article{mum71,
  title={Theta characteristics of an algebraic curve},
  author={David Mumford},
  journal={Ann. Sci. \'{E}cole Norm. Sup. (4)},
  volume={4},
  issue={2},
  pages={181--192},
  doi={10.24033/asens.1209},
  year={1971}
}

@article{aw45,
  title={Axiomatic characterization of fields by the product formula for valuations},
  author={Emil Artin and George Whaples},
  journal={Bull. Amer. Math. Soc.},
  volume={51},
  pages={469--492},
  doi={10.1090/S0002-9904-1945-08383-9},
  year={1945}
}

@article{gin01,
  title={The global nilpotent variety is {Lagrangian}},
  author={Victor Ginzburg},
  journal={Duke Math. J.},
  volume={109},
  issue={3},
  pages={511--519},
  doi={10.1215/S0012-7094-01-10933-2},
  year={2001}
}

@incollection{cog07,
  title={{$L$}-functions and converse theorems for {$\mathrm{GL}_n$}},
  author={James Cogdell},
  booktitle={IAS/Park City Math. Ser. 12},
  publisher={AMS},
  pages={97--177},
  originalbooktitle={Automorphic Forms and Applications},
  originalseries={IAS/Park City Math. Ser.},
  originalvolume={12},
  year={2007}
}

@article{n06,
  title={Fibration de {Hitchin} et endoscopie},
  author={Bao-Ch{\^a}u Ng{\^o}},
  journal={Invent. Math.},
  volume={164},
  issue={2},
  pages={399--453},
  doi={10.1007/s00222-005-0483-7},
  archivePrefix={arXiv},
  eprint={math/0406599},
  year={2006}
}

@article{gro66,
  title={{\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique. {IV}. {\'E}tude locale des sch{\'e}mas et des morphismes de sch{\'e}mas. {III}},
  author={Alexander Grothendieck},
  journal={Publ. Math. IHES},
  volume={28},
  pages={5--255},
  doi={10.1007/BF02684343},
  year={1966}
}

@article{mpr11,
  title={Two generalizations of the {PRV} conjecture},
  author={Pierre-Louis Montagard and Boris Pasquier and Nicolas Ressayre},
  journal={Compos. Math.},
  volume={147},
  pages={1321--1336},
  doi={10.1112/S0010437X10005233},
  year={2011}
}

@article{r12,
  title={A geometric proof of the {Feigin--Frenkel} theorem},
  author={Sam Raskin},
  journal={Represent. Theory},
  volume={16},
  pages={489--512},
  doi={10.1090/S1088-4165-2012-00417-4},
  archivePrefix={arXiv},
  eprint={1106.3112},
  year={2012}
}

@article{jia23,
  title={On the {Chow} theory of projectivizations},
  author={Qingyuan Jiang},
  journal={JIMJ},
  volume={22},
  issue={3},
  pages={1465--1508},
  doi={10.1017/S1474748021000451},
  year={2023}
}

@article{magee20,
  title={{Littlewood--Richardson} coefficients via mirror symmetry for cluster varieties},
  author={Timothy Magee},
  journal={Proc. LMS},
  volume={121},
  issue={3},
  pages={463--512},
  doi={10.1112/plms.12329},
  year={2020}
}

@article{birk20,
  title={On the {$p$}-adic {Langlands} correspondence for algebraic tori},
  author={Christopher Birkbeck},
  journal={J. Th\'eor. Nombres Bordeaux},
  volume={32},
  issue={1},
  pages={133--158},
  doi={10.5802/jtnb.1114},
  year={2020}
}

@article{z19,
  title={Companions on {Artin} stacks},
  author={Weizhe Zheng},
  journal={Math. Z.},
  volume={292},
  issue={1--2},
  pages={57--81},
  archivePrefix={arXiv},
  eprint={1512.08929},
  year={2019}
}

@article{s91,
  title={{$\mathcal D$}-modules on analytic spaces},
  author={Morihiko Saito},
  journal={Publ. RIMS},
  volume={27},
  issue={2},
  pages={291--332},
  doi={10.2977/PRIMS/1195169840},
  year={1991}
}

@article{gps24,
  title={Microlocal {Morse} theory of wrapped {Fukaya} categories},
  author={Sheel Ganatra and John Pardon and Vivek Shende},
  journal={Ann. Math.},
  volume={199},
  issue={3},
  pages={943--1042},
  doi={10.4007/annals.2024.199.3.1},
  archivePrefix={arXiv},
  eprint={1809.08807},
  year={2024}
}

@article{yz11,
  title={Integral homology of loop groups via {Langlands} dual groups},
  author={Zhiwei Yun and Xinwen Zhu},
  journal={Represent. Theory},
  volume={15},
  pages={347--369},
  archivePrefix={arXiv},
  eprint={0909.5487},
  year={2011}
}

@article{b05,
  title={Quasi-isolated elements in reductive groups},
  author={C{\'e}dric Bonnaf{\'e}},
  journal={Comm. Algebra},
  volume={33},
  issue={7},
  pages={2315--2337},
  doi={10.1081/AGB-200063602},
  archivePrefix={arXiv},
  eprint={math/0402276},
  fulljournal={Communications in Algebra},
  year={2005}
}

@article{r21,
  title={{$W$}-algebras and {Whittaker} categories},
  author={Sam Raskin},
  journal={Selecta Math. (N.S.)},
  volume={27},
  issue={3},
  pagetotal={114},
  doi={10.1007/s00029-021-00641-6},
  archivePrefix={arXiv},
  eprint={1611.04937},
  note={Art. 46. arXiv:1611.04937v1},
  numbering={arXiv:1611.04937v1},
  fulljournal={Selecta Mathematica. New Series},
  year={2021}
}

@article{bmr05,
  title={A geometric approach to complete reducibility},
  author={Michael Bate and Benjamin Martin and Gerhard R{\"o}hrle},
  journal={Inventiones Mathematicae},
  volume={161},
  number={1},
  pages={177--218},
  archivePrefix={arXiv},
  eprint={math/0408109},
  year={2005}
}

@article{rs21,
  title={The motivic {Satake} equivalence},
  author={Timo Richarz and Jakob Scholbach},
  journal={Mathematische Annalen},
  volume={380},
  number={3--4},
  pages={1595--1653},
  doi={10.1007/s00208-021-02176-9},
  archivePrefix={arXiv},
  eprint={1909.08322},
  year={2021}
}

@article{k81,
  title={Irreducibility of principal series representations for {Hecke} algebras of affine type},
  author={{Shin-ichi} Kato},
  journal={Journal of the Faculty of Science, University of Tokyo, Section IA, Mathematics},
  volume={28},
  number={3},
  pages={929--943},
  doi={10.15083/00039616},
  url={https://doi.org/10.15083/00039616},
  note={Issued in 1982. \newline{\color{black}\nolinkurl{HTTPS://doi.org/10.15083/00039616}}},
  year={1981}
}

\appendix
\section*{Acknowledgements and AI Disclosure}

The author became aware of this website (\url{https://jihaoliu.org/liuxiv.html}) in early December, 2026. This project is inspired and motivated by that website. The AI tool being used in this paper is GPT 6.3 Astra. This work was completed on December 29, 2026. Most of the ideas in this paper are from AI tools. All of the proofs have been carefully verified by the authors and different AI models. All of the proofs have been carefully rewritten by the authors. The authors take full responsibility for the correctness of the proofs in this work.

\end{document}